\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage[a4paper,margin=23mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath,mathrsfs,microtype}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5<6.5-8>rsfs7<8->rsfs10}{}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\allowdisplaybreaks[2]
\begin{document}
\title{Global exact controllability to trajectories for heat equations with polynomial reactions of odd degree and positive leading coefficient}
\author{Kaiwen Jin\thanks{\texttt{yui.ui.siki@gmail.com}}}
\date{December 27, 2026}
\maketitle

\begin{abstract}
We consider the Dirichlet heat equation with a polynomial reaction of odd degree at least three and positive leading coefficient. The lower coefficients are arbitrary. On any smooth bounded connected domain in any dimension, a bounded control acting on any nonempty open subset can steer any bounded initial state to the endpoint of any bounded controlled trajectory in any prescribed positive time. The solution stays bounded throughout. The main step is to add a smooth spatial increment to any uniform accuracy in arbitrarily short time, even beyond the support of the control. We construct a pulse that oscillates in the direction normal to a sphere. In a local expansion for the decay of this wave we prescribe the positive peak heights and the future mean independently to any fixed order. This allows even powers and a constant term in the reaction. A local control then gives exact agreement with the reference trajectory.
\end{abstract}

\section{Introduction}\label{sec:intro}

Consider the heat equation with a source depending on the temperature and a force acting only in a subregion. A large initial value far from that subregion can drive a solution to blow-up. Can the force keep the solution bounded and make it agree at a prescribed time with another solution? We study this question for reactions that amplify sufficiently large positive and negative values, allowing different behavior on the two sides of zero.

Let $\Omega\subset\mathbb R^d$, $d\ge1$, be a bounded connected domain with smooth boundary, let $\omega\subset\Omega$ be a nonempty open set and let $T_f>0$. We use $\Delta=\sum_{j=1}^d\partial_{x_j}^2$. The controlled equation is
\begin{equation}\label{eq:domain}
 \begin{cases}
 \partial_t y-\Delta y=P(y)+\mathbf1_\omega h
      &\text{in }(0,T_f)\times\Omega,\\
 y=0 &\text{on }(0,T_f)\times\partial\Omega,\\
 y(0)=y_0 &\text{in }\Omega .
 \end{cases}
\end{equation}
All data, states and controls are real. We extend the control by zero off $\omega$. A bounded solution means a distributional solution with the indicated traces and
\[
 y\in L^\infty((0,T_f)\times\Omega)\cap C([0,T_f];L^2(\Omega))
          \cap L^2(0,T_f;H^1_0(\Omega)),\qquad
 y_t\in L^2(0,T_f;H^{-1}(\Omega)).
\]
A reference trajectory $\bar y$ is such a solution with its own initial value $\bar y_0$ and bounded control $\bar h$. The target is $\bar y(T_f)$. If the solutions agree before $T_f$, we can follow $\bar y$ for the remaining time by using $\bar h$.

Fern\'andez-Cara and Zuazua \cite[(1.6), Theorems~1.1--1.2]{FCZ} studied this endpoint condition for nonlinear heat equations. They obtain it under their local regularity and derivative hypotheses when the reaction is $o(|y|\log^{3/2}(1+|y|))$ at infinity and a bounded trajectory exists. They also exhibit reactions for which localized control cannot prevent blow-up. In the example of \cite[Remark~1.1]{FCZ} the reaction has the same sign at both ends of the real line. The signs matter in the present problem. For the family $K y\log^\alpha(2+|y|)$ with either sign of $K$ and $1<\alpha<2$, Le Balc'h \cite[Theorem~1.1]{LB26} proves global null controllability in arbitrary positive time.

The focusing cubic admits global approximate controllability and exact control to zero \cite{Jin}. In that construction a periodic solution adjusts the outgoing mean and the time derivative of the descending wave adjusts the peak heights \cite[Sections~10.3, 15.5 and 16.3]{Jin}. We use both solutions. For a general polynomial, even powers can prevent cancellation between opposite lobes. In the local expansions we prescribe the positive maxima and leave the depths of the negative lobes free. The remaining wave also requires different decay estimates in degree three and in higher degrees. We use the resulting pulse to reach a neighborhood of a given trajectory and then obtain exact agreement at the prescribed time.

\begin{theorem}\label{thm:main}
Let $\Omega,\omega,d,T_f$ be as above and let
\[
          P(s)=\sum_{l=0}^{2m+1}a_l s^l,\qquad
          m\in\mathbb N,\quad m\ge1,\qquad a_{2m+1}>0,
\]
with all lower coefficients real and arbitrary. For every $y_0\in L^\infty(\Omega)$ and every bounded reference trajectory $\bar y$ of \eqref{eq:domain} with $\bar h\in L^\infty((0,T_f)\times\omega)$ there is a control $h\in L^\infty((0,T_f)\times\omega)$ for which the bounded solution of \eqref{eq:domain} exists throughout the interval and satisfies
\[
                         y(T_f)=\bar y(T_f)\quad\text{in }L^2(\Omega).
\]
\end{theorem}

There is no prescribed bound on the control or the intermediate states. The control may change sign. When $P(0)=0$ the zero trajectory gives global null controllability. A constant term is permitted, in which case the zero function need not be a trajectory. The theorem concerns bounded initial data and targets supplied by actual solutions.

\subsection{How the control is constructed}

Two different accuracies occur in the proof. On an interior ball we can add an arbitrary smooth increment to any uniform accuracy in arbitrarily short time. The force is confined to a concentric ball of half the radius. By repeating this operation along paths one can bring the state close to the reference. The remaining error must vanish exactly. A bounded-potential control estimate and a sequence of corrections with quadratic errors accomplish this on a final time interval. Section~\ref{sec:reduction} proves this reduction, including the time spent reproducing the increments.

The rest of the proof constructs one such increment. The physical domain need not be a ball. We use a sphere inside the actuator and a larger sphere enclosing the support of the increment. A radial solution of a linear heat equation gives a normal coordinate in which many oscillations fit between the two spheres. The speed of its level sets and the size of its radial derivative determine the time and amplitude scales of the nonlinear pulse. Near the larger sphere the limiting normal equation reduces to a heat equation on the line with the pure power source. Sections~\ref{sec:radial}--\ref{sec:selection} construct an evolution for this limit by prescribing successive extrema. Their heights fix when the wave leaves its oscillating state. We need the actual numbering of the extrema, since an error of half a period would interchange their signs.

The pulse must carry an angularly varying background. Linearization around a large oscillator produces growing modes, and propagation from one end of a long time interval can amplify small errors. Section~\ref{sec:graph} shows how the phase and amplitude of the stationary oscillation control the linearized equation on small spatial regions. Sections~\ref{sec:primary}--\ref{sec:angprod} first construct a field with a cutoff in spherical harmonics. Sections~\ref{sec:angular}--\ref{sec:rates} obtain estimates independent of the angular degree, including those above the cutoff. A terminal condition on selected tests controls the growing components. A signed quadratic form and a local estimate in the two oscillator coordinates give two bounds for one and the same solution. Sections~\ref{sec:finite}--\ref{sec:integral} use these estimates to correct the field up to the time when the oscillations start to decay.

The desired increment enters through the future solution on the interior side of the moving wave. In Sections~\ref{sec:overlap} and \ref{sec:match} we construct local expansions at fixed physical centers. One solution of the linearized periodic equation changes the future mean. A time translation of the descending wave changes the positive maxima while preserving that mean. At each order we match the ordinary future field and the heights of the numbered positive maxima. Agreement on overlaps then follows from an estimate using both end values and these maxima.

Even a small residual outside the actuator would amount to an additional force. Section~\ref{sec:physical} cancels it on the true domain. The control can then be switched off, leaving the prescribed increment and a wave concentrated in a thin annulus. Section~\ref{sec:release} proves that this wave dissipates. In degree three we must first choose the line evolution to cancel the mass contributed by the nonlinear source together with the initial mass. For higher degrees an estimate on the absolute mass and height suffices.

\tableofcontents

\section{From a local increment to exact control}\label{sec:reduction}

Write $S_D(t)$ for the Dirichlet heat semigroup, and $C_0(\Omega)$ for the continuous functions on $\overline\Omega$ vanishing on the boundary. In this section we use $T_f$ for the prescribed terminal time. The question about the nonlinear equation reduces to the following assertion, in which no terminal time is fixed.

\begin{proposition}\label{prop:ball}
For each dimension and degree as in Theorem~\ref{thm:main} there is a number $D_g>3$ with the following property. Suppose $B(0,D_g)\subset\Omega$ and $P$ is monic. Given $g\in C_0(\Omega)$, $F\in C_c^\infty(B(0,2))$ and $\epsilon,b>0$, one can find a time $0<s<b$ and a bounded force supported in a compact spatial subset of $B(0,1)$ such that the solution from $g$ stays bounded and
\[
                    \|y(s)-g-F\|_\infty<\epsilon .
\]
\end{proposition}

In particular the increment can be supported a positive distance from the force. We first prove the reduction to Proposition~\ref{prop:ball}. Its proof occupies the rest of the article.

\subsection{Bounded solutions and local control}

For a bounded source $H$ we use
\[
 y(t)=S_D(t)y_0+\int_0^t S_D(t-v)H(v)\,dv .
\]
The Dirichlet kernel is nonnegative and bounded by the free heat kernel $(4\pi t)^{-d/2}\exp(-|x-x'|^2/(4t))$. The operators $S_D(t)$ act strongly continuously on $L^2$ and on $C_0$ and map bounded data into $C_0$ at positive times \cite[Chs.~3--5]{Arendt}. Hence $y$ is continuous into $C_0$ at positive times. Indeed the last $\eta$ units of the integral cost at most $\eta\|H\|_\infty$, and on the remaining interval strong continuity applies after smoothing. At zero we only require $L^2$ continuity for bounded data. The energy theorem \cite[Theorem~1.1]{ADLO}, applied with $H^1_0\subset L^2\subset H^{-1}$ and the Dirichlet form, gives the weak solution in the class of Theorem~\ref{thm:main}. Testing on Dirichlet eigenfunctions identifies it with this formula.

With $H=P(y)+\mathbf1_\omega h$, contraction in the supremum norm on a fixed bounded range gives local existence. Two bounded solutions for the same data coincide by the Lipschitz bound on their range and Gronwall's inequality. Thus one can continue the solution as long as the bound persists. We use the same facts with a bounded measurable dependence on space and time and a uniform local Lipschitz bound in $y$.

Fix a ball $O\Subset\omega$. We shall use the linear result of Fern\'andez-Cara and Zuazua \cite[Theorem~3.1]{FCZ}. For $l>0$, a bounded measurable potential $a$ on $(0,l)\times\Omega$ and $z_0\in L^2(\Omega)$ there is a control $v$ for
\[
 z_t-\Delta z+az=\mathbf1_O v,\qquad z(0)=z_0,\quad z(l)=0
\]
with homogeneous Dirichlet data and
\[
 \|v\|_\infty\le
 \exp\!\big\{C(1+l^{-1}+l+(\sqrt l+l)\|a\|_\infty+\|a\|_\infty^{2/3})\big\}\|z_0\|_2 .
\]
Here $C$ depends on $\Omega$ and $O$. Our smooth connected domain satisfies the $C^2$ assumption. We may translate the time interval and take real parts for real data and potential.

\begin{lemma}\label{lem:tracking}
Fix $0<S<T_f$. There is $\nu>0$ such that, on any subinterval $[t_a,t_a+S]$ of the reference trajectory, an initial discrepancy of essential supremum less than $\nu$ can be removed exactly at the right endpoint by a bounded change of the control on $O$. The perturbed solution stays bounded.
\end{lemma}

\begin{proof}
Let $z=y-\bar y$, $M=\|\bar y\|_\infty$. On $|z|\le1$ write
\[
 a=-P'(\bar y),\quad N(t,x,z)=P(\bar y+z)-P(\bar y)-P'(\bar y)z,\qquad
 |N(t,x,z)|\le C_N|z|^2
\]
with $C_N=1+\frac12\max_{[-M-1,M+1]}|P''|$. The potential $a$ has the same bound on every subinterval. Temporarily truncate the argument of $N$ to $[-1,1]$, so the discrepancy equation with right side $N+\mathbf 1_Ov$ and left side $z_t-\Delta z+az$ is globally Lipschitz in $z$.

Put $r=3/2$, $s_j=(S/3)r^{-j}$ and $t_{j+1}=t_j+s_j$, $t_0=t_a$. Their lengths sum to $S$. At time $t_j$ let $z_j=z(t_j)$ and $a_j=\|z_j\|_\infty$. Use the linear theorem above to choose a control $v_j$ for the linear equation from $z_j$ with the same $a$. Its solution $\ell_j$ satisfies
\[
 \|v_j\|_\infty+\|\ell_j\|_\infty\le e^{A r^j}a_j
\]
for a single $A>0$ depending only on the fixed data, by $\|z_j\|_2\le|\Omega|^{1/2}a_j$ and the heat sup estimate with factor $e^{S\|a\|_\infty}$. The discrepancy under the same control satisfies
\[
 \sup_{t_j\le t\le t_{j+1}} \|z(t)-\ell_j(t)\|_\infty
    \le C_2\sup_{t_j\le t\le t_{j+1}}\|z(t)\|_\infty^2,
 \qquad C_2=1+S e^{S\|a\|_\infty} C_N .
\]
This estimate holds up to every intermediate time with the two suprema truncated there. It follows directly by Duhamel and Gronwall. If $E_j=e^{A r^j}a_j\le(8C_2)^{-1}$, the bound $\sup\|z\|_\infty\le2E_j$ follows by a first-contact argument, since $E_j+4C_2E_j^2<2E_j$ when $E_j>0$. At a merely bounded starting datum the mild formula gives $\limsup_{t\downarrow t_j}\|z(t)\|_\infty\le a_j$. If $E_j=0$ take zero perturbing control throughout the remainder. Thus the truncation is inactive and
\[
     a_{j+1}\le4C_2 e^{2Ar^j}a_j^2\le e^{B r^j}a_j^2,\qquad
     B=2A+\log(4C_2).
\]
Choose $b>A+\log(8C_2)$ with $(2-r)b>B$, and $\nu=e^{-b}$. Induction gives $a_j\le e^{-b r^j}$, so the premise on $E_j$ holds throughout. Both the piecewise controls and the discrepancy are bounded, with suprema on the remaining tail tending to zero. In particular the control formed from the pieces and extended by zero off $O$ is measurable and bounded. The heat integral identity on each finite concatenation passes to $t_a+S$ in $L^2$ by strong continuity and bounded forcing. It gives zero discrepancy there, with no endpoint measure. Adding back $\bar y,\bar h$ proves the lemma.
\end{proof}

\subsection{Propagation along a path}

Call an open set $U\subset\Omega$ available if, from any $g\in C_0(\Omega)$, we can add any $F\in C_c^\infty(U)$ to arbitrary uniform accuracy in arbitrarily short positive time using bounded controls in $\omega$ and bounded solutions. The bound during the control may depend on the accuracy and time allowed.

Each ball compactly contained in $\omega$ is available. Use the force $F/h$ for time $h$. Its linear contribution is bounded by $\|F\|_\infty$ and converges uniformly to $F$ by strong continuity. The reaction integral is $O(h)$ on a fixed larger bounded range, so the solution stays there for small $h$. Availability passes to unions by a partition of unity on the compact support, taking each new initial state to be the actual state reached in the preceding step.

If $U$ is available, any bounded forced trajectory from a $C_0$ state with force supported in a compact subset of $U$ can be reproduced at its endpoint to any uniform tolerance in the given duration plus arbitrarily little extra time. Truncate the polynomial outside the symmetric interval of radius two more than the known bound. Approximate the force in space-time $L^q$, $q>d+2$, by time steps with smooth values compact in $U$. Hölder's inequality with the heat kernel and Gronwall give uniform approximation for the clipped equation, and the clipping is inactive for this approximant. Subdivide the steps to mesh $h$. For a substep of length $l\le h$ and fixed value $V$, evolving freely from the same state and then adding $lV$ has error at most
\[
 l\sup_{0\le r\le h}\|S_D(r)V-V\|_\infty+C l^2\|V\|_\infty
\]
since the forced and free states differ by $O(l\|V\|_\infty)$ throughout. The total error after multiplication by the fixed Gronwall factor tends to zero for the finite list of values $V$. Replace each formal addition by an available one with sufficiently small total error and duration. Free portions stay in the unclipped range. The short additions use their own bounded actual solutions. Only the simulated endpoint is compared, since the simulated equation is autonomous.

Write $p=2m+1$ for the degree of $P$. Let $B(c,l)$ be available and $B(c,D_g l)\subset\Omega$. Under
\[
 x=c+l x',\qquad t=l^2t',\qquad Y=(l^2 a_p)^{1/(p-1)}y=:\lambda_l y,
\]
the new polynomial is $\lambda_l l^2 P(Y/\lambda_l)$ and the force and increment are multiplied by $\lambda_l l^2$ and $\lambda_l$, respectively. The polynomial is monic. Proposition~\ref{prop:ball} gives a bounded trajectory adding any prescribed smooth increment supported compactly in $B(c,2l)$ to the desired accuracy after reversing the scaling. Its force has compact spatial support in $B(c,l)$, so the preceding approximation applies. Allowing half the time and error for each of the two approximations proves availability of $B(c,2l)$.

A polygonal path in $\Omega$ from a point of $\omega$ to any given interior point has positive distance from $\partial\Omega$. Choose one $l>0$ small enough along this path and start with a ball compactly contained in $\omega$. At steps of length less than $l/2$, the next ball of radius $l$ is contained in the doubled ball. Thus $\Omega$ is available.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:ball}]
Evolve freely to a small time $0<t_0<T_f/4$ at which the state is $g\in C_0(\Omega)$. Take $S=(T_f-t_0)/2$ and $\nu$ from Lemma~\ref{lem:tracking}. Approximate $\bar y(t_0)-g$ to within $\nu/4$ in the uniform norm by a smooth compactly supported function, first cutting off near the boundary and then mollifying. Add this increment to within $\nu/4$ in a time $0<h<S$ so short that $\|\bar y(t_0+h)-\bar y(t_0)\|_\infty<\nu/4$. The discrepancy at the actual arrival time is less than $\nu$.

Apply Lemma~\ref{lem:tracking} there, then follow the reference with its own control until $T_f$. This gives a bounded control and a bounded state. The heat equation with the resulting bounded source gives the energy regularity and the two $L^2$ traces on the full interval.
\end{proof}

\section{The normal coordinate and the stationary oscillations}\label{sec:radial}

We work in the setting of Proposition~\ref{prop:ball}. Choose a short free evolution from the initial state and reset the time origin at its end. Denote the free solution by $G$. Its value at the new origin can be made arbitrarily close to the given state in $C_0$. Keep the smoothing time fixed from now on. Fix radii
\[
 r_s=\tfrac12,\qquad r_f=\tfrac52,\qquad L_f=r_f-r_s=2,
 \qquad r_s<r_{c0}<r_{c1}<1.
\]
The oscillations will start near $r_s$. When their outer edge reaches $r_f$, they will leave the desired increment behind them. The comparison with $G$ takes place in a collar extending well beyond $r_f$. The size of this collar will be fixed by Gaussian decay in Section~\ref{sec:physical}.

Let $r$ denote radius and $\vartheta\in\Sigma=S^{d-1}$ direction. For $d=1$ use two rays and omit angular derivatives. Put
\[
 p=2m+1,\quad a=1/m,\quad D=1+2a,\quad
 \kappa=a(1+a),\quad H=(d-1)/r.
\]
The identity $a(p-1)=2$ balances a second derivative against the leading reaction. Choose $c=-a_{p-1}/p$, so that the monic polynomial satisfies
\[
                 P(c+v)=v^p+\sum_{i=0}^{p-2}p_i v^i .
\]
We shift by $c$ locally. At the outer edge we must instead subtract the whole free field, since even a constant in the reaction can dominate the oscillation there.

\subsection{An exact change of variables}\label{sec:transform}
Let $K$ tend to infinity along a sequence chosen in Section~\ref{sec:stationary}. Define
\[
 \Lambda=\log K,\qquad M_0=\Lambda/D,\qquad
 X_t=D X_{rr}+H X_r,\qquad
 X(0,r)=K\sqrt{4\pi D}\,\mathbf1_{\{r<r_s\}} .
\]
We use the solution vanishing at infinity given below. Write $T=X(t,r)$, $g=-X_r>0$. Let $t_*$ be the small time when $X(t_*,r_f)=1$ and use
\begin{equation}\label{eq:time}
 u=t/t_*,\qquad \tau=M_0\log u,\qquad
 j=t g^2/M_0,\quad \alpha=t/(M_0r^2).
\end{equation}
Capital $T$ is a spatial variable throughout the construction. The time $\tau$ ranges from $-\infty$ to a fixed positive value. A derivative in $\tau$ holds $T$ fixed unless a different coordinate is specified.

Multiply $G-c$ by a smooth radial cutoff supported in an annulus compactly contained in $\Omega$ and equal to one on the whole collar used in the physical construction. Extend the product by zero and denote it by $B_e$. Set $\mathcal P(Y)=Y_t-\Delta Y-P(Y)$ and $F_e=\mathcal P(c+B_e)$. Choose $\chi=1$ on $T\le1$ and $\chi=0$ on $T\ge2$, smooth with values in $[0,1]$, and put
\[
 A_b=c+\chi(T)B_e,\qquad
 Y=A_b+g^a U(\tau,T,\vartheta).
\]
The identity $X_t-X_{rr}-H X_r=-2a g_r$ cancels the first derivative of $U$ from differentiating $g^a$. Using $g_t=D g_{rr}+Hg_r+H'g$ gives
\begin{align}
 \mathcal P(Y)&=\chi F_e+(M_0/t)g^a\mathcal R(U),\label{eq:normal}\\
 \mathcal R(U)&=U_\tau-j(U_{TT}-W_gU)-\alpha\Delta_\Sigma U
      -\frac{t}{M_0}g^{-a}\big[P(A_b+g^a U)-P(A_b)\big]-f_{\rm lift},\notag\\
 W_g&=\frac{\kappa g_T^2+2a^2 g g_{TT}+aH'}{g^2},\qquad
 f_{\rm lift}=-\frac{t}{M_0}g^{-a}\big[\mathcal P(A_b)-\chi F_e\big].\notag
\end{align}
Here $\Delta_\Sigma$ has nonpositive spectrum. On $T\ge2$ this reads
\begin{equation}\label{eq:shifted}
 \mathcal R(U)=U_\tau-j(U_{TT}+P_\lambda(U))-\alpha\Delta_\Sigma U,\qquad
 P_\lambda(v)=v^p-W_gv+\sum_{i=0}^{p-2}p_i g^{-a(p-i)}v^i .
\end{equation}
The factor $\chi F_e$ is zero wherever the physical field is retained.

\subsection{The radial heat kernel}\label{sec:bessel}
Put $h_0=(d-1)/(2D)$, $z=(r-r_s)/\sqrt t$, $Z=rr_s/(2Dt)$, and define
\begin{align*}
 B(Z)&=\frac{Z^{h_0+1}}{\Gamma(h_0+1)}
          \int_0^2 e^{-Zv}[v(1-v/2)]^{h_0}\,dv,\qquad
 L(t,r)=(r_s/r)^{h_0}B(Z),\\
 g(t,r)&=\frac K{\sqrt t}e^{-z^2/(4D)}L(t,r),\qquad
 X(t,r)=\int_r^\infty g(t,R)\,dR .
\end{align*}
These formulas apply also for $d=1$, when $B=1-e^{-2Z}$. Integrating the derivative of $e^{-Zv}[v(1-v/2)]^{h_0+1}$ gives
\[
 B''+2B'-h_0(h_0+1)B/Z^2=0 .
\]
Indeed for $b=Z^{-h_0-1}B$ the equation is $b''+2b'+2(h_0+1)(b'+b)/Z=0$. Conjugating $D\partial_{rr}+H\partial_r+H'$ by $r^{-h_0}$ gives $D(\partial_{rr}-h_0(h_0+1)/r^2)$. In applying $\partial_t$ minus this last operator to the Gaussian times $B$, the coefficients of $B''$ and $B'$ are $-DZ^2/r^2$ and $-2DZ^2/r^2$. This verifies the equation for $g$ and, by integration, that for $X$.

For real $Z>0$, $0<B(Z)\le\min(1,CZ^{h_0+1})$. At large $|Z|$ in a closed subsector of the right half-plane, $B(Z)=1+O(|Z|^{-1})$ with all fixed relative derivatives. Expand $(1-v/2)^{h_0}$ at zero and use the gamma integral, first on the positive axis and then by holomorphy. The remaining tail is exponentially small. The bound at zero compensates for $r^{-h_0}$ and the Gaussian localizes the initial mass at $r_s$, where $L$ tends to one. This proves the prescribed step. In the exterior, $\log L=-h_0\log(r/r_s)+O(t/r)$ and the derivatives of positive order $i$ of the remainder in $r$ are $O_i(t/r^{i+1})$ by Cauchy's formula.

\paragraph{Comparison with the flat tail.}
Fix $\gamma<1$ close enough to one that $L_f\sqrt{1-\gamma}<r_{c0}-r_s$. Work on $0<T\le C K^\gamma$, $0<t\le C/\Lambda$, with any fixed enlargements of the upper bound in $T$. Put
\[
 d_f(z)=\int_z^\infty e^{-s^2/(4D)}\,ds,\quad
 d_f(z_0)=T/K,\quad M_f(z)=e^{z^2/(4D)}d_f(z),\quad
 M=T/(\sqrt t\,g).
\]
Both $z$ and $z_0$ are at least $c_\gamma\sqrt\Lambda$. For $z$ this follows by integrating on a bounded radial interval immediately beyond $r_s+c_\gamma\sqrt{t\Lambda}$, where $L$ is bounded below. Changing variables in the tail gives
\[
 M=\frac1z\int_0^\infty e^{-w/(2D)-w^2/(4Dz^2)}
                  \frac{L(t,r+\sqrt t\,w/z)}{L(t,r)}\,dw .
\]
The bound on $\partial_r\log L$ and $B(Z)\asymp1$ imply
\[
 M/M_f(z)=1+O(\sqrt t/(zr)),\qquad
 M_f(z)=(2D/z)(1+O(z^{-2})).
\]
Comparing the logarithms of $d_f(z_0)$ and $d_f(z)L(t,r)$ now gives
\[
 z^2\asymp z_0^2\asymp 1+\log(K/T),\qquad |z-z_0|\le C\sqrt t .
\]
Indeed $|\log L|\le C(\sqrt t\,z+t)$ and the flat logarithmic slope is $-1/M_f(z)$. Thus $t_*\sim L_f^2/(4D\Lambda)$. At fixed exterior radius the tail increases for small $t$ by the formula for $X_t$ and the derivative estimates below. A level $T\asymp K^\gamma$ lies strictly inside $r_{c0}$ up to any fixed upper value of $\tau$ for large $K$.

With $j_0=T^2/(M_0M_f(z_0)^2)$ we have
\begin{align}
 j&=\frac{T^2}{M_0 M^2}\asymp T^2\frac{1+\log(K/T)}{\Lambda},
 & j/j_0-1&=O(\sqrt t/z),\label{eq:mobility}\\
 g_T&=\frac{z}{2D\sqrt t}+\frac{h_0}{r}+O(t/r^2),
 &g g_{TT}&=(\log g)_{rr}=-\frac1{2Dt}+\frac{h_0}{r^2}+O(t/r^3).\notag
\end{align}
In particular $j_0/T^2\le1+o(1)$ on $1\le T\le CK^\gamma$. The flat potential is
\[
 W_0=K^{-2}e^{z_0^2/(2D)}
      \left(\frac{\kappa z_0^2}{4D^2}-\frac{a^2}D\right).
\]
Multiplying $W_g$ by $T^2$ gives $M^2$ times
$\kappa(\sqrt t\,g_T)^2+2a^2t g g_{TT}+atH'$. At the same $z$ the difference from the flat expression is $O(\sqrt t/(zr))$. Replacing $z$ by $z_0$ in the latter costs $O(\sqrt t/z)$, since its expansion starts with $\kappa+O(z^{-2})$. Consequently
\begin{equation}\label{eq:geometric}
 T^2(W_g-W_0)=O(\sqrt t/z),\qquad T^2 W_0=\kappa+O(z_0^{-2}).
\end{equation}
Also $\partial_T\log\alpha=2/(rg)$. At fixed $T$, $r_t=Dg_T-H$, whence
\[
 t r_t=(r-r_s)/2-(d-1)t/(2r)+O(t^2/r^2),\qquad
 M_0\partial_\tau\log\alpha=r_s/r+(d-1)t/r^2+O(t^2/r^3)>0.
\]
The last quantity has a positive lower bound at bounded radii.

These bounds hold with any fixed number of relative derivatives $T\partial_T,t\partial_t|_T$ (for a positive lower bound we use only the undifferentiated formula). Here is the analytic justification, needed when a phase change moves $T$ many unit wavelengths. Near real $(T_b,t_b)$ use complex disks of radii $\delta T_b,\delta t_b$. Write $z_b$ for the actual real value. The tail integral continues along $z+w/z_b$, $w\ge0$. In $|z-z_b|\le c/z_b$ its integrand after the common Gaussian factor is bounded by $Ce^{-c' w}$, and the comparison with $M_f$ persists. At fixed $z$ the relative time derivative of $\log L$ is $-h_0\sqrt t\,z/(2r)+O(t/r)$, uniformly bounded. The logarithmic derivative of the tail in $z$ is $-1/M$, of order $z_b$ and with ratio to $-z_b/(2D)$ tending to one there. Thus inversion on the disk of radius $c/z_b$, after decreasing $\delta$, gives a holomorphic inverse with displacement $O(\delta/z_b)$ from $z_b$. Comparing logarithms with the flat tail on the continued branches gives $|z-z_0(T)|\le C\sqrt{t_b}$ as on the real axis. Cauchy's estimates on smaller disks give the asserted derivative bounds. In particular $\partial_\tau$ acting on the geometric factors gains $\Lambda^{-1}$. This argument concerns only the geometric functions.

Write $\lambda^0$ for the coefficients of $v^p-W_0v$ and combine the two terms linear in $v$ in \eqref{eq:shifted}. Since $g\asymp T z/\sqrt t$, the removal of degree $p-1$ implies, for $T\ge1$,
\begin{equation}\label{eq:lambda}
 |(T\partial_T)^i\partial_\tau^j(\lambda-\lambda^0)|
 \le C_{ij}\Lambda^{-j}\varepsilon w(T^{-2a}+T^{-2}),\qquad
 \varepsilon=\Lambda^{-a/4},\quad w=u^{a/16}.
\end{equation}
The first power comes from degree $p-2$, the second from curvature. We will have to allow a large accumulated phase change even with this estimate.

\subsection{Angular regularity of the free field}\label{sec:rot}

The terms depending on the direction enter first through $B_e$. We give the multiplication and analyticity estimates we shall use when resolving them into spherical harmonics.

For $d\ge2$ take surface measure of mass one. In dimension one use two copies of the scalars. Use the infinitesimal rotations $\Omega_{ij}=x_i\partial_j-x_j\partial_i$, $i<j$, on the unit sphere $\Sigma$. Their squares sum to $\Delta_\Sigma$ by expansion of the Euclidean Laplacian in polar coordinates. They are skew by invariance of surface measure and commute with $\Delta_\Sigma$. Restrictions of homogeneous harmonic polynomials of degree $l$ have eigenvalue $-\nu_l=-l(l+d-2)$. Denote the corresponding orthogonal projection by $\Pi_l$. Every polynomial is a sum of such polynomials times powers of $|x|^2$, by induction since for harmonic homogeneous $H_j$,
\[
 \Delta(|x|^{2i} H_j)=2i(2j+2i+d-2)|x|^{2i-2}H_j .
\]
This also proves surjectivity of the Laplacian from degree $l$ to $l-2$. Thus the dimension of the degree space is the difference of the two dimensions, at most $C_d(1+l)^{d-2}$. Completeness follows from polynomial approximation on the compact sphere and density of continuous functions. The squared sum of an orthonormal basis is rotation invariant and hence equals the dimension with normalized measure. Put $J_A=(1-\Delta_\Sigma/A^2)^{1/2}$, so $\|f\|_{H^s}=\|J_1^sf\|_2$ on the sphere. It follows by Cauchy–Schwarz on each degree, then on their sum, that $H^s$ embeds into $L^\infty$ for $2s>d-1$. Products of degrees $i,j$ have degrees only between $|i-j|$ and $i+j$, using the polynomial decomposition and testing against a third degree. The supremum norm of a degree-$j$ factor costs $C(1+j)^{(d-2)/2}$ times its $L^2$ norm. These arguments also apply to radial or temporal differences at a fixed degree with the angular norm inside each supremum. 

At ordinary integer order $k$, the sum of squared $L^2$ norms of all words of precisely $j$ rotations on $f$ equals $\sum_l\nu_l^j\|\Pi_l f\|_2^2$ by iteration. Thus for $0\le j\le k$ the sum with binomial weights and $A^{-2j}$ gives the exact squared $J_A^k$ norm. To see the tame product estimate without an angular coordinate extension, let $D_j$ consist of all length-$j$ words on a smooth scalar $f$ and set $a_j=\|D_j f\|_{2k/j}$ with $a_0=\|f\|_\infty$. For $0<j<k$ integrate one leading rotation by parts in $\int |D_j f|^{2k/j}$, pairing each word against itself times $|D_j f|^{2k/j-2}$. Differentiating the latter product is bounded by $C|D_j f|^{2k/j-2}|D_{j+1}f|$. Hölder with reciprocals $(j-1)/(2k),(j+1)/(2k),1-j/k$ yields
\[
 a_j^2\le C_k a_{j-1}a_{j+1},\qquad
 a_j\le C_k a_0^{1-j/k}a_k^{j/k}.
\]
The last inequality follows by subtracting the chord from $\log a_j$ and comparing with a sufficiently large multiple of $j(k-j)$. If a derivative norm vanishes the field is constant by the spectral identity. For products at order $k$ distribute the words, apply these bounds and Hölder at their respective orders, and use weighted arithmetic-geometric mean on the allocation of $k$ derivatives. Together with the order-zero estimate this gives
\[
 \Big\|\prod_i f_i\Big\|_{H^k}
 \le C\sum_i\|f_i\|_{H^k}\prod_{j\ne i}\|f_j\|_\infty .
\]
For $k=0$ take the elementary product estimate. Density for bounded $H^k$ functions follows by averaging rotations with a smooth approximate identity on the rotation group, or by smoothing in a finite atlas with a partition, preserving a uniform sup bound. For $k>(d-1)/2$ one may simply truncate the degree series. With $A\ge1$ a multiplier having bounded rotation derivatives through $k$ also acts boundedly on the scaled norm by the word identity and Leibniz, and on its dual. No uniform embedding of the scaled norm into $L^\infty$ as $A$ grows is used here. We use the product estimate above in the ordinary norm.

\begin{lemma}\label{lem:free}
After the preliminary smoothing one has, on any smaller closed collar and a short time interval, exponential decay in harmonic degree for $B_e$ and any fixed finite list of its ordinary derivatives. The exponent can be fixed before the derivative orders.
\end{lemma}

\begin{proof}
Use a positive time slab containing the new initial time in its interior. A cutoff in time gives a heat equation with zero start and bounded source. The $W^{2,1}_q$ estimate on smooth bounded domains \cite[Theorem~2.11 and Remark~2.4]{DK} and parabolic embedding \cite[Section~5.2]{Huang} with $q>(d+2)/(1-\delta)$ give H\"older regularity for $G$ and its gradient, for fixed $0<\delta<1$. The solution is identified by energy uniqueness. Apply the Dirichlet Schauder theorem \cite{Bies} with another time cutoff, and the interior estimates \cite[Theorems~5--6]{Picard} for higher orders. All time cutoffs vanish near the initial slice, ensuring corner compatibility. The second-order principal coefficients here are constant. After a smooth change of coordinates on a fixed bounded annulus they remain uniformly elliptic and have vanishing mean oscillation at small radii.

For a word of $j$ rotations with skew matrices $A_i$, let $R(\zeta)=\prod_{i=1}^j\exp(\zeta_i A_i)$ in that order. Use the real change of variables
\[
 x\longmapsto x+\theta_0(t)\chi_0(x)(R(\zeta)x-x)
\]
for real $\zeta$, equal to the identity initially and near the boundary, and to $R(\zeta)x$ on the collar for all times of interest. The product has norm at most $e^{C\delta_0}$ and differs from the identity by $O(\delta_0)$ for $\sum_i|\zeta_i|\le\delta_0$. Thus the coefficients of the pulled equation, obtained by two space derivatives and one time derivative of the change of variables, are holomorphic on this parameter set and differ from the original ones by $O(\delta_0)$ in parabolic $C^\delta$, independently of $j$.

Solve the pulled equation on the real domain for the difference from $G$. Its linearization at zero parameter is $\partial_t-\Delta-P'(G)$ with zero data. The inverse in $C^{2+\delta,1+\delta/2}$ for compatible $C^\delta$ sources is bounded by the linear parabolic Dirichlet estimates \cite[Theorems~5.2.2, 5.2.5]{Huang}, with an exponential time factor if needed. The term independent of the difference is $O(\delta_0)$ and vanishes near the start. The principal perturbation and polynomial remainder have Lipschitz constant $O(\delta_0)$ on a ball of radius $C'\delta_0$, with $C'$ fixed sufficiently large. The contraction iterates give a holomorphic solution, identified with the real pullback by uniqueness. Where the rotation is constant in space and time the complex orthogonal matrix preserves the Laplacian. Ordinary interior estimates on smaller collars give all fixed further real derivatives on the same smaller parameter domain. They too are holomorphic, by local convergence of difference quotients.

Cauchy's estimate on circles of radius $\delta_0/(2j)$ bounds each ordered word by $C_1(Cj)^j$. Extra fixed derivatives change the prefactor. In $\Delta_\Sigma^j$ there are at most $C_d^j$ words of length $2j$. Divide by $\nu_l^j$ on degree $l>0$ and choose $j=\lfloor c_1 l\rfloor$ with $c_1>0$ sufficiently small. This proves the lemma, since the extension cutoff is radial.
\end{proof}

\subsection{The stationary solutions}\label{sec:stationary}

In the flat problem for the leading power, the stationary equation in the new variable is
\[
 q_K''+q_K^p-W_0 q_K=0.
\]
We need solutions with a regular left end and arbitrarily many oscillations, with the right slope normalized to have modulus one. Put $\lambda_f=1/(4D)$, $D_f=d_f(0)=\sqrt{\pi D}$ and
\[
 W_*(v)=e^{2\lambda_f z^2}(4\kappa\lambda_f^2 z^2-4a^2\lambda_f),
 \qquad v=d_f(z)\in(0,D_f),\qquad W_0(T)=K^{-2}W_*(T/K).
\]
The derivative of $W_*$ in $z$ equals
$8\lambda_f^2 z e^{2\lambda_f z^2}[a(1-a)+2\kappa\lambda_f z^2]\ge0$, so $W_*'(v)\le0$. Moreover $W_*^-\le a^2/D$, $v^2W_*\to\kappa$ and $-v^3W_*'\to2\kappa$ as $v\downarrow0$, with bounded relative derivatives by the Gaussian tail estimates. The form
\[
          Q_*(f)=\int_0^{D_f}(|f'|^2+W_* f^2)\,dv
\]
is equivalent to $\int |f'|^2$ on $H^1_0$ by Hardy's inequality and the Poincar\'e bound $(a^2/D)D_f^2/\pi^2=a^2/\pi<1$.

Partition $(0,D_f)$ into $k$ successive intervals. On each minimize $Q_*$ for functions supported there with $\int|f|^{p+1}=1$, and scale to $Q_*(f)=\int|f|^{p+1}$. The positive minimizer before scaling exists by weak compactness, uniform compactness in one dimension, taking absolute values and ODE uniqueness in the interior. Minimize the sum of the resulting energies $(1/2-1/(p+1))Q_*(f)$ over the partitions. Collapse of an interval of length $l$ would force the normalized minimum to be at least $c l^{-1-2/(p+1)}$ by $\|f\|_\infty\le\sqrt l\|f'\|_2$, so the scaled energy diverges. Compactness of the endpoints, weak lower semicontinuity and uniform convergence of the zero extensions now give an attaining partition.

Move one interior junction by smooth transport of the selected functions, rescaling each as above. The two-sided derivative of this competitor energy is zero. The amplitude derivative vanishes by the scaling identity. Integration by parts with the Euler equation gives the upper endpoint contribution $-|f'|^2/2$ and the lower one $+|f'|^2/2$ per unit displacement. The transport is supported away from zero. Thus consecutive slopes agree in modulus. Alternating signs gives a global solution $U$ with $k$ sign intervals of
\[
 U''+U^p-W_* U=0,\qquad U(0)=U(D_f)=0,
\]
positive on its first interval. Its energy
\[
 J= U'^2/2+U^{p+1}/(p+1)-W_*U^2/2,\qquad J'=-W_*'U^2/2
\]
increases from zero. Indeed $U''>0$ near zero, so the slope has a finite nonnegative limit there. A positive limit would imply $U''\ge c/v$, which is impossible. Thus $U=o(v)$ and $J(0)=0$.

Set $K=|U'(D_f)|^{1/(1+a)}$ and $q_K(T)=K^{-a}U(T/K)$. Its corresponding energy $J_K$ increases to $1/2$ at $K D_f$. As $k\to\infty$ one has $K\to\infty$. Otherwise $J$ would be bounded along a subsequence. Its derivative bounds $\int_0^{v_0} U^2/v^3$ near zero, and integration of its defining identity then bounds $\int_0^{v_0}|U'|^2$. Away from zero the bounded energy and bounded potential control $U,U'$. On each sign interval
\[
 \int |U'|^2\le(\|U\|_\infty^{p-1}+\|W_*^-\|_\infty)\int U^2 ,
\]
which forces a uniform positive lower length, a contradiction.

In scaled variables, for fixed $R$ and large $K$, the same argument bounds $\int_0^R q_K^2/T^3$ and $\int_0^R(|q_K'|^2+|q_K|^{p+1})$. In particular $|q_K|\le C\sqrt T$ near zero. For $1<\beta<1+a$, $T^2(W_0-|q_K|^{p-1})\ge\beta(\beta-1)+c_\beta$ on a sufficiently short fixed interval. Comparison with $\pm C T^\beta$ there and the rescaled ODE on half-to-double intervals give
\[
 |(T\partial_T)^i q_K(T)|\le C_{i,\beta}T^\beta\qquad(0<T\le1).
\]
On $R\le T\le KD_f$, $R$ large, the energy and $|W_0|\le C/T^2$ give bounded $q_K,q_K'$ and
\[
 0\le1/2-J_K(R)\le C[W_0(R)-W_0(KD_f)]\le C/R^2 .
\]
Thus at large $T$ the zeros have uniformly bounded gaps and slopes separated from zero, by translation and compactness on the nonzero limiting energy oval. In particular we can take several distinct upper endpoints at such zeros on the scale $K^\gamma$, separated by fixed factors.

Every compact limit $q$ satisfies $q''+q^p-\kappa q/T^2=0$ and has limiting energy $1/2$. For $b=1+a$,
\[
             (T^{2b}(q/T^b)')'=-T^b q^p .
\]
The integration constant at zero must vanish since the other behavior is $T^{1-b}$. Two integrations and the preceding power bound give a finite value of $q/T^b$ there. The resulting Volterra equation is locally contractive on bounded sets for $q/T^b$, with a Lipschitz factor tending to zero with the interval length. A zero value would give the zero solution. The initial sign is positive by convexity on the common small interval. Solutions for different positive values are dilates $q_\lambda(T)=\lambda^a q(\lambda T)$. Their energies at infinity scale by $\lambda^{2+2a}$, proving uniqueness of the limit.

\paragraph{A quantitative comparison.}
For every fixed $i$ and $1<\beta<1+a$,
\begin{equation}\label{eq:static}
 \begin{aligned}
 |(T\partial_T)^i(q_K-q)|&\le C_{i,\beta} T^\beta/\Lambda && (0<T\le1),\\
 |\partial_T^i(q_K-q)|&\le C_{i,\beta}(1+T)/\Lambda && (1\le T\le\sqrt K).
 \end{aligned}
\end{equation}
Only the central part of the second interval gives a small phase error.

Indeed $(T\partial_T)^j(T^2W_0-\kappa)=O_j(\Lambda^{-1})$ up to $\sqrt K$ by the flat tail formula. At a fixed small $b_1>0$ choose $\lambda_K\to1$ with $q_K(b_1)=q_{\lambda_K}(b_1)$. The derivative in $\lambda$ is nonzero there by the regular asymptotics at zero. Write $q_\lambda=q_{\lambda_K}$ temporarily. Then $v=q_K-q_\lambda$ has zero end values on $(0,b_1)$ and satisfies
\[
 -v''+\left(W_0-\frac{q_K^p-q_\lambda^p}{q_K-q_\lambda}\right)v
           =-(W_0-\kappa/T^2)q_\lambda .
\]
The quotient is continued through equality. The coefficient is bounded below by $(\beta(\beta-1)+c_\beta)/T^2$ and the source is $O(T^{a-1}/\Lambda)$. Comparison with $\pm C T^\beta/\Lambda$ and the ODE as above, including the one-sided estimate at $b_1$, give the first bound relative to $q_\lambda$. Continue to any fixed $R$ by continuous dependence.

Use the angle of the unperturbed oscillator on a compact annulus of positive energies, running at constant speed along each orbit. The coordinates formed by the modified energy $J$, the angle and the small potential $W$ are smooth there, by the implicit function theorem and the relation between the two energies $J+Wq^2/2$ and $J$. The angle speed is its zero-potential value at $J$ plus $W$ times a smooth bounded function. Write $E(x)$ and $\Theta(x)$ for the absolute differences in modified energies and consistently lifted angles at $T=x$. Since $J'=-W'q^2/2$, the coefficient bounds give
\begin{align*}
 E(x)&\le C_R/\Lambda+C\int_R^x y^{-3}(E(y)+\Theta(y)+1/\Lambda)\,dy,\\
 \Theta(x)&\le C_R/\Lambda+C\int_R^x [E(y)+y^{-2}(\Theta(y)+1/\Lambda)]\,dy .
\end{align*}
Gronwall's inequality with the integrable coefficient gives $\Theta(x)\le C_R/\Lambda+Cx\sup_{[R,x]}E$. Inserting this in the first line costs at most $(C/R)\sup_{[R,x]}E$, absorbed for $R$ large. At $\sqrt K$ the energies are within $O(K^{-1})$ of $1/2$ and $\lambda_K^{2+2a}/2$. Hence $|\lambda_K-1|=O(\Lambda^{-1})$. Undoing the dilation costs $O(|\lambda_K-1|(1+T))$ on the tail and $O(|\lambda_K-1| T^{1+a})$ near zero, also for the derivatives in \eqref{eq:static}, by the orbit equations. This proves \eqref{eq:static}.

\subsection{The small end of the normal coordinate}\label{sec:low}

We give the estimates which keep the lower terms in \eqref{eq:normal} regular down to $T=0$. Use $\beta_0=1+a/2$ and $1/2<\sigma<1$. A local estimate here uses spatial scale $T$, time scale $T^2/j$, and source weight $F_{\rm low}=(1+j/T^2)T^\sigma$. On $T\le1$ the lift source is zero. At $1\le T\le2$,
\begin{align*}
 \mathcal P(A_b)-\chi F_e
 &=\chi P(c+B_e)-P(c+\chi B_e)
    +(\partial_t-\Delta)\chi\, B_e-2\chi_r(B_e)_r,\\
 (\partial_t-\Delta)\chi&=(D-1)\chi'gg_T-\chi''g^2 .
\end{align*}
Thus $f_{\rm lift}=O(\Lambda^{-a}u^{a/2})$ there, since $j\asymp1$ and $g\asymp\Lambda/\sqrt u$.

At $T\le1$ the reaction difference divided by the factor $(M_0/t)g^a$ is
\[
 jU^p+\sum_{l=1}^{p-1}(t/M_0)g^{a(l-1)} b_l(c+B_e)U^l,
 \qquad b_l=P^{(l)}/l! .
\]
On $q_K$ the error from $W_g-W_0$ divided by $F_{\rm low}$ is at most $C\Lambda^{-1}w T^{\beta_0-\sigma}$. The linear term costs $C(t/M_0)T^{\beta_0-\sigma}$. For $2\le l\le p-1$,
\[
 \frac{(t/M_0)g^{a(l-1)} T^{l\beta_0}}{F_{\rm low}}
 \le T^{2+l\beta_0-\sigma}g^{-a(p-l)}
 \le C\Lambda^{-a(p-l)}u^{a(p-l)/2}
           T^{a(l-1)+l\beta_0-\sigma}.
\]
All final powers of $T$ are positive. The estimates persist under fixed scaled derivatives. Extra $\tau$ derivatives at fixed $T$ gain $\Lambda^{-1}$ each, since the derivatives of $B_e$ are supported at bounded radii and $t r_t$ and its relative derivatives are bounded there. In the difference of linearizations with and without $B_e$, the highest power of $g^a U$ is $p-2$. On $U=O(T^\sigma)$ this gives a bound $C\Lambda^{-a}w E$ after application to $O(E T^\sigma)$ and division by $F_{\rm low}$. Finally
\[
 -W_g+g^{-2}P'(c+B_e+g^a U)\le-\kappa_s/T^2
\]
for $T$ sufficiently small and $K$ large, with $0<\kappa_s<\kappa$. Indeed the second term is bounded above by $C(g^{-2}+|U|^{p-1})$ and $T^2/g^2=O(\Lambda^{-2})$. In particular $\kappa_s>\sigma(\sigma-1)$.

\section{Prescribing successive extrema for the pure equation}\label{sec:history}

On a fixed compact interval of positive $T$, \eqref{eq:normal} has limiting equation $v_h=T^2(v_{TT}+v^p)-\kappa v$, with $h$ denoting the limiting time. It is invariant under $v(h,T)\mapsto\lambda^a v(h,\lambda T)$. For this part of the proof we normalize the stationary solution $q$ to have limiting energy $1/(p+1)$, so its limiting peak is one. To return to energy $1/2$ we use
\[
                \lambda=\big((p+1)/2\big)^{1/(2+2a)} .
\]
For the pure problem only, use $X$ for the positive independent variable and $c=D$ for a drift. The substitutions $X=e^z$ and $w=X^a v$ give
\begin{equation}\label{eq:pure}
 v_h=X^2(v_{XX}+v^p)-\kappa v,\qquad
 w_h=w_{zz}-cw_z+w^p,\qquad
 W(h,z)=w(h,z+ch).
\end{equation}
Thus $W_h=W_{zz}+W^p$. We shall construct a solution on the line for $h\le0$ with specified absolute heights of successive extrema at $h=0$. The heights must be adjustable without losing control of the oscillations earlier in time.

Let $Q''+Q^p=0$ with $Q(0)=0$, $Q'(0)>0$ and peak one, and let $d_*$ denote its half-period. In a nonzero pair $(U,V)$ write $U=AQ(\theta)$, $V=A^{m+1}Q'(\theta)$, where $A>0$ and the angle is lifted continuously. Then
\begin{equation}\label{eq:action}
 A^{2m+2}=U^{2m+2}+(m+1)V^2,\qquad
 V\,dU=I\,d\theta+d\big(UV/(m+2)\big),\qquad I=A^{m+2}/(m+2).
\end{equation}
Indeed $(m+1)V\,dU-U\,dV=A^{m+2}d\theta$. For $(q,q')$ the difference of its energy from the limiting energy is $O(X^{-2})$, and its equation differs from the autonomous equation by $\kappa q/X^2$. Thus $A^m=1+O(X^{-2})$, $\theta'=1+O(X^{-2})$, and $\theta=X+\theta_\infty+O(X^{-1})$. In particular its $i$th positive zero lies at $i d_*+O(1)$ with the indexing fixed at the first lobe. The stationary profile $X^a q(X)$ starts as a positive constant times $e^{cz}$ at $-\infty$. Its $i$th peak is of order $i^a$ and its central slopes are of order $i^{1+a}$.

\subsection{Peak coordinates on a finite interval}\label{sec:peaks}

Start a stationary solution $w_*$ of \eqref{eq:pure} at a zero $A$ with slope $s>0$, and stop at its $n$th subsequent zero $B$. We translate the interval when setting the right endpoint. All these zeros exist. In fact, for $E=w_*'^2/2+w_*^{p+1}/(p+1)$, $E'=cw_*'^2\le2cE$ excludes finite escape. During a positive rise, $r=w_*'/w_*$ satisfies $r'=cr-r^2-w_*^{p-1}$. If the rise is unbounded, $r'$ is eventually less than $-1$. If it tends to a finite positive height, $r$ is integrable at infinity with bounded derivative, hence tends to zero, again forcing $r'$ strictly negative. After the turn $w_*''<0$ until the next zero. Reversing sign repeats the argument.

\begin{lemma}\label{lem:peaks}
Let $M_{i,*}$ be the magnitudes of the $n$ successive extrema of $w_*$. For any $0<M_i\le M_{i,*}$ there is a solution for $h\le0$ with zero side values approaching $w_*$ in the past and with terminal peak magnitudes $M_i$. On each slice there are $n$ lobes with one simple turn each. Their heights and their absolute slopes at common levels are bounded above by the stationary values. The solutions can be selected continuously along compact paths in this rectangle.
\end{lemma}

\begin{proof}
The linearization $L=\partial_{zz}-c\partial_z+p w_*^{p-1}$ is self-adjoint with Dirichlet conditions in $L^2(e^{-cz}\,dz)$, by conjugation with $e^{-cz/2}$. The form of $-L$ is negative on the span of the $n$ individual zero-extended lobes. Indeed on each it gives $-(p-1)\int e^{-cz}|w_*|^{p+1}$. The function $w_*'$ solves $Lw_*'=0$ with exactly one simple zero in each lobe by $(e^{-cz}w_*')'=-e^{-cz}w_*^p$. On functions vanishing at these $n$ points the form is nonnegative. On each piece it is the integral of $e^{-cz}(w_*')^2|(f/w_*')'|^2$, first on compactly supported tests, with nonnegativity extending by density. Thus $L$ has $n$ positive eigenvalues. A zero mode adjoined to their span would force an intersection with that codimension-$n$ space. The positive component of the intersection vector must vanish. The zero mode would then share a zero with $w_*'$, forcing proportionality, contrary to the wall values. Differentiating the shooting solution in $s$ shows that the $n$th zero has nonzero derivative for every $s>0$, since otherwise the variation would be such a zero mode. Thus this stationary solution is unique on its interval with the given count and first sign.

For the perturbation $v$ write $v_h=Lv+N(v)$, with $N$ the nonlinear remainder. Let $P_\pm$ denote the two spectral projections. Given $P_+v(t_0)=\xi$ small, integrate the positive part backwards from $t_0$ and the negative part forwards from $-\infty$,
\[
 v(t)=e^{(t-t_0)L}\xi-\int_t^{t_0}e^{(t-s)L}P_+N(v(s))\,ds
                 +\int_{-\infty}^t e^{(t-s)L}P_-N(v(s))\,ds .
\]
The shifted positive form of $-L$ is equivalent to the Dirichlet $H^1$ norm because the potential is bounded. The resolvent is compact by the elementary bound $|v(x)-v(y)|\le |x-y|^{1/2}\|v'\|_2$ and uniform compactness. The Dirichlet eigenvalues are simple by ODE uniqueness at the left endpoint. For the past graph, the nonlinear remainder on a ball of radius $\rho$ in $H^1_0$ has Lipschitz constant $C\rho$ in the same norm by the product rule and the preceding supremum bound. In the equivalent form norm the spectral multipliers have the same exponential bounds as in $L^2$. Choose an exponential weight $e^{-\delta(t-t_0)}$ for $t\le t_0$ with $0<\delta<g_+$, where $g_\pm$ denote the distances to the two parts of the spectrum. The two integrals of the split map have combined Lipschitz constant at most $C\rho((g_+-\delta)^{-1}+(g_-+\delta)^{-1})$, also small at $\delta=0$. Thus the solution selected on the weighted ball is the unique small bounded past solution with that positive projection. The map and its derivatives depend smoothly on that projection by the same contraction. On subsequent fixed finite intervals use bounded local flow and smoothing. For instance, a bounded solution on a padded slab has a uniform first spatial derivative by the Dirichlet heat formula after conjugation, using odd extension and the integrable derivative kernel. The time increment from the heat integral is then $O(\sqrt{|\Delta t|})$. Thus the estimates of \cite{Picard,Bies} apply, with a time cutoff before any desired later slice. Time differentiation preserves zero side values and the equation recovers the remaining spatial derivatives. This gives all finite orders on smaller slabs, also for the linearized equations. Compactness in the past argument on a fixed interval therefore applies through both walls.

We next show that evaluation at any $n$ ordered interior points is nonsingular on the tangent space of this graph propagated to a later time. For the initial ordered determinant use normalized conjugated eigenfunctions of $-L$, with increasing eigenvalues $\mu_i$. The determinant of the first $n$ of them on the whole cube is antisymmetric. In the tensor product orthonormal basis an antisymmetric vector has zero coefficients on repeated indices. For form vectors its quadratic form is the sum of the squared moduli of the coefficients times the corresponding sums of eigenvalues, by the one-dimensional form identity in each variable and integration (shift first to nonnegative terms). Its quotient is at least $\sum_{i=1}^n\mu_i$. Equality on the antisymmetric space is simple since only permutations of the first $n$ indices occur, with their alternating signs. The absolute value of the determinant on the ordered chamber extended by alternating reflections is in the same form domain and has the same quotient. Indeed it is piecewise Lipschitz with matching zero traces on all collision faces, and its squared gradient agrees almost everywhere. Hence it is a constant multiple of the determinant, which therefore has a fixed sign on the chamber. It is nontrivial there by orthonormality.

The determinant of $n$ solutions of the same linearized equation evaluated at ordered points satisfies the sum of their scalar operators on the chamber $A<z_1<\cdots<z_n<B$. It vanishes on collisions and on the outside walls for homogeneous data. The weak sign comparison on the chamber uses the interior minimum test directly after a strict exponential change for the bounded potential. A negative minimum cannot lie on a collision, an outer face or their intersections. Strict interior positivity propagates along a finite chain of interior balls by the strong maximum principle \cite{Picard}, also for the stationary determinant by multiplication by its time exponential. Whenever simplicity requires Hopf, all other evaluation points are separated, so an interior tangent ball meets only the single flat face under consideration. The inward derivative of a determinant on a two-point collision is a nonzero constant times the determinant with one of the identical rows differentiated. At an outer wall there is just one differentiated row. These tests require no regularity theory on the corners. 

The tangent space on the local past graph is the limit of the propagations of the first $n$ eigenfunctions initialized at times $-R$. Indeed at a sufficiently negative fixed $h_0$, split a tangent solution into its projections for $L$ and solve the positive part backwards from $\xi$ at $h_0$, the negative part forwards from zero at $-R$. For the time-dependent difference $V=p(w^{p-1}-w_*^{p-1})$ the sup-in-time contraction factor is $q=\sup_{h\le h_0}\|V\|_\infty(g_+^{-1}+g_-^{-1})<1/2$, with $g_\pm$ the two spectral distances to zero. The difference from the bounded past solution is at most $\sup_{s\le-R}\|V\|_\infty\|\xi\|/[g_-(1-q)^2]$. The map from $\xi$ to the positive part at $-R$ is injective by forward uniqueness, thus onto. Smooth convergence on later slices follows by parabolic smoothing. Positivity of the ordered evaluation determinant passes first to nonnegativity after choosing the orientation. Strict positivity follows using a nonzero determinant on some tuple on the limiting early slice (linear independence), then the interior strong maximum principle on the ordered chamber. In particular the bound for nonzero tangent fields is $n-1$ distinct interior zeros.

Here is a direct justification of the sign and simplicity argument also at the final time. For a scalar linear equation with smooth drift and potential split the absolute value at an early slice into $k$ nonnegative pieces supported on successive sign intervals. Propagate each with zero walls, except that any nonzero fixed-sign wall trace of the solution is assigned in absolute value to its extreme piece. Use the actual zeroth-order potential throughout. The original field is the alternating sum. The determinant of the $k$ propagated pieces evaluated at $k$ ordered points satisfies the sum of the scalar operators, has nonnegative nonzero initial data, vanishes on collision faces, and has nonnegative data on the outside walls by expansion along the end row and induction on $k$. The induction allows one or both end data zero. The determinant is positive on later interior tuples. It follows that the solution has at most $k-1$ distinct interior zeros. When it has this many, replacing a repeated row at a zero by its derivative gives a nonzero determinant by Hopf on the simple collision face. Hence all these zeros are simple. At a homogeneous wall the same argument uses the wall face and the other $k-1$ rows at the interior zeros. These assertions apply on any compact slab with the indicated wall signs. If a slice had fewer changes of sign than forced by the final alternating samples, starting from that slice would contradict the bound. An initial interval of zeros can be included in either adjacent piece. For continuous starting pieces the heat identity gives continuity to the initial slice and regularity on later slices, with a smooth lift for nonzero wall values.

Apply this argument first to $w$ with $n$ alternating terminal samples and then to $D_0=w_z$ with nonzero wall signs and $n$ extrema forced by the lobes. For a tangent $Y$ giving strictly positive increments of the absolute terminal heights, its values at the terminal turns alternate, forcing $n-1$ simple zeros by the determinant bound. For any nonzero scalar $k$, $D_0+kY$ has the $n$ terminal sign changes forced by the turns and one of the two walls, and exactly $n$ early simple zeros as it approaches $w_*'$. At no earlier time can $D_0,Y$ vanish simultaneously. Indeed $Y$ has to keep its signs at each earlier extremum, since a common zero with $Y_z\ne0$ would allow $k=-D_{0,z}/Y_z$ giving a multiple zero. Thus $D_0Y_z-D_{0,z}Y$ cannot vanish, by the same test away from zeros of $D_0,Y$, and is positive at a positive peak. The derivative of the oriented absolute slope at a fixed level is this determinant divided by $|D_0|$. By continuity nonnegative terminal directions suffice for weak ordering. Indeed the displacement at a fixed level is $-Y/D_0$, so the change of $|D_0|$ is $\operatorname{sgn}(D_0)(Y_z-D_{0,z}Y/D_0)$.

At a simple turn the height differential is just signed evaluation of the tangent vector. The evaluation determinant therefore gives local peak coordinates. Lift the straight segment from $(M_{i,*})$ to $(M_i)$ by these local inverses. The preceding argument applies as long as the terminal samples alternate. At every earlier slice the signed peak derivatives are nonpositive along the segment, by positivity of the determinant $D_0Y_z-D_{0,z}Y$ for strictly increasing directions. The same holds for the slope magnitudes on the common range of levels, extending to its ends by continuity. This bounds $w,w_z$ on the entire past for fixed $n,A,B$.

At a possible last parameter, take a compact limit $w_\infty$ of such solutions without time translation up to the sides. There are at most $n-1$ sign changes per slice. If $L_*=\|w_*'\|_\infty$, alternating samples of magnitudes $M_i$ lie at least $(M_i+M_{i+1})/L_*$ apart with end gaps at least $M_1/L_*$ and $M_n/L_*$. A terminal limit retains these samples. For $u=e^{-cz/2}w$,
\[
 \mathcal E(w)=\int_A^B\left(\frac{u_z^2+c^2u^2/4}{2}
       -\frac{e^{(p-1)cz/2}u^{p+1}}{p+1}\right)\,dz,\qquad
 \frac{d\mathcal E}{dh}=-\|u_h\|_2^2 .
\]
This bounded energy gives stationary subsequential limits towards the past, since the dissipation on each translated bounded interval tends to zero. The zero limit is impossible. The Dirichlet semigroup with shift $-c^2/4$ decays exponentially in the form norm, so the Duhamel formula with a higher-order remainder gives a forward attracting neighborhood of zero, contradicting the terminal heights. Each nonzero stationary limit has simple zeros including the walls and thus fixes the count on nearby earlier slices. The sign bound and propagated terminal samples force exactly $n$ lobes and positive first sign. This proves $w_\infty(h)\to w_*$ as $h\to-\infty$ by shooting uniqueness. The ordered determinants apply again. If first exits from an isolating ball occurred at $\tau_j\to-\infty$, the time-translated limit $V$ would satisfy $\mathcal E(w_*)\ge\mathcal E(V(t))\ge\mathcal E(w_\infty(h))$ for each fixed $t,h<0$ by $\tau_j+t<h$. Send $h\to-\infty$ to get a stationary solution on the boundary of the ball. The contradiction gives a common early graph slice. The inverse chart around the limiting graph point then contains the final part of the straight path in peak space, giving continuation by local uniqueness. Constants in all these arguments may depend on the interval and $n$. A finite cover of each lifted segment by inverse charts gives continuous dependence on its final vector and hence the asserted selection on paths.
\end{proof}

\subsection{Slopes at a fixed level}\label{sec:levels}

To let the number of peaks tend to infinity we need lower bounds on their separation and on the slopes near the zeros. The terminal heights may be very small compared with the corresponding stationary ones. The estimates have to extend backwards in time, with no assumption that the individual heights are monotone. For the uniform estimates below we take the initial slope $s$ of the finite stationary shot in $0<s\le1$.

Orient each monotone branch by taking $w$ or $-w$ so that it is increasing. Use its level $y$ as independent variable. In the slope calculation write $P=w_z>0$ for the oriented slope and $A=P^2/2$. At a fixed level,
\[
 P_h=w_{zzz}-cw_{zz}+p w^{p-1}w_z
              -(w_{zz}/w_z)(w_{zz}-cw_z+w^p).
\]
Substituting $w_{zz}=P P_y$, $w_{zzz}=P(P_y^2+P P_{yy})$ eliminates the drift and gives
\begin{equation}\label{eq:level}
 P_h=P^2P_{yy}-y^pP_y+p y^{p-1}P,\qquad
 A_h=2A A_{yy}-A_y^2-y^p A_y+2p y^{p-1}A .
\end{equation}
For comparison slopes prescribe $A_y=dP-y^p-\widetilde\mu y$ with a variable drift $d$. Substituting its derivative in \eqref{eq:level} shows that the subsolution inequality is
\begin{equation}\label{eq:bar}
 A_h/A+2(\widetilde\mu+y\widetilde\mu_y)-\widetilde\mu y A_y/A
                 \le 2P d_y .
\end{equation}
We divide by $A$ only inside the branch. At a right Dirichlet wall the true slope has $P_y=c$ at $y=0$, since $w_h=0$ there.

For stationary comparisons the increasing slope satisfies $P_y=c-y^p/P$. The finite shot from a positive initial slope dominates the fast rise of the singular stationary solution, whose slope $P_0$ starts as $cy$. Indeed the slope difference solves a linear equation with coefficient $y^p/(P P_0)$, integrable at zero while the slopes are ordered. This gives strict order up to the first turn, with a larger first height for the finite shot. On the next branch, oriented to start at a negative level, the larger lobe already has positive slope at the starting level of the smaller. Repeating the argument orders all heights and absolute slopes at common levels. It also bounds the finite shots with $s\le1$ from above by the shot from $1$. If a comparison branch has drift $d<c$, the equation for the difference has the additional positive term $c-d$ and the same argument applies.

\paragraph{The first rise.}
Let $p=2m+1$, $a=1/m$, $c=1+2a$. For drift $d>0$ consider the positive fast trajectory of $Y''=dY'-Y^p$ with $Y'/Y\to d$ as the spatial argument tends to $-\infty$. Its first peak is denoted by $H(d)$. On the rising part write $P(y)=Y'$ at $Y=y$. Then $P>0$,
\[
 P(y)=d y-\int_0^y\frac{z^p}{P(z)}\,dz,\qquad
 \partial_y\left(\tfrac12P^2+y^{p+1}/(p+1)\right)=dP .
\]
The first formula is integrable at zero. The rise turns by the preceding logarithmic derivative argument. At any first contact $P(y)=d y/2$ one has
\[
 d y/2=P(y)>d y-\frac{2y^p}{dp}.
\]
The strict inequality follows by using $P(z)>dz/2$ at all earlier positive levels. A contact necessarily occurs before the peak by continuity. Integrating the energy derivative with $P(y)<dy$ gives the upper bound. Thus
\[
 \left(\frac{p d^2}{4}\right)^{1/(p-1)}
       < H(d) <
 \left(\frac{(p+1)d^2}{2}\right)^{1/(p-1)}.                  
\]
In particular $H(c)>1$ for every degree in the problem, since $p c^2>4$ for $p=3$ and for every $p\ge5$. Scaling $Y$ by the factor $d^a$ and its argument by $d$ gives $H(d)=d^a H(1)$. The unit-height drift $D_0=H(1)^{-m}=c/H(c)^m$ satisfies
\[
 \sqrt{2/(p+1)}<D_0<2/\sqrt p<c .
\]

\paragraph{Stationary heights for the comparison.}
Choose $c_0>0$ small and $J$ large. Define
\[
 d_i=c c_0\,\frac{i+1}{J+i+1},\quad i\ge0,\qquad
 K_1=(d_0/c)^a.
\]
The drift on the initial fast rise of height $K_1$ is $K_1^m D_0<d_0$. For $i\ge1$ shoot from $-K_i$ with zero slope to the next positive turn $K_{i+1}$ in $Y''=d_iY'-Y^p$. Along this increasing branch the energy $E=P^2/2+|y|^{p+1}/(p+1)$ satisfies $E_y=d_i P$. At zero comparison with a fast rise gives $K_{i+1}\gtrsim d_i^a$, so $d_i/K_i^m$ stays bounded. On $|y|\le K_i/2$ one has $P\gtrsim K_i^{m+1}$. Since $(\sqrt E)_y\le C d_i$,
\[
 K_{i+1}^{m+1}\le K_i^{m+1}+C d_i(K_i+K_{i+1}),
\]
and the height ratio is bounded. Integrating $E_y$ across the branch now gives $K_{i+1}^m-K_i^m\asymp d_i$. Summation yields
\begin{equation}\label{eq:Kheights}
 K_i^m\asymp c_0\frac{i^2}{J+i},\quad
 \frac{K_{i+1}}{K_i}=1+O(i^{-1}),\quad
 \frac{d_i}{K_i^m}\lesssim i^{-1},\quad
 \frac{d_i-d_{i-1}}{K_i^m}\gtrsim i^{-3}.
\end{equation}
The last estimate follows from $d_i-d_{i-1}=c c_0J/[(J+i)(J+i+1)]$. The same energy argument for initial slopes at most one bounds the true stationary heights and slopes by $C i^a,C i^{a+1}$. Since the singular peaks are comparable to $i^a$, we may fix $c_0$ so the comparison heights are strictly smaller and all the $d_i$ are less than $c$.

\paragraph{Time dependence.}
Let $\gamma_b=1/20$. Use a positive smooth function $B(f)$ on $f>0$ equal to $\eta f^{1+\gamma_b}$ near zero and to $\eta(1+(1+f)^{-1})$ for $f\ge2$. By choosing $\eta$ small in a fixed smooth interpolation we obtain
\[
 (p-1)C_p(r)e^{-(p-1)f}-B'(f)\gtrsim(1+f)^{-2},\qquad
 C_p(r)=\frac2{p+1}\sum_{l=0}^m r^{2l},\quad |r|\le1 .
\]
For $A_b>a+10$, $\ell>0$ small, set
\begin{align*}
 L_i&=\ell+A_b\max(0,\log(i/J^{1/4})),&
 f_i'&=K_i^{2m}B(f_i)=:\mu_i,\quad f_i(0)=L_i,\\
 H_i&=K_i e^{-f_i},& H_i'&=-\mu_iH_i .
\end{align*}
Here $A_b$ is local to the height prescription. As $h\to-\infty$ we have $f_i\to0$ since $1/B$ is nonintegrable at zero. From \eqref{eq:Kheights}, $\sup_i H_i(0)\lesssim J^{-a/2}$, by splitting at $J^{1/4}$, and $H_i(h)\ge c_J i^{a-A_b}$ for $i\ge J$. The time spent above $f_i=1/4$ is at most $C(1+\log i)/K_i^{2m}$. Hence $H_i(h)\gtrsim i^a$ for $i\ge J$ and $h\le-C\log i/i^2$.

For equal opposite heights $H_i$, drift zero and $\widetilde\mu=\mu_i$, the slope satisfies
\[
 P^2=(H_i^2-y^2)\big(\mu_i+H_i^{p-1}C_p(y/H_i)\big).
\]
At fixed $r=y/H_i$ the left side of \eqref{eq:bar} is $\partial_h\log(A(h,H_i r)/H_i^2)$, equal to
\begin{equation}\label{eq:neg}
 \mu_i\frac{B'(f_i)-(p-1)e^{-(p-1)f_i}C_p(r)}
                   {B(f_i)+e^{-(p-1)f_i}C_p(r)}
           \le -c'\mu_i/(1+f_i)^2.
\end{equation}
The vanishing factor at each endpoint has disappeared. We must preserve this strict inequality and the strict order of the endpoint drifts when neighboring heights differ.

\subsection{Matching unequal turns}\label{sec:unequal}

Let $j=i+1$ in this subsection. Put $\epsilon_i=C(1+\log i)^C/i$, with constants enlarged when needed. The implicit relation
$\int_f^L B(v)^{-1}\,dv=K_i^{2m}|h|$
gives
\[
 \partial_{\log K_i}f=-2m B(f)\int_f^L \frac{dv}{B(v)},\qquad
 \partial_L f=B(f)/B(L).
\]
The first expression is bounded by $C(1+L)\min(f,1)$. When $L_i=L_j=\ell$ is in the small power range the identity
$f_i^{-\gamma_b}=\ell^{-\gamma_b}+\gamma_b\eta K_i^{2m}|h|$
gives $|\partial_{\log K_i} f_i|/f_i\le 2m/\gamma_b$, independently of $\ell$. Otherwise $L_j-L_i=O(1/i)$ and the constant may depend on fixed $\ell$. Thus
\begin{align*}
 |f_j-f_i|&\le\epsilon_i\min(f_i,1),&
 |\mu_j-\mu_i|&\le\epsilon_i\mu_i,&
 |\mu_j'-\mu_i'|&\le\epsilon_i K_i^{2m}\mu_i,\\
 R&=H_j/H_i=1+O(\epsilon_i),&
 R'&=O(\epsilon_i\mu_i).
\end{align*}
Near zero use the exact power in $B$ and $BB'$ for these differences. In particular $fB''(f)=O(f^{\gamma_b})$ even though $B''$ itself is unbounded.

On the branch from $-H_i$ to $H_j$ use $r=y/H_i$, $P=H_iK_i^m S$, $\alpha=e^{-(p-1)f_i}$, $B_i=B(f_i)$ and $\delta_i=d_i/K_i^m$. Interpolate $B_1(r)=\widetilde\mu/K_i^{2m}$ from $B_i$ to $\mu_j/K_i^{2m}$, changing only in the middle third. We need $S>0$ satisfying
\begin{align*}
 S_r&=\bar d(r)-(\alpha r^p+B_1(r)r)/S,\quad S(-1)=S(R)=0,\\
 \bar d(r)&=d/K_i^m=\delta_i+e Z(r),\qquad Z=1-\theta+\theta\zeta(r).
\end{align*}
Here $\zeta$ is a nonnegative nonzero smooth bump in the middle third and $\theta=\chi_b(f_i i^3)$, with a smooth $\chi_b$ vanishing through one, equal to one from two on and between zero and one. When the heights have changed appreciably the modification of the drift must stay away from the endpoints, where the gap in \eqref{eq:Kheights} can be very small.

Shoot $r''=\bar d(r)r'-\alpha r^p-B_1(r)r$ in the scaled spatial variable from each turn to zero, backwards from the right one. Match the positive slopes at zero. For $R=1,\delta_i=e=0$, equal endpoint parameters, $\alpha+B_i$ is bounded above and below uniformly. The explicit slope giving \eqref{eq:neg} separates the central slope and the absolute endpoint curvatures from zero. The two hitting times are transverse, so the difference $F$ of the two half squared slopes at zero depends smoothly on the parameters in a common neighborhood. Differentiating the half squared slope, whose linear equation has coefficient $\bar d/S$, gives at a match
\[
 F_e=\int_{-1}^R S(r)Z(r)\exp\!\left(\int_r^0\bar d/S\right)dr,\qquad
 F_\theta=e\int_{-1}^R S(r)(\zeta(r)-1)\exp\!\left(\int_r^0\bar d/S\right)dr.
\]
Both singularities of $1/S$ are integrable. In particular $F_e$ is bounded below by a positive constant even at $\theta=1$ on the equal family. The implicit function theorem gives $e$, with $|e_\theta|\le C|e|$. At each endpoint the level distance is the squared spatial displacement times a smooth positive factor. Invert the signed square root. Thus $S^2/(1+r)$ and $S^2/(R-r)$ at the respective ends are positive smooth functions of the square root of the level distance and the parameters.

Put $\Delta B=\mu_j/K_i^{2m}-B_i$, $R_*=K_j/K_i$. For the resulting function $e=e(\alpha,B_i,\Delta B,\delta_i,R,\theta)$,
\[
 e(\alpha,B_i,0,0,1,\theta)=0,\qquad e(1,0,0,\delta_i,R_*,\theta)=0 .
\]
The second equality is the stationary matching. The first makes the partial derivatives in $\alpha,B_i$ of order $\epsilon_i$ throughout the neighborhood of the actual parameters. For small $f_i$ we have $R-R_*=O(\epsilon_i f_i)$ and $\Delta B=O(\epsilon_i B_i)$. Subtract the stationary identity at the same $\theta$ and use $|\alpha-1|+B_i=O(f_i)$. Away from zero the first identity alone suffices. This proves
\[
 |e|\lesssim\epsilon_i\min(f_i,1),\qquad |e_h|\lesssim\epsilon_i\mu_i .
\]
Indeed the common parameters have derivatives $O(\mu_i)$, the differences have derivatives $O(\epsilon_i\mu_i)$, and $|\theta_h|\lesssim\mu_i/f_i$ on the switch multiplies $O(e)$.

On the middle third $|\widetilde\mu-\mu_i|+|y\widetilde\mu_y|\lesssim\epsilon_i\mu_i$. The difference of the normalized shape from the equal family is $O(\epsilon_i)$ with time derivative $O(\epsilon_i\mu_i)$, by the smooth dependence just proved. At the left turn differentiate $S^2/(1+r)$ at fixed $r$. At the right use $r_j=y/H_j$ and normalize the slope by $H_jK_j^m$ before removing $1-r_j$. In each case the endpoint factor is constant in the differentiation. The left side of \eqref{eq:bar} therefore differs from \eqref{eq:neg} for the corresponding endpoint by $O(\epsilon_i\mu_i)$.

The right side is $2K_i^{2m} S\bar d_r$. It is zero except on the bump with $f_i\ge i^{-3}$, where its modulus is at most $C\epsilon_i i^{3\gamma_b}\mu_i$. Relative to the strict margin this costs at most $C(1+\log i)^C i^{3\gamma_b-1}\to0$. At an endpoint a drift correction occurs only for $f_i\le2i^{-3}$ and costs $O(K_i^m\epsilon_i i^{-3})$. Hence the endpoint drifts remain strictly increasing. On the final half branch from $-H_n$ to zero use drift $d_n$ and coefficient $\mu_n$ throughout. This is an $O(1/n)$ perturbation of the symmetric branch, with time derivative of the perturbation $O(\mu_n/n)$ and $P_y(0)=d_n<c$. Integration of the slope equation gives
\[
 P_{\rm bar}(0)^2=\frac{2H_n^{p+1}}{p+1}+\mu_n H_n^2+2d_n\int_{-H_n}^0 P_{\rm bar}\,dy
 \ge b H_n^2 K_n^{2m},\quad
 b=\inf_{f\ge0}\left(\frac{2e^{-2mf}}{p+1}+B(f)\right)>0 .
\]

\paragraph{The finitely many small indices.}
Where $L_i=L_{i+1}=\ell$ in the power range, the preceding large-index estimates hold uniformly in $\ell$ by the explicit formula for $f_i^{-\gamma_b}$. Fix a threshold $i_*$ for that class. For $1\le i\le i_*$ the normalized stationary parameters stay in a compact set for large $J$, with positive relative gaps in the drifts. On the branch starting at $-H_i$ let $x$ be spatial distance from the turn and use
\[
                       d=d_{\rm base}+b_iK_i^{2m}x .
\]
Adjust $d_{\rm base}$ to hit the next prescribed height. At the stationary value $d_i$, $b_i=0$, differentiation with respect to this drift gives $(\delta A)_y=P+d_i\delta A/P$ starting from zero. Since $1/P$ is integrable at the two turns, the variation is strictly positive at the right end where $A_y<0$. The peak derivative is therefore positive. The implicit function theorem applies for small $b_i,f_i,f_{i+1}$. Choose these finitely many $b_i>0$ small enough to preserve the endpoint order and $d<c$. The moving endpoint calculation above bounds the left side of \eqref{eq:bar} by $C_i K_i^{2m}\sup_{f\le\ell} B(f)$, while $2P d_y=2b_iK_i^{2m}$. Decrease $\ell$ accordingly.

For the first rise write $\nu=\mu_1/H_1^{2m}=e^{2mf_1}B(f_1)$. In this paragraph only, use $\mathfrak d$ for the drift in units of $H_1^m$. The equation at unit height is
\[
 r''=\mathfrak d r'-\nu r-r^p .
\]
There is a $C^1$ choice $\mathfrak d=\mathfrak d(\nu)$ attaining its first turn at one, with $\mathfrak d(0)=D_0$. To see this near zero put $r'=r(\lambda+t(r))$, $\lambda=(\mathfrak d+\sqrt{\mathfrak d^2-4\nu})/2$. At fixed parameters in a compact neighborhood of $(D_0,0)$,
\[
 r t'=-b t-\frac{r^{p-1}}{\lambda+t}
         -\frac{\nu t^2}{\lambda^2(\lambda+t)},\qquad b=1-\nu/\lambda^2>0.
\]
The integral inverse of $r\partial_r+b$ is $\int_0^1 v^{b-1}F(rv)\,dv$. In the norm $\sup_{0<r\le r_0}|t|/r^{p-1}$ the right-hand map preserves a fixed ball for small $r_0$ and has Lipschitz constant $O(r_0^{p-1})$. Derivatives in $b$ insert integrable logarithms. This gives $C^1$ dependence on the parameters by contraction. Continue in the spatial variable from $r_0$ to the first turn, which is simple because $r''=-\nu r-r^p<0$ there for $\nu\ge0$ small (and by continuity in an open neighborhood). At $\nu=0$ the derivative of the peak with respect to $\mathfrak d$ is $a/D_0$ at $D_0$. The implicit function theorem applies. The half squared normalized slope $F(r,\nu)$ is proportional to $r^2$ at the left end, with bounded relative parameter derivative. At the right end, the expansion at the turn is $1-r=(s-s_*)^2 G(s-s_*,\nu)$ with $G(0,\nu)>0$ in spatial time $s$. Invert the signed square root. The squared slope then has a factor $1-r$ with a positive smooth factor in $\sqrt{1-r},\nu$, so $|F_\nu|\le C F$ holds up to both ends.

The actual drift in the first rise is
\[
 d_{\rm first}(h)=H_1(h)^m \mathfrak d(\nu(h))
       =d_0 e^{-m f_1(h)} \mathfrak d(\nu(h))/c .
\]
For small $\ell$ this stays strictly below $d_0$. The perturbed starting drift of the next branch can be kept above $d_0$ since $d_1/d_0=2(J+1)/(J+2)$. With $A=H_1^{2m+2}F(y/H_1,\nu)$, the change of $y/H_1$ at fixed $y$ cancels the transport term in \eqref{eq:bar}. Its left side becomes
\[
 -2m\mu_1+\nu_h F_\nu/F,\qquad
 \nu_h=\mu_1 e^{2m f_1}(B'(f_1)+2mB(f_1)).
\]
This is negative since the second term is $o_\ell(1)\mu_1$ uniformly. The right side is zero. We now take $J$ so large that $J^{1/4}>i_*+1$ and all pairs with changing $L_i$ are above the large-index threshold for the chosen $\ell$.

\paragraph{Comparison through a turn.}
For $0<\sigma\le1$ rescale the comparison heights and slopes by
\[
 \sigma H_i(\sigma^{2m}h),\qquad
 \sigma^{m+1}P(\sigma^{2m}h,y/\sigma).
\]
The drifts are multiplied by $\sigma^m$ and $\widetilde\mu$ by $\sigma^{2m}$, preserving \eqref{eq:bar} and the strict drift order. Suppose $H_i(0)\le M_i\le M_{i,*}$. For fixed $n$ the true heights have a positive infimum on the compactified past. Hence for small $\sigma$ they dominate strictly. This order holds strictly at $-\infty$ for all $\sigma$ by the stationary comparisons, including the modified drifts below $c$.

As long as the heights dominate strictly, comparison in \eqref{eq:level} gives domination of the half squared slopes throughout the common level intervals. At a comparison turn the true slope is positive. At the left wall it is positive and the comparison slope vanishes. At the right wall a first zero of $A_{\rm true}-A_{\rm bar}$ would have derivative $(c-\sigma^m d_n)P>0$ in $y$, impossible at a minimum at the right end. Thus on compact times one can truncate away from the turns and use the ordinary interior minimum test. The limiting stationary inequalities start the comparison for each fixed $n$.

Increase $\sigma$ to the first possible height contact. Continuity of the minimum of the height differences over all labels and $-\infty\le h\le0$ follows from uniform convergence at $-\infty$ for $\sigma$ bounded away from zero. At a first contact below one, the terminal and stationary inequalities are strict, so the contact is at an interior time. The slopes still dominate at common regular levels by continuity. At the shared positive height $H$ (orient the sign accordingly), the two height derivatives coincide and equal $-\mu H$, where $\mu$ is the scaled endpoint coefficient. The curvature has magnitude $C_H=H^p+\mu H$. The true quotient
\[
                d_{\rm true}=(w_{zz}+\mu w+w^p)/w_z
\]
has the same limit from either side because its numerator vanishes at this simple turn. Integrating $A_y=dP-y^p-\mu y$ on the left at level $H-s$ and on the sign-reversed right at $-H+s$ gives, respectively,
\[
 C_Hs-\tfrac23 d_{\rm left}\sqrt{2C_H}\,s^{3/2}+O(s^2),\qquad
 C_Hs+\tfrac23 d_{\rm right}\sqrt{2C_H}\,s^{3/2}+O(s^2).
\]
Domination would give $d_{\rm true}\le d_{\rm left}$ and $d_{\rm true}\ge d_{\rm right}$, contradicting the strict ordering of the comparison drifts. Passing to $\sigma=1$ gives both comparisons.

Thus for $0<s\le1$ and all times the height on lobe $i$ is between $c_J i^{a-A_b}$ and $C i^a$ and its slopes are bounded above by $C i^{1+a}$. For $i\ge J$ and $h\le-C\log i/i^2$ the peak is at least $c'i^a$ and the absolute slopes at levels of magnitude below $c''i^a$ are at least $c'i^{1+a}$, including on the final half branch. These constants are uniform in the number of lobes.

\subsection{The choice of heights and the absolute count}\label{sec:count}

First set $M_i^0=H_i(0)$ for $i\le J^2/2$, and $M_i^0=(id_*)^a i^{-6}$ for $i\ge J^2$, interpolating by a smooth convex combination in between. At $i\ge J^2/2$ the ratio of $H_i(0)$ to the second expression is at most $C J^{A_b/4}i^{6-A_b}=o(1)$. These choices lie between the barriers and the stationary heights, and $\sup_i M_i^0\le C J^{-a/2}$.

Fix $0<\delta<1$, a number $\gamma_d>0$ and a smooth cutoff of the integer label which vanishes on the first few lobes and equals one thereafter. Multiply the second term in
\begin{equation}\label{eq:delay}
 M_i=M_i^0+\delta(id_*)^a\frac{(i/H)^{\gamma_d}}{1+(i/H)^{\gamma_d}}
\end{equation}
by this cutoff. Here $H$ is a delay, taken large after $J$. Since the singular stationary heights divided by $(id_*)^a$ tend to one, the new heights are at most a fixed fraction $\delta'<1$ of the stationary heights for all sufficiently large labels. The remaining finite list is accommodated by increasing $H$. For large $i$ the smooth formula $M(i)$ satisfies $|M^{(k)}(i)|\le C_k i^{-k}M(i)$ uniformly in large $H$ and $M_i/(id_*)^a\ge i^{-6}$. Through any fixed multiple of $J$ the heights can be kept $O(J^{-a/2})$. For $p=3$ we also allow a continuous path raising only the first or only the second height to $J^{-1/10}$, passing through the unraised vector. The lower and upper bounds persist since the first two singular stationary peaks have fixed positive heights.

Put the $n$th zero at $B=\log(nd_*)$. Take the initial stationary slope $s=s_n\in(0,1]$ so small that $A<-n$ and the first $n$ stationary heights differ from their singular counterparts by relative errors at most $1/n$. Indeed at small positive levels the difference from the fast rise solves a linear equation with coefficient bounded by $Cy^{p-2}$ and initial difference $s$. The duration of that rise diverges as $s\downarrow0$, and any fixed finite list of subsequent turns converges after alignment at a fixed small level. The stationary ordering in Section~\ref{sec:levels} therefore gives $M_i\le M_{i,*}$ with the original indices. Use Lemma~\ref{lem:peaks} for these data.

Denote by $z_i(h)$ the $i$th zero after the left wall. We claim that for large labels
\begin{equation}\label{eq:count}
       |e^{z_i(h)}-id_*|\le C(J+i^{1-\alpha}),\qquad \alpha=1/1000,
                        \quad -\infty<h\le0 .
\end{equation}
The sublinear error fixes the integer part of the phase sufficiently well for the energy argument in Section~\ref{sec:phase}.

At early times each half width is at least $c/i$. The portions next to the zeros below a fixed small height $c'i^a$ have width at most $C/i$. The following propagation bound holds for all times. Extend an individual positive oriented lobe by zero across both moving zeros. Its signed outward spatial derivatives give a nonpositive distributional defect in $\partial_h-\partial_{zz}+c\partial_z-Ci^2$, and its vanishing values create no time delta. If it attains magnitude $\xi i^a$ at $z$ then $z$ is within
\[
 ct+C\sqrt{t(1+i^2t+|\log \xi|)}
\]
of that lobe at time $h-t$ by the Gaussian tail inequality. For the early upper width, an arbitrarily long central plateau in units $1/i$ would therefore contain, after trimming bounded margins, a fixed long subinterval on all earlier times of a fixed scaled duration $T$. On this subinterval the oriented scaled solution is at least $c'$ by the small-level slope inequality, since the earlier endpoints lie outside by $C/i$. Its mean against the normalized adjoint Dirichlet ground state satisfies $M'\ge M^p-(\pi^2/\ell^2+c^2/(4i^2))M$ in scaled time. Choose the length $\ell$ and then $T$ to force blowup. Hence the early widths are also at most $C/i$.

Write $C_0$ for the constant in the early time condition and take $h_i=-C_1\log i/i^2$ with $C_1\ge128C_0$. This makes all present labels from $i/8$ to $8i$ early at once. For any later time, applying the propagation bound to each peak with the polynomial lower bound on height shows that the peak is displaced from the earlier lobe by at most $C\log i/i$. Interior zeros are bracketed by their two peaks, and the right wall is fixed. At the same spatial point near label $i$ the real phase at the two times therefore differs by $O(\log i)$ by early spacing. Here the phase of $(w,w_z)$ uses \eqref{eq:action}, with value $j d_*$ at zero $j$ and between consecutive such values on each lobe. The positive scaling $(w,w_z)\mapsto(i^{-a}w,i^{-1-a}w_z)$ preserves this angle.

At an early center put $f=\theta/i$. We first obtain a backward cylinder of fixed size on which all labels are comparable to $i$. Stop at time length one or when the center has crossed $i/4$ labels. The lower width gives a fixed spatial neighborhood of comparable labels until stopping. Backwards by another $1/i^2$ the peak propagation estimate and the width bounds keep the smaller neighborhood in an enlarged comparable range, by bracketing with two peaks on each side, or the fixed wall. This gives uniform local estimates for $w/i^a$ in the variables $i(z-z_0),i^2(h-h_0)$ around each $(h_0,z_0)$, including at the bottom and the right wall. In particular $|f_z|\le C$. The identity
\[
 (w_z^2/2-w^{p+1}/(p+1))_h=(w_z w_h)_z-w_h^2-cw_z w_h
\]
and testing the equation of $w_h$ on a smaller spatial interval give $\iint(w_h^2+i^{-2} w_{zh}^2)\le C i^{2a+2}$. The boundary flux vanishes, and the initial term uses $|w_h|\le C i^{a+2}$. Nondegeneracy then gives $\|f_h\|_2\le C$. Averaging on a spatial interval of length $|\Delta h|^{1/3}$ gives a temporal modulus $C|\Delta h|^{1/3}$ for small increments, also one-sided at the wall. Thus the stopping time length is bounded below by a fixed constant.

Let $U=w/i^a,V=w_z/i^{a+1}$, $k=A^m$ for this pair, and $D_h=\partial_h+c\partial_z$. Put $H_0=A^{2m+2}/(2m+2)$. Since $U_z=iV$, $V_z=-iU^p+D_hU/i$, the identity \eqref{eq:action} gives
\[
 \|f_z-k\|_2\le C/i,\quad \|k_z\|_2\le C,\quad
 (H_0)_z=I D_h f+(i(m+2))^{-1} D_h(UV),\qquad dH_0/dk=DI .
\]
Mollify $f_z$ at scale $i^{-1/2}$ in space and call the result $\bar k$. Then $\|\bar k-k\|_2\le C i^{-1/2}$ and $\|D_h\bar k\|_2\le C i^{1/2}$. Test with a compactly supported function times a smooth bounded extension of $1/I(\bar k)$ from the actual compact band, moving the derivative off $UV$. Replacing multipliers by their values at $k$ costs $C i^{-1/2}$ times the test $C^1$ norm by the two $L^2$ estimates. Replacing $k_z$ by $f_{zz}$ in distributions costs $C/i$. Space-time smoothing of $f$ on radii $i^{-1/20},i^{-1/10}$ from earlier times thus gives a sup error $C i^{-1/30}$ and drift heat residual $C i^{-1/4}$ wherever separated from the wall by twice the spatial radius. Indeed the normalized kernel has $C^1$ norm $O(i^{1/20+1/10+1/10})=O(i^{1/4})$. The spatial and temporal moduli contribute $O(i^{-1/20})$ and $O(i^{-1/30})$, respectively.

For a short interval $[z,z+s]$ of comparable labels these estimates give
\[
 c i s-C\log i\le\theta(h,z+s)-\theta(h,z)\le C i s+C\log i .
\]
At the early time count whole lobes using the two width bounds. The two incomplete lobes contribute a bounded error. At a later time the phase at each endpoint changes by at most $C\log i$.

Set $\alpha=1/1000$, $g_\pm(s)=s\pm(s^{1-\alpha}+K_0 T)$, $T$ a large fixed multiple of $J$. On $\theta\ge T$ maximize $g_-(\theta)e^{-z}$ or $e^z/g_+(\theta)$, including the stationary past. A violating maximum exceeds one. For the lower bound this implies $\theta>K_0T$. For the upper bound the range $[T,2T]$ is excluded by a fixed small step to the right. The numerator increases by a fixed relative amount whereas the denominator increases at most $C i$ times the step plus $C\log i$, and $K_0$ can be chosen large. Take $n$ sufficiently large relative to $T$ throughout. A violating maximum has distance at least $c i^{-\alpha}$ from the wall. If $n>4i$ the early intervening widths already give fixed separation, with only $O(\log i/i)$ loss. Otherwise use $|\theta-nd_*|\le C i(B-z)+C\log i$ and the additive $s^{1-\alpha}$ slack. At its center $(h_0,z_0)$, $s_0=\theta(h_0,z_0)$, $g_\pm(s_0)\asymp i$. For the lower sign this follows by moving right by $\min(r_0,B-z_0)$ for small fixed $r_0$. The numerator increases by at least $c i$ times that step minus $C\log i$, whereas the maximizing ratio bounds its increase by $g_-(s_0)$ times the exponential increment.

On a small backward cylinder of radius $r=c' i^{-\alpha}$ and duration $r^2$ define $g_\pm(iF)=e^{z-z_0}g_\pm(s_0)$. Then $F'\asymp1$ and
\[
 (D_h-D\partial_{zz})F=D i (g_\pm''/g_\pm')(iF) (F')^2
\]
has size at least $c i^{-\alpha}$, positive for the lower sign and negative for the upper sign. The maximum inequality bounds $f-F$ or $F-f$ above by zero. If late, move the top to $h_i$, keeping the same $F$ and losing at most $C\log i/i$ at the center. The comparable-label modulus keeps $\theta\ge T$ on the enlarged backward cylinder. After smoothing, comparison with a constant minus a small multiple of $i^{-\alpha}(h-h_{\rm top}+r^2)(1-(z-z_0)^2/r^2)$ forces a deficit $c i^{-3\alpha}$, larger than both discrepancies. This proves \eqref{eq:count}. All estimates above $CJ$ are independent of $J$ once the time parameters of the height barriers are fixed, since $J^{A_b/4}$ in the lower height bound is favorable.

\subsection{Passage to the line}\label{sec:line}

Choose $r=\log J+C_2$ large enough that \eqref{eq:count} brackets a fixed neighborhood with labels comparable to $J$. The solution, spatial derivative and time derivative there are bounded by polynomials in $J$ by unit estimates. On $(A,r)$ put $\rho=e^{-cz}$, $M=\int\rho w^2$, $A_1=\int\rho w_z^2$, $B_1=\int\rho |w|^{p+1}$, $Z=\int\rho w_h^2$, $E=A_1/2-B_1/(p+1)$. Integration by parts gives
\[
 c^2 M\le4A_1,\quad E'=-Z+[\rho w_z w_h]_A^r,\qquad
 (p+1)E-(p-1)A_1/2=[\rho ww_z]_A^r-\int\rho w w_h,
\]
\[
 cE=[\rho(w_z^2/2+|w|^{p+1}/(p+1))]_A^r-\int\rho w_h w_z .
\]
The last left-wall contribution has favorable sign. With $P(J)$ a polynomial bound, these imply $A_1\le C(E_++Z)+P(J)$ and $E\le C Z+P(J)$, then $E'+c'E\le P(J)$. Integrate from the stationary past for each $n$. The small prescribed terminal peaks through $CJ$ give $B_1(0)\le b_J^{p-1}M(0)$ with $b_J\to0$ and so $M(0)\le P(J)$. Since $M'=(p-1)A_1-2(p+1)E+2[\rho w w_z]_A^r\ge c'' M-P(J)$, all past $M$ satisfy a polynomial bound. The spatial derivative bound gives uniform left vanishing, and local heat estimates improve it to $C_J e^{cz/2}$. On a far left segment where $|w|^{p-1}$ is sufficiently small, compare both signs with
$C e^{(c-\epsilon)z}+C_J e^{cz/2-c^2(h-h_1)/8}$ and send $h_1\to-\infty$. This gives $w=O_J(e^{(c-\epsilon)z})$ with fixed derivatives, for every small $\epsilon>0$.

Local parabolic compactness now gives a line solution through $h=0$. Every finite list of marked lobes persists by its positive height bounds, bounded local slopes, \eqref{eq:count} and left vanishing. Here is a way to retain strict turns in the limit. At a fixed time, take nonzero alternating samples and points with strict derivative signs on either side of each peak, available by the mean value theorem. For a zero use endpoints of opposite sign inside the neighboring lobes. For a turn use endpoints with opposite derivative signs inside the same lobe. The same strict signs persist on a short preceding time interval. On it the approximants have exactly one sign change of the relevant field between those endpoints, by their monotone branches and the neighboring samples. The limit therefore has at most one change and has both signs. The determinant argument with two pieces in the proof of Lemma~\ref{lem:peaks} gives precisely one simple zero of that field on the final slice. On the first rising branch the derivative is nonnegative and strictly positive in its interior by the strong maximum principle. The procedure on arbitrary finite lists rules out extra flat pieces, including at $h=0$. Ordered peaks retain their prescribed heights.

Thus $v=X^{-a}w$ is $O_J(X^{1+a-\epsilon})$ at zero with fixed relative derivatives. At the other end $v_X=X^{-a-1}(w_z-aw)$. On early lobes either the height or the slope bound keeps $(v,v_X)$ in a compact annulus separated from zero. The lifted angle of this pair lies between the labels at the two adjacent zeros since $v$ has fixed sign in between. In particular, by \eqref{eq:count}, $\theta-X=O_J(X^{1-\alpha})$ there. If $ci\le X\le Ci$ on such a lobe, one may use $h\le-A_0\log X/X^2$ with $A_0>2C^2C_1$ above a fixed threshold.

\section{Absolute phase and convergence towards the past}\label{sec:phase}

We now improve the count in Section~\ref{sec:line} in two steps. We first bound the angle error of the line solution by a constant. We then show that the only possible past limit is the stationary solution with the prescribed first sign and obtain a rate up to a logarithmic time before zero. In the notation of \eqref{eq:action} put

\[
 (v,v_X)=(A Q(\theta),A^{m+1}Q'(\theta)),\quad
 A^{p+1}=(m+1)v_X^2+v^{p+1},\quad \psi=\theta-X .
\]

The angles are fixed at the successive zeros. On
$E_{C_0}=\{X\ge X_0>2,\ h\le-C_0\log X/X^2\}$, for a sufficiently large $C_0$, we have $0<c\le A\le C$ and $|\psi|\le C X^{1-\alpha}$ for some $0<\alpha<1$. We claim that for a larger $C_1$ and $X$ sufficiently large,

\begin{equation}
 |\psi|\le C',\qquad |A-1|+|\psi_X|+X^{-2}(|v_h|+|v_{Xh}|+|\theta_h|)
       \le C'X^{-1/2}                                           \label{eq:ab2}
\end{equation}

on $E_{C_1}$. Thus at centers tending to infinity with a diverging margin in microscopic time, limits on bounded microscopic boxes are stationary oscillators of unit peak.

\subsection{Local relative energy}\label{sec:relenergy}

Take $X\sim L\to\infty$, $t=L^2(h-h_0)$, $u(t,X)=v(h,X)$, $b=L^2/X^2$, $W=\kappa/X^2$. Work on fixed relative spatial intervals and fixed intervals of $t/L^2$ before 0, enlarged in the future by $H\log L$ units of $t$. All estimates below are on strictly smaller spatial and earlier-time windows through $t=0$. A fixed additional unit-scale margin in the hypotheses gives bounded local derivatives by the scalar heat equation with smooth bounded coefficients. Suppose $|\psi|\le B$, $1\le B\le CL$. Square norms in this section are normalized by $L^3$, also on the enlarged domain.

Write $I=A^{m+2}/(m+2)$, $I_*=1/(m+2)$, $d=I-I_*$, $k=A^m$, $H_0=A^{2m+2}/(2m+2)$ and $\mathcal H=H_0-Wu^2/2$. In the coordinates $u=U(I,\theta)$, $v_1=u_X$,
\[
 v_1\,du=I\,d\theta+d(uv_1/(m+2)),\quad
 H_0'(I)=k,\quad H_0''=m/A^2,\quad dH_0/dk=DI.
\]
The first identity follows by substitution on the oval, including its turns. With $P=|u_t|+|u_{Xt}|$,
\[
 \theta_X=\mathcal H_I-bU_Iu_t,\qquad I_X=-\mathcal H_\theta+bU_\theta u_t,\qquad
 |d_X|+|\psi_X-(k-1)|+|\psi_t|+|\psi_{XX}|\le C(P+L^{-2}).
\]
Here $|\partial_X W|\le C L^{-3}$, $|\partial_X b|\le C/L$. Direct differentiation gives
\[
 E=d\theta_X-\mathcal H+H_0(I_*),\qquad E_t=(d\theta_t)_X-bu_t^2 .
\]
Strict convexity on the compact action interval gives $c d^2-C(P^2+L^{-2})\le E$ and $|E|\le C(d^2+|d|P+L^{-2})$.

Choose a cutoff $0\le\chi\le1$ vanishing near the spatial and lower edges, one on a smaller box, with derivatives $O(1/L)$ in space and $O(1/L^2)$ in time, independent of time after zero. Multiply the measure by $\sigma=\exp(-\rho t_+)$, cutting it off on the last unit. Choose $\rho>0$ small, then $H$ large enough that discarded end terms are $O(L^{-20})$. Denote weighted norms by double bars and put
$S=\|\chi^4 P\|_2$, $R=\|\chi^4 d^2\|_2$, $N=\|\chi^3 d\|_2$. In particular $N^2\le C R$. Testing the differentiated heat equation with $\chi^8\sigma u_t$ gives
\[
 S^2\le C\|\chi^4 u_t\|_2^2+CL^{-8}.
\]
The weight derivative is favorable, and $L^{-1}\chi^3\le C(\chi^4+L^{-4})$. Testing $\psi_X=k-1+O(P+L^{-2})$ against $\chi^8 d^3$ and integrating by parts gives
\[
 R^2\le C B(S+L^{-2})R+\tfrac12 R^2+C B^4/L^4.
\]
In fact the term with $d_X$ uses Cauchy--Schwarz against $d^2$, and the derivative of the cutoff costs $C B L^{-1}\chi^7 |d|^3$. In the energy identity the spatial flux costs $C L^{-1}NS$, and the earlier cutoff costs $C L^{-2}(N^2+NS+L^{-2})$. For the negative derivative of $\sigma$ use the lower bound of $E$. The error is at most $C\rho S^2+C_\rho L^{-4}$, since the normalized weighted future volume is $O_\rho(L^{-2})$. Absorb first with $\rho$ and then by Young's inequality to get
$S^2\le C L^{-2}(N^2+L^{-2})$. It follows that
\begin{equation}
 S\le C B/L^2,\qquad R\le C B^2/L^2.                         \label{eq:ab3}
\end{equation}
By unnormalizing on any unit backward cylinder, local smoothing for the linear equation for $u_t$ gives $P+|\psi_t|\le C B L^{-1/2}$ through the top.

For $x=X/L$, $\tau=t/L^2$, the quotient $\psi/B$ now has uniformly bounded $W^{2,1}_2$ on smaller boxes, hence is Hölder continuous, with exponents $1/2,1/4$ in space and time. The endpoint modulus here also follows by multiplying by a local cutoff and convolving with the line heat kernel. The squared $L^2$ norm of a spatial difference of the causal kernel is bounded by $C|\Delta x|$ by splitting at time $|\Delta x|^2$, and that of a time difference by $C|\Delta\tau|^{1/2}$ by splitting at $|\Delta\tau|$. Smoothness beyond the top is unnecessary.

In distributions on the smaller backward boxes,
\begin{equation}
 |\langle x^{-2}\psi_\tau-D\psi_{xx},\varphi\rangle|
        \le C B^2 L^{-1}\|\varphi\|_{C^2}.                    \label{eq:ab4}
\end{equation}
Indeed $\mathcal H_X=b v_1 u_t-W_X u^2/2$, $v_1u_t=I\theta_t+(u v_1/(m+2))_t$, and
$\psi_X=(\mathcal H-H_0(I_*))/(D I_*)+O(d^2+P+L^{-2})$.
Multiply the last identity by $L$ and differentiate in $x$ against tests. Replacing $I$ by $I_*$ costs $C(B/L)B$ by \eqref{eq:ab3}. The extra time derivative of $u v_1$ costs $C/L$ since $u v_1=(u^2)_x/(2L)$, and $L^2W_X=O(L^{-1})$. This proves \eqref{eq:ab4}.

\subsection{Maximum comparison up to the logarithmic interval}

Set $r=\log(X/L)$. In these coordinates \eqref{eq:ab4} gives the same error for $\mathcal P=\partial_\tau-D(\partial_{rr}-\partial_r)$ with a bounded change of test norms. Fix $\beta=1-\alpha/2$, $\lambda=\alpha/20$, $\nu=\lambda/2$ and $0<q<\nu$. Increase $X_0$ so $1-X^{-q}\ge1/2$. For a small $\delta>0$ consider
\[
 g_\delta(X)=1-X^{-q}+\delta X^\beta,\qquad
 M_\delta=\sup_{E_{C_*}}|\psi|/g_\delta .
\]
The fixed $C_*$ is large enough that the following is true at every high center $(L,h_0)\in E_{C_*}$. On $|r|\le 1/2$, $-1\le \tau\le H\log L/L^2$ and a spare unit margin, the nondegeneracy and crude phase hypotheses hold on $E_{C_0}$. This follows from $L^2X^{-2}\le e$ there and the chosen order of constants. Each $M_\delta$ is finite by the sublinear count.

Suppose $M_\delta\to\infty$. On the central octave put $B_0=M_\delta g_\delta(L)$, and work only at centers where $|\psi(L,h_0)|\ge B_0/2$, so that $B_0\le C L^{1-\alpha}$. For points of the box outside $E_{C_*}$, shift backwards by at most $C'\log L$ microscopic units to reach it. By the unit bound on $\psi_t$, the whole enlarged box satisfies
$|\psi|\le C(B_0+\log L)$. Applying \eqref{eq:ab3} at all intermediate times of such shifts on a smaller spatial range, for points with $\tau\le0$, improves the bound to
\[
 \pm\psi/B_0\le g_\delta(X)/g_\delta(L)+O(L^{-1/2}(1+\log L)^2).
\]
The second use costs no new margin since all shifted times are at or below zero. For \eqref{eq:ab3}--\eqref{eq:ab4} retain $B=C(B_0+\log L)$. The Hölder constant of $\psi/B_0$ costs at most $C(1+\log L)$, and the weak residual at most $C L^{-\alpha}(1+\log L)^2$.

Smooth the signed quotient by a compactly supported unit-mass kernel with spatial radius $L^{-\lambda}$ and earlier times of order $L^{-2\lambda}$. Its $C^2$ test norm is $O(L^{7\lambda})$. The smoothing error is $O((1+\log L)L^{-\nu})$ and the pointwise heat residual $O((1+\log L)^2 L^{7\lambda-\alpha})$, both $o(L^{-q})$. The barrier $g_\delta(Le^r)/g_\delta(L)$ has $\mathcal P$ at least $c L^{-q}$ on a fixed smaller rectangle, since the numerator contributes
$D[q(q+1)X^{-q}+\beta(1-\beta)\delta X^\beta]$. Comparing the difference with $o(L^{-q})-c' L^{-q}(\tau+\eta^2)(1-r^2/\eta^2)$ on $|r|\le\eta$, $-\eta^2\le\tau\le0$ for fixed small $\eta$ and small $c'>0$ gives a strict deficit of at least $c''L^{-q}$ at the center. For each $\delta$ the tail ratio goes uniformly to zero as $X\to\infty$, so choose a near maximizer within less than half this relative deficit using the finite upper cutoff on $L$ for ratios above half the supremum. Its center escapes by the crude bound on every compact range. This contradiction gives $|\psi|\le C$ on $E_{C_*}$.

Enlarge $C_1$ to fit the previous boxes inside $E_{C_*}$ and apply \eqref{eq:ab3} with fixed $B$. At the center $P+|\psi_t|\le C L^{-1/2}$ and the phase varies by at most $C L^{-1/2}$ over one spatial unit. Since $|d_X|\le C L^{-1/2}$, averaging $\psi_X=k-1+O(L^{-1/2})$ over that unit gives $|k-1|\le C L^{-1/2}$ at its starting point. This proves \eqref{eq:ab2} uniformly for histories sharing the stated bounds.

\subsection{Linearized solutions on the entire time axis}\label{sec:singex}

For the convergence rate we need two linear uniqueness results. The first one also applies at the lower end of the radial construction for a polynomial. We use finite matrices to separate the positive spectrum from zero without having to specify an operator domain at infinity.

\begin{lemma}\label{lem:singex}
Let $q$ solve

\[
 q''+q^p-\kappa q/x^2=0,\quad q(x)\sim c x^{1+a}\ (x\downarrow0),\quad c>0,
 \qquad q'^2/2+q^{p+1}/(p+1)\longrightarrow E_*>0\quad(x\to\infty).
\]
Write $L=\partial_x^2+p q^{p-1}-\kappa/x^2$, $\mathcal A=x^2 L$, $H=L^2((0,\infty),x^{-2}dx)$ and
$\eta_1=(m+2)^2(1+a)=D(m+1)(m+2)$. Suppose
\[
 z_t=(\mathcal A-\sigma)z\quad (x>0,\ t\in\mathbb R),\qquad
 |z(t,x)|\le C(1+e^{\omega t})
 \begin{cases}x^b&x\le1,\\ x^\gamma&x>1,\end{cases}
\]
in distributions with $0\le\sigma<\eta_1$, $0\le\omega<\eta_1-\sigma$, $b>1/2$, $0\le\gamma<1/2$. Then $z=0$. In particular $5D<\eta_1$ works at zero shift for every $m$, and $\omega=0$ works throughout $[0,\eta_1/2]$.

\end{lemma}

\begin{proof}

Put $b_0=1+a$, $v=x^{m+2}/(m+2)$ and $q=x^{b_0}w(v)$. Then
\[
 w''+(1+a)w'/v+w^p=0,\qquad
 Y_1=x^{b_0}w'(v),\qquad Y_0=x^{b_0}(a w(v)+v w'(v)).
\]
The regularity condition gives $w(0)=c$, $w'(v)\sim-c^p v/(2+a)$ by integrating the equation in divergence form. A nonzero constant of integration is excluded by boundedness. Differentiation and dilation give $\mathcal A Y_1=\eta_1Y_1$, $\mathcal A Y_0=0$ and $(m+2)Y_0=a q+xq'$. The tail has infinitely many crossings. Every sequence of translates escaping to infinity has a subsequence converging on compact intervals to a periodic oscillator of energy $E_*$ by the equation, boundedness and the positive limiting energy. Such oscillators have both signs on each interval longer than one period. Between successive zeros of $w$ the quantity $v^{1+a}w'$ is strictly monotone, giving exactly one extremum, with none on the first lobe before the first positive zero. Write $X_k$ for the $x$ coordinate of the $k$th strictly positive zero of $w'$. Then $Y_1$ has $k-1$ interior zeros in $(0,X_k)$. The derivative of $a w+v w'$ is $-v w^p$. This expression $a w+v w'$ changes sign once on each completed lobe, starting with the one at the origin. It has the new sign from the last crossing to the extremum. Thus $Y_0$ has exactly $k$ interior zeros.

We shall use $\|\phi/x\|_2\le2\|\phi'\|_2$ on any interval $(0,l)$ with zero traces. Integrate $(1/x)'=-1/x^2$ against $\phi^2$ for compact tests and use Cauchy--Schwarz and density.

On $(0,X_k)$ use the symmetric form
\[
 Q(\phi,\psi)=\int_0^{X_k}
 \big(-\phi'\psi'+(p q^{p-1}-\kappa/x^2)\phi\psi\big)\,dx,
 \qquad \phi,\psi\in H^1_0(0,X_k).
\]
Hardy's inequality gives continuity in $H^1_0$ and the embedding into $H$ by zero extension. The $k$ pieces of $Y_1$ between its zeros, extended by zero, span a space on which $Q=\eta_1\|\cdot\|_H^2$ on the diagonal. The end at zero contributes no boundary term. Conversely imposing vanishing at the $k$ interior zeros of $Y_0$ gives a subspace of codimension at most $k$ with $Q\le0$. On each component use $Q(\phi,\phi)=-\int Y_0^2|(\phi/Y_0)'|^2$ first for compact tests and then the sign by density in the zero-trace space. No derivative condition is imposed on a nodal piece.

Consequently on \emph{every} finite-dimensional space $V\subset H^1_0(0,X_k)$ containing the $k$ pieces, the symmetric matrix $B_V$ representing $Q$ in the $H$ metric has $k$ eigenvalues at least $\eta_1$ and all others nonpositive. Indeed a smaller positive cluster above or at $\eta_1$, or a larger strictly positive cluster, contradicts one of the two subspace bounds by intersection. For $\phi\in V$ smooth and compactly supported in the interval we have $B_V\phi=\Pi_V\mathcal A\phi$ by integration by parts, where $\Pi_V$ is $H$-orthogonal projection. This last identity is required only for the smooth time slices of the spatial approximants.

\smallskip
\noindent\emph{Spatial approximation in the graph norm.}

Mollify $z$ in time with an arbitrary fixed compact smooth kernel. The equation persists and the same bounds hold for every fixed number of time derivatives with new constants. We retain the letter $z$. On a fixed time slab every estimate below is uniform. The equation $Lz=x^{-2}(z_t+\sigma z)$ gives $|z_x|\lesssim x^\gamma$ at infinity by the second derivative bound and the difference quotient on unit intervals. Similarly $|z_x|\lesssim x^{b-1}$ near zero using intervals of length comparable to $x$. The same applies after time differentiation. These ODE estimates are valid after local regularization by the equation in space.

At the high end put $A=q'$, $C=a q$. Then
\[
 L A=-2\kappa q/x^3,\qquad L C+2A'=2\kappa q/x^2,\qquad
 W=A(C'+A)-A'C=(a+1)q'^2+a q^{p+1}-a\kappa q^2/x^2.
\]
In particular $W$ stays separated from zero. Decompose
\[
 z=A\beta+C\mu,\qquad z'=A'\beta+(C'+A)\mu .
\]
The coordinates are $O(x^\gamma)$. Differentiating the rows gives
\[
 F=Lz-(LA)\beta-(LC+2A')\mu=O(x^{\gamma-2}),\qquad
 \mu'=AF/W,\quad \beta'=\mu-CF/W .
\]
The limit of $\mu$ at infinity exists. A nonzero limit contradicts $\beta=o(x)$, so $\mu,\beta'=O(x^{\gamma-1})$. Also $F'=O(x^{\gamma-2})$ using the bound for $z_t'$ and the displayed exact coefficients. Thus $\beta''=O(x^{\gamma-2})$. The argument applies to time derivatives as well.

Choose smooth $\chi=1$ through $1$ and $0$ beyond $2$, $\chi_R(x)=\chi(x/R)$. For large $R$ take
\[
 z_R=(1-\chi(Rx))\big[\chi_R z+\chi_R' C\beta\big],
\]
with the correction used only on its support. On $[R,2R]$ the two leading terms combine as
\[
 2z'+(LC)\beta=2(C'+A)\mu+2\kappa q\beta/x^2=O(x^{\gamma-1}).
\]
In $L(\chi_R z+\chi_R'C\beta)-\chi_R Lz$ the other terms are
$\chi_R'' z+\chi_R'(2C'\beta'+C\beta'')+2\chi_R''(C\beta)'+\chi_R'''C\beta$.
Together with the combined term multiplied by $\chi_R'$ these cost $O(x^{\gamma-2})$. Multiplication by $x^2$ and inclusion of the time and shift terms gives $O(x^\gamma)$ there. On the lower annulus the bare commutator costs $O(x^b)$ after multiplication by $x^2$. Hence uniformly on each fixed slab
\begin{equation}
 \|z_R-z\|_H+\|(\partial_t-\mathcal A+\sigma)z_R\|_H
 \ \lesssim\ R^{\gamma-1/2}+R^{1/2-b}.
 \label{eq:sg1}
\end{equation}
A bare cutoff at infinity lacks this estimate even on the profile $q'$. On a subinterval of $[R,2R]$ where $|\chi_R'|\ge c_1/R$ the term $2x^2\chi_R'q''$ has $H$ norm at least $c_2\sqrt R$. Indeed on every sufficiently high interval longer than a period the integral of $|q''|^2$ is bounded below by translate compactness and positive energy. The other commutator term has norm $O(R^{-1/2})$. This test concerns the commutator alone, since $q'$ is not itself a null vector.

\smallskip
\noindent\emph{Finite dimensional comparison in time.}

Fix $u,v\in(-T,T)$. Choose $X_k>3R$. On a mesh of $[-T,T]$ of size at most $h$, let $v_h$ be the piecewise affine interpolant in time of the snapshots $z_R(t_j)$. Let $V$ be their span together with the nodal pieces above. At fixed $R,T$, the interpolation errors in $H$ for the function, its time derivative off the nodes and its image under $\mathcal A$ tend uniformly to zero by smoothness on the compact support. Thus
\[
 v_h'=(B_V-\sigma)v_h+e_h,\qquad
 \|e_h\|_{L^\infty_t H}\le C_T(R^{\gamma-1/2}+R^{1/2-b})+o_{R,T}(1).
\]
Indeed the forcing is precisely the projection of the residual of the interpolant. No estimate on the action of the matrix on the nodal pieces is needed.

Split into the positive and nonpositive spectral spaces of $B_V$. For $t=u,v$ the positive component is bounded, by integrating from $T$, by
\[
 e^{-(\eta_1-\sigma)(T-t)}\|z_R(T)\|_H+2T\|e_h\|_{L^\infty_t H}.
\]
For $\sigma>0$ the other component is bounded by $e^{-\sigma(T+t)}\|z_R(-T)\|_H+2T\|e_h\|_{L^\infty_t H}$. For $\sigma=0$ bound the \emph{difference} of those other components at $u,v$ by
\[
 \frac{|u-v|}{e(T+\min(u,v))}\|z_R(-T)\|_H+4T\|e_h\|_{L^\infty_t H}
\]
using $\sup_{\lambda\le0}|\lambda|e^{\lambda r}=1/(er)$ for $r>0$. Combine the bounds before taking limits. First $h\to0$, then $R\to\infty$ at fixed $T$, and finally $T\to\infty$. The actual endpoint norms of $z$ are bounded by $C(1+e^{\omega T})$ at $T$ and $2C$ at $-T$ by the assumed spatial powers. Neither the matrix nor the projections have to converge. The result is $z=0$ for positive shift and $z(u)=z(v)$ at zero shift.

In the latter case $Lz=0$. Near zero $Y_0$ is proportional at leading order to $x^{1+a}$, and the independent solution obtained by reduction of order behaves as $x^{-a}$. The lower-end bound selects a multiple of $Y_0$. At large zeros of $q$, $|Y_0|=x|q'|/(m+2)$ grows linearly along the sequence, excluding a nonzero multiple. Finally remove the time mollification by an approximate identity. This proves the stated exclusion.

\end{proof}

\subsection{The periodic comparison}\label{sec:periodic}

The second linear result concerns $\mathcal B=\partial_{XX}+pQ^{p-1}$ on the line. We give the argument also for a smooth real $d_*$-periodic potential $V$ lying just below $pQ^{p-1}$, as will be needed on the final time interval.

Here the half-period $d_*$ refers to the unit-peak oscillator. For a cell phase $\theta$ use the form domain $v(d_*)=e^{i\theta}v(0)$ in $H^1(0,d_*)$. The operator imposes the corresponding derivative equality in $H^2$, by integration by parts. Cauchy data on successive cells are transported using that phase. Changing the cell origin identifies the form and the $L^2$ norms by the quasiperiodic extension and translation because the potential has period $d_*$. Hence the lower bound for the first eigenvalue from a cell between zeros and the upper bound for the second from a cell between turns hold on the same operator. More explicitly, the real Dirichlet test $Q$ on the first cell gives
$c_p=(p-1)\int Q^{p+1}/\int Q^2>0$ by integration of its equation. On the second cell impose vanishing of the value at one end, hence at both. This is one complex linear constraint. For a smooth compactly supported test $z$ there the negative of the quadratic form is $\int |Q'|^2|(z/Q')'|^2\ge0$ by the differentiated oscillator equation. Use density for the sign on all zero-trace tests. The eigenfunction expansion follows from compactness on a bounded interval as in Lemma~\ref{lem:peaks}. The codimension statement excludes two strictly positive eigenvalues. For a smaller half-periodic potential within $c_p/2$ in supremum, the same tests give lower bound $c_p/2$ and upper bound zero, respectively.

For either real potential let $B=\partial_{xx}+V$ on the whole line. Given $0<\lambda<c_p/2$ take any smooth compact test $v$, enclose its support strictly inside $N$ cells, and identify the two ends periodically. For $j=0,\dots,N-1$ take the normalized discrete Fourier transform of the $N$ successive copies $v(x+jd_*)$ on the first cell, translating the origin by full cells as needed. The $k$th output has phase $2\pi k/N$ at the endpoints for both its value and its first derivative. Parseval for this finite unitary matrix and the preceding bounds give
\[
 \|(B-\lambda)v\|_2
      \ge \min(\lambda,c_p/2-\lambda)\|v\|_2 .
\]
For the stationary potential use $c_p$ in place of $c_p/2$. Approximation by cutoffs and convolution extends this to $H^2(\mathbb R)$, the operator domain for bounded smooth $V$. Thus the range is closed and dense by self-adjointness, hence all of $L^2$. This proves the line gap using only finite cell decompositions. Shift and dilate by the affine phase and multiply by the positive diffusion to multiply gap sizes by $a_c k_c^2$ when the diffusion is $a_c$ and the spatial frequency is $k_c$. The odd extension at a zero is invariant under any such potential even about that zero, and division of the extension by $\sqrt2$ gives a unitary identification with the odd subspace. Consequently the same open gap applies there. These spectral statements concern the model comparisons alone.

For the stationary potential the gap implies the following uniqueness property. No nonzero entire solution $y_t=\mathcal B y$ satisfies $|y|\le C e^{\beta_0 t}$, $0<\beta_0<c_p$. Apply the squared estimate for $\partial_t-\mathcal B+\beta_0$ to a cutoff of $e^{-\beta_0 t}y$ on a square of side $R$. The cross term vanishes by self-adjointness, and the error is bounded in $L^2$ by the cutoff derivatives of size $O(1/R)$ and unit smoothing. This puts the weighted solution in global $L^2$. Its spatial derivative is then in $L^2$ by local energy, so the cutoff error tends to zero.

\subsection{Rate of approach to the stationary solution}\label{sec:rate}

\begin{proposition}\label{prop:rate}

Let $\mu>0$ and $D\mu(\mu+1)<\omega<\eta_1=D(m+1)(m+2)$. In particular $\mu=3/2$, $\omega=5D$ work for every $m$. With $q$ the positive-first singular stationary solution of unit limiting peak,
\begin{equation}
 |v-q|+|v_h|\le C e^{\omega h} X^{-\mu}\quad (X\ge 1,\ h\le -C_2\log X/X^2).\label{eq:rate1}
\end{equation}
On $X\le1$ use instead $C e^{\omega h} X^\sigma$ for any fixed $1<\sigma<1+a$, $h\le0$. Constants may depend on the fixed $J$ and uniform constants of the input family. In the high region any fixed number of unit spatial and microscopic time derivatives are allowed with a larger margin. The low end allows relative spatial derivatives.

\end{proposition}

\begin{proof}
\emph{Variations of the local energy.}

As in Section~\ref{sec:relenergy}, put $t=L^2(h-h_0)$, $u(t,X)=v(h,X)$, $b=L^2/X^2$ and $W=\kappa/X^2$. Take $B$ bounded. For $y$ solving
$b y_t=y_{XX}+(p u^{p-1}-W)y$ on a box of scale $L$, allow $|y|\le C R(t)$, $R=e^{\beta t_+}$, with $\beta$ fixed sufficiently small compared with $\rho$. Work on slightly smaller boxes so all unit derivatives needed are bounded by $C R$ by interior smoothing. Let $(a_1,\beta_1)=\xi$ denote the variations of $(I,\theta)$ evaluated on $(y,y_X)$, so $y=\nabla U\cdot\xi$. Write $Q_1=|y_t|+|y_{Xt}|$, $Z=(I,\theta)$. Vary the two spatial equations for the angle and action. Then
\[
 |(a_1)_X|+|(\beta_1)_X-H_0''a_1|+|(\beta_1)_{XX}|
    \le C(Q_1+RP+RL^{-2}),\quad |\xi_t|\le C(Q_1+RP).
\]
Differentiating $E_1=a_1(\beta_1)_X-\mathcal H''[\xi,\xi]/2$ gives
\[
 \partial_t E_1=(a_1(\beta_1)_t)_X-b y_t^2+
 b U''[Z_t,\xi]y_t-b U''[\xi,\xi_t]u_t-\mathcal H'''[Z_t,\xi,\xi]/2 .
\]
This follows by canceling the Hessian terms and using $y_t=\nabla U\cdot\xi_t+U''[Z_t,\xi]$. In the last term all third derivatives involving $\theta$ cost $O(L^{-2})$. The remainder beyond the negative square and flux is bounded by $C[RP(Q_1+RP)+P(a_1^2+R^2/L^2)]$. Also
\[
 E_1=\tfrac12 H_0'' a_1^2+O(|a_1|(Q_1+RP)+R^2/L^2).
\]

Choose $\rho$ small for both energy estimates, $0<4\beta_0<\rho$ with $\beta_0<c_p$, and a future length coefficient $H_{\rm log}$ with $(\rho-4\beta_0)H_{\rm log}>25$. We can then take $\beta=2\beta_0$ above. Indeed the background energy with weight $\sigma R^2$ has future damping $\rho-4\beta_0$. Two extra units for the background suffice to treat the end cutoff. With future length $H_{\rm log}\log L$ the cutoff errors with growth at most $R^2$ are $O(L^{-25})$ and the normalized weighted volume stays bounded.

Repeat the proof of \eqref{eq:ab3} on a slightly larger box with $\sigma R^2$ in place of $\sigma$, so $\|RP\|_2\le C/L^2$ on the present domain. All norms here use $\sigma$ and volume normalization $L^{-3}$. Let $S_1=\|\chi^4 Q_1\|_2$, $N_1=\|\chi^3 a_1\|_2$. Test the spatial equation for $\beta_1$ by $\chi^8 a_1^3/R^2$. With $|\beta_1|+|a_1|\le C R$, the term from $(a_1)_X$ costs $C\|\chi^4 a_1^2/R\|_2(S_1+L^{-2})$ and the cutoff error is absorbed up to $C L^{-4}\int \sigma R^2/L^3$. Thus
\[
 N_1^2\le C\|\chi^4 a_1^2/R\|_2\le C(S_1+L^{-2}).
\]
The differentiated heat equation of $y_t$ has extra source $O(RP)$, so $S_1^2\le C\|\chi^4y_t\|_2^2+C L^{-4}$. In the energy identity the remainder costs $C L^{-2}(S_1+L^{-2})$ by the preceding inequalities. The spatial flux costs $C L^{-1}N_1(S_1+L^{-2})$. The earlier cutoff terms cost $C L^{-2}(N_1^2+S_1^2+L^{-2})$ and the future damping costs $C\rho S_1^2+C_\rho L^{-4}$ by the lower estimate for $E_1$. Thus $S_1^2\le C(L^{-2}N_1^2+L^{-4})$, whence $S_1\le C L^{-2}$. All end cutoffs are harmless by taking $H$ large after $\rho,\beta$.

On smaller backward boxes through zero this gives a bounded scaled $W^{2,1}_2$ norm for $\beta_1$, and
$\int |a_1|^4\,dX\,dt\le C/L$ without volume normalization. Unit derivative bounds force $a_1=o(1)$ at interior points including the top. Moreover $|y_t|\le C L^{-1/2}$ there by unit smoothing, using the analogous pointwise bound for $P$. On scale $x=X/L,\ s=t/L^2$ the variation of \eqref{eq:ab4} gives
\[
 |\langle x^{-2}(\beta_1)_s-D(\beta_1)_{xx},\varphi\rangle|
       \le C L^{-1}\|\varphi\|_{C^2}.
\]
Indeed the error when replacing $(\beta_1)_X$ by $\delta\mathcal H/(D I_*)$ is $O(|d a_1|+Q_1+P+L^{-2})$ in the backward box. The differentiated one-form term is $I(\beta_1)_t+a_1\theta_t+\partial_t\partial_X(uy)/(m+2)$. Apply the established $L^2$ bounds to both products with action errors. This argument uses no integration over an unknown future. The same local estimates apply on a smaller length scale $r\to\infty$, $r\le L$, with the original microscopic time $t$, since the bounds for $b,W$ persist with $r$ replacing $L$.

\smallskip
\noindent\emph{Past limits.}

Take any sequence of histories with common constants and times tending to $-\infty$, and extract a local limit $u(h,X)$ on all real times. The tail phase error is bounded at every time and the low bound has exponent $1+a-\epsilon>1$. Each fixed alternating sample persists. On the high tail $u_h$ is bounded. To see this, if the suprema of $|u_h|/(1+\delta X^3)$ diverge as $\delta\downarrow0$, choose half-maximizers at $L\to\infty$ and normalize $u_h$ by that supremum times $1+\delta L^3$. The normalized Jacobi fields are bounded on the relative boxes. Their normalized $L^2$ means go to zero by \eqref{eq:ab3}, since $u_h=L^2u_t$. Their spatial derivatives have the same property by local energy. Thus the corresponding phase variations go to zero in mean and by the variation estimate uniformly on smaller boxes. The action variations vanish at the centers by the fourth-power estimate. This contradicts the normalization.

The actual Hamiltonian $\mathcal H$ satisfies $\mathcal H_X=X^{-2}u_X u_h+\kappa X^{-3}u^2$. Its limiting value is $1/(p+1)$ by \eqref{eq:ab2}, so $I-I_*=O(X^{-1})$ uniformly. Unit linear smoothing for $u_h$ gives bounded $\theta_h$. In particular $E$ of the relative energy identity is $O(X^{-2})$. Write $e=u_X^2/2-u^{p+1}/(p+1)+\kappa u^2/(2X^2)$. For a fixed high $X_0$ define
\[
 \mathcal E=\int_0^{X_0}e\,dX+\int_{X_0}^\infty E\,dX
        -I_*\theta(X_0)-\frac{u(X_0)u_X(X_0)}{m+2}.
\]

This is uniformly bounded. To compute the change, anchor the lift at a high crossing with fixed index $j$, carrying value $j d_*$. Transport this value to $X_0$. There
\[
 u_Xu_h=(I-I_*)\theta_h+\partial_h\{I_*\theta+uu_X/(m+2)\}.
\]
Thus the fluxes cancel with the boundary correction. At infinity the remaining flux is $O(1/X)$ and at zero it is $O(X^{1+2a-2\epsilon})$ for $\epsilon<a$. The energy change on a finite time interval is $-\iint X^{-2}u_h^2$. The tails are uniformly integrable. Here every fixed list of extrema has a positive lower height, bounded slope and a common compact location by Section~\ref{sec:line}. In particular a limiting stationary solution cannot lose its first sign or any integer period. Equivalently one can anchor at a high crossing between two fixed alternating samples, using nondegenerate slope there. The energy at both temporal ends therefore has stationary limit points by finite dissipation and smooth local compactness. Every such point is the same $q$. Indeed if $q=X^{1+a}v_0$, then $(X^{2+2a}v_0')'=-X^{1+a}q^p$. The low bound excludes a nonzero singular integration constant and makes the remaining derivative integrable. Volterra uniqueness fixes the solution for each limiting coefficient, zero coefficient giving the zero solution. Positive coefficients are related by dilation, whose scale is fixed by the tail energy. Thus the two limiting energies agree and $u_h$ vanishes. This proves local convergence to $q$ towards the past, uniformly under the stated common bounds.

\smallskip
\noindent\emph{Simultaneous spatial and temporal weights.}

Choose $0<\beta_0<c_p$ as above, allowing growth $2\beta_0$. For fixed $R_0$ with $\beta_0 R_0^2>\omega+1$ set
\[
 G=X^M e^{\beta_0 X^2 h}\mathbf1_{X\ge R_0},\qquad H=e^{\omega h}(1+X)^{-\mu}.
\]

Enlarge $C_1$ to cover the bounded-phase estimate. Take $M>2+\beta_0(2C_1+2H_{\rm log}+10)$. Then $G(L,h_c)\le C L^2$ implies $L^2h_c\le-(2C_1+2H_{\rm log}+10)\log L+O(1)$. On the spatial scale $L/(1+\log L)^2$ the threshold changes by a relative $O((1+\log L)^{-2})$. This leaves the required logarithmic future.

The crude $|v_h|\le C X^2$ at high $X$ follows from the count and local parabolic regularity on unit micro boxes for all $h\le0$, including late times.

First prove $|v_h|\le C(1+G)$, then $|v_h|\le C(H+G)$. In the first test add $\delta(1+X)^3$ to the denominator, in the second add $\delta(1+X)^\gamma$, $0<\gamma<1/2$. The suprema are finite, for the second by the first test. Suppose a sequence of suprema $M_\delta$ diverges. Write $B$ for the corresponding regularized denominator, choose a half-maximizer $(L,h_c)$ and set $B_c=B(L,h_c)$.

In the second test the low tail is bounded by $C M_\delta(e^{\omega h}+\delta)X^\sigma$ with $1<\sigma<1+a$. Indeed the equation for $v_h$ has potential $pX^2 v^{p-1}-\kappa$ there, and $\kappa>\sigma(\sigma-1)$. Use a fixed sufficiently small right endpoint, add a transient $C e^{-c'(h-h_1)}X^\sigma$ at an initial time $h_1$ from the low regularity with a larger exponent, and send $h_1$ to $-\infty$. Thus the centers stay away from zero. Compact centers are impossible in the first test. In the second they would have $h_c\to-\infty$. Translate by $h_c$, divide $v_h$ by $M_\delta(e^{\omega h_c}+\delta)$, and pass to a nonzero limit. The coefficient tends locally to that of $\mathcal A$, and the $G$ term vanishes on each compact set by the choice of $R_0$. The low barrier and high bound $C(e^{\omega h}(1+X)^{-\mu}+(1+X)^\gamma)$ give the bound in Lemma~\ref{lem:singex}. That lemma gives a contradiction.

Suppose $L\to\infty$. Set $y=v_h/(M_\delta B_c)$. If $G(L,h_c)/B_c\to1$, comparison to $1$ or $H$ gives $L^2|h_c|=O(\log L)$. On fixed micro boxes about the center the normalized weight tends to $e^{\beta_0 t}$ because the spatial log variation is $O(\log L/L)$ on each bounded spatial interval. Equation~\eqref{eq:ab2} gives a translated unit periodic limit with diverging early margin. This contradicts the periodic uniqueness result of Section~\ref{sec:periodic}.

Otherwise pass to a subsequence where $B_c-G(L,h_c)\ge c B_c$. On the box of width $r=L/(1+\log L)^2$ in $X$ and duration comparable to $r^2$ in $t=L^2(h-h_c)$, $|y|$ is bounded with growth $C e^{2\beta_0 t_+}$ allowed through a future margin $H_{\rm log}\log r$. Indeed for $L^2|h_c|\le C'\log L$ the logarithmic spatial variation of $G$ at the center time is $O(1/\log L)$. If $L^2|h_c|>C'\log L$, take $C'$ large enough so $G$ on this narrow spatial interval at $h_c$ is negligible compared with $H(L,h_c)$ or 1, as appropriate. At earlier times it only decreases. The other summands obey the required upper bounds. The choice of $M$ puts this box in the bounded-phase region. The variation estimate gives $|y_t|\le C r^{-1/2}$ through the top. Shifting the center back by any fixed multiple of $\log L$ in micro time thus changes its value by $o(1)$.

On each compact relative spatial interval $0<l\le X/L\le l'$ choose that multiple large enough so the whole shifted box, including the future margin, lies in the bounded-phase region and $G/B_c\to0$ there. This follows from $B_c\ge H(L,h_c)$ in the second test and $\beta_0 l^2 L^2>\omega$ for large $L$. In the first test the argument for bounding the time derivative of the past limits applies to the shifted box since $M_\delta B_c\to\infty$. In the second one extract the limiting phase variation on $x=X/L>0$, $s=h-h_c\le0$. On each compact, the variation estimate gives equicontinuity through the shifted top. On overlapping intervals limits agree first at $s<0$ and then at 0 by continuity, since the shifts tend to zero on the macro scale. At $x=1$ the action variation vanishes and the shifted field stays nonzero in the limit, forcing $Z(1,0)\ne0$ for the limiting phase. But
\[
 Z_s=D x^2 Z_{xx},\qquad
 |Z|\le C(e^{\omega s}x^{-\mu}+x^\gamma).
\]
The constant in the last bound is independent of the relative compact set, by taking the limit of the original weights before using local regularity. More explicitly center a unit box at $X=xL$ with time width $(xL)^{-2}$ for each fixed $x>0$. The spatial derivative of $y$ on this box has the same limiting upper bound up to a uniform multiple by interior smoothing. The phase differential on the compact action annulus is bounded independently of $x$. From $s_0<0$ evolve the two powers on the right by the heat equation with respective factors $e^{D\mu(\mu+1)(s-s_0)}$ and $e^{-D\gamma(1-\gamma)(s-s_0)}$. Comparison on truncated intervals is justified by adding an arbitrarily small positive multiple of the solutions from $x^{-\mu-1}$ and $x^{\gamma+1}$, then exhausting and removing that multiple. Both bounds vanish at fixed $(x,s)$ as $s_0\to-\infty$, a contradiction.

This proves the two estimates. By increasing the early constant, $G$ is absorbed by $H$ on the stated region. Integrate $v_h$ from the identified stationary past. For derivatives apply interior smoothing to the equation for $v_h$ and to the difference from $q$ with its bounded unit-scale secant potential. At low $X$ use log coordinates and the established regular barrier. This proves the asserted rates.

\end{proof}
\section{The last logarithmic interval}\label{sec:descent}

A small error in initial data can grow by a large power of the peak index on the interval still to be studied. We therefore use data from both ends. Derivatives at the earlier end determine the part of a local expansion that persists in the past, while the terminal peak heights determine the coefficients of its growing directions.

\subsection{A comparison on a growing number of periods}

Use the history from Sections~\ref{sec:line} and~\ref{sec:rate}. Let $L=i d_*$, $W(h,z)=w(h,z+ch)$, $s=L^2h$, and

\[
 U(s,y)=(-1)^i L^{-a}W(h,z_c+y/L),
\]
where $z_c$ is the actual $i$th zero at $s=-T$, $T=D_0\log L$. Then $U_s=U_{yy}+U^p$, $U(-T,0)=0$, $U_y(-T,0)>0$. Write the high terminal heights as $M(j)$ with
\[
 cL^{-P}\le M(i)/L^a\le\delta'<1,\qquad
 |M^{(r)}(j)|\le C_r j^{-r} M(j)
\]
on comparable high labels, for each fixed required $r$. Use the lower bound on peaks throughout the past from Section~\ref{sec:levels}, enlarging $P$ if necessary. The upper bound for the physical peaks on any fixed polylogarithmic label window around $i$, divided by $L^a$, is $1+o(1)$ by the finite stationary comparison with slopes chosen to approximate the singular shot up to the last label.

\begin{proposition}\label{prop:log}

Let $Q_d(t,y)$ be the descending solution from $Q$ to zero on the positive Dirichlet half-cell, extended anti-periodically. Fix its origin by the half-height condition. Let $\sigma$ solve $Q_d(\sigma,d_*/2)=M(i)/L^a$ and put $H(t)=\min(1,\exp(-k_0^2 t))$, $k_0=\pi/d_*$. For each fixed accuracy $A>0$, derivative count $j_0$ and patch radius $(\log L)^b$, there are fixed $N,D_0$ and a finite approximation $V$ on the patch with
\[
 \|U-V\|_{C^{j_0}}\le C L^{-A}\quad(-T\le s\le0),\qquad
 V=Q_d(s+\sigma,y)+O_{C^{j_0}}(L^{-\epsilon} H(s+\sigma))
\]
for some fixed $\epsilon>0$. Its free coefficients are determined by the actual incoming derivatives and the prescribed final peak law. The constants and fixed orders are uniform when those input bounds are common. The construction of $V$ also applies on fixed multiples of this time interval in both directions with residual as specified below, without asserting the same error estimate against an actual forward solution there.

\end{proposition}

\subsection{The descending periodic solution and the incoming derivatives}\label{sec:cell}

For completeness the cell is obtained by letting $b Q$ descend on its first positive half-cell for $b\uparrow 1$, translating time at half height. The initial time derivative $(b^p-b)Q^p<0$ stays negative inside. Compactness, uniqueness of the positive stationary arch by the first integral and monotonicity give the two endpoints. The spatial derivative has strict sign between successive turns by reflection and the strong maximum principle, with simple turns by Hopf. The linearized positive Dirichlet eigenvalue $\lambda_a$ is simple, all others negative. Indeed the cell trial $Q$ gives positivity, restriction to the extremum by one Dirichlet condition gives nonpositivity by $Q'$, and the zero mode satisfying a zero trace at the first zero is proportional to $aQ+yQ'$, nonzero at the next zero. The positive eigenfunction is symmetric about the peak and extends anti-periodically. By the quasiperiodic argument in Section~\ref{sec:periodic} it is the only positive direction in that sector.

Let $e=Q-Q_d$ on the positive half-cell and $A_1$ its projection on this positive eigenfunction $\phi$, normalized in $L^2$. The Dirichlet heat kernel at time one is bounded by $C\phi$ in its integration variable, so $\|e(t)\|_\infty\le C A_1(t-1)\le C A_1(t)$ by the bounded secant potential and monotonicity. Since $A_1'/A_1=\lambda_a+O(\|e\|_\infty)$ one first gets the integrable upper bound $C e^{\lambda_a t/2}$ on the past, then $e^{-\lambda_a t}A_1\to c_->0$. The remaining spectrum propagated from the past against the quadratic remainder gives
$e=c_-e^{\lambda_a t}\phi+O(e^{2\lambda_a t})$
with fixed derivatives by smoothing. In the future the heat gap, small potential and positive first projection yield
$Q_d=c_+e^{-k_0^2 t}\sin(k_0 y)+O(e^{-(k_0^2+\epsilon)t})$, $c_+>0$.

Indeed the preliminary decay at any slightly smaller exponent makes the nonlinear forcing integrable after multiplying by $e^{k_0^2t}$, and the weighted first projection increases. Thus $\sigma\ge \sigma_{\min}(\delta')$ and $\sigma\le C_P\log L$. The curvature at turns and the slope at zeros are comparable to $H$, and $-\partial_t Q_d(t,d_*/2)\ge cH(t)$ for $t$ above any fixed lower cutoff.

For the approximants of the descending cell starting from $bQ$, $0<b<1$, write $P_b$ for the magnitude of the spatial slope on a branch at fixed signed level $y$. Initially
\[
 P_b^2/2=(b^2-b^{1-p}y^{p+1})/(p+1)<(1-y^{p+1})/(p+1)=P_Q^2/2.
\]
The moving turn levels stay strictly inside the stationary ones. Orient each branch to increase. On a fixed compact time interval the first equality could occur only in the interior. In that region the difference satisfies a scalar linear parabolic equation with locally bounded coefficients, by subtracting the two instances of \eqref{eq:level} for the moving and stationary profiles, both with zero drift. The strong minimum principle excludes a first zero. Pass through the time translations and the limit $b\uparrow1$ at common regular levels, then to endpoints. Thus for the scaled descending cell with $0<\lambda<1$ the half squared slope has the strict gap
\[
 \frac{1-y^{p+1}}{p+1}-\lambda^{2m+2}\frac{P_d(t,y/\lambda)^2}{2}
 \ \ge\ \frac{1-\lambda^{p+1}}{p+1}.
\]
This makes the large-parameter lower comparison uniform even on the decaying side.

Set $R=L^{1/8}$. In an incoming box $|y|\le C R$, $|s+T|\le C R$ with $s\le-C_{\rm in}\log L$, take $C_{\rm in}$ large enough for \eqref{eq:rate1} and its required derivatives after replacing $X$ by a comparable $L$. The rate in Proposition~\ref{prop:rate} and $X=e^{z_c+y/L+ch}=L+O(1+|y|+|s+T|/L)$ give
$U=Q(y)+O(L^{-1/2})$, $U_s=O(L^{-1})$ with fixed spatial jets. Indeed $X=L+O(1)$ at the base zero by the absolute phase, the change of $X$ from this base is $y+O((1+R^2)/L)$, and the singular stationary angle has derivative $1+O(L^{-2})$. Align at the true simple zero.

For any finite number of steps one has, shrinking the box and losing $C_j\log L$ of future margin at each step,
\begin{equation}
 |\partial_s^j U|\le C_j B_j,\qquad B_j=L^{-1}R^{-(j-1)/3},\qquad j\ge1.            \label{eq:cell1}
\end{equation}
Use a spatial cutoff of radius comparable to $R$ on $\partial_s^j U$, and write the equation as $Z_s=\mathcal B Z+G$ with $\mathcal B$ from Section~\ref{sec:periodic}. The commutators, potential discrepancy and lower products give $\|G\|_2+\|\mathcal B G\|_2\le C B_j/\sqrt R$ on each time slice, since $B_l B_{j-l}=B_j L^{-1}R^{1/3}$ and all required spatial derivatives follow by unit smoothing. Duhamel backwards across the positive spectral gap costs that bound plus $O(e^{-c C_j\log L}\sqrt R B_j)$ for $\|\mathcal B Z_+\|_2$, taking the endpoint at the lost margin. The nonpositive part is integrated forward from a distance comparable to $R$, at cost $C B_j(1+\log R)/\sqrt R$ by $\|\mathcal B e^{r\mathcal B}\Pi_-\|\le C/r$, moving the derivative onto $G$ for $r\le1$. The resulting $L^2$ bound for $Z_s$ is $O(B_{j+1})$. The differentiated equation and unit interior smoothing give the next pointwise estimate with fixed jets. Choose $D_0$ after the last differentiation.

\subsection{A finite expansion with data at both ends}\label{sec:fexp}

Give weight $j$ to the actual Cauchy pair $\partial_s^j(U,U_y)(-T,0)$ for $j\ge1$, weight one to $U_y(-T,0)-Q'(0)$, and weight $j$ to $M^{(j)}(i)/M(i)$. Each positive-weight input has size $O(L^{-j/24})$ for its weight $j$. At fixed weight $r\le N$ solve for the incoming polynomial $F_r$ in $s+T$ of degree at most $r$ with spatial Cauchy values at zero given by these jets (only the designated weight of each derivative is inserted). Equate the weight-$r$ terms of $F_s-F_{yy}-F^p=0$ with $F_0=Q$. Descend time-degree, solving the ordinary equation with fundamental pair $Q',aQ+yQ'$. Their Wronskian at zero is nonzero. Products of an odd number of anti-periodic factors are anti-periodic, and variation of constants integrates polynomials times periodic coefficients, which remain in that class by separating the mean. Thus all $F_r$ are polynomials in $y$ with anti-periodic coefficients as well.

At $s=-T$ the incoming polynomial agrees with the true solution to any prescribed power on fixed polylogarithmic patches, by increasing $N$. To see this, write the spatial equations for the time jet errors through $j=N$. At zero their Cauchy data vanish. The first neglected jet is bounded by \eqref{eq:cell1} for $j=N+1$. For each retained jet the equation has the next error as forcing, plus coefficients $O(L^{-\epsilon})$ times the retained errors through that jet, and the neglected higher weights. The diagonal smallness uses closeness of the zeroth profiles to $Q$, the lower terms all have a positive-order time factor. The spatial variation-of-constants maps grow only polynomially with patch length. Descend from $N$ in the upper triangular system before absorbing the small matrix, incurring only fixed logarithmic powers. Fixed derivatives either follow from these equations or are included by increasing the initial order.

Now set $t=s+\sigma$. At weight zero use $Q_d(t,y)$. At each weight insert a polynomial $\sum_l y^l v_l(t,y)$ with anti-periodic coefficients into the forced linearized equation about $Q_d$. Descend spatial degree. The cross derivatives involve only higher degrees already determined. Require the past asymptote of each coefficient to be that of $F_r(t-\sigma,y)$. Subtract this polynomial times a past cutoff. The resulting source decays exponentially towards the past by the previous weights and higher degrees. In an exponentially weighted sup norm of exponent strictly between zero and $\lambda_a$, smaller than the decay exponent of the source, solve the nonpositive modes from $-\infty$ and the positive one backwards from a fixed negative time. The perturbation of the limiting potential is exponentially small there, so this is a contraction. One can decrease the exponent finitely often to absorb polynomial factors. Continue on each bounded time interval, then use the anti-periodic heat gap in the future. The extra potential is integrable, products of lower weights decay at least as $H^p$ times a polynomial, and the spatial cross terms decay as $H$ times a polynomial. Variation of constants after dividing by $H$ and unit smoothing give polynomial times $H$ with fixed derivatives.

For later weighted use we can sharpen the left-tail conclusion. After subtraction of the incoming polynomial, each coefficient on the past ray is bounded, with fixed derivatives, by $C(1+|t|)^b e^{\lambda_a t}$ times its finite coefficient bounds. Indeed the weaker exponential estimate already obtained makes the unknown difference bounded. Move the perturbation of the potential to the source, where it now costs exactly $O(e^{\lambda_a t})$ times a polynomial. Induct in weight and descending spatial degree, since on subtracting the incoming products every remaining product contains a previously improved difference or $Q_d-Q$. The nonpositive evolution from the past integrates this new bound with at most the same polynomial degree, since $\int_0^\infty (1+u)^b e^{-\lambda_a u}\,du<\infty$. The positive mode from a fixed past endpoint gains at most one polynomial degree by resonance. Fixed derivatives follow by interior smoothing. This is a statement on the finite coefficient functions. To divide a comparison error against the actual solution by $e^{\lambda_a s}$ on $-C_-\log L\le s\le0$, fix $C_-$ first, request accuracy $A>P_{\rm out}+\lambda_a C_-$ for a desired output power $P_{\rm out}$ and only then increase $D_0>C_-$. The argument does not permit division on a window whose left margin was chosen after $A$.

The free decaying homogeneous direction at each coefficient is exactly $(Q_d)_t$, by the one-dimensional past graph and its nonzero past asymptote. Completing $y^l(Q_d)_t$ by lower degrees gives triangular homogeneous directions. At $s=0$, hence $t=\sigma$, evaluate their first variations at $y=(j+1/2)d_*$. After sign correction the resulting polynomial in $j$ has leading coefficient $d_*^l (Q_d)_t(\sigma,d_*/2)$. This divided by $H(\sigma)$ stays bounded away from zero. At every successive weight, the lower-weight displacements of the turns are found by the implicit equation for zero spatial derivative divided by $H(\sigma)$. The current displacement contributes zero to the current value. Thus the target Taylor coefficients of $M(i+1+j)/L^a$ can be met by enlarging the polynomial degree first and descending the triangular system. The degree required at each weight is finite, since all lower products and the incoming data are already finite. All losses in $\sigma,T$ are at most polynomial. Uniform curvature bounds after division by $H$ give the same Taylor error control for actual nearby extrema.

For any specified comparison depth $M$, make the residual with its required derivatives at most $C L^{-M_1}H(t)$, the final height errors at most $C L^{-M_1} H(\sigma)$, and the incoming field mismatch at most $C L^{-M_1}$, where \emph{$M_1>M+P+3$}. First fix the spatial log powers, take $N$ large enough for the retained precision, then take $D_0$ large enough for \eqref{eq:cell1} and the exponentially small negative-time discrepancies. The time interval for the residual is enlarged to $|s|\le C_m T$ for any fixed required $C_m$. Constants and polynomial losses in the log patch can depend on $N$, which is fixed before sending $L$ to infinity.

\subsection{Upper and lower comparisons on each branch}\label{sec:sliding}

Here one cannot simply advance the incoming error under a forward Lipschitz bound, since $D_0$ has already been taken large. Also a residual only $O(L^{-M}H)$ at comparison depth $M$ does not suffice. For example, add $L^{-M}\chi(s+\sigma)Q(y)$ to a more accurate approximation, where $\sigma$ is fixed, the cutoff is supported near $\sigma-1$ with $\chi(\sigma-1)=0$ and $\chi'(\sigma-1)=1$. This preserves the two end data and the weaker residual bound, but at that intermediate time the new defect at a turn exceeds the smallest strict perturbation below by a factor of order $(\log L)^{10}$. The stronger accuracy above gives $L^{-M_1}=o(L^{-M}(\log L)^{-10})$.

Let $B=\log L$. For $L^{-M}\le r\le1$ let
\[
 \lambda=\lambda_0 e^{-\nu s},\quad \tau'=\lambda^{2m},\qquad
 (\lambda_0,\nu,\tau(0))=
 \begin{cases}
 (1-r/2,r B^{-10},C r T) &\text{lower},\\
 (1+2r,-r B^{-10},-C r T)&\text{upper}.
 \end{cases}
\]
Choose $C$ so large that at $r=1$ the lower comparison is far into the decaying future on all $[-T,0]$ and the upper one far in the stationary past. For $r\le r_0$ sufficiently small both have $\tau(-T)+\sigma\le-T/2$. For example $\sigma\le (P/k_0^2)\log L+O(1)$ by Section~\ref{sec:cell}, where one can use $P=6$ for the delayed terminal fraction alone. Take $D_0>4(P/k_0^2+1)$ and $C>3^{2m}+2$. Then take $Cr_0<1/8$, $(1-r_0/2)^{2m}>7/8$. Since $|\nu|T=O(B^{-9})$, the strict margins imply the stated small-$r$ inequality for large $L$. The coefficient ranges are compact, with their time arguments in the enlarged interval of Section~\ref{sec:fexp}, using an enlargement factor greater than $C+3^{2m}+2$.

Let $P_{\rm all}$ bound the loss in the normalized lower height $cL^{-P_{\rm all}}$ at all times on all labels used. Include the normalization $L^{-a}$. Choose $k_0^2(C-1)D_0>P_{\rm all}+2$ in addition to the conditions above. At $r=1$ the lower time exceeds $(C-1)D_0\log L$ since its dilation is less than one. Its heights are $O(L^{-k_0^2(C-1)D_0})$. The upper time stays in the stationary past and its height is asymptotic to 3. Fix the model enlargement after this choice.

In the odd anti-periodic sector solve
\[
 Z_t-Z_{yy}-pQ_d^{p-1}Z=Q_d .
\]
The limiting past operator is invertible at zero there by the Dirichlet calculation of Section~\ref{sec:cell}. Take its stationary particular solution and solve for the decaying correction as in Section~\ref{sec:fexp}. In the future $Z=O((1+t)H(t))$ with all fixed derivatives by the integrable potential and heat gap. About the central zero $y_0$ of each model branch at leading order, use the local coordinate $x$ and put
\[
 R(s,x)=\lambda \left[V(\tau,y_0+\lambda^m x)
           +\nu\lambda_0^{-2m} Z(\tau+\sigma,y_0+\lambda^m x)\right].
\]
Restrict to a fixed enlargement of the branch. For $F=R_s-R_{xx}-R^p$ the exact scaling contribution is $-\nu R-m\nu x R_x$. The linear contribution of $Z$ is $\nu\lambda^{2m+1}\lambda_0^{-2m}Q_d$. Thus
\[
 F+m\nu x R_x=o(|\nu|H(\tau+\sigma)).
\]
This holds also with fixed derivatives on bounded $x$ since $|\nu|T=o(1)$, $V-Q_d=O(L^{-\epsilon}H)$ and $L^{-M_1}=o(L^{-M}B^{-10})$. The strict curvature and monotonicity of the normalized branches survive.

Assign parameters at turns $j$ by $r_j=\min(1,\rho+L^{-M}\exp(|j-i|/B^{20}))$, $0\le\rho\le1$. Use enough extra labels to reach $r_j=1$ at either end, at distance at least $2M B^{21}$. For a requested wider patch replace 20 by a fixed exponent larger than its log power plus 20. Adjacent differences are at most $C r_j B^{-20}$. Initially each branch uses the parameter of its left turn. At the right turn the neighboring parameter changes the normalized height, spatial jets and first time derivative by $O(r_j B^{-19})$ because differentiation in $r$ costs $O(T+1)$ since only the time, bounded dilation and $Z$ correction vary, and the normalized curvature is bounded below. For each end use the height $h_j(s)$ and third-to-second derivative ratio from its own parameter at the corresponding turn. Retain the old turn locations. Change the second derivative to $h_j'-h_j^p$, the first derivative to zero, and the ratio to the requested value plus $c_*\nu_j$ on the branch to its right, minus $c_*\nu_j$ to its left. These prescriptions are for the signed field. Implement the changes by degree-three Taylor polynomials in distance from the moving turn, multiplied by fixed smooth cutoffs with disjoint supports. The time derivatives of the jet changes have the same orders since differentiating the implicit critical point equation only divides by curvature after normalization. Throughout this calculation apply derivatives to the fields first and only then divide by the weight, which has a corner at time zero. Reserve at least four spatial derivatives, a time derivative with two spatial derivatives, and the mixed derivatives needed for two time derivatives of the moving height and the third spatial jet. Before changing parameters the second derivative error is precisely the residual at the turn. Hence all changes, with the derivatives needed for $F$, are bounded by $(o(1)+C c_*)|\nu|H$.

Now $F$ vanishes at the turns, and division by a simple zero of $R_x$ using the fundamental theorem of calculus gives, for $d=-F/R_x$,
\[
 |d_x-m\nu|\le m|\nu|/2
\]
by fixing $c_*$ sufficiently small and then taking $L$ large. At a turn $x_j(s)$ of height $h_j$ one has $R_{xxx}/R_{xx}=d-x_j'$ by differentiating the equation in $x$. For an increasing oriented branch the positive slope at fixed level $y$ solves
\[
 P_s=P^2P_{yy}-y^p P_y+p y^{p-1}P-d_x P .
\]
All orientations are allowed because $p$ is odd. Thus the inequalities are strict for the respective lower and upper comparisons.

At $s=-T$ for $r\le r_0$, the derivatives in $r$ of the turn heights in absolute value and of the half squared slopes at fixed regular levels are the stationary derivatives up to $o(1)$. Indeed the time derivative costs $O(T)$ times an exponentially small past term or $O(L^{-\epsilon})$. The squared-slope derivative is $R_x R_{xr}-R_{xx}R_r$, continuous up to a turn, and the stationary expression is $\lambda_0^p\partial_r\lambda_0$. The normalized corrections cost $o(r)$ in value. One may compare first with $r=0$ on the common level range, extending the squared slope by zero on the missing range. A $C^2$ perturbation of a simple monotone branch by $\epsilon$ changes this extension by $O(\epsilon)$, by interpolation of the profiles and the same derivative formula. At lost levels the endpoint curvature and the height ordering give the correct strict inequality. The incoming $L^{-M_1}$ discrepancy is smaller than the smallest $r$. For $r\ge r_0$ use the uniform scale gap and the slope ordering of Section~\ref{sec:cell} for the lower graph, and near stationarity for the upper graph. This proves the initial inequalities.

At $s=0$ compare the actual unscaled model height at $\tau(0)$ to that at zero before replacing either by an approximation. Above a fixed time $\sigma_*<\sigma_{\min}-1$ its signed absolute height derivative is at most $-cH$ by the derivative control in Section~\ref{sec:fexp}. Below $\sigma_*$ there is a fixed gap above the largest target fraction, choosing $\sigma_*$ sufficiently negative. Multiplication by $\lambda_0$ strengthens the inequalities. The $Z$ and jet corrections are $o(r)H(\tau(0)+\sigma)$, and the unshifted height error is $O(L^{-M_1})H(\sigma)$. This proves strict final ordering even for $\delta'$ near 1. At $r=1$ the lower graph is smaller than the polynomial lower bound and the upper graph is near three times the stationary peak for all times. This orders both outer labels throughout and starts the slide at $\rho=1$.

Fix the finite adjacent turns with both outer parameters identically one and compare only complete intervening branches. The minimum $g(\rho)$ over these turns and the closed time interval of the strict signed height gap is continuous. If $\{g\le0\}$ is nonempty take its largest element. It is less than one and gives $g=0$. No monotonicity in the slide parameter is needed. For each larger parameter use the fixed-level comparison on open common ranges. At either endpoint the shorter branch has slope zero and the longer has strictly positive slope. At fixed parameter compactness and strict initial ordering exclude the ends as first crossings. At an interior equality the sign of $-d_xP$ excludes crossing. Pass to the limiting parameter on common regular levels, then approach the contacting turn, which has both adjacent branches. At first contact in height, the time derivatives agree, so the true and comparison curvatures have identical nonzero magnitude $\kappa_1$. At distance $z$ in level from a positive turn the half squared slope on the left and right equals

\[
 \kappa_1 z\ \mp \frac{2\sqrt 2}{3}\sqrt{\kappa_1}
          (R_{xxx}/R_{xx}) z^{3/2}+O(z^2)
\]
respectively, by Taylor expansion. Negating the field handles a negative turn. The true ratio is common to both sides. The lower comparison would require the right ratio to be at most the true ratio and the left ratio at least the true ratio, contrary to the prescribed jump. The upper comparison reverses both inequalities and gives the same contradiction. This argument uses the entire comparison window, including all intermediate times, and proves the ordering through $\rho=0$.

\subsection{Recovering positions and derivatives}\label{sec:positions}

In the requested central patch $r_j=O(L^{-M})$ at $\rho=0$. Both comparison profiles up to translation differ from the model by $O(L^{-M}(1+\log L))$ in the necessary branch jets. Divide by $H(s+\sigma)\ge c L^{-P}$. The height and zero-extended half squared slope errors for the normalized true and model profiles are bounded by

$E=C L^{-M+1+2P}$. Unit upper bounds for actual derivatives before this normalization use both the all-time count and the lobe height bound. The count locates these moving labels in $e^z\asymp i$ and makes all neighboring labels on enlarged unit boxes comparable to $i$. Their height bound gives bounded values after the initial microscopic rescaling. Interior estimates from earlier times supply the derivatives without assuming the displacement under study. These derivatives become at most $C L^P$ after division.

Align the central zero. Stop each half branch at level distance $\eta=L^{-b_1}$ from its model turn, $b_1>2P$. For $E=o(\eta)$ the absolute slopes on the truncated pieces are bounded below by a constant times the square root of that distance. The inverse slopes integrate with total error $C E/\sqrt\eta$. At the stopping level use the exact level identities $A_y=U''$, $A_{yy}=U'''/U'$ for the half squared slope of the normalized field. On the level strip of distances $[\eta,2\eta]$, $|A_{yy}|\le C L^P/\sqrt\eta$. Difference quotients thus give curvature error $O(E/\eta+L^P\sqrt\eta)=o(1)$. The true curvature keeps this sign over a spatial interval of length $c L^{-P}$ from the stopping point, long enough to encounter the turn within $C\sqrt\eta$. The half-branch length discrepancy is at most $C(\sqrt\eta+E/\sqrt\eta)$. These errors add over consecutive branches. To compare field values near either turn multiply position errors by at worst $C L^P$, which is allowed by choosing $b_1$ larger.

At the central zero itself, difference quotients at normalized level step $l$ give second derivative error $C(E/l+L^P l)$ and the slope discrepancy is $O(E)$. The zero velocities are $-U_{yy}/U_y$ and $-(V_{yy}+F_V)/V_y$, where $F_V=V_s-V_{yy}-V^p$ there. The normalized zero slopes are bounded below by a positive constant. Take $l$ an arbitrarily small fixed inverse power and $M$ large enough to pay for it. The initial zero positions agree within $O(L^{-M_1})$, so integration for $O(\log L)$ gives arbitrary power control of the true translation. This also justifies following those labels in the central comparison once the slopes are bounded. The count and the individual lobe bounds together control the solution in an enlarged window during the comparisons. Alternatively the Gaussian displacement estimate at $-T$ confines the actual labels to within an additional $O(\log L)$ in the micro coordinate. Finally interpolate in space on a slightly larger patch with the unit jet bounds and use the equation and differentiated residual for all fixed time derivatives. For the desired output first allow the finite losses from interpolation, then choose $b_1,l$, then $M$, then $M_1,N$, finally $D_0$. This proves Proposition~\ref{prop:log}.

\section{Selection of a pure solution and extension of the incoming field}\label{sec:selection}

We need two continuations for different purposes. The true solution must exist at positive times and decay sufficiently fast to let us remove the large pulse. The incoming field must remain close to the stationary solution. We construct the second field by Taylor expansion and keep its residual.

\subsection{Positive time}\label{sec:glue}

Use drift-free $W(h,z)=w(h,z+ch)$, $X=e^z$ in this section. For large $i$ the fraction $S_H(i)=M(i)/(id_*)^a$ equals $i^{-6}+\delta (i/H)^\gamma/(1+(i/H)^\gamma)$ with a fixed $0<\delta<1$, $\gamma>0$. All constants may depend on $J,\delta,\gamma$ and fixed exponents but must be common for large $H$. Write $S_H(X/d_*)$ for its interpolation. For each large fixed $B$ we construct a smooth approximate real $A$ for $0\le h\le1$ with
\[
 |A(0)-W(0)|+|A_h-A_{zz}-A^p|\le C_B D_B(X),\qquad
 D_B=X^\lambda(1+X)^{-\lambda-B},
\]
and $|A(h,z)|\le C X^a S_H(X/d_*) e^{-c'X^2h}$ above a fixed large threshold. Here $0<\lambda<D$ can be chosen arbitrarily close to $D=1+2a$.

Use the actual patch $(-1)^i L^a V(L^2h,L(z-z_c))$ with $L=i d_*$. Its center in $X$ is within a bounded distance of $L$, by \eqref{eq:ab2} at the chosen base time. For $s\ge0$ the main mode and each higher coefficient carry $H_0(s+\sigma)=\min(1,e^{-k_0^2(s+\sigma)})\le C S_H(i)e^{-k_0^2s}$. The polynomial factors in the higher coefficients are harmless up to any fixed multiple of $\log L$ by their positive weights. Cut to zero from $C_B'\log L$ to $2 C_B'\log L$ in $s$, choosing $C_B'$ sufficiently large to pay for the factor $L^{a+2}$ and the required derivatives. Take the precision of Section~\ref{sec:fexp} larger than these losses. Work initially on patches of radius $(\log L)^3$ in micro space. This gives the claimed bounds with spare powers on each patch.

Adjacent patches have tiny difference at zero because they approximate the same $W(0)$. Compare them in the micro coordinates of one patch, including the exact scale ratio of the other. The secant potential is bounded by $C e^{-c's}$ after decreasing $c'$, uniformly over the comparison window. Use the heat comparison principle on the intersection, retaining a margin comparable to $(\log L)^3$. The accumulated source error costs $C(1+\log L)$ times the individual errors. Boundary terms are bounded by a polynomial times $\exp(-c(\log L)^5)$ by the Gaussian probability of crossing the margin in $O(\log L)$ time (or by an exponential heat supersolution optimized in the exponent). The same conclusion for fixed space derivatives follows by interior estimates with the known smooth initial errors. Hence a partition of unity in $X$ on overlapping intervals of fixed length centered at $i d_*$ produces the claimed global approximation. Its derivatives in $z$ cost fixed powers of $L$, already allowed. On the left join to the stationary-in-time function $W(0,z)$ across a fixed compact interval. The low bound follows from Section~\ref{sec:line}, since the error at the left is estimated in absolute size.

Set
\[
 B_*(h,z)=C_{B,0} D_B(X)\exp\{C_1h+C_2(1-e^{-c_2 X^2h})\}.
\]
In this formula $C_{B,0}$ denotes a positive prefactor larger than the initial and residual constants. The spatial log derivatives through order two are bounded for fixed $C_2,c_2$, uniformly in $h$, and the time log derivative is $C_1+C_2 c_2 X^2 e^{-c_2 X^2h}$. As $a(p-1)=2$, first choose $0<c_2<(p-1)c'$ and then $C_2$ to dominate the high part of $C_p|A|^{p-1}$. With $C_1 h\le1$ the bound on $C_p B_*^{p-1}$ is independent of $C_1$. Choose $C_1$ last to pay for it, the low potential, spatial derivatives and source. Thus $A\pm B_*$ are ordered super- and subsolutions on a short interval independent of the delay. On finite intervals solve with boundary values $A$ and compatible initial mismatch cut off near the walls. Comparison gives uniform local bounds to the common time. Exhaustion and parabolic compactness give an actual solution from $W(0)$, locally smooth through zero. A bounded-data global Cauchy theorem is inapplicable at $h=0$.

Uniqueness here means uniqueness in the constructed class. Given two approximations, even of different orders, their right-tail difference at the lower order is bounded by the initial and residual errors by the same forward comparison on common patches. The same left bound follows from the construction. For the difference of two solutions use $B_*$ with slower weight exponents $\lambda'<\lambda$ and $0<B'<B$, and arbitrarily small prefactor. Its fixed coefficients dominate the secant potential. On sufficiently distant walls it dominates the known difference for the entire time interval. Let the walls recede and then let the prefactor go to zero. Higher orders, initially on possibly shorter time intervals, thus give the same solution. At positive times the potential is bounded, and comparison with a fixed slower exponential weight preserves each required order over the rest of the first interval. In particular at a fixed positive time the right tail decays faster than any prescribed exponential in $z$. For fixed delay the map from the compact set of incoming histories to a positive slice is continuous into
$\mathscr D=L^\infty\cap L^1((1+|z|)dz)$ with the sum norm. Indeed the local construction uses continuous simple zero positions, finitely many actual jets and peak coordinates. Local convergence and uniform barriers put every subsequential limit in the uniqueness class. The uniform tails at positive time give the asserted norm convergence.

\subsection{Increasing the delay}\label{sec:delay}

The all-lowered law without the $\delta$ term yields $\|W(0)\|_{\mathscr D}\le C J^{-a/2}(1+\log J)^2$. Use the polynomial in $J$ weighted left estimate from Section~\ref{sec:line} below $-C\log J$, increasing the fixed $C$ to make the weighted first moment arbitrarily small by Cauchy--Schwarz. On the remaining interval up to $C\log J$ use the terminal bound $\sup_i M_i^0\le C J^{-a/2}$ from Section~\ref{sec:count}. Beyond it use the absolute count and $i^{a-6}$. In the cubic case allow the connected path that raises the first or second peak to $b_0=J^{-1/10}$, leaving the other peaks lowered. The bound becomes $C b_0(1+\log J)^2$. At each of the two marked endpoints the absolute integral on the raised lobe is at least $c b_0^2$ by the uniform upper slope at these two fixed labels. The total absolute integral on the other lobes is $O(J^{-1/2}(1+\log J)^2)$. This gives opposite signs with a margin of order $b_0^2$.

For any sequence of delayed histories with $H\to\infty$, local compactness and the persistence of labels give a subsequence with an all-lowered limit (allowing the same marked path). Put $X_H=H^\xi$, $0<\xi<\gamma/(a+\gamma)$, $z_H=\log X_H$. On $z\le z_H$ the extra terminal height is bounded by $C H^{-\gamma}X_H^{a+\gamma}$, using the absolute count at high labels and a fixed low cutoff. The smallness of this bound times $(1+\log H)^2$, the uniform left tail and the all-lowered high bound imply norm convergence of the initial data restricted to this half-line to the corresponding limiting data there. This uses local convergence plus tail bounds, without comparing displaced peaks pointwise. At the wall $z_H$ the bound of Section~\ref{sec:glue} makes $\sup_h |W_H(h,z_H)|(1+|z_H|)\to0$. For the all-lowered ordinary heat evolution the corresponding wall bound follows from comparison with heat applied to a fixed decaying envelope on a common small time interval, since the potential is bounded there.

On the left of this wall ordinary scalar ODE comparison gives a uniform bound on a short interval. The difference from the limiting evolution is dominated by $e^{Ch}$ times heat applied to the restricted absolute initial discrepancy extended by zero, plus the wall error times $\exp(z-z_H+(C+1)h)$. Both vanish in $\mathscr D$ on the half-line. On the right, at any fixed positive time, use the exponential term of Section~\ref{sec:glue} and $D_B$, both small uniformly in the required norm. Thus at that time the actual delayed fields converge in $\mathscr D$ to the bounded ordinary all-lowered evolutions. The order is fixed $J$, a common small time, then $H$ sufficiently large. For $p>3$ we obtain a slice $h_*$ with $\|W(h_*)\|_1\|W(h_*)\|_\infty^{(p-3)/2}$ arbitrarily small. For the cubic one needs the following additional selection.

\subsection{The nonlinear mass condition in the cubic case}\label{sec:mass}

For the cubic use the positive heat kernel $G_t$ on the line. Give $Z$ the norm
\[
 \sup_{t\ge0}[(1+t)\|u(t)\|_\infty+(1+t)^{1/2}\|u(t)\|_1+
 \int |z||u(t,z)|\,dz].
\]
For small $g\in\mathscr D$ of zero integral solve
\[
 u(t)=G_t*g+\int_0^t G_{t-s}*u(s)^3\,ds
          -G_{1+t}\int_0^\infty\!\!\int u(s,z)^3\,dz\,ds .
\]
Here the free term at zero is interpreted as $g$. For the three unweighted norms (sup, integral, absolute first moment), the kernel translation difference is bounded by $C|y|(t^{-1},t^{-1/2},1)$ and the time derivative by $C(t^{-3/2},t^{-1},t^{-1/2})$. The first moment difference follows by the mean value formula for $|y|\le\sqrt t$ and direct integration otherwise. Thus the free term is in $Z$ by subtraction of its zero mass at long times. The cube on a ball of radius $R$ has respective bounds $R^3((1+t)^{-3},(1+t)^{-5/2},(1+t)^{-2})$. Up to time $t/2$ subtract $G_{t-s}\int u(s)^3$ inside the convolution. The difference is controlled by the translation bound integrated against the first moment, and replacing $G_{t-s}$ by $G_{1+t}$ is paid by $\int(1+s)\|u(s)^3\|_1 ds$. The remaining subtracted mass is $O(R^3(1+t)^{-3/2})$. On the later time interval use contraction in the first two norms and moment growth at most $C\sqrt{t-s}\|u(s)^3\|_1$ in the third. For $t\le2$ ordinary convolution bounds suffice throughout. The resulting nonlinear bound is $C R^3$ in $Z$ and the difference bound has constant $C R^2$. Contraction gives a continuous scalar $m(g)=-\int_0^\infty\int u^3$, $|m(g)|\le C\|g\|_{\mathscr D}^3$. By the semigroup identity this is precisely a global solution from $g+m(g)G_1$ and $\int_0^\infty\|u(t)\|_\infty^2\,dt<\infty$.

For each fixed $H$, take the finite peak paths in $C^0_{\rm loc}((-\infty,0]\times\mathbb R)$, together with the path parameter and the countable real coordinates of marked terminal zeros. Extend by zero across the Dirichlet walls, and give temporarily absent labels coordinate zero. The finite images are compact and connected by continuous dependence and the simplicity of the labeled crossings. On each compact space-time box all sufficiently large indices have the interior derivative bounds, so that any convergent subsequence with indices tending to infinity automatically converges smoothly there. The finitely many earlier path images on each box are themselves compact in the value topology. The label coordinates are tight by the lower peak heights and the left bound.

In the product of the local value topology on a countable exhaustion with the compact label intervals, the closure of the union of finite path images is compact by a diagonal subsequence, using the uniform bounds on every tail of the exhaustion and compactness of each of the finitely many earlier images. On this compact space the distance functions to the images are uniformly Lipschitz and bounded. Take a uniformly convergent subsequence. Its zero set is nonempty by taking a convergent subsequence of points of the images. Each point of the zero set has distance to those images tending uniformly to zero, and points in the images have distance to the zero set tending uniformly to zero by compactness. A disconnected zero set would split into two separated compact parts, contradicting connectedness of the approximants in their disjoint neighborhoods. Both marked endpoints are retained by a further subsequence. All limit histories solve the true equation and have the indicated law by Section~\ref{sec:line}.

On the compact all-lowered family at $H=\infty$ ordinary evolution is continuous in $\mathscr D$ at zero by spatial continuity, tight tails and the heat moment bound. Uniformly choose a small $h_0$ so all the marked opposite signs persist for
\[
 \Phi(f)=\int f-m\big(f-G_1\int f\big),
\]
since $b_0^3(1+\log J)^6=o(b_0^2)$. By Section~\ref{sec:delay} the same is true at $h_0$ for all sufficiently large finite $H$, and the entire family stays in the neighborhood of definition of $\Phi$. The image at $h_0$ is connected in $\mathscr D$ by Section~\ref{sec:glue}. A zero of $\Phi$ selects a genuine delayed history whose future is on the decaying graph. One may start the subsequent comparison at $h_*=h_0/2$, using ordinary bounded evolution to $h_0$ before the graph. The graph cancels the sum of the initial mass and the time integral of the nonlinear source. It can select data with nonzero initial mass.

Henceforth choose $\delta$ close enough to one for the estimates of Section~\ref{sec:terminal}, then $J$ sufficiently large, a common short positive lifetime, and finally $H$ sufficiently large. Keep one such actual history, with the mass condition above when $m=1$. For $m>1$ only smallness in $\mathscr D$ on the chosen slice is needed. In either case keep a little more positive lifetime than is used for that slice. All choices precede the choice of the finite stationary shot.

\subsection{An extension with a prescribed residual}\label{sec:extension}

Return to drift coordinates and $X=e^z$, $v=X^{-a}w$. Fix $\mu=3/2,\omega=5D$. The following extension is only a supplied reference with a known residual. For $X\sim L$, $s=L^2h$, the equation is $v_s=(X/L)^2(v_{XX}+v^p)-\kappa v/L^2$. Repeat the proof of \eqref{eq:cell1} with $R=L^{1/8}$ using Proposition~\ref{prop:rate} to start at $B_1=e^{\omega h}L^{-2-\mu}$. On a box of width and time $R$ the change of principal coefficient is $O(R/L)$ with its fixed derivatives, and the stationary singular oscillator differs from a translated periodic solution by $O(L^{-1})$ there. After $j$ time derivatives the variable principal part multiplies two already bounded spatial derivatives of the same time order. Thus the source estimate in that proof still holds. Increase the margin for the finitely many orders used, obtaining
\[
 |\partial_s^j v|\le C_j e^{\omega h}L^{-2-\mu} L^{-(j-1)/24},\qquad j\ge1 .
\]
Put $t_X=X^{-2+\eta}$, $0<\eta<1/24$. On $[-t_X,2t_X]$ form the actual time Taylor polynomial about $-t_X$ through degree $N$. Each positive term of degree $j$ costs at most $C_j e^{\omega h}L^{-2-\mu+\eta} L^{-(1/24-\eta)(j-1)}$. A spatial derivative on the moving Taylor center cancels at consecutive degrees except at the last, where the factor in microscopic units is $O(L^{\eta-1})$. Subsequent derivatives have the same control with a finite number of extra reserved input jets. Use a smooth transition from the true $v$ to the polynomial on $[-t_X,-t_X/2]$. Equalities of the Taylor coefficients of the equation at the center and the previous bounds show that its residual, including the return factor $L^2$, is of any preassigned inverse power for $h\le t_X/2$ by taking $N$ sufficiently large. For the polynomial nonlinearity, any omitted product at total degree at least $N$ contains positive-degree terms whose summed $(j-1)$ is at least $N-p$, giving the requisite reserve. The transition terms have the same bound by Taylor remainder in the true early region.

Keep the effective time argument equal to $h$ to $t_X$, then replace it by $t_X\varphi(h/t_X)$ for a fixed smooth function equal to the identity through 1 and constant from 2, valued at most 2 for positive arguments. For $h\ge t_X$ the new residual is $O(e^{\omega h} X^{-\mu})$ since time differentiation uses the first derivative bound and spatial changes of the microscopic time argument cost $O(L^{\eta-1})$. Use the actual history near zero and a fixed compact transition, with the positive continuation on the chosen common band. This gives a field $v_e$ agreeing with the true past for $h$ sufficiently negative, and for large $X$
\[
 |v_e-q|+|\partial_h v_e|+|\mathcal R_e|\le C e^{\omega h} X^{-\mu},\qquad
 \mathcal R_e=\partial_h v_e-X^2(v_{e,XX}+v_e^p)+\kappa v_e.
\]
The bound holds through fixed spatial and microscopic time derivatives. After the fixed $H$ is selected the shift $\sigma$ stays bounded at infinity. On the negative logarithmic patch the difference $v-v_e$ is $O(e^{c X^2 h}+X^{-A})$ for any specified $A$, with a small fixed $c>0$ after the finite orders are chosen. Indeed the early incoming jets of the two fields agree to the required powers. In drift-free coordinates each time derivative of the extrapolated field gains a positive power since $X_s=c X/L^2$ and the displayed Taylor gains apply. Taylor expansion on the patch therefore agrees with the incoming polynomial of Section~\ref{sec:fexp} to the specified accuracy. The decaying difference between that polynomial and the descending expansion supplies the exponential term, absorbing polynomial factors in $\log L$ of the positive weights.

In fact on each fixed target strip $-C_-\log L\le s\le0$ after $H$ is fixed, use the sharpened coefficient estimate of Section~\ref{sec:fexp}. For any specified $P_{\rm out}$ first enlarge the comparison accuracy beyond $P_{\rm out}+\lambda_a C_-$ and the extrapolation order accordingly. Then the difference of the actual and extrapolated profiles equals the main descending difference $Q_d(s+\sigma)-Q$ in the above centered drift-free normalization, plus $O(L^{-\epsilon'}e^{\lambda_a s})+O(L^{-P_{\rm out}}e^{\lambda_a s})$ with prescribed fixed derivatives for some $\epsilon'>0$. Every positive weight has an algebraic gain before the polynomial log losses. For this conclusion choose the extrapolation and Taylor comparison with all those orders reserved at the outset. The two exponents $c$ and $\lambda_a$ serve different estimates.

\subsection{Taylor expansions in a common frame}\label{sec:taylor}

We justify this comparison, keeping track of the moving Taylor center. Use $L$ fixed on a patch and put $s_0(X)=-L^2 X^{-2+\eta}$, $r=s-s_0$. With $\mathcal T_N$ denoting the Taylor operator at that moving center, direct cancellation gives
\[
 \partial_X\mathcal T_N f-\mathcal T_N f_X
   =s_0'(X)\frac{r^N}{N!}\partial_s^{N+1}f(s_0(X),X),
 \qquad |s_0'|\lesssim L^{\eta-1}.
\]
A second derivative adds terms involving $s_0''$, $(s_0')^2r^{N-1}$ and one higher jet. On $-L^2 t_X\le s\le-D_0\log L$ the difference from the actual early history in a fixed number of microscopic jets is therefore
$O(e^{\omega h}L^{-2-\mu+\eta-(1/24-\eta)N})$. For spatial derivatives use the commutator just proved repeatedly, with fixed additional spatial jets reserved in the incoming bounds. For time derivatives either the Taylor degree decreases by their order and the starting derivative improves, or the derivative hits the cutoff, gaining $O(L^{-\eta})$. At a center merely comparable to $L$, the operator frozen for the incoming jet estimate is $(X_c/L)^2\mathcal B$, using the period appropriate to the undilated variable. The spectral gap and nonpositive spectral estimates remain uniform.

Use $T=D_0\log L$ as in Section~\ref{sec:descent}, $N_f$ the incident hierarchy degree there, and $N_e\ge N_f+1$ the extrapolation degree here. Write $\mathcal U_e=(-1)^i(X/L)^a v_e$ with $X=e^{z_c+y/L+ch}$. In this coordinate a microscopic time derivative on $v_e$ is $\partial_s+c X L^{-2}\partial_X$. Each transport hit costs $O(L^{-1})$ in these jets and each derivative on $(X/L)^a$ costs $O(L^{-2})$. Thus $\partial_s^{N_f+1}\mathcal U_e=O(L^{-1-N_f/24})$ on $[-T,0]$. At $s=-T$ compare the two sets of jets first to the actual fields, using the Taylor bound and the triangular spatial system in Section~\ref{sec:fexp}. Taylor expansion through degree $N_f$ about $-T$ then gives, for fixed $q<N_f$ with the spatial reserves, on the prescribed patch
\[
 \|\mathcal U_e-F\|_{C^q([-T,0]\times{\rm patch})}
 \le C(1+\log L)^{C(N_e,q)}
  (L^{-(N_f+1)/24}+L^{-2-\mu+\eta-(1/24-\eta)N_e}).
\]
Here $F$ is the sum of the incoming polynomials only. Take $N_f,N_e$ before the early margin $D_0$, so the latter pays the requirements of all these jets. The comparison strip with the relative exponential weight is fixed before those three choices. The early absolute power on the larger patch does not require division by the exponential there.

Finally put $B=e^{\omega h}X^{-\mu}$. Subtract the stationary version of
\[
 \partial_X\left(\tfrac12 v_{e,X}^2+
 \frac{v_e^{p+1}}{p+1}-\frac{\kappa v_e^2}{2X^2}\right)
 =\frac{v_{e,X}}{X^2}(\partial_h v_e-\mathcal R_e)+\frac{\kappa v_e^2}{X^3}.
\]
Integration from infinity improves the difference of actions and frequencies to $O(B/X)$. The canonical equations then give
$|\psi|\lesssim B$, $|\psi_X|\lesssim B/X$ and $|(\Delta k)_X|+|\psi_X-\Delta k|\lesssim B/X^2$, where $\psi,\Delta k$ are the phase and frequency differences from $q$. The lift is fixed by continuity from the actual stationary past. This yields the indicated pure incident data, retaining the residual produced by the time cutoff.

Interpolate on a fixed compact range with the actual history so that the extension agrees with it below a fixed $T_l>0$ and throughout a sufficiently early fixed past. Write $F_{\rm pure}$ for the resulting pure residual. To restore energy $1/2$ as in Section~\ref{sec:history}, apply $f(h,X)\mapsto\lambda^a f(h,\lambda X)$ to both fields and the residual, with $\lambda=((p+1)/2)^{1/(2+2a)}$. All the preceding estimates hold in the corresponding dilated coordinates, with the same exponents on powers, including $\mu=3/2$ and $\omega=5D$.
\section{Local estimates in an oscillating frame}\label{sec:graph}

The pure construction used a fixed phase on each small interval. For a polynomial, even the radial phase may differ from that of the pure solution by many periods. We first give the estimates that will let us use an unknown angular displacement. They apply to a field that has already been selected. Existence of such fields, and verification of the coefficient assumptions at the successive solutions, will be separate steps.

\subsection{Coefficients, norms and conclusion}\label{sec:graphhyp}

The letters $a,d,m$ within this section denote local coefficients. They resume their previous meanings in Section~\ref{sec:primary}.

Write $\Delta_\Sigma=\sum\Omega_i^2$ for the rotation Casimir, $D_i=\Omega_i/\Lambda$, $\mathcal D=-\Delta_\Sigma/\Lambda^2$, $\mathcal J=(1-\Delta_\Sigma/\Lambda^{2C})^{1/2}$ with $C>2$. Use the norm $|u|_s=\|\mathcal J^s u\|_2$ on the sphere, at fixed even $s\ge0$. In one space dimension these are two scalar copies. Multiplication bounds for a coefficient are denoted by the same order notation as scalar coefficients, with the bound required in sup through $s$ normalized rotations $D_i$, or more when differentiated. Indeed the finite polynomial for $\mathcal J^s$ and the Casimir inequality give this bound. No assertion about the Banach algebra constant of this $\Lambda$-dependent norm is needed.

On high normal boxes $X\asymp L$, in microscopic time $t=L^2(\tau-\tau_c)$, suppose the actual real equation is
\[
 b z_t=\mathcal L z+\mathcal A z+f,\quad
 \mathcal L=a\partial_{XX}+d\partial_X+V,
\]
\begin{equation}
 L^2\mathcal A z=-\sigma\mathcal D z
 -\sum_i(2g_i D_i z_X+(D_i g_i)z_X)+
 h_2 z_{XX}+h_1 z_X+h_0 z+\sum q_iD_i z .                       \label{eq:gr1}
\end{equation}
Here $h_2$ is allowed. The unknown $z$ is the field before division by time weights and $b$ is its time coefficient. At a right wall $X=N$ independent of time we impose $z=0$. Only neighborhoods with a fixed positive margin in $\tau$ on both sides will be needed.

Take $0<\delta\le1$ and a small number $e=e(K,L)\to0$ uniformly for $L\ge\Lambda^B$ as $K\to\infty$, $\Lambda=\log K$. We allow $e$ to tend to zero more slowly than any power of $L$. We require the following estimates.

\begin{itemize}

\item The time density $b$ is a uniformly positive bounded radial scalar. It and the radial leading coefficient $a_0\asymp1$ are Lipschitz in $(X/L,t/L^2)$. The real coefficients $a,d,V$ are uniformly bounded, $a-a_0=O(L^{-\delta})$. The frame $F=(A,C_1)$ and second row $F_1=(A_X,C_{1,X}+A)$ have bounded entries and determinant $W\ge c>0$, and $C_1=0$ at a true right wall. Unit derivatives through the orders used below are bounded. For the coefficients of $\mathcal L$ and the frame, every unit derivative involving at least one microscopic time derivative is $O(L^{-2})$. Set
\[
 r_A=\mathcal L A-bA_t,\qquad
 k_C=\mathcal L C_1+2aA_X+d A-b C_{1,t}.
\]
Their bounds with unit derivatives are $e/L^2,e/L$ respectively, allowing a fixed multiplicative constant. It suffices that their undifferentiated bounds have these small factors and their differentiated bounds have a constant in place of $e$.
\item For a static $\phi$ with $\phi'\asymp1$, $|\phi''|\lesssim L^{-1}$, radial $d_0\asymp1$ Lipschitz on the relative box and bounded smooth periodic $U$, we have
\begin{equation}
 A=d_0 U(\phi)+O(L^{-\delta}),\qquad
 A_X=d_0\phi' U'(\phi)+O(L^{-\delta}),\qquad
 W=d_0^2 W_0+O(L^{-\delta}).                                      \label{eq:gr2}
\end{equation}
$W_0$ is spatially and temporally constant and $W_0,\langle U^2\rangle\asymp1$ uniformly. The component $C_1$ is radial up to $O(L^{-\delta})$ but need not equal the unmodified periodic corrector. No power-small difference of $d_0$ from 1 is assumed.
\item $\sigma=\sigma_0+O(L^{-\delta})$ with scalar radial $0\le\sigma_0\le C_0$ Lipschitz on the relative box, $g_i,D_i g_i=O(e)$ with $X$-derivatives $O(1/L)$, $|h_0|+|h_1|+|h_2|=O(e)$ and $q_i=O(L^{-\delta})$. All coefficients inside $L^2\mathcal A$ and their required unit derivatives are bounded. Thus no time gain on these last coefficients is required. For example, for an angular divergence operator formed with the derivatives $\Omega_i-v_i\partial_X$ and scalar diffusion coefficient $s_{\rm ang}$ as in Section~\ref{sec:angular}, expansion gives $\sigma=L^2\Lambda^2 s_{\rm ang}$ and $g_i=L^2\Lambda s_{\rm ang} v_i$. The term $q_i$ includes $L^2\Lambda[\Omega_i s_{\rm ang}-(s_{\rm ang}v_i)_X]$. In particular the derivative of $v_i$ in $X$ must have the relative factor $1/L$ here. Merely bounding this derivative on unit boxes does not justify \eqref{eq:gr1} with the required bounds.
\item For the basic maximum and affine estimate take any desired even unit order $k\ge 6$, counting $t$ twice and $X$ once, and bounded coefficients and frame jets at least through $k+4$ and $s+M+4$ normalized rotations. The spare even index $M$ is fixed below. The polynomial constants may depend on these orders. We only use the large reserve for a priori bounds on the single field and its frame products.

\end{itemize}

\begin{proposition}\label{prop:graph}

Work on $\tau\le S$, with estimates requested on $\tau\le S_w$ where $S_w\le S-4\epsilon_0$ for a fixed $\epsilon_0>0$. Let $w>0$ be nondecreasing in $\tau$, with bounded relative ratios on fixed intervals and smooth on each such interval, and let $w_f\ge1$ be another such function, identically 1 for $\tau\le S_w+\epsilon_0$. Fix
$0<r_s<\rho<1/2$.
Suppose a single response exists on finite walls up to $S$, with high unit $\partial_{X,t}$ jets through $k+2$ for $z$ and $k$ for $f$, satisfying
\begin{equation}
 |z|_{s+M,\mathrm{unit}}\le H w L^2,\qquad
 |f|_{s,\mathrm{unit}}\le H w L^{r_s-2}.                       \label{eq:gr3}
\end{equation}
Here and below unit norms include the field itself and are pointwise on the boxes. We may increase $H$ by a fixed polynomial in $\Lambda$. We require that the last strip $[S-\epsilon_0,S]$ has $\sup X^2/w_f=O(1)$, and only apply the argument on $X$ above a fixed threshold. For $X\le K^\gamma$ this holds if $w_f$ grows exponentially over a sufficiently long additional interval. Equivalently \eqref{eq:gr3} may use a common additional monotone factor in both bounds, also placed in $w$. The cited time strip condition concerns the ratio of the final comparison envelope to the crude response envelope, even in that case. Small $X\le\Lambda^B$ is paid by \eqref{eq:gr3} and the fixed polynomial enlargement. Take the relative boxes about earlier centers with time radius less than $\epsilon_0/4$.

Define $\xi=(\beta,\mu)$ by $(z,z_X)=(F\xi,F_1\xi)$. Then for $\tau\le S_w$
\begin{equation}
 |z|_s+|\beta|_s\le C H' w X^\rho,\quad
 |\mu|_s+|\beta_X|_s\le C H' w X^{\rho-1+\nu},
 \quad |R|_s+|\xi_t|_s+|\mu_X|_s+|\beta_X-\mu|_s
     \le C H' w X^{\rho-2+\nu},                                  \label{eq:gr4}
\end{equation}
where $H'=\Lambda^{O(1)}H$, $\nu>0$ is arbitrary, $R=a[z_{XX}-A_{XX}\beta-(C_{1,XX}+2A_X)\mu]$ as in \eqref{eq:gr6}, and the estimates persist for unit derivatives of total degree at most $k-3$. Any fixed number of extra $D_i$ derivatives is allowed with the same loss by choosing constants in the order below and reserving further rotation derivatives. No homogeneous angular Dirichlet condition is imposed on $\mu$.

\end{proposition}

\subsection{Angular interpolation and estimates on unit boxes}\label{sec:units}

Take $\eta>0$ arbitrarily small, then $B>2(C-1)/\eta$, so that $\Lambda^{C-1}\le L^{\eta/2}$ in the part to be estimated. Splitting a function into spherical eigenspaces at $\sqrt{\nu_l}=\Lambda L^\eta$ gives for any fixed word of length $j\le M$
\begin{equation}
 |D^j u|_s \lesssim L^{j\eta}|u|_s+
                   L^{j\eta-M\eta/2}|u|_{s+M}.                  \label{eq:gr5}
\end{equation}
This follows from commutation of all rotations with the Casimir and the spectral bound for a word on a single eigenspace. Choose $M$ large enough to pay every fixed loss below, for example $M\eta/2>50+(k+j_{\max}+6)\eta$. We will apply \eqref{eq:gr5} only to objects bounded by $C L^{10}$ at the high level after normalization. The inequality also holds for space-time $L^2$ norms. No $D_i$ ever acts on a frequency cutoff depending on position.

Suppose a normalized field satisfies $|z|_s\le C$ and the above polynomial high bound on the indicated jets, with $|f|_{s,\mathrm{unit}}\le C$. Then its $s$-unit jets through $k$ are bounded on smaller unit boxes. Here is a local proof. Regard $\mathcal A$ as a source. In the norm of the equation its contributions after any unit derivative $P$ of degree $\le k$ are bounded by
\[
 C L^{-2+2\eta}\sum_{Q\le P}\big(|Qz|_s+|(Qz)_X|_s+|(Qz)_{XX}|_s\big)
       +C L^{-20}.
\]
For this bound apply \eqref{eq:gr5} only to the angular terms, which have at most one $X$ derivative. The extra two unit derivatives in \eqref{eq:gr3} are reserved here, including for the affine remainders.

Indeed, freeze $a_0,b$ on a sufficiently small fixed box. Fourier transform in time and normal position (sine transform at the true wall) gives
$\|u_t\|_2+\|u_{XX}\|_2\le C\|b_c u_t-a_c u_{XX}\|_2$
in the angular Hilbert norm for a localized Dirichlet field. Absorb the oscillation of $a_0,b$, the perturbation $a-a_0$ and the small coefficient above. The bounded first derivative terms are paid by interpolation, with an arbitrarily small multiple of the second derivative. To localize, on concentric boxes with radii $r<R$ use first and second cutoff costs $O((R-r)^{-1}),O((R-r)^{-2})$. The first derivative on the intermediate box is at most $\lambda\|z_{XX}\|_2+C(\lambda^{-1}+(R-r)^{-1})\|z\|_2$ on the larger one for $\lambda<R-r$, by finite differences with admissible one-sided increments. With $\lambda$ a small multiple of $R-r$ one gets less than one eighth of the graph norm on the larger box plus the other terms at cost $C(R-r)^{-2}$. Iterating over dyadic gaps sums the estimates. Differentiate first purely in $t$ through $k/2$, using the same estimates since differentiated coefficients multiply previously controlled derivatives, and Dirichlet data persist. Then solve for $z_{XX}$ using $a+h_2/L^2\ge c$, inducting on the normal count at total degree through $k+2$. At one normal derivative the claim follows already from time differentiation and the evenness of $k$. Angular derivatives on the right have lower normal count, so \eqref{eq:gr5} applies before the induction step. Every jet through $k$ now has the two spatial and one temporal derivatives in $L^2$ required for the supremum bound. The parabolic Hölder estimate of any exponent $\alpha<1/2$ follows by the heat kernel difference bound of Section~\ref{sec:relenergy}, with Hilbert-valued data. A bounded extension across the straight wall is obtained, for instance, by $3u(-x)-2u(-2x)$ to match the value and first derivative in a translated coordinate. This is an extension of a function for the embedding only.

\subsection{Time derivatives and transverse components}\label{sec:cov}

Use any box of radius $r\gg1$, $r\le cL$ (time radius $r^2$), normalized to bounded $|z|_s$ there, and polynomial high jets as above. Work inside a slightly smaller box, which may still touch the true wall. Suppose $|f|_{s,\mathrm{unit}}\le\lambda$, where $\lambda\ge r^{-2}+L^{-2+2\eta}$ and $\lambda\le1$. Write $f_*=f+\mathcal A z$. By the preceding unit estimates and \eqref{eq:gr5}, $f_*$ and its first $X,t$ derivatives are $O(\lambda)$ in the $s$ norm. The following identities are exact in unprojected variables:
\begin{equation}
 \begin{gathered}\zeta=F\xi_t=z_t-F_t\xi,\quad
 R=b\zeta-r_A\beta-k_C\mu-f_*,\\
 \beta_X=\mu+c_1 R,\qquad \mu_X=c_2 R,\qquad
 (c_1,c_2)=(-C_1,A)/(a W).\end{gathered}                                       \label{eq:gr6}
\end{equation}
To see this, differentiate $z=F\xi$ and $z_X=F_1\xi$ and substitute the equation. The second normal derivative is
$A_{XX}\beta+(C_{1,XX}+2A_X)\mu+R/a$.
At a true wall $\beta=\beta_t=z_t=0$.

In the next estimates norms are root mean squares on the large box, with the same denominator on smaller boxes. Use a cutoff $\chi$ with derivatives $C/r,C/r^2$, vanishing at the temporal ends and artificial sides, and fixed $j\ge2$. Put
$Y=\|\chi^j\zeta\|$, $Z=\|\chi^{j-1}\mu\|$. By \eqref{eq:gr6}
\begin{equation}
 \|\chi^j R\|\lesssim Y+\lambda+r^{-1}Z,\qquad
 \|\chi^j\xi_t\|\lesssim Y+\lambda.                                \label{eq:gr7}
\end{equation}
For the second inequality differentiate $b z_t=\mathcal L z+f_*$ in $t$ and test with $\chi^{2j} z_t$ in the $s$ inner product. All differentiated coefficients times unit jets are $O(\lambda)$, including the differentiated time density. Integrating $a\partial_{XX}$ once produces a coercive derivative norm because the angular multiplier differs from $a_0 I$ by $o(1)$ in operator norm. Terms with $a_X,d,V$ are bounded by Young's inequality. The squared derivative cutoff on $z_t$ costs $C r^{-2}\|\chi^{j-1}z_t\|^2$. To avoid weakening \eqref{eq:gr7}, use a cutoff with a spare power, or apply the following weighted interpolation. Since $|z_t|_s\le C$ on the support,
\[
 r^{-2}\|\chi^{j-1}z_t\|^2
 \le C r^{-2}(\|\chi^j z_t\|^2)^{1-1/j}
 \le C\|\chi^j z_t\|^2+C r^{-2j}.
\]
The time cutoff term admits the same bound. Hence $\|\chi^j z_{Xt}\|\lesssim Y+\lambda$ since $j\ge2$. Differentiating the inverse frame gives \eqref{eq:gr7}. This argument uses slow time coefficients of the \emph{actual} linear operator. It does not justify using the same test on a fast, unaligned departure potential.

In the real $s$ inner product define $\mathcal E=(\mu,\beta_X)_s-|\mu|_s^2/2$. Product differentiation gives
\[
 \mathcal E_t=\partial_X(\mu,\beta_t)_s+
              (\mu_t,c_1R)_s-(c_2R,\beta_t)_s.
\]
In the last two terms each multiplier is radial up to $O(L^{-\delta})$. The radial leading part is $-(R,\zeta)_s/(a_0 d_0^2 W_0)$, with error $O(L^{-\delta}|R|_s|\xi_t|_s)$. In particular we have not treated a general nonconstant angular multiplier as self-adjoint. Integrate against $\chi^{2j}$. The spatial cutoff costs $C r^{-1}Z(Y+\lambda)$, and the time cutoff costs $C r^{-2}(Z^2+Z\|\chi^jR\|)$ by $\mathcal E=|\mu|_s^2/2+(\mu,c_1R)_s$. There is no wall flux. By \eqref{eq:gr6}, \eqref{eq:gr7}, Young's inequality and positive $b$,
\[
 Y^2\le C(\lambda^2+r^{-2}Z^2).
\]
Put $U_4=(\mathop{\rm avg}\chi^{4j-4}|\mu|_s^4)^{1/2}$. Test the $\beta_X$ equation by $\chi^{4j-4}|\mu|_s^2\mu$. Integration by parts costs at most $C U_4\|\chi^j R\|+C r^{-1}U_4^{3/2}$, since $\beta,\mu$ are bounded and $|(|\mu|_s^2\mu)_X|_s\le3|\mu|_s^2|\mu_X|_s$. Thus $Z^2\le U_4\le C(Y+\lambda+r^{-1}Z+r^{-2})$. Substitution gives $Y\lesssim\lambda$, $Z\lesssim\sqrt\lambda$. Using \eqref{eq:gr6} and its $X$ derivative, on the inner box
\begin{equation}
 \|\mu\|+\|\beta_X\|\lesssim\sqrt\lambda,\qquad
 \|R\|+\|R_X\|+\|\xi_t\|+\|\mu_X\|+\|\xi_{XX}\|\lesssim\lambda.     \label{eq:gr8}
\end{equation}
In $R_X$ use $\zeta_X=z_{Xt}-F_{tX}\xi-F_t\xi_X$ and $k_{C,X}=O(1/L)$. Rescaling to $y=(X-X_c)/r$, $h=(t-t_c)/r^2$ gives a parabolic Hölder seminorm of exponent $1/4$ at most $C r^2\lambda$ for both components. For $r\asymp L$ and $\lambda\asymp L^{-2+2\eta}$, average over a relative parabolic ball of radius $L^{-1/4}$. The mean square bound in \eqref{eq:gr8} and the Hölder estimate give, respectively, the two terms in
$\sup|\mu|_s\le C(L^{3/8-1+\eta}+L^{-1/16+2\eta})=o(1)$.
At smaller scales with $\lambda\asymp r^{-2}$ the same argument gives $o(1)$ as $r\to\infty$.

\subsection{The averaged phase equation}\label{sec:weakphase}

On the large box use $y=X/L,\ h=t/L^2$, with $|z|_s=O(1)$ and $L^2|f|_{s,\mathrm{unit}}=o(1)$. Take $\lambda=C L^{-2+2\eta}$. Put $m=b/a_0$, $D=W_0/\langle U^2\rangle$, $p_0=\sigma_0/a_0$. We claim the weak equation
\begin{equation}
 m\beta_h-D\beta_{yy}+p_0\mathcal D\beta
     =B_0\beta_y+F_0+E_0+\partial_y E_1+\partial_h E_2,             \label{eq:gr9}
\end{equation}
where $m\asymp1,p_0\ge0$ are uniformly Lipschitz, $\|B_0\|_{\rm op}\lesssim e$ pointwise, $\|F_0\|_2=o(1)$, and $\sum\|E_j\|_2\lesssim L^{-\delta+6\eta}$. In particular $E_j$ may not contain an untreated $e L^\eta$ error.

Each normalized angular derivative of a bounded unit field costs $C L^\eta$ by \eqref{eq:gr5}. This also holds on root mean square bounds in \eqref{eq:gr8} up to negligible $O(L^{-20})$ remainders by the high frame product bounds. In particular $\mathcal D\mu$ costs $O(L^{-1+3\eta})$, and $\mathcal D\beta_y$ costs $O(L^{3\eta})$.

\begin{enumerate}

\item $L\mu=\beta_y-Lc_1 R$ and $L\mu_y=c_2 L^2 R$. This incurs one divergence error $O(L^{-1+2\eta})$. Replace multipliers in $c_2$ by \eqref{eq:gr2} and $a_0$ at cost $O(L^{-\delta+2\eta})$. After multiplication by $W_0$ the $\zeta$ terms are $m U^2\beta_h$ and a coefficient times $\mu_h$. Integrate the latter in $h$. Its coefficient and first $h$ derivative are bounded by the actual frame hypotheses, so it costs $O(L^{-1+\eta})$ in $E_0,E_2$. The $r_A$ and source terms cost $O(e)+o(1)$ in $F_0$. The $k_C$ term gives $B_0\beta_y$ with an $O(L^{-1+2\eta})$ remainder by the exact first equation for $L\mu$.
\item $-\mathcal A z$ contributes $p_0 U^2\mathcal D\beta$ plus power errors from the angular diagonal by \eqref{eq:gr5}, \eqref{eq:gr2}, \eqref{eq:gr8} and the product rule. Terms with $h_i$ are $O(e)$ in $F_0$ by the unit estimates. Terms with $q_i$ are $O(L^{-\delta+\eta})$. In the mixed terms use $z_X=A_X\beta+(C_{1,X}+A)\mu$. The $\mu$ term costs $O(L^{-1+2\eta})$. The possible large term is exactly, up to $O(L^{-\delta+2\eta})$,
\[
 \frac{\partial_y(U(\phi)^2)}{2L a_0}
           \sum_i\{2g_iD_i\beta+(D_i g_i)\beta\}.
\]
Writing it as a $y$ derivative minus the derivative on the bracket and $a_0^{-1}$ yields $O(L^{-1+2\eta})$ in $E_0,E_1$. This uses the relative bounds on $g_i,D_i g_i$. The sign here is for $-\mathcal A z$ in $R$.
\item Take a periodic primitive $P'=U^2-\langle U^2\rangle$. Then $U^2-\langle U^2\rangle=\partial_y P_L+O(1/L)$, with $P_L=P(\phi)/(L\phi')=O(1/L)$ independent of $h$. For $m\beta_h$ the derivative part equals
\[
 \partial_y(m P_L\beta_h)-\partial_h(m P_L\beta_y)
                  +m_h P_L\beta_y-m_y P_L\beta_h.
\]
For $p_0\mathcal D\beta$ integrate once in $y$ using the bound on $\mathcal D\beta_y$. All errors have the stated powers. Division by the mean gives \eqref{eq:gr9}.

\end{enumerate}

Test by $\chi^2\beta$ in the $s$ inner product. The time derivative costs a bounded amount after integration by parts. The $B_0$ term is paid by Young, and $\mathcal D$ is nonnegative and commutes with $\mathcal J$. The weak errors cost $O(L^{-\delta+8\eta})$ by \eqref{eq:gr8}. At the wall use $\beta=0$. Hence $\|\beta_y\|_2\lesssim1$ on a smaller box and only then $B_0\beta_y=o(1)$ in $L^2$. No rate assumption on $e$ has been made.

Take $\eta<\delta/200$, $\kappa=\delta/8$ and mollify in these two variables at parabolic radius $L^{-\kappa}$. At the wall odd-extend $\beta$ and the strong terms, evenly extend $m,p_0,E_1$ and oddly extend $E_0,E_2$. Equation \eqref{eq:gr9} then tests against the difference of reflected test functions, zero at the wall. The odd extension has matching first derivative and is in $W^{2,1}_2$. Use an even spatial kernel. By \eqref{eq:gr8} the mollified $\beta^*$ differs uniformly by $o(1)$ from $\beta$. Its equation has right side of $L^2$ norm $o(1)$ because weak errors cost at most $L^{2\kappa}$, strong errors are not amplified, and the commutator on the left costs $C L^{-\kappa+2\eta}$ by the Lipschitz bounds and the $L^2$ bounds on $\mathcal D\beta,\beta_h$. The unbounded angular diagonal is retained exactly.

If $F^*$ is this last right side, convex regularization of the Hilbert norm gives
\[
 m(|\beta^*|_s)_h-D(|\beta^*|_s)_{yy}\le |F^*|_s .
\]
The right side has a scalar majorant response $E$ with zero parabolic boundary data, nonnegative and $\sup E=o(1)$ on fixed smaller rectangles. Indeed solve $mE_h-D E_{yy}=|F^*|_s$ by finite sine approximation and test by $E_h$ to get
$\int |E_h|^2+\sup_h\int |E_y|^2\le C\|F^*\|_2^2$.
The one-dimensional spatial inequality gives the supremum. Passage to the weak equation and the maximum principle follow by weak compactness and the negative-part energy test with bounded $m_h$. This gives scalar subsolution comparison directly for $|\beta^*|_s-E$.

\subsection{A maximum estimate with a growing weight}\label{sec:growing}

Define $M_z,M_\beta$ as suprema of $|z|_s,|\beta|_s$ divided by $w w_f X^\rho$ above the fixed threshold. Both are finite by \eqref{eq:gr3} for fixed $K$. Enlarge $H$ to $H'$ to cover $X\le4\Lambda^B$ and the terminal strip. If $\max(M_z,M_\beta)/H'$ diverges along a sequence, the centers of near-maxima for the larger quantity escape into high boxes with real time margin. Normalize at each center by $\max(M_z,M_\beta)w_c w_{f,c} L^\rho$. Then $|z|_s$ is bounded on the box, \eqref{eq:gr3} gives polynomial high bounds, and $L^2|f|_{s,\mathrm{unit}}=o(1)$. If the field supremum is the larger one, \eqref{eq:gr8} makes $\mu=o(1)$ at its near-maximum, hence $M_\beta\gtrsim M_z$ by $z=F\xi$. No division by $A$ is needed.

Now use a near-maximum of $M_\beta$ and normalize by that quantity times $w_c w_{f,c}L^\rho$, $L=X_c$. Then $|\beta|_s\le g=y^\rho w w_f/(w_c w_{f,c})$ and $|\beta(1,0)|_s\ge1-o(1)$. But $m g_h-Dg_{yy}\ge c_\rho>0$ on a real relative rectangle. Subtract $c(h-h_-)\psi(y)$ from $g+o(1)$, taking $\psi$ nonnegative, zero at artificial sides and one at the center, with $c>0$ small enough to retain a supersolution. If the center approaches the right wall take a rectangle ending there, with $\psi=1$ near that end. Make the subtraction less than half the minimum of $g$ there and use $\beta^*=0$ on the wall. The comparison at the previous time and sides holds since $\beta^*$ differs uniformly from $\beta$ by $o(1)$. The scalar comparison contradicts the near-maximum by a fixed amount. This proves the growing bound, including on the padded work region.

\subsection{Affine approximation and higher derivatives}\label{sec:affine}

Take $\theta>\eta$, $\theta<1/4$, $R_0=L^{1-\theta}$ and $0<\nu_0<1/2$. Divide on a work box by $C H' w_c L^\rho$ to bound the field by one. Iteratively subtract
\begin{equation}
       A c+\{(X-X_c)A+C_1\}m_1,                                \label{eq:gr10}
\end{equation}
where $c,m_1$ are angular functions independent of normal position and time. The corresponding frame components are $(c+(X-X_c)m_1,m_1)$ so $R,\xi_t$ vanish exactly.

Let $r\le R_0$ tend to infinity. Suppose a residual divided by its error allowance has unit sup bound and polynomial high jets as in Section~\ref{sec:units} and satisfies $r^2|f|_{s,\mathrm{unit}}=o(1)$. In \eqref{eq:gr8} use $\lambda=C/r^2$, since $r^2 L^{-2+2\eta}=o(1)$. On a smaller box $\mu=o(1)$ uniformly and the rescaled frame components have bounded $W^{2,1}_2$ norms. Redo \eqref{eq:gr9} on this scale. All terms of $\mathcal A$ cost $O(r^2 L^{-2+2\eta})$, the $r_A,k_C$ terms cost $O((r/L)^2+r/L)$ and $m$ can be frozen at its center value $m_c$ at $O(r/L)$ cost in $L^2$. The periodic primitive and $C_1\mu_h$ errors cost $O(1/r)$ as weak errors. Thus in coordinates $(y,h)=((X-X_c)/r,(t-t_c)/r^2)$ the equation $m_c\beta_h-D\beta_{yy}=0$ holds up to a vanishing strong source and weak errors of norm $O(r^{-1}+L^{-\delta})$. Mollify as in Section~\ref{sec:weakphase} at a parabolic scale tending to zero slowly enough. Choose an even spatial kernel also in the interior. At a wall center use the same odd extension.

On a fixed smaller rectangle let $v$ solve this constant heat equation with the smoothed $\beta$ as parabolic boundary data. On a symmetric rectangle it is odd for a wall center. By scalar comparison applied to the difference, $\|\beta-v\|_{\infty,s}=o(1)$. The suprema of $v$ in either angular norm $s,s+M$ are bounded by the corresponding suprema of the boundary data by the heat maximum principle. The angular partial sums of continuous Hilbert-valued boundary data converge uniformly by compactness of their image for each finite parameter choice. Interior derivatives have the same bound up to a constant. To see this, localize with a cutoff, integrate its first order commutator by parts and use the scalar heat kernel at positive space or time separation.

Put $c=v(0,0)$ and $m_1=v_y(0,0)/r$. In a concentric box of radius $\lambda_0 r$, \eqref{eq:gr10} approximates the normalized field with error $C\lambda_0^2+o(1)$ by Taylor expansion, $|\mu|_s=o(1)$ and $|m_1|_s\le C/r$. At the wall $c=0$. Fix $\lambda_0<1/8$ with $C\lambda_0^{\nu_0}<1/4$. The error is then at most $\lambda_0^{2-\nu_0}$ once the minimum radius $r_*$ and $K$ are sufficiently large, uniformly for the iteration below. Failure for all choices would give a sequence with $r\to\infty$ to which this argument applies.

We explain why the high norm stays controlled. At each step, the operation on the first frame component consisting of smoothing, heat extension and extraction of the affine jet is linear and reproduces every spatial affine function (at the wall, every slope through zero). This follows from even spatial mollification and uniqueness for the constant heat equation. Therefore the cumulative coefficients after the update, in the initial normalization, equal the fit made directly to the original $\beta$ on that rectangle. Indeed the subtracted component is itself affine, and the scalar error normalization commutes with the fit. The operator may change at every step. Its high angular estimate is used once, with no product of constants.

Use $r_j=\lambda_0^j R_0$, $E_j=(r_j/R_0)^{2-\nu_0}$ and divide the current remainder by $E_j$. Commence at $j=0$. The high bound in \eqref{eq:gr3} and bounded frame multiplication give $|c_{\rm cum}|_{s+M}+r_j|m_{\rm cum}|_{s+M}\le C L^2$ after the fit. On the next box the remainder after division by $E_{j+1}\ge cL^{-2}$ thus has high norm at most $C L^4$ through the required $k+2$ unit derivatives by the frame bounds. This proves the high hypothesis in Section~\ref{sec:units} inductively. It does not require any high regularity of independently fitted angular data.

Each increment in the low norm has size at most $C E_j,C E_j/r_j$, respectively. Hence
$|c_{\rm cum}|_s+R_0 |m_{\rm cum}|_s\lesssim1$.
For the actual residual source use the exact lift source
$r_A c_{\rm cum}+((X-X_c)r_A+k_C)m_{\rm cum}$, up to sign, plus the angular operator on the full lift. By \eqref{eq:gr5} applied to each coefficient, with the previous high bound, and the product estimates, the resulting unit source, before division by $E_j$, is bounded by
\[
 C\big(L^{-2+2\eta}+1/(L R_0)\big).
\]
This includes differentiation of the linear factor in \eqref{eq:gr10}. The factor $r_j^2/E_j\le R_0^2$ gives a uniform $o(1)$ for the single-step test. This closes both induction hypotheses. At a wall start with wall-centered rectangles if the point is within a small fixed multiple of $R_0$ of the wall. When the distance becomes comparable to the current radius, restrict to an interior box centered at the point, with radius a fixed fraction of the distance, and re-express the previous affine lift by shifting its constant. This step costs a fixed factor once. More explicitly, for distance $d_w$ choose the last wall radius $r_j\ge 2d_w$ and start the interior sequence at $d_w/2$, so $\lambda_0/4<d_w/(2r_j)\le1/4$. If the remaining radii are bounded use the one-sided unit estimate directly on a box containing the point with a fixed margin.

Stop at a fixed radius comparable to $r_*$. The unit bound of Section~\ref{sec:units} on the normalized remainder gives error $O(R_0^{-2+\nu_0})$ in the desired unit derivatives. Since the accumulated lift has exactly affine frame coordinates, the right sides for the transverse and higher terms in \eqref{eq:gr4} now follow with losses $\theta$ and $2\theta+\nu_0$. Any $j_{\max}$ additional normalized rotations cost at most $L^{j_{\max}\eta}$ by \eqref{eq:gr5}. Choose $\nu_0,\theta,\eta$ so $2\theta+\nu_0+j_{\max}\eta<\nu$, respecting the earlier bounds. For the first two value bounds without a loss, run the proof with $r_s<\rho'<\rho$ and also $j_{\max}\eta<\rho-\rho'$, then restore the stated exponent. Then choose $B,M$ and finally $K$. Constants in \eqref{eq:gr3} and in the coefficient assumptions may depend on the fixed reserve. This proves \eqref{eq:gr4}.
\section{A radial approximation for the polynomial}\label{sec:primary}

Recall $T=X(t,r)$, $g=-X_r$ and $j=tg^2/M_0$ in \eqref{eq:normal}. Set $B_e=0$ and seek $Y=c+g^a U_b$, keeping all coefficients of $P$. We need a radial $U_b$ with small residual in a time-dependent norm and derivatives giving the frame of Section~\ref{sec:graph}. This requires two angle conventions. We use a canonical transformation to compute the phase displacement. We measure the resulting pair $(U_b,U_{b,T})$ on the oscillator with the actual coefficients frozen at the observation point.

\subsection{Periodic equations on a finite cylinder}\label{sec:circle}

At first take two positive walls and a finite time interval $[a_t,b_t]$ inside the range of the prescribed coefficients, allowing a fixed enlargement of the upper bound $u_{\max}$ for $u=\exp(\tau/M_0)$. Extend the time parameter to a circle by reflection, with slope one on $[a_t-c_0\Lambda,b_t+c_0\Lambda]$ and minus one on the reflected copy. Smooth with an even probability kernel of radius $c_0\Lambda/2$. The result $\tau_{\rm eff}$ equals $\tau$ on $[a_t,b_t]$ and has derivatives of order $i\ge1$ bounded by $C_i\Lambda^{1-i}$. Take $u_{\rm eff}=\exp(\tau_{\rm eff}/M_0)$ and $w_M=u_{\rm eff}^{a/16}$. Sample all given coefficients at this effective argument. In equations for unknowns, including the fitted phase and changes of coordinates, the time derivative is always in the actual circle parameter. We use the physical equation and monotonicity of the time parameter only on the original interval.

We record the solvability argument used twice below. Consider a scalar equation with Dirichlet conditions on those walls, including a single spherical degree when present. Divide by the positive time coefficient. The scalar equation has uniformly positive diffusion, bounded drift and potential and smooth enough coefficients on this fixed cylinder. Retain the principal part and drift and put $+1$ on the left as zeroth-order term. For periodic Hölder right side $f$ start with zero data $n$ periods in the past, ramping the right side smoothly from zero on the first half period, then using $f$ exactly. The maximum principle gives sup bound $\|f\|_\infty$ and decay of differences by $\exp(-\Delta t)$ on common unaltered intervals. Boundary Schauder theory \cite[Theorems~5.2.2, 5.2.5]{Huang} supplies the finite solutions with zero corner compatibility and positive-time estimates. Take a compact limit on every finite interval. Decay of differences implies uniqueness among bounded solutions, hence periodicity. Interior and boundary estimates on the circle bound this map $B$ from parabolic $C^\alpha$ to $C^{2+\alpha,1+\alpha/2}$ with constants possibly depending on the cylinder. The embedding back into $C^\alpha$ is compact by uniform convergence and interpolation.

For a bounded Hölder zeroth-order change $V$ solve $z=Bf+BVz$ in $C^\alpha$. Write $U=BV$. If $I-U$ is injective it is bounded below by compactness, since a violating unit sequence has a subsequence with converging image under $U$ and thus converges itself. Each range $(I-U)^n C^\alpha$ is then closed. If the first range were proper all inclusions would be strict by injectivity. Choose unit vectors $z_n$ in successive ranges at distance at least $1/2$ from the next range by subtracting a near-minimizer of distance and normalizing. For $l>n$, $U z_n-U z_l$ then has norm at least $1/2$, a contradiction. Thus injectivity suffices. Use the periodic maximum principle in the log phase solve and the scalar a priori estimate of Section~\ref{sec:scalar} for the degree solves.

A homogeneous solution has the required regularity by the following bootstrap. Time difference quotients preserve the sides. Their right sides use only divided differences of already differentiable coefficients and derivatives of the lower time orders, and their sup norms are bounded by the previous parabolic estimate. Iterate the positive-time $C^{2+\alpha,1+\alpha/2}$ estimate and pass to the limit for all the available time derivatives. Higher normals follow from the equation. The uniform rescaled estimates use the separate arguments given below.

\subsection{The family of frozen oscillators}\label{sec:ovals}

Write $P_\lambda(v)=v^p+\sum_{l=0}^{p-2}\lambda_l v^l$ and $V_\lambda(v)=\int_0^v P_\lambda(s)\,ds$. The actual $\lambda$ is given by \eqref{eq:shifted}. The vector $\lambda^0$ has only its linear coefficient $-W_0$ different from zero. For energies in a compact subinterval of $(0,\infty)$ and $\lambda$ sufficiently small, $V_\lambda(Q)=E$ has two simple outer turns $Q_\pm$, and $E-V_\lambda>0$ between them. Indeed this holds uniformly away from neighborhoods of the pure turns by compactness and near them by simplicity, independently of the critical points near zero.

Use a $2\pi$-periodic angle $\phi$ starting at the positive turn, frequency $k$, and pair $(Q,P_m)=(Q,kQ_\phi)$, where $Q=Q(\phi;k,\lambda)$ is even in $\phi$. Brackets denote average in this angle. Its action is
\[
 I=(2\pi)^{-1}\oint P_m\,dQ=k\langle Q_\phi^2\rangle,\qquad E_I=k.
\]
For the derivative identity differentiate the action integral in energy, giving the period divided by $2\pi$. The substitution $Q=Q_-+(Q_+-Q_-)\sin^2 s$ in the period integral removes the endpoint singularities since $E-V_\lambda=(Q-Q_-)(Q_+-Q)C(Q)$ with $C$ smooth, analytic in the parameters and bounded below. The same dependence holds for the flow through each turn. In the pure case $I$ is proportional to $k^D$, so $k_I$ remains uniformly positive. To relate this notation to the unit-peak oscillator $Q_*$ of Section~\ref{sec:history}, put $k_*=\pi/d_*$. Then
\begin{equation}\label{eq:ovalunits}
 Q(\phi;k,0)=(k/k_*)^a Q_*((\phi+\pi/2)/k_*),\qquad
 k_\infty=\big((p+1)/2\big)^{1/(2+2a)} k_* .
\end{equation}
This follows from the normalized initial data and uniqueness. Thus $kQ_\phi=(k/k_*)^{1+a}Q_*'$ and $kQ_k=aQ$ in this case. The frequency $k_\infty$ corresponds to energy $1/2$.

The periodic operator $L_f=k^2\partial_{\phi\phi}+P_\lambda'(Q)$ has kernel spanned by $Q_\phi$. The second variation obtained by changing the energy at fixed physical time is independent of the phase variation at a turn. At one period its mismatch is a nonzero multiple of the phase vector because the period derivative is nonzero. Thus only the phase variation is periodic. Adding the orthogonal projection on this kernel gives an invertible operator by the compact periodic spectral expansion. The inverse from $L^2$ to $H^2$ is bounded uniformly on the compact parameter set by the equation and compactness. Differentiating gives all the required finite parameter bounds. No oddness of the mixed polynomial is used.

\subsection{An independent angle for the stationary pair}\label{sec:canonical}

On $R\le T\le N_{\rm prim}\asymp K^\gamma$, $R$ sufficiently large, $\gamma<1$, we call a bound of order $T^{-j}$ slow if it persists under the required finite numbers of $T\partial_T$ and parameter derivatives at fixed independent angle. The coefficients $\lambda^0$ have slow bound $O(T^{-2})$. At fixed parameters $dP_m\wedge dQ=dI\wedge d\phi$ by Hamilton's equation and $E_I=k$. Hence $P_m\,dQ-I\,d\phi$ has a periodic primitive $S$, since its period integral vanishes. Its $I$ derivative is $P_m Q_I$, odd in $\phi$, so the mean of $S$ can be fixed independently of $I$. For varying parameters,
\[
 P_m\,dQ=I\,d\phi+dS+\sum_l A_l\,d\lambda_l,\qquad
 A_l=P_m Q_{\lambda_l}-S_{\lambda_l}
\]
with the parameter derivatives here at fixed action. Thus the spatial Hamiltonian for $\lambda^0(T)$ is $E(I,\lambda^0)-\sum_l A_l\lambda^0_{l,T}$, with a slow perturbation of order $T^{-3}$.

For a Hamiltonian $H_{\rm eff}(I,T)+R_n(I,\phi,T)$ with slow remainder $O(T^{-n})$, take the mean-zero periodic primitive
\[
 (\chi_n)_\phi=(R_n-\langle R_n\rangle)/\partial_I H_{\rm eff}.
\]
The denominator stays separated from zero. The time-one canonical change generated by $\chi_n$ contributes $-\partial_I H_{\rm eff}(\chi_n)_\phi$ to first order. The quadratic remainder is $O(T^{-2n})$ and the term from explicit $T$ dependence of the transformation is $O(T^{-n-1})$. Indeed the latter is the integral of $\partial_T\chi_n$ along the change, up to sign, and the two bounds follow with derivatives by differentiating the flow integral on a slightly smaller annulus. Add the mean to $H_{\rm eff}$ and repeat. For any fixed $N_c$ this yields an exact transformation $\mathcal C=(Q_{\rm can},P_{\rm can})$ differing from the frozen one by $O(T^{-3})$, with remainder $R_{N_c}=O(T^{-N_c})$. All bounds are slow at the prescribed orders.

Apply the inverse to $(q_K,q_K')$ and write $(J,\phi_K)$ for the resulting action and lifted angle. With $R_c=R_{N_c}$,
\[
 J'=-R_{c,\phi}(J,\phi_K,T),\qquad
 k_0=\phi_K'=H_{{\rm eff},J}+R_{c,J}(J,\phi_K,T).
\]
Then $k_0\asymp1$, $k_{0,T}=O(T^{-3})$. For slow estimates on compositions choose $N_c$ sufficiently large to absorb one power per relative derivative of a rapidly varying argument. Put $(U_0,P_0)=\mathcal C(J(T),\phi,T)$ at independent $\phi$ and $D_0=\partial_T+k_0\partial_\phi$. The exact defect is
\begin{align*}
 D_0(U_0,P_0)-(P_0,-P_{\lambda^0}(U_0))
 &=\mathcal C_J[R_{c,\phi}(J,\phi,T)-R_{c,\phi}(J,\phi_K,T)]\\
 &\quad+\mathcal C_\phi[R_{c,J}(J,\phi_K,T)-R_{c,J}(J,\phi,T)] .
\end{align*}
Both components vanish on the stationary path, and $D_0$ acts there by differentiation along the path. Consequently, for any fixed required $n$ and sufficiently large $N_c$,
\begin{equation}\label{eq:anchor}
 R_0=D_0^2U_0+P_{\lambda^0}(U_0)=O(T^{-n}),\qquad
 R_0(T,\phi_K(T))=0,\qquad V_0=U_0-Q(\phi;k_0,\lambda^0)=O(T^{-3}).
\end{equation}
The exact zero in this formula will retain the time weight arbitrarily far in the past.

\subsection{The radial phase equation}\label{sec:radphase}

Write $\theta=\phi_K+\psi$, $k=k_0+\psi_T$, $b=1/j$, $D_T=\partial_T+k\partial_\phi$, $D_\tau=\partial_\tau+\theta_\tau\partial_\phi$. For $Q(\phi;k,\lambda)$ the microscopic residual with the spatial sign is
\[
 \mathfrak R(Q)=D_T^2Q+P_\lambda(Q)-bD_\tau Q
 =2k Q_{T\phi}+k_T Q_\phi+Q_{TT}-bQ_\tau-b\theta_\tau Q_\phi .
\]
Partial derivatives in $T,\tau$ on the right hold $\phi$ fixed. Since $Q$ is even and $Q_\phi$ odd, taking the average against $Q_\phi$ gives $I_T-b(I/k)\theta_\tau$. Equate this to the stationary projection $\Pi_0=\partial_T I(k_0,\lambda^0)$. Thus
\begin{equation}\label{eq:radphase}
 \psi_\tau=\frac{jk}{I}\left[I_k(k_{0,T}+\psi_{TT})+
               \sum_l I_{\lambda_l}\lambda_{l,T}-\Pi_0\right].
\end{equation}
At $\lambda=\lambda^0$ the zero correction solves the equation for every $j$.

Choose
\[
 r=1-\min(a,1/2),\qquad b_0=(1-r)/2,\qquad b_s=b_0/2,\qquad
 \kappa_e=a/4,\qquad \varepsilon=\Lambda^{-\kappa_e}.
\]
Here $r$ is an exponent, unrelated to the physical radius. With $s=\log T$ and $\psi=T^r z$,
\[
 \psi_T=T^{r-1}(z_s+r z),\qquad
 \psi_{TT}=T^{r-2}[z_{ss}+(2r-1)z_s+r(r-1)z].
\]
The linearization at $\lambda^0,z=0$ has leading coefficient $A_0=(j/T^2)k_0 I_k/I\asymp1$ in $s$, bounded drift and zeroth coefficient $A_0 r(r-1)+O(T^{-2})\le-c_1$. Here $k_{0,T},\lambda^0_T=O(T^{-3})$ and the derivative of the prefactor multiplies a zero bracket. The forcing at $z=0$ is $O(\varepsilon w_M T^{1-2a-r})=O(\varepsilon w_M)$ by \eqref{eq:lambda}, also in fixed log derivatives. In particular $1-r<2a$.

Impose zero corrections at both ends of the padded log interval. Divide by $w_M$. Its logarithmic derivative $O(1/\Lambda)$ preserves the strict negative zeroth coefficient. Section~\ref{sec:circle} and the periodic maximum principle give solvability and a uniform supremum estimate for the linearization. Schauder estimates on unit log cylinders up to the Dirichlet faces give an inverse uniform in the period and log length in the corresponding local parabolic Hölder norms. On a ball of radius $C\varepsilon$ in $C^{2+\alpha,1+\alpha/2}$ for $z/w_M$ the nonlinear remainder has Lipschitz constant $O(\varepsilon)$ in $C^{\alpha,\alpha/2}$. Indeed $k-k_0=T^{r-1}(z_s+r z)$ and the highest perturbation multiplies $z_{ss}$ with coefficient $O(\varepsilon+\|z/w_M\|)$. The oscillator functions have bounded derivatives there. This proves existence by contraction.

Differentiate the equation in $\tau$ and use the actual linearization, which retains the strict zeroth sign. A derivative on $j$ cannot create a stationary forcing because the stationary bracket vanishes. Derivatives of the relative parameters and products containing lower time derivatives of $z$ give $\Lambda^{-i}$ at total time order $i$. Applying the same bounds inductively with sufficiently many initial derivatives, then recovering spatial derivatives by the equation, gives for this solution
\begin{equation}\label{eq:slow}
 |(T\partial_T)^l\partial_\tau^i\psi|
       +T|(T\partial_T)^l\partial_\tau^i(k-k_0)|
       \le C_{li}\varepsilon w_M\Lambda^{-i}T^r .
\end{equation}

\subsection{Correction perpendicular to the phase derivative}\label{sec:perp}

At common independent angle put $Q_0=Q(\phi;k_0,\lambda^0)$ and $F_0=\mathfrak R(Q+V_0)-R_0$. Use the stationary derivatives in $\mathfrak R_0(Q_0)$. Both projections equal $\Pi_0$, and $\mathfrak R_0(Q_0)=O(T^{-3})$. Thus
\[
 \langle Q_\phi(\mathfrak R(Q)-\mathfrak R_0(Q_0))\rangle
 =\langle(Q_{0,\phi}-Q_\phi)\mathfrak R_0(Q_0)\rangle
 =O(\varepsilon w_M T^{r-4}).
\]
The relative terms $(D_T^2-D_0^2)V_0-bD_\tau V_0$ and the polynomial differences involving $V_0$ have this same bound. Indeed $V_0=O(T^{-3})$ and the changes in $k,\lambda$ are $O(\varepsilon w_M T^{r-1})$. Hence $F_0=O(\varepsilon w_M T^{r-2})$ and its kernel projection is $O(\varepsilon w_M T^{r-4})$. Solve
\[
 L_f V_1=-F_0+\frac{\langle F_0 Q_\phi\rangle}{\langle Q_\phi^2\rangle}Q_\phi,
             \qquad V_1\perp Q_\phi.
\]
The inverse in Section~\ref{sec:ovals} gives $V_1=O(\varepsilon w_M T^{r-2})$, with the slow derivative bounds and the gains $\Lambda^{-i}$. Set $U_{\rm mix}=Q+V_0+V_1$. Then
\begin{align*}
 \mathfrak R(U_{\rm mix})-R_0
 &= F_0+L_fV_1+2kV_{1,T\phi}+k_T V_{1,\phi}+V_{1,TT}-bD_\tau V_1\\
 &\quad+[P'_\lambda(Q+V_0)-P'_\lambda(Q)]V_1+O(V_1^2).
\end{align*}
The first transport term is $O(\varepsilon w_M T^{r-3})$ and all other terms after projection are no larger, using $r<1$ for the time transport and the square. On the actual angle $\theta$, \eqref{eq:anchor} gives $|R_0(T,\theta)|\le C_n\varepsilon w_M T^{r-n}$ by subtracting its value at $\phi_K$. The order $n$ can absorb any prescribed finite number of derivatives on the fast arguments. Thus the radial residual $-j\mathfrak R(U_{\rm mix})$ is $O(\varepsilon w_M T^{r-1})$. We shall estimate its time derivatives at fixed supplied phase below.

Fix $\xi_0>0$ with $\xi_0(r+3+b_0+b_s)<\kappa_e/2$ and $R_1=\Lambda^{\xi_0}$. Use a smooth cutoff $\chi_1(T/R_1)$ equal to zero through 1 and one from 2. Form $U_b$ by using
\[
 \theta_\chi=\phi_K+\chi_1\psi,\quad k_\chi=k_0+(\chi_1\psi)_T,\quad
 \lambda^\chi=\lambda^0+\chi_1(\lambda-\lambda^0)
\]
in $Q$, adding $V_0+\chi_1 V_1$ at the common angle. Extend by $q_K$ below $R_1$. In the residual keep the actual $\lambda,j$. In the transition both $U_b-q_K$ and the residual divided by $j$ are $O(\varepsilon w_M R_1^r)$ with fixed unit derivatives. Each time derivative gains $\Lambda^{-1}$, since factors from the shifted phase cost at most $\varepsilon w_M R_1^r\ll1$ apart from that gain. Multiplication by $j$ and charging both high weight factors $T^{b_s},T^{b_0}$ costs at most $C\varepsilon w_M R_1^{r+2+b_s+b_0}\le C\Lambda^{-\kappa_e/2}w_M$. Below this transition the raw high residual is $O(\varepsilon w_M T^2)$ by \eqref{eq:lambda}. At the low end apply Section~\ref{sec:low} with $B_e=0$ and $F_{\rm low}=(1+j/T^2)T^{3/4}$. Consequently, for $0<c_*<\kappa_e/2$, $s_K=\Lambda^{-c_*}$ and $E=s_K w_M$, the residual $r_b=\mathcal R(U_b)$ has bound $CE T^{-b_0}$ at high $T$ and $CE F_{\rm low}$ at low $T$. The change to a nonradial $B_e$ will be treated as a source.

\subsection{Recovering the physical pair at a fixed angle}\label{sec:measured}

Use $x$ or $X$ for the supplied static label. Write $\phi_0(x)$ for the frozen phase of $(q_K,q'_K)$, using $\lambda^0(x)$, and $\omega_f$ for the frozen frequency as a function of energy and parameters. At high $x$, $\phi_0'>c_1$ and $\phi_0-\phi_K=O(x^{-3})$. Distinguish the canonical $k_0=\phi_K'$ from
\[
 k_{{\rm fr},0}=\omega_f(H,\lambda^0),\quad
 H=\tfrac12 q_K'^2+q_K^{p+1}/(p+1)+\tfrac12\lambda^0_1 q_K^2,\qquad
 \lambda^0_1=-W_0 .
\]
In general these two static functions are different. Indeed $H'=(\lambda^0_1)' q_K^2/2$ implies
$k_{{\rm fr},0}''=\partial_H\omega_f\,(\lambda^0_1)' q_K q_K'+O(X^{-4})$.
At high labels well below the wall $(\lambda^0_1)'\sim 2\kappa X^{-3}$ by the relative Mills expansion, $\partial_H\omega_f$ stays positive, and phases with $|q_K q_K'|$ bounded below recur. In contrast $k_0''=O(X^{-4})$ by the canonical construction with sufficient remainder reserve. Let $k_b$ denote the measured frequency of the radial pair at the supplied angle. Thus a bound $k_b-k_0=O(\varepsilon w_M X^{r-1})$ with $w\to0$ is in general false. One must use
\[
 k_b-k_{{\rm fr},0}=O(\varepsilon w_M X^{r-1}),\qquad
 k_{{\rm fr},0}-k_0=O(X^{-3}).
\]
Here $\lambda^0_1$ in the energy denotes the linear coefficient of $\lambda^0$. The second bound has the same power for fixed unit derivatives and zero time derivative.

We now construct the measured pair and prove the first bound. For independent angle the pair $(U_b,D_T U_b)$ differs from $(Q,kQ_\phi)$ in the high region by
\[
 (V_0+V_1,\ Q_T+V_{0,T}+V_{1,T}+k(V_{0,\phi}+V_{1,\phi})),
\]
of size $O(T^{-3}+\varepsilon w_M T^{r-2})$. Measure this pair on its frozen oval for the actual coefficients. The angle takes the form $\theta+\delta(T,\theta,\tau)$. Its offset differs from the pure offset at the same independent angle by $O(\varepsilon w_M T^{r-2})$, since $Q_T$ changes by that amount, as does $V_1$, and the change of the frozen inversion on $V_0$ costs $O(\varepsilon w_M T^{r-1} T^{-3})$. These estimates hold with the chosen finite independent angle derivatives. In the transition use also
$g^{-2a}\lesssim\Lambda^{-2a}u_{\rm eff}^a T^{-2a}$ and \eqref{eq:geometric}. Since $2a-\kappa_e>\kappa_e$ and $\xi_0(2-r-2a)<\kappa_e$, the difference between the spliced and the actual coefficients is within the offset allowance.

First invert $\theta(T,\tau)=\vartheta$ with $\theta_T=k\ge c_1$, using the spliced values where needed. Its inverse $T_0(\vartheta,\tau)$ differs from the pure inverse by $O(\varepsilon w_M x^r)$. Implicit differentiation and \eqref{eq:slow} give the gain $\Lambda^{-i}$ at positive time order $i$, since a derivative on a slow parameter gains a power of $1/T$ against a displacement of order $T^r$. At fixed $\vartheta$ this applies to $\delta(T_0(\vartheta,\tau),\vartheta,\tau)$ without differentiating a rapidly moving angle. Now invert the map $\vartheta\mapsto\vartheta+\delta(T_0(\vartheta,\tau),\vartheta,\tau)$, a small $C^1$ perturbation of the identity, to reach $\phi_0(x)$. This defines $T_b(x,\tau)$ and the measured frequency $k_b(x,\tau)$. Comparison at common independent angle and differentiation of the inverses give
\begin{equation}\label{eq:measured}
 |T_b-x|+x|T_{b,x}-1|+x|k_b-k_{{\rm fr},0}|
                     \le C\varepsilon w_M x^r .
\end{equation}
For the last term, the two pairs before measurement have relative change $O(\varepsilon w_M x^{r-1})$, including the shift of the slow coefficients by $T_b-x$, and undergo the same smooth frozen inversion. The estimates retain their powers under fixed unit derivatives and gain $\Lambda^{-i}$ under $i$ positive time derivatives. They reduce to equality of the pairs at $\lambda=\lambda^0$. Interpolate to the identity on a fixed large compact interval before the change of variables used below. In that region $U_b=q_K$ is analytic in the physical variable $T$ on each fixed interval $[3R,4R]$ with $8R<R_1$. Choose an upper wall $N$ at a zero of $q_K$, strictly inside the image allowed by the padded construction. Only the pure oscillator has to vanish at the chosen phase. The mixed oscillator may be nonzero there.

\subsection{The two columns of the radial frame}\label{sec:rows}

Write $T=T_b$, $\pi=T_x$, $b=1/j(T)$, $C_d=bT_\tau$, $\Theta=x^{-b_0}$ and $\widetilde U_b(x,\tau)=U_b(T_b,\tau)$. We have the identities
\begin{equation}\label{eq:physicalpair}
 \begin{aligned}
 (\widetilde U_b,U_{b,T})&=(Q,k_b Q_\phi)(\phi_0(x);k_b,\lambda(T_b)),\\
 U_{b,TT}+C_d U_{b,T}+P_\lambda(U_b)&=F_b,\qquad
 F_b=b(\widetilde U_{b,\tau}-r_b).
 \end{aligned}
\end{equation}
All entries are sampled at the supplied label. At fixed $\phi_0$ only slow parameters vary in the first line. In particular the transport terms in the residual after the perpendicular correction have the gains $\Lambda^{-i}$ under $\tau$ differentiation. Indeed use the two inverse maps above to evaluate the independent angle expressions, and reserve extra powers in \eqref{eq:anchor} for the terms containing the stationary remainder. Denote these derivatives by superscripts in parentheses.

For any fixed $i\ge1$, the label bounds and relative geometry give
\[
 b^{(i)}/b=O((\Lambda^{-1}+\Theta)\Lambda^{-i}),\qquad
 (C_d)^{(i)}=O(\Lambda^{-1-i} E x^{r-2}),\qquad
 (C_{d,T})^{(i)}=O(\Lambda^{-1-i} E x^{-2}\Theta).
\]
The last two hold also for $i=0$. In fact $T^{(i)}=O(E\Lambda^{-i}x^r)$ and $\pi^{(i)}=O(E\Lambda^{-i}x^{r-1})$. A derivative on the raw radial $j$ uses either its intrinsic positive macro gain with the extra $\Lambda^{-1}$ of the Mills difference, or one of these label derivatives divided by $x$. The formula for $C_{d,T}$ uses $b_T T_\tau+b\pi_\tau/\pi$, with $b_T$ denoting the intrinsic normal derivative. The same power is retained by further unit derivatives.

Write $F_b=b(\widetilde U_{b,\tau}-r_b)$ in the physical damped normal equation. This includes the full sampled radial source. Since $r_b^{(i)}=O(E\Theta\Lambda^{-i})$ and $\widetilde U_{b,\tau}^{(i)}=O(E x^{r-1}\Lambda^{-1-i})$, we get $(F_b,F_{b,T})^{(i)}=O(E\Theta x^{-2}\Lambda^{-i})$ for $i\ge0$. To differentiate $F_{b,T}$ use $\pi^{-1}\partial_x$ after evaluating the preceding formula. An intrinsic $\lambda_{l,T^j}$ for $j\ge1$ is $O(\Theta x^{-j})$ and its successive macro derivatives cost $\Lambda^{-i}$ with the same spatial factors. For $2a<1$ this uses $b_0<1-r<2a$. For $2a\ge1$ it follows from $b_0<1$.

To see the estimates for the pair derivatives explicitly, abbreviate $k=k_b$, $\phi=\phi_0(x)$, $(Q,P_m)=(U_b,U_{b,T})$. Differentiating in the physical position gives
\begin{align*}
 Q_\phi(\phi_T-k)+Q_k k_T&=-\sum_l Q_{\lambda_l}\lambda_{l,T},\\
 P_{m,\phi}(\phi_T-k)+P_{m,k}k_T&=F_b-C_d P_m-\sum_l P_{m,\lambda_l}\lambda_{l,T}.
\end{align*}
The determinant has magnitude $I_k$, separated from zero also at turns.
The right sides are bounded by $C\Theta/x$ and their positive time derivatives by $C_i\Theta x^{-1}\Lambda^{-i}$ by the previous paragraph. Each derivative of the inverse has the same time gain, since the oval parameters have that gain, their static parts have no time derivative, and $|\phi_T|$ stays away from zero. Applying $\pi^{-1}\partial_x$ preserves these powers. In particular $\pi=\phi_0'/\phi_T$ and $\pi-\phi_0'/k=O(\Theta/x)$, with the same gains. Also $\pi_x=O(\Theta/x)$ by differentiating $\phi_T=k+(\phi_T-k)$ and using $\phi_0''=O(x^{-3})$. Positive macro derivatives of $\pi_x$ have this power times $\Lambda^{-i}$.

Set $M_{\rm phys}=\partial_{TT}+C_d\partial_T+P'_\lambda(U_b)$ and
\[
 A=U_{b,T}-\sum_l\lambda_{l,T} Q_{\lambda_l},\qquad C_{\rm gen}=k Q_k .
\]
The derivatives of $Q$ in the first expression hold $k$ fixed. Differentiating \eqref{eq:physicalpair} gives
$M_{\rm phys}U_{b,T}=F_{b,T}-C_{d,T}U_{b,T}-\sum_l\lambda_{l,T}U_b^l$.
Since $L_f Q_{\lambda_l}=-Q^l$, the quantity $H_l=M_{\rm phys}Q_{\lambda_l}+U_b^l$ is $O(\Theta/x)$. In fact subtracting the frozen equation leaves a factor $\phi_T-k,k_T,\lambda_T,C_d$ or one of their spatial derivatives in each term. Thus
\begin{equation}\label{eq:rowA}
 \begin{aligned}
 R_A=M_{\rm phys}A
 &=F_{b,T}-C_{d,T}U_{b,T}\\
 &\quad-\sum_l\big[\lambda_{l,T}H_l+2\lambda_{l,TT}(Q_{\lambda_l})_T+
          (\lambda_{l,TTT}+C_d\lambda_{l,TT})Q_{\lambda_l}\big].
 \end{aligned}
\end{equation}
In particular $\lambda_T$ occurs paired with $H_l$. The estimate uses $F_b$ with the transport term included. Similarly $L_f(kQ_k)=-2k^2 Q_{\phi\phi}$ gives $M_{\rm phys}C_{\rm gen}+2 A_T+C_d A=O(\Theta/x)$, with the same time gains.

On the label interval write
\[
 a_b=\pi^{-2},\quad d_b=C_d/\pi-\pi_x/\pi^3,\qquad
 L_b=a_b\partial_{xx}+d_b\partial_x+P'_\lambda(U_b).
\]
The preceding second residual is exactly
$K_{\rm gen}=L_b C_{\rm gen}+2a_b\pi A_x+(a_b\pi_x+d_b\pi)A$.
For $q_c=k/\phi_0'$, $C_{\rm std}=q_c C_{\rm gen}$ the determinant with second row $(A_x,C_{{\rm std},x}+A)$ is
\[
 q_c W_{\rm gen}+(1-q_c\pi)A^2+q_{c,x}A C_{\rm gen},
\]
where $W_{\rm gen}$ uses second row $(A_x,C_{{\rm gen},x}+\pi A)$. It stays positive by the frozen determinant and the preceding estimates. Direct differentiation gives
\begin{align*}
 K_{\rm std}&=L_b C_{\rm std}+2a_b A_x+d_b A\\
 &=q_c K_{\rm gen}+2a_b(1-q_c\pi)A_x+
       [d_b(1-q_c\pi)-q_c a_b\pi_x] A\\
 &\quad+2a_b q_{c,x} C_{{\rm gen},x}+(a_b q_{c,xx}+d_b q_{c,x})C_{\rm gen}.
\end{align*}
Here $1-q_c\pi,q_{c,x},q_{c,xx}=O(\Theta/x)$ with the same time gains. It follows that
\begin{equation}\label{eq:rowbounds}
 |R_A^{(i)}|/b\lesssim\Theta\Lambda^{-i},\qquad
 |K_{\rm std}^{(i)}|/b\lesssim x\Theta\Lambda^{-i},\qquad i\ge0 .
\end{equation}
For the wall use $C_1=C_{\rm std}-\eta A$, $\eta=C_{\rm std}(N)/A(N)$. The denominator stays away from zero by the pure crossing. This preserves the determinant and subtracts $\eta R_A$ from the spatial second residual. Positive time derivatives of the quotient cost $O(\Theta(N)\Lambda^{-i})$ with $\Theta(N)\le\Theta(x)$. The parabolic residual includes the corresponding time derivative of this change. Equation~\eqref{eq:rowbounds} concerns the spatial part before a time weight is applied. At the small end we will use ordinary addition without this frame.

\section{The scalar equation at each angular degree}\label{sec:scalar}

The coefficients of the high radial approximation move with time. We use a stationary spatial label for the linear angular term and keep the discrepancy in the nonlinear equation. The advantage is that the angular truncation can then be made independently of the displacement.

\subsection{Truncating the angular coefficient}\label{sec:mask}

With $\eta_1=D(m+1)(m+2)$ from Lemma~\ref{lem:singex} take $0<d_a<\eta_1/8$. Let $\chi_{\rm ang}$ be smooth, in $[0,1]$, one on $[0,d_a]$ and zero from $2d_a$ on. Take $\operatorname{cap}(s)=\int_0^s\chi_{\rm ang}(v/2)\,dv$ on $[0,\infty)$. This equals $s$ up to $2d_a$, takes values at most $4d_a<\eta_1/2$, and is a positive constant beyond $4d_a$. It is comparable to $\min(s,1)$ up to fixed positive factors and obeys $s^j|\operatorname{cap}^{(j)}(s)|\le C_j\operatorname{cap}(s)$ for every integer $j\ge0$. Use the argument $\nu_l A_*$ defined below. In particular the support of each differentiated mask lies in the region of equality to $s$ of the unmoved cap.

Use the time of the genuine interval or the effective time of the artificial return. With the physical source radius $r_s=1/2$, define
\[
 A_*(\tau)=\frac{t}{M_0 r_s^2},\quad
 \alpha_0(x,\tau)=\frac{t}{M_0 r(t,x)^2},\quad
 d_l^0=\frac{\alpha_0}{A_*}\operatorname{cap}(\nu_l A_*),\qquad
 \chi_l^0=\chi_{\rm ang}(\nu_l A_*).
\]
Here $r(t,x)$ is the inverse of the original Bessel field at \emph{$T=x$}. Neither $T_b$ nor the unknown phase is used in these definitions. The mask has support within the identity interval of the cap. For $d=1$ keep the two copies with $d_l^0=0$, no mask. On all relevant labels $r(t,x)>r_s$, $0<\alpha_0/A_*\le1$. On the whole high band $r\le C$ uniformly so this ratio is also bounded below. The intrinsic Mills estimates give
\[
 |(x\partial_x)^j\partial_\tau^i d_l^0|\le C_{ji} d_l^0\Lambda^{-i},
 \qquad |\partial_\tau^i\chi_l^0|\le C_i\Lambda^{-i}.
\]
Indeed in the exterior geometry $x\partial_x\log r=-x/(rg)$ and $t\partial_t\log r$ and all of their fixed relative derivatives are bounded. Use the effective time chain rule and $s^k|\operatorname{cap}^{(k)}(s)|\le C_k\operatorname{cap}(s)$. At a translated compact center in the scalar equation below, the ratio $\alpha_0/A_*$ has vanishing variations on every fixed space-time rectangle since $x/(rg)=O(\Lambda^{-1})$ there. The compact limit of $d_l^0$ is therefore a constant even for varying $l$. On relative boxes at escaping centers $d_l^0$ is comparable to its central value, including the trivial zero mode. These are the required uniform scalar inputs.

\subsection{The scalar estimate and its spaces}\label{sec:scgraph}

Fix a smooth periodic return as in Section~\ref{sec:circle}, a lower wall $0<d\le K^{-1}$ and the upper wall $N$. The symbol $d$ for the lower wall is local to this argument. Take $d_l=d_l^0$. For a single degree the equation with zero side values is
\begin{equation}\label{eq:capped}
 b h_\tau-L_b h+b d_l h=b f,\qquad b=1/j(T_b).
\end{equation}
Here $L_b$ is the operator from Section~\ref{sec:rows}, continued by the actual radial linearization of \eqref{eq:normal} with $B_e=0$ at low $x$, in the interpolated coordinates in between. The high unit boxes have normal radius one and time radius $1/j$, and the low boxes have radii $x,x^2/j$, up to fixed factors. We use $x$ below for the supplied coordinate. On the high part define the fixed density $b_0^{\rm den}=1/j_0(x)$, with $j_0$ from \eqref{eq:mobility}. The frame coordinates and the rows $R,\zeta$ are those of \eqref{eq:gr6} in the scalar equation in these units. Take the small loss $0<\nu\le b_0/8$. Explicitly,
\[
 (h,h_x)=(A\beta+C_1\mu,A_x\beta+(C_{1,x}+A)\mu),
 \qquad C_1=C_{\rm std}-\frac{C_{\rm std}(N)}{A(N)}A
\]
on the wall chart. Take the angular shift to the right as part of the source, replacing $f$ by $f-d_lh$ before conversion to microscopic units in \eqref{eq:gr6}. Thus $R$ is the remainder of the spatial operator without the shift.

Use an even raw source order $k\ge4$ and the fixed Hölder exponent of the local estimates. All local Hölder norms use normal order one and time order two, in these scaled boxes, up to the sides with the equation on their interior. For each degree use the supremum of the source norm through $k$ divided by $w_M F$ at the box center with $F=x^{-b_s}+d_l^0+\Lambda^{-1}$ high and $F=(1+j/x^2)x^{\sigma'}$ low, $\sigma'=3/4$. Use a smooth positive interpolation on the fixed compact transition. Here $j$ is mobility. On the transition the degree correction to the weight may equivalently be retained up to fixed factors. Define the response norm using the following seminorms, each divided by $w_M$.

\begin{itemize}

\item In the low region and on the compact transition use the raw scaled norm through $k+2$. In the low region divide also by $x^{\sigma'}$.
\item In the high region use the raw norm through $k+2$, the frame coordinate $\beta$ through $k+1$, $x\mu$ through $k+1$, and $x\beta_x$ through $k$. Include $x^{2-\nu}$ times the norms of $R,\zeta,\mu_x,\beta_x-\mu$ through $k$, and of the individual microtime derivatives of $\xi$ through $k-1$. In particular $\zeta=F_{\rm row}\partial_{\rm micro}\xi$ uses the row at that point, with time differentiated at fixed supplied label. These orders follow from the scalar affine remainder and the smooth frame, since $\xi$ itself uses one normal derivative and $F_{\rm row}\partial_{\rm micro}\xi$ can be rewritten using the single time derivative of the raw field and the differentiated row. A time-only change of wall column is applied before defining these coordinates.

\end{itemize}

Use the maximum of these seminorms, then sum over degrees with weights $e^{r_a l}(1+l)^s$ as specified in Section~\ref{sec:angprod}. On the finite cylinders these are Banach spaces. A Cauchy sequence converges in the raw Hölder spaces on all the boxes, closed differential expressions converge to the expressions of those limits in the indicated norms, and the periodic and zero side traces are closed conditions. Completeness of the weighted sum follows from that of the components by taking finite partial sums of the Cauchy bound first. For $i$ macro derivatives of coordinates take $k_i=k_{\rm base}-2i$ with $k_{\rm base}$ even and $k_i\ge4$. The individual time derivatives are never assigned order $k_i$.

\begin{proposition}\label{prop:scalar}
For sufficiently large $K$, \eqref{eq:capped} has a unique periodic solution. Its response norm is bounded by $CS$, where $S$ is the source norm. The bound is uniform in the walls, the period and the angular degree under the conditions just given.
\end{proposition}

\subsection{Normalization and compact centers}\label{sec:normalized}

For this proof put $\sigma=\sigma'=3/4$ and denote the even raw order $k$ by $m$.

Use the finite true lower and upper Dirichlet walls $d,N$, the periodic slow return and the weight $w=w_M$ of Section~\ref{sec:circle}. Write $z=h/w$ in \eqref{eq:capped}. The scalar reaction shift becomes
\[
 d_c=d_l+\partial_\tau\log w,\qquad
 0\le d_l\le \eta_1/2,\quad |\partial_\tau\log w|\le C/\Lambda,
\]
where $\eta_1$ is given in Lemma~\ref{lem:singex}. It suffices to use any strictly smaller fixed cap bound. The two stationary energy normalizations are related by a dilation, which conjugates the two singular operators by the spatial dilation in $X$, up to a scalar normalization of the Hilbert norm. Thus the spectral exclusion in that lemma applies with the same gap.

On a high box of size comparable to $L$ put $t=L^2(\tau-\tau_c)$, $B=L^2 b_0^{\rm den}$, $A_0=b_0^{\rm den} j(x,\tau)$, and $\mathcal L=b_0^{\rm den} j(T_b,\tau)L_b$ with $L_b$ as in \eqref{eq:capped}. Thus
\begin{equation}
 B z_t=\mathcal L z +B(f/w-d_c z)/L^2.                          \label{eq:sc1}
\end{equation}
Both $B,A_0$ are bounded above and away from zero and uniformly Lipschitz on the relative scales. The coefficient of $\partial_{xx}$ differs from $A_0$ by $O(L^{-b_0})$ in unit jets, since $\pi-1$ and $(T_b-x)/x$ are $O(E L^{r-1})$. This does not approximate $j/j_0$ by a quantity with power error in $L$. The coefficient $d_l$ is Lipschitz on relative scales, and comparable at any two points of a fixed such box, with the zero mode identically zero. Indeed $\alpha_0/A_*$ is bounded above and below on the high annulus and $|\partial_\tau d_l|\lesssim d_l/\Lambda$. All positive microscopic time derivatives needed of the coefficients and the frame cost $O(L^{-2})$ by the actual slow estimates.

For the frame of the graph estimate take $F=(A,C_1)$, $A=A_{\rm phys}$ and $C_1=C_{\rm std}$ with wall adjustment as in Section~\ref{sec:rows}. Its spatial residuals in $\mathcal L$ cost $O(L^{-2-b_0})$ and $O(L^{-1-b_0})$ by \eqref{eq:rowbounds}. The time term $B A_t$ costs $O(L^{-2-b_0})$ by the strictly smaller slow exponent $b_0<1-r$, and $B C_{1,t}=O(L^{-2})$ suffices. Those estimates hold in the needed unit jets. The phase column and determinant obey \eqref{eq:gr2} with $d_0=1$, some $\delta>0$, $W_0/\langle U^2\rangle=D$ and
\[
 \lambda=k_\infty/k_*,\qquad
 \psi_{\rm z}(x)=\frac{\phi_0(x)+\pi/2}{k_*},\qquad
 U(\phi_0(x))=\lambda^{a+1}Q_*'(\psi_{\rm z}(x)).
\]
Thus $\phi_0$ starts at the positive turn in the $2\pi$ convention and $\psi_{\rm z}$ starts at the rising zero in the unit-peak convention of \eqref{eq:ovalunits}. The prime on $Q_*$ denotes differentiation in the latter variable. Indeed the static frozen frequency is within $O(x^{-2})$ of its limiting value, the perturbations of it and of $\pi$ are $O(E x^{r-1})$, the lower parameters are $O(x^{-b_0})$, and the actual lifted phase in these rows is fixed. Subtracting a multiple of the first column at the wall does not change the determinant. The wall is a static zero, so $A(N)$ stays separated from zero and $C_1(N)=0$.

Use the raw bounded norms and source $S$ of Section~\ref{sec:scgraph} with the source weight $F_h=x^{-b_s}+d_l+\Lambda^{-1}$. Suppose for now the normalized field has sup at most one and $S\le1$. Standard interior or one-sided parabolic estimates on unit boxes give $C^{m+2,\alpha}$ bounds with $m=k\ge4$. This is a scalar equation with bounded unit coefficients, flat Dirichlet wall, bounded lower terms and supplied source jets in those units. Keep $d_c$ on the left for this first estimate. Accordingly $(B/L^2)(f/w-d_cz)$ and its first unit derivatives in \eqref{eq:sc1} are $O(L^{-2})$ also at the upper wall.

Use Section~\ref{sec:cov} with $s=0$, $\mathcal A=0$, $\lambda_{\rm err}=C/L^2$ on a fixed relative box. In that proof the restriction $L^{-2+2\eta}$ was needed only for angular terms. Here direct testing of the time derivative of \eqref{eq:sc1} against the cut-off $z_t$, which vanishes on the true wall, bounds the root mean square of $\xi_t$ by the corresponding norm of $\zeta$ plus $O(L^{-2})$. Differentiating the whole right side of \eqref{eq:sc1} in this test is legitimate by the unit bound just obtained. With the frame equations and the same quartic inequality one therefore obtains \eqref{eq:gr8} with $\lambda_{\rm err}=C/L^2$. There is no condition on $\mu(N)$. In the relative variables $y=x/L,\ s=\tau-\tau_c$ both coordinates are bounded in $W^{2,1}_2$, hence parabolically Hölder with exponent $1/4$ on smaller boxes. In particular $\mu$ tends uniformly to zero there since its relative $L^2$ norm is $O(1/L)$.

Set $m_r=B/A_0=L^2/j(x,\tau)$ and $\bar U_2=\langle U^2\rangle$. Keeping the shift and source separate gives
\begin{equation}
 m_r\beta_s-D\beta_{yy}+m_r d_c\beta
     =\frac{m_r U(\phi_0)}{\bar U_2}\,\frac{f}{w}
        +E_0+\partial_y E_1+\partial_s E_2,\qquad
   \sum\|E_j\|_{L^2}\lesssim L^{-\delta_1}                       \label{eq:sc2}
\end{equation}
for some $\delta_1>0$. To check the power, write $\beta_y=L\mu+L c_1 R$ and differentiate $L\mu$ by the second spatial row. The divergence term $L c_1R$ costs $O(L^{-1})$. The multiplication by the first and second frame defects costs $O(L^{-b_0})$, using $\|\mu\|_2\lesssim L^{-1}$. Replacing the coefficients of $\beta_s,\mu_s,z,f/w$ by their limiting frame factors but keeping $A_0,B$ costs $O(L^{-\delta})$ in $L^2$. The coefficient of $\mu_s$ has bounded macro derivative and is integrated by parts against $\mu$. The same procedure as Section~\ref{sec:weakphase} for the zero-mean part of $U^2$ uses a static primitive of size $O(1/L)$, the bounded relative derivatives of $m_r,d_c$ and the bounds for $\beta_s,\beta_y$. Terms with $\mu$ in $d_cz$ cost $O(L^{-1})$. This proves \eqref{eq:sc2} without a weak error whose smallness depends on $1/\Lambda$ alone.

At the wall odd-extend $\beta$, the right source, $E_0,E_2$ and evenly extend $m_r,d_c,E_1$. This is the weak equation by testing on the original side with the difference of the reflected tests. The first derivative of the odd field has matching trace. On smaller boxes convolve at relative parabolic radius $L^{-\kappa}$, $\kappa<\delta_1/4$, with even spatial kernel. The source retains the bound $CS(L^{-b_s}+d_l(L,\tau_c)+\Lambda^{-1})$. Commutators of the leading coefficients cost $O(L^{-\kappa})$ in $L^2$ since $\beta_s,\beta$ are bounded there in $L^2$. The differentiated errors cost $O(L^{-\delta_1+2\kappa})$, and the value changes by $O(L^{-\kappa/4})$. Subtract the solution with these $L^2$ errors as source and zero parabolic data on a smaller fixed rectangle. Its sup is bounded by a constant times the $L^2$ norm of the errors. For example, after a fixed exponential shift to make the zeroth coefficient nonnegative compare the absolute value to the equation without this coefficient and with absolute forcing. Testing the latter by the time derivative controls the sup-in-time spatial $H^1_0$ norm, hence the sup by one-dimensional embedding. Use a rectangle ending at the true wall when near it, so the corrected field vanishes there. Equivalently use the symmetric rectangle and oddness. This gives the equation with only the indicated bounded source, with sup error $O(L^{-\delta_2})$ from $\beta$, some fixed $\delta_2>0$.

If the weighted sup estimate failed, normalize the low weighted and high unweighted maximum to 1 on a sequence with $K\to\infty$, $S\to0$. At any compact center bounded away from zero after time translation, the scalar coefficients converge to the singular ones, because $j/x^2\to1$, $T_b\to x$, the pure shot converges, the actual perturbation tends to zero and $\partial_\tau\log w\to0$ locally. A subsequence of $d_l$ has constant limit $d_{\rm lim}$ on all fixed compact subsets, by the logarithmic derivatives of the radial angular coefficient and the fact that the cap is applied to $\nu_l A_*$, independent of $x$. The limit solves $z_\tau=(\mathcal A-d_{\rm lim})z$ on the full time axis. It is bounded in $L^2(x^{-2}dx)$ by $|z|\le C\min(x^\sigma,1)$, $\sigma>1/2$. Apply Lemma~\ref{lem:singex} with shift $d_{\rm lim}$, growth $\omega=0$, lower exponent $\sigma$ and upper exponent 0. The compact limit is zero, including at zero shift. Below a fixed small threshold the scalar barrier $x^\sigma$ is strict with margin $c(1+j/x^2)x^\sigma$ in macro units, since $\sigma(\sigma-1)<0$, the potential is strictly negative singular, $j/x^2$ is bounded below there and $\partial_\tau\log w$ is small. Compare on the period from the artificial left wall to the threshold. Thus the low weighted supremum tends to zero too.

At escaping centers $\mu=o(1)$ by the preceding box argument and $z=A\beta+C_1\mu$. Therefore $\beta$ has high supremum bounded below, with a uniform upper bound from the unit estimate. For fixed sufficiently small $0<b_*<\min(b_s,\delta_2)$ and fixed large $A_{\rm cmp}$ take
\[
 g(x)=(x/R)^{A_{\rm cmp}/\Lambda}(2-x^{-b_*})
\]
on $[R,N]$. It is bounded above and below there since $\log N\le C\Lambda$. The maximum of $|\beta|/g$ is attained on this closed finite band and time circle, and its center $L$ escapes by compact convergence. Divide by its attained value times $g(L)$ and choose the sign at the center. Then $\beta(1,0)=1$ in the new relative variables and $\beta\le g(Ly)/g(L)$ throughout. The normalized fields retain a uniform relative Hölder bound $H$ since the attained value is bounded below. If the wall is in the smaller relative box, $1\le H|N/L-1|^{1/4}$ since $\beta$ vanishes there. Otherwise $N/L-1$ is already separated from zero. Thus we can use an interior comparison box of fixed relative size at the attained maximum. Differentiate the two powers in $g$. On a fixed relative box about 1 and for large $K$,
\[
 -D\partial_{yy}[g(Ly)/g(L)]+m_r d_c\,g(Ly)/g(L)
     \ \ge\ c(L^{-b_*}+\Lambda^{-1}+d_l(L,\tau_c)).
\]
Here $A_{\rm cmp}$ is large enough for the bounded coefficient of $\Lambda^{-1}$ in $\partial_\tau\log w$, and the constant $c$ can depend on it. The smoothed source is smaller than half this bound. Add $O(L^{-\delta_2})e^{C(s-s_0)}$ to this supersolution to pay the parabolic boundary error, choosing $C$ for the lower bound on $d_c$. Subtract $c_1 L^{-b_*}(s-s_0)\chi(y)$, where $\chi$ is fixed, supported away from the artificial sides and equals one at 1. If a physical wall truncates the support, the resulting supersolution is still positive there. Choose $c_1>0$ small for the remaining strict margin. At the top center comparison contradicts $\beta(1,0)=1$ because $\delta_2>b_*$. This proves the weighted bound and rules out a homogeneous kernel for every sufficiently large $K$, uniformly in degree, period and the lower wall. For each regular problem invert the period map by compactness of the positive-time scalar evolution and the Fredholm alternative. The weighted estimates are independent of the norm of its forward evolution.

\subsection{An affine estimate without loss in the slope}\label{sec:scaff}

On radii $r\le\delta_0 L$ use the same estimates as Section~\ref{sec:normalized} with $r$ for $L$ in the rescaling of the local rectangle only. The frame, microscopic clock and equation \eqref{eq:sc1} are unchanged. On normalizing a remainder to have sup at most 1, write its non-shift source in the microscopic equation as $f_r$. This includes the factor $B/L^2$ on $f/w$, subtraction of the applied affine profile residual (including its shift), and division by the current error bound. If $r^2\|f_r\|_{m,\alpha}\le\epsilon_0$ in unit coordinates and $\epsilon_0\le1$, use $\lambda_{\rm err}=C/r^2$ in \eqref{eq:gr7}--\eqref{eq:gr8}. The shift and its unit derivatives cost $O(L^{-2})$ times bounded unit jets. Thus the estimates persist. In the coordinate $(x-x_c)/r$, time $t/r^2$, the temporal coefficient $B/A_0$ differs from its value at the center by $O(r/L)$. The $L^2$ error multiplying the rescaled time derivative is bounded by the same order. The shift, source and the two defects cost at most $C((r/L)^2+\epsilon_0+r/L)$ in $L^2$, the last term using $\|\mu\|_2\lesssim1/r$. The static primitive costs $O(1/r)$ in the weak errors, and the frame approximation costs $O(L^{-\delta})$. Thus for $r\to\infty,\ r/L+\epsilon_0\to0$, $\beta$ is uniformly approximated on a smaller box by a bounded solution of
$m_c\beta_s-D\beta_{yy}=0$, with $m_c$ in a fixed compact positive range. This follows either by mollification as above or by compactness of the scalar $W^{2,1}_2$ ball, using the weak errors against compact tests. At the true wall use the odd extension of the effective equation only, passing to an odd limit.

Fix $0<\nu<1$. The spatial first-order Taylor polynomial at the center of this heat solution, evaluated at the central time, approximates it on a $\delta$-box to $C\delta^2$ by the interior derivative bounds. Its coefficients are bounded, and the constant vanishes at a wall center. In the original variables this gives the field approximation
\begin{equation}
 A c+[(x-x_c)A+C_1]m_1,\qquad |c|+r|m_1|\lesssim1 .            \label{eq:sc3}
\end{equation}
Indeed the error from the actual $\mu$ tends uniformly to zero and the extra second column costs $O(1/r)$. Choose $\delta<1/8$ so the leading field error is below $\delta^{2-\nu}/4$. Compactness now supplies a radius $r_*$ and a small threshold for $r/L,\epsilon_0$ ensuring one-step error at most $\delta^{2-\nu}$ uniformly. Otherwise let the thresholds decrease to zero and $r_*$ tend to infinity to contradict the preceding limit. A genuine one-sided heat solution satisfies the same Taylor bound at a wall by odd extension.

Take $r_0=\delta_0 L$, $r_j=\delta^j r_0$, $E_j=(r_j/r_0)^{2-\nu}$ and initially normalize by a fixed multiple of $S$ using Section~\ref{sec:normalized}. The accumulated coefficients cost $C,C/r_0$ by the geometric sums, since $1-\nu>0$. The exact lifted residual in the principal evolution is, up to sign,
\[
 r_A c_{\rm sum}+
       [(x-x_c) r_A+k_C]m_{\rm sum}
\]
and the full residual has in addition the shift term $B d_c/L^2$ times \eqref{eq:sc3}. Consequently the source of the remainder \emph{before division by $E_j$} is bounded in local order $m$ by
$C(L^{-2}+(Lr_0)^{-1})$ including the original source. Multiplication by $r_j^2/E_j\le r_0^2$ makes this at most $C(\delta_0^2+\delta_0)$, below the one-step threshold for $\delta_0$ fixed sufficiently small. This keeps the initial radius a fixed fraction of the center, permissible because there is no surviving angular forcing. If a spatial point lies close to the wall, start with wall centers, continue until its distance to the wall is comparable with the radius, and then use one interior recentering as in Section~\ref{sec:affine}. In detail, for last wall radius $r_j\ge 2d_w$ use an interior radius $d_w/2$ about the point. Its ratio to $r_j$ is between $\delta/4$ and $1/4$. Shifting the accumulated constant by the slope times the center change and increasing the error prefactor by $(4/\delta)^{2-\nu}$ pays this one step. For $r_0/2<d_w<r_0$ start directly in an interior box of radius $r_0/4$. For the switch just described put $\rho=d_w/2$. Keep $E_j$ as the initial error of this interior iteration. Its subsequent errors are $E'_i=E_j\delta^{i(2-\nu)}$ with radii $\rho\delta^i$. Then
\[
 \sum_{i\ge0}\frac{E'_i}{\rho\delta^i}
 \le\frac{4}{\delta(1-\delta^{1-\nu})r_0},\qquad
 \frac{(\rho\delta^i)^2}{E'_i}\le r_0^2.
\]
This changes the constant in the slope bound only once and preserves the microscopic source bound on choosing $\delta_0$ after $\delta$. If the distance stays bounded use the one-sided estimate on a fixed larger box.

At a final fixed radius around the evaluation point, the scalar unit estimate gives $O(L^{-2+\nu})$ for the raw remainder in order $m+2$, since its source has the order just obtained. For \eqref{eq:sc3} the frame coordinates are exactly $(c+(x-x_c)m_1,m_1)$ with $R=\zeta=0$ in the ungauged spatial row and covariant time derivative. The resulting estimates are $|\beta|\lesssim S$, $|\mu|+|\beta_x|\lesssim S/L$, and the errors in $R,\zeta,\mu_x,\beta_x-\mu$ are $O(S L^{-2+\nu})$ in their available fixed orders. This step adds no estimate for the raw time derivative of a profile with moving coefficients. Restoring $w$ multiplies the two frame coordinates by $w$ and contributes $O(L^{-2}/\Lambda)$ in the microscopic time derivative of the relative weight. The low and compact estimates are the ordinary equations in their respective units. All arguments apply to each scalar component in a harmonic eigenspace with the same operator. Testing against an arbitrary fixed unit vector and taking its supremum also for the Hölder difference controls the Euclidean multiplicity norm with no dimension cost.

This proves the a priori bound in Proposition~\ref{prop:scalar}. Existence and uniqueness now follow from Section~\ref{sec:circle}, first at the fixed walls. The time derivative of the angular coefficient need have no prescribed sign on the return interval.

\subsection{The retained angular discrepancy}\label{sec:discrepancy}

Use $d_l^0$ in the \emph{linear} radial inverse. Still sample $\alpha_b=\alpha(T_b)$ and $\alpha(T)$ at their actual points in the nonlinear PDE. The residual must therefore include
\begin{equation}
            -(\alpha_b-\alpha_0)\Delta_\Sigma y,\qquad
             y_l=\chi_l^0\widetilde y_l .                        \label{eq:mask5}
\end{equation}
The sign corresponds to subtracting the angular part $-\alpha_0\Delta_\Sigma y$ from the entire physical residual. In particular $\alpha_0$ does not replace $\alpha_b$ in the physical equation. At the low additive end $T_b=x$. Elsewhere at $x\gg1$ the radial primary and the intrinsic geometry give, for $E=s_K w_M$,
\begin{equation}
 \left|\partial_\tau^i\left(\frac{\alpha_b-\alpha_0}{\alpha_0}\right)
                          \right|_{\rm unit}
        \le C_i E\Lambda^{-i}x^{r_{\rm exp}-1}.                   \label{eq:mask6}
\end{equation}
Here $r_{\rm exp}<1$ denotes the growth exponent denoted by $r$ in Section~\ref{sec:radphase}, unrelated to the physical radius. To see this integrate the relative first derivative of $\alpha$ between $x$ and $T_b$, using $(T_b-x)/x$ and its unit derivatives as the small factor. Positive macro derivatives hit this displacement or the intrinsic relative coefficients. The same bound with $x^{r_{\rm exp}-1}$ replaced by 1 suffices on fixed compact transitions. No iterated relative spatial derivative of $T_b$ is needed.

On every participating degree $\nu_l\alpha_0=d_l^0$. Thus the $l$th term of \eqref{eq:mask5}, divided by $x^{-b_s}+d_l^0+\Lambda^{-1}$, is bounded by $C E x^{r_{\rm exp}-1}$ times the unmasked input in the corresponding box, with the compact modification above. This holds also in Hölder quotients on a box meeting the support by comparability of $d_l^0$. For positive macro derivatives use \eqref{eq:mask6} and the time-only differentiated mask, keeping the highest differentiated unknown multiplied by the same small coefficient. Dividing by the input time weight and taking the angular sum gives operator norm $O(s_K)$.
\section{A change of variables through all turning points}\label{sec:contact}

We take a linear correction $y$ on the supplied interval and construct a physical perturbation whose first variation at fixed physical position is $y$. At a turn, the vertical change caused by a translation vanishes to first order. We therefore use both the value and the slope. The map is a contact transformation, meaning that it preserves the differential relation between a graph and its slope.

\subsection{Inversion of the two equations}\label{sec:ctinv}

Use $\vartheta=\phi_0(x)$, $\lambda_b=\lambda(T_b,\tau)$ and the pair $(Q,P_m)(\vartheta,I,\lambda_b)$ of Section~\ref{sec:ovals}, now parametrized by action. In this section $Q_\lambda$ holds the action fixed. Let $q_*$ be the pure oscillator of frequency one starting at its positive turn and $A_0=q_*'$. The zeros of $A_0$ and $P_m$ are the same simple turns with the same orientation. Hence $\mu_c=A_0/P_m$ extends to a positive analytic function, by factoring those simple zeros. Choose $B_I=\mu_c Q_I$ with primitive $B=-a q_*/k$ at $\lambda=0$. Fix the integration constant by keeping this value at a fixed reference action $I_{\rm ref}$ independent of $\lambda$. Set $\Gamma=\mu_c Q_\lambda-B_\lambda$. For the generating function $Z$ impose
\begin{equation}\label{eq:ct}
 \begin{aligned}
 Z&=A_0 T-B,\qquad Z_\vartheta=A_0' T+f_0,\\
 f_0&=-B_\vartheta+\mu_c Q_\vartheta+\Gamma\cdot\lambda_{b,\vartheta}.
 \end{aligned}
\end{equation}
Partial derivatives hold the other arguments fixed. The determinant in $(T,I)$ is
\begin{equation}\label{eq:ctdet}
 \begin{aligned}
 A_0(f_0)_I+A_0' B_I
 &= A_0(-\mu_{c,\vartheta}Q_I+\mu_{c,I}Q_\vartheta+
               \Gamma_I\cdot\lambda_{b,\vartheta})+A_0'\mu_c Q_I\\
 &=-\mu_c^2+A_0\Gamma_I\cdot\lambda_{b,\vartheta}.
 \end{aligned}
\end{equation}
Indeed $P_{m,I}Q_\vartheta-P_{m,\vartheta}Q_I=1$. Since $\lambda_{b,\vartheta}=O(\Theta/x)$, the determinant stays separated from zero uniformly in phase. Differentiating the first equation and using the second gives $U_\vartheta=P_m T_\vartheta$ for $U=Q(\vartheta,I,\lambda_b)$.

Let $Z_0$ denote the base generating function and take
$Z=Z_0+z$, $z=-\mu_0 y$, with $\mu_0$ evaluated at the base. The combination $A_0 Z_\vartheta-A_0' Z$ determines $I$ by \eqref{eq:ctdet}. Recover $T$ from both rows using $A_0^2+(A_0')^2\ge c>0$. With $P_0=U_{b,T}$ one has exactly
\begin{equation}\label{eq:ctinv}
 \eta_c=A_0 z_\vartheta-A_0' z
   =-\mu_0^2 T_{b,\vartheta}(P_0 y_T-P_{0,T}y).
\end{equation}
Here $y_T=y_x/\pi$. In the frame $y=A\beta+C_1\mu_{\rm amp}$, the coefficient of $\beta$ on the right is $O(\Theta/x)$ because $P_0-A=O(\Theta/x)$ with unit derivatives. That of $\mu_{\rm amp}$ is bounded. If the local graph size including its time weight is $Y$, this gives $\eta_c,\delta I=O(Y/x)$. Also
\[
 z+A_0\beta=\mu_0(P_0-A)\beta-\mu_0 C_1\mu_{\rm amp}=O(Y/x),
 \quad z_\vartheta+A_0'\beta
    =\partial_\vartheta(z+A_0\beta)-A_0\beta_\vartheta=O(Y/x).
\]
Thus $\delta T+\beta,\delta T_x,\delta T/x=O(Y/x)$. The two inverse maps and their differences have these bounds in the available unit derivatives by the same formulas. In particular $T_\vartheta$ stays positive. There is no division by a slope at a turn.

\subsection{The normal force}\label{sec:ctforce}

Put $E_c=(\partial_{\vartheta\vartheta}+p q_*^{p-1})Z$. Differentiating \eqref{eq:ct} gives
\begin{align*}
 A_0 T_\vartheta-\mu_c Q_I I_\vartheta
      &=\mu_c(Q_\vartheta+Q_\lambda\cdot\lambda_{b,\vartheta}),\\
 A_0' T_\vartheta+(f_0)_I I_\vartheta
      &=E_c-H_1,\\
 H_1&=(f_0)_\vartheta+(f_0)_\lambda\cdot\lambda_{b,\vartheta}
     +(f_0)_{\lambda_\vartheta}\cdot\lambda_{b,\vartheta\vartheta}-p q_*^{p-1} B .
\end{align*}
The determinant is unchanged. Define the force for the supplied parameters by
\begin{equation}\label{eq:ctS}
 S(I,E_c)=\frac{P_{m,\vartheta}+P_{m,I}I_\vartheta+
                 P_{m,\lambda}\cdot\lambda_{b,\vartheta}}{T_\vartheta}
                     +P_{\lambda_b}(Q).
\end{equation}
At pure parameters $Q=k^a q_*$, $P_m=k^{a+1}A_0$, $\mu_c=k^{-a-1}$, $B=-a q_*/k$, $f_0=(a+1)A_0/k$, whence
\[
 E_c=A_0'(T_\vartheta-1/k)-(a+1)A_0 k_\vartheta/k^2,\qquad
 S=-k E_c/(\mu_c T_\vartheta).
\]
Thus $S(I,0)=0$ throughout the action interval, and $|S_E|$ is bounded below there.
At the radial base, $Z_0=A_0 T_b-B$. In the second equation of \eqref{eq:ct} put $f_0=f_0(\vartheta,I,\lambda,\lambda_{\vartheta})$. Direct differentiation gives
\[
 E_{c,0}=A_0'(T_b)_\vartheta+
 \partial_\vartheta^{\rm tot} f_0-p q_*^{p-1} B .
\]
The total derivative includes the derivatives of $I,\lambda$ and of the independent argument $\lambda_\vartheta$, multiplied in the last case by $\lambda_{\vartheta\vartheta}$. The bare position has disappeared because $A_0$ solves the variational equation. At the frozen pure parameters $(T_b)_\vartheta=1/k_b$, $I_\vartheta=0$, $\lambda=\lambda_\vartheta=\lambda_{\vartheta\vartheta}=0$ the right side is zero for every $k_b$ in the band, by substitution of $f_0=(a+1)A_0/k_b$, $B=-a q_*/k_b$. The radial bounds on the measured pair and parameters thus give $E_{c,0}=O(\Theta)$, with the same factor times $\Lambda^{-i}$ at positive macro order $i$. This proves that the base lies in the uniform neighborhood where $|S_E|\ge c$ by the pure formula of \eqref{eq:ctS}.

At the displaced point add $\sum_l(\lambda_l(T)-\lambda_{b,l})Q^l$ to $S$. At fixed $\vartheta$, $\lambda_b$ stays fixed, so $B_I=\mu_c Q_I$ and $\mu_c P_m=A_0$ give
\[
 \mu_0(\delta U-P_0\delta T_{\rm lin})=-\delta Z=\mu_0 y .
\]
Thus the variation at fixed physical position is $y$. Sampling the force at the displaced position adds $\delta T_{\rm lin}\partial_T S_0$ to $L_{\rm sp}y$. Subtracting the variation of the explicit coefficient increment above gives
\begin{equation}\label{eq:ctlin}
 S_E\delta E_c+S_I\delta I_{\rm lin}
  =L_{\rm sp}y+\delta T_{\rm lin}
        \left(\partial_T S_0-\sum_l\lambda_{l,T}U_b^l\right),
 \qquad L_{\rm sp}=L_b-(C_d/\pi)\partial_x ,
\end{equation}
where $S_0=F_b-C_d U_{b,T}$ and $\delta E_c$ is linear in $z$. This relation expresses $\delta E_c$ in the spatial remainder and the two frame coordinates. The coefficients of $R,\beta,\mu_{\rm amp}$ are respectively $O(1),O(\Theta/x),O(\Theta)$ by \eqref{eq:rowbounds}, the bounds on $C_d$ and the estimate $S_I=O(\Theta)$.

For a rotation $\Omega_i$ and the time derivative at fixed realized position, differentiating \eqref{eq:ct} gives
\[
 U_\tau|_T=\mu_c^{-1}(-Z_\tau+\Gamma\cdot\lambda_{b,\tau}),\qquad
 \Omega_i U|_T=-\Omega_i Z/\mu_c=(\mu_0/\mu_c)\Omega_i y .
\]
Thus the normal residual divided by $j_b=j(T_b)$ is
\begin{equation}\label{eq:ctnormal}
 \frac{-Z_{0,\tau}-z_\tau+\Gamma(I)\cdot\lambda_{b,\tau}}{j_b\mu_c(I)}
 -\frac{j(T)}{j_b}\left[S(I,E_c)+\sum_l(\lambda_l(T)-\lambda_{b,l})Q^l\right].
\end{equation}
The linear part of the sampled physical residual includes $\delta T_{\rm lin}\partial_T r_b$. We keep it as a source. Only the geometric coefficients are sampled at a displacement in their relative complex disks. All supplied cutoffs are evaluated on the real label.

\subsection{Joining the transformation to ordinary addition}\label{sec:ctcompact}

On a fixed compact transition $[3R,4R]$ first take the real base physical position $X=T_b$ as independent variable and $v=y_X=y_x/\pi$. For the formal derivative $z_\vartheta=-\mu_{0,\vartheta}y-\mu_0 T_{b,\vartheta} v$ the two equations give
\[
 \mu_c(dU-P_m\,dT)=-dZ+Z_{\vartheta,{\rm formal}}\,d\vartheta
                  =\mu_0(dy-v\,dX).
\]
Time and angle on the sphere are parameters in this differential. The first variation at a fixed physical position is $(y,v)$. To use the same construction later on a smooth base $b(X)$, take $s=\mu_0/\mu_c$ and denote the transformed slope by $P$. 
Define
\[
 B(X,T)=\sum_{i=0}^2 b^{(i)}(X)(T-X)^i/i!,\quad
 Y=U-B,\quad Q=P-B_T,\quad S=Y-Q(T-X).
\]
Here $B_X=b'''(X)(T-X)^2/2$ is a partial derivative. At zero $T=X$, $Y=Q=0$ and $(\delta Y,\delta Q)=(y,v)$, so use $Q$ instead of $v$ as an independent variable. Then
\[
 S_Q=-(T-X),\quad S_y=s,\quad S_X=Q-sv-B_X.
\]
For a smooth cutoff of the real label put $S_\chi=y+\chi(S-y)$, then set
\[
 T=X-S_{\chi,Q},\qquad
 v=(Q-S_{\chi,X}-B_X(X,T))/S_{\chi,y},\qquad
 U=B+S_\chi+Q(T-X),\quad P=B_T+Q .
\]
Since $S-y$ and $B_X$ vanish to second order in the jets, the middle equation has derivative one in $Q$ at zero and defines $Q$ analytically in the jets on a uniform small ball on compact sets with the given uniform smooth bounds. At $\chi=0$ the map is exactly additive, at $\chi=1$ it reproduces the high map. Differentiation gives
$dU-P\,dT=S_{\chi,y}(dy-v\,dX)$
and at fixed realized coordinate
$U_\tau=S_{\chi,y}y_\tau|_X+S_{\chi,\tau}+B_\tau$
where the last two terms are explicit partial derivatives holding the arguments fixed. The rotation identity has the same form. No second time derivative of the unknown was introduced. Reserve the finite extra base derivatives before fixing the earlier jet orders.
Convert back to the supplied coordinate after this interpolation. The formulas use two spatial derivatives, also for a second angular derivative at fixed physical point, and only one time derivative of the correction. A displacement of the upper wall stays inside the padded interval. We impose no slope condition there.

\section{Solving with an angular cutoff}\label{sec:angprod}

Write $\mathcal G_{k;l},\mathcal F_{k;l}$ for the response and source spaces of Section~\ref{sec:scgraph} in degree $l$, including the indicated box divisors but no angular weight. Use the scalar bound in the norms
\[
 \|h\|_{\mathcal G_k}
    =\sum_l e^{r_a l}(1+l)^s\|\Pi_l h\|_{\mathcal G_{k;l}},
 \qquad
 \|f\|_{\mathcal F_k}
    =\sum_l e^{r_a l}(1+l)^s\|\Pi_l f\|_{\mathcal F_{k;l}},
\]
where $\Pi_l$ is the degree projection. In dimension one take the two rays without an angular weight. The only terms that may cost two unscaled rotations will have inputs in the band of the angular cutoff. They can have output at any degree, including zero. We first prove a product estimate that takes this cancellation into account.

\subsection{Two angular derivatives on a product}\label{sec:products}

For $d\ge2$ write $\nu_l=l(l+d-2)$ on $\Sigma=S^{d-1}$, and use the distinct degree projector $\Pi_l$. In dimension one the term to estimate vanishes. Let $B$ be a unit box in the high chart, including one-sided wall boxes. Use the local parabolic $C^{k,\alpha}$ norm with values in $L^2(\Sigma)$, denoted by $|\cdot|_B$, with time measured in the central microscopic unit. The radial and time variables are parameters for this angular decomposition. Fix $r=r_a>0$ strictly below the radius from Lemma~\ref{lem:free}, $s>d/2$. Write
\[
 |v|_{\mathcal A}=\sum_{j\ge0} e^{r j}(1+j)^s
                  \sup_B|\Pi_j v|_B .
\]
Additional positive weights on the input can be divided out at box centers, provided the output is charged their product. In particular $w_M^q\le C^{q-1}w_M$ for $q\ge1$. Use the actual high source weight
\begin{equation}
 D_l(B)=x_B^{-b_s}+\Lambda^{-1}+d_l(B),\qquad
 d_l(B)=\frac{\alpha_0}{A_*}\operatorname{cap}(\nu_lA_*),
                                                               \label{eq:prod1}
\end{equation}
where $d_l=d_l^0$ and both coefficients on the right are at the center. We use $\alpha_b\asymp\alpha_0$ and the following bounds.

\begin{itemize}

\item $0<\alpha_b\le CA_*$, $A_*\le C/\Lambda^2$, $|\alpha_b|_B\le C\alpha_b(B)$ with the scalar version of the norm. The cap is smooth, equals the identity near zero, and is bounded above and below by positive multiples of $\min(t,1)$ for $t\ge0$. The cap in Section~\ref{sec:mask} equals the identity throughout the support of the mask.
\item For a factor $v_j$ of pure degree $j$ carrying a rotation word, its support in a box requires $A_*(B)\nu_j\le C_1$. This holds for any term of the masked variable $\chi_j^0(\tau)\widetilde y_j$, also after taking fixed ordinary macro derivatives, by the logarithmic derivative bounds on $A_*$ across a box. It need not hold for the unmasked source or output. No comparison between $A_*$ at remote times is used.

\end{itemize}

For $q$ factors let $R_i$ be a word of length $m_i$ in the unscaled infinitesimal rotations, with $\sum m_i=2$. Then, with constants independent of $q$, $\Lambda$, the endpoint, degree cutoff and duration of the time circle,
\begin{equation}
 \sum_l e^{rl}(1+l)^s
 \sup_B\frac{\big|\Pi_l(\alpha_b\prod_{i=1}^q R_i v_i)\big|_B}
                 {D_l(B)}
 \ \le\ C_r C_2^q\prod_{i=1}^q |v_i|_{\mathcal A}.              \label{eq:prod2}
\end{equation}
A bounded radial coefficient with its chosen local jets costs its own uniform bound. Coefficients bounded by $C^q$ are thus allowed. The constant $C_r$ is incurred once per product.

Fix all input degrees $j_i$ in a term. Put $N=\sum j_i$ and $M=\max_{m_i>0}j_i$. Terms differentiating an angular constant vanish, so $M\ge1$. Rotation preserves the individual eigenspace and has norm at most $\sqrt{\nu_{j_i}}$ there by the sum of squares identity. The combined cost is at most $C_d M^2$. Every output has $l\le N$. We claim the following scalar bound, uniform over the boxes where the term can occur:
\begin{equation}
 e^{-r(N-l)}\frac{\alpha_b(B) M^2}{D_l(B)}\le C_r .              \label{eq:prod3}
\end{equation}
Indeed if $l\ge M/2$, then $\nu_l\ge M^2/4$ and $A_*(B)M^2\le C_1$. Consequently
\[
 d_l(B)\gtrsim
 \frac{\alpha_0(B)}{A_*(B)}
 \min(A_*(B)M^2/4,1)\gtrsim\alpha_b(B) M^2 .
\]
This remains true past the plateau and when the largest undifferentiated degree is much larger than $M$. If $l<M/2$, then $N-l\ge M/2$ and $D_l(B)\ge\Lambda^{-1}$, so the left hand side of \eqref{eq:prod3} is at most
\[
 C\Lambda^{-1} M^2 e^{-rM/2}
       \le C_r/\Lambda.
\]
This includes the output $l=0$. In particular the argument gives a spare factor $\Lambda^{-1}$ for this second range and uses no lower bound on the nonzero output frequency.

For the rest of the norm consider any two pure degrees $i,j$ and write $b=\min(i,j)$. The harmonic decomposition of the product uses at most $2b+1$ output degrees, all $\le i+j$. For example restrict homogeneous harmonic polynomials to the sphere and use their decomposition by powers of $|x|^2$. Each application of the ambient Laplacian contracts one gradient in each factor since both factors are harmonic, and it vanishes after more than $b$ contractions. The addition formula, or rotation invariance of the diagonal reproducing kernel and the dimension of the harmonic space, bounds the sup of a pure degree $b$ by $C_d(1+b)^{(d-2)/2}$ times its $L^2$ norm. Hence for each possible output the norm of its projection of the product is bounded by $C_{k,\alpha,d}(1+b)^{(d-2)/2}$ times the two input norms. The same estimate holds for differences in the radial and temporal variables by the ordinary product difference. The ratio of the output polynomial weight to the two input weights is bounded by $2^s(1+b)^{-s}$. Summing over all possible outputs costs a fixed constant since $s>d/2$. This proof places the parameter supremum inside each output norm. It never sums orthogonal squares taken at distinct parameter values.

For the $q$-fold product, multiply in a fixed order and decompose at each step. On each path from the input degrees to the last output use \eqref{eq:prod3} \emph{once}, exploiting precisely the exponential ratio of the final weight to the product of the input weights. The remaining polynomial and projection bounds sum successively by the two-factor inequality above, with cost at most $C_2^q$. Since \eqref{eq:prod3} is uniform in the box, the same argument takes the supremum separately for each degree with the actual denominator \eqref{eq:prod1}. Summing over the input degrees proves \eqref{eq:prod2}. If masks at different times are compared in a Hölder difference, every participating degree lies in the enlarged band at that box center. This is enough for \eqref{eq:prod3}. No kernel commutation assertion is needed.

\subsection{Angular terms in the displaced equation}\label{sec:angsource}

Work on the upper plateau of the radial approximation with $\vartheta=\phi_0(x)$, $y=\chi^0\widetilde y$. In \eqref{eq:ct} use $Z=Z_0-\mu_0 y$. Set $s_c=\mu_0/\mu_c$, $a_c=\alpha(T)/\alpha_b$. At fixed supplied label, $T-T_b$ and $s_c$ are analytic functions of $(y,y_x)$, with $s_c=1$ at zero. In the difference of the contact equations the bare terms $A_0T_b,A_0'T_b$ cancel. The uniform determinant \eqref{eq:ctdet} and the uniform radius in the relative Bessel coordinate give a common small polydisc in the jet variables with bounded coefficients, including the prescribed unit derivatives. The same applies to $a_c$, $T_x^{-1}$ and $(s_c)_x$ on adding the variable $y_{xx}$, since the base $\pi$ is bounded below. For the ratio $a_c$ one uses the relative estimates for $\alpha$ in Section~\ref{sec:bessel}. The coefficients are radial. At fixed supplied label positive macro derivatives of these coefficient maps cost $\Lambda^{-i}$ from the actual radial estimates. In particular $T_{b,\tau}$ enters composites of the sampled radial coefficients multiplied by a relative radial derivative. The differentiated radial row itself has the estimates of Section~\ref{sec:rows}.

For each rotation the exact angular contact identity at fixed realized position is $\Omega_i U|_T=s_c\Omega_i y$. Consequently, after taking the linear part out of the residual, the full high angular nonlinearity including the coefficient displacement is
\begin{equation}
 -\alpha_b\sum_i\left[
  (a_c s_c-1)\Omega_i^2 y
  +a_c(\Omega_i s_c)\Omega_i y
  -a_c\frac{\Omega_i T}{T_x}
       ((s_c)_x\Omega_i y+s_c\Omega_i y_x)\right].                 \label{eq:prod4}
\end{equation}
This is an exact expression in the supplied chart. $\Omega_i s_c$ and $\Omega_i T$ are analytic coefficients times $\Omega_i y,\Omega_i y_x$ by the chain rule. Every Taylor monomial in \eqref{eq:prod4} contains at least two jet factors, exactly two rotations and at most two radial derivatives per factor. In particular a rotation on $y_{xx}$ is not needed to differentiate the displayed coefficient functions in angle. A source jet of parabolic order $k$ consumes at most order $k+2$ of $y$. The \emph{full} term \eqref{eq:prod4}, without isolating a formal principal translation term, obeys \eqref{eq:prod2} on the stated ball. For clarity the radial coefficient jets of degree $q$ are bounded by $C_3^{q+1}$ by the Cauchy formula on a smaller fixed jet polydisc, using the uniform bounds through the finite space-time orders. Additional counts polynomial in $q$ due to the finite derivatives can be included in $C_3^{q+1}$. Taylor summation now gives
\begin{equation}
 \|\mathcal N_{\rm ang}(y)\|_{\mathcal F_k}\le C\|\widetilde y\|_{\mathcal G_k}^2,
 \quad
 \|\mathcal N_{\rm ang}(y)-\mathcal N_{\rm ang}(y')\|_{\mathcal F_k}
  \le C(\|\widetilde y\|_{\mathcal G_k}+\|\widetilde y'\|_{\mathcal G_k})
                       \|\widetilde y-\widetilde y'\|_{\mathcal G_k}.    \label{eq:prod5}
\end{equation}

The norms include the analytic weight at radius $r$ and the prescribed box-center weights. The second inequality uses a product difference with the same mask on the difference factor. On any fixed compact transition the denominator is bounded below and $\sqrt{A_*}\Omega$ on masked inputs is bounded, which suffices for the same estimate. On the low additive portion the genuine Laplacian is linear, with radial coefficient, so there is no corresponding nonlinear angular term. Dependence of the ordinary low lift on angle belongs to the nondifferentiated reaction and the known source.

\subsection{The normal Taylor remainder}\label{sec:normerr}

Use the same analytic degree sum and source order throughout. Write $\Theta=x^{-b_0}$ and recall $\nu<b_0-b_s$ and $\nu<1-b_0$.

Write $Y$ for the local graph size, including the factor $w_M$. By \eqref{eq:ctinv} and the two radial rows, the scalar variable of the action inversion is $O(Y/x)$. In the two displacement rows the terms linear in $(z,z_\vartheta)$ are separated explicitly. All nonlinear dependence in those rows is through the action, hence
\[
 \delta I=O(Y/x),\qquad \delta T=O(Y),\qquad
 \delta I-\delta I_{\rm lin},\ \delta T-\delta T_{\rm lin}
                    =O(Y^2/x^2).
\]
These bounds in the analytic sum follow by the small-ball power series argument of Section~\ref{sec:products} with no angular derivatives. To control the remaining linear variable $\delta E_c$, use \eqref{eq:ctlin}. The raw spatial row is $R_A\beta+K_{\rm std}\mu_{\rm amp}+R$, which has norm $O(Y(\Theta x^{-2}+x^{-2+\nu}))$. Removing the drift adds $O(Y x^{r_{\rm exp}-2})$, and the sampling term costs $O(Y\Theta/x)$ since $S_0=F_b-C_d U_{b,T}$ and $(\lambda_l)_T=O(\Theta/x)$. The derivative $S_I$ is $O(\Theta)$ on the base by the preceding all-action vanishing. Hence
\[
 |\delta E_c|\lesssim Y\Theta/x,\qquad
 |z_\tau/j_b|\lesssim Y x^{-2+\nu}\lesssim Y\Theta/x .
\]

The latter uses the actual time row, $bF\partial_\tau\xi$ at order zero, with the extra term from the mask derivative bounded by $C Y x^{-2}/\Lambda$.

In the exact divided normal expression \eqref{eq:ctnormal} use the variables $u=(\delta I,\delta T/x)$ and $v=(\delta E_c,z_\tau/j_b)$. The relative sampling map $j(T_b+xu_2)/j_b$ has bounded derivatives of the required orders on a uniform small disk. The sampled lower coefficients and their relative derivatives cost $O(\Theta)$ there. With $v=0$ the divided expression is $O(\Theta)$ uniformly for all small $u$. For $S$ this follows from the pure all-action identity, for the time numerator from $(T_b)_\tau/j_b=O(x^{r_{\rm exp}-2})$ and the slow parameter estimates, and for the remaining terms from the coefficient bounds. Thus derivatives in $u$ alone are $O(\Theta)$ by analyticity, including the first derivative. All mixed derivatives needed are bounded. These assertions retain $\Lambda^{-i}$ upon positive coefficient differentiation by the radial estimates at fixed supplied angle. Taylor expansion followed by multiplication by $j_b$ gives
\[
 C x^2\{\Theta(Y/x)^2+(Y/x)(Y\Theta/x)+(Y\Theta/x)^2\}
       \le C'Y^2\Theta
\]
for the normal nonlinear error. The first-order terms in the nonlinear parts of $u$ satisfy the same estimate. Here $x^{-2+\nu}\le\Theta/x$ was imposed before estimating. Dividing by $D_l(B)$ is now harmless for \emph{every} output degree since $\Theta\le x^{-b_s}$. Taking a difference or a positive derivative gives the bounds in \eqref{eq:prod5} and its time differentiated version below by differentiating the convergent products. The linear sampling term $\delta T_{\rm lin}\partial_T r_b$ is still present. It is bounded by $C s_K$ times the graph size in the same source norm because the radial residual and its first unit derivative have weight $s_K w_M x^{-b_0}$. No derivative is taken on the output harmonic projection.

On a fixed regular transition the contact formulas of Section~\ref{sec:ctcompact} give an analytic function of the two spatial jets, the first time derivative and the two weighted angular derivatives, including mixed first derivatives. All base spatial derivatives entering the Taylor polynomial there are evaluated at the supplied label. The radial dependence of the background on the transition where the contact displacement is nonzero is that of the actual radial primary, and the external lift is absent there. Below this region the chart is additive. The source weight is bounded below on a compact collar, so that two rotations can be paid by the input masks with their factor $\alpha_b$. At small $x$ the genuine nonlinear Taylor products have at least two increments. Their ratio to $F_l=(1+j/x^2)x^{\sigma'}$ is bounded by $C(1+j)x^{2\sigma'}/F_l$ times the squared local size after removal of $x^{\sigma'}$. Indeed $(t/M_0) g^{a(k-1)}\le C(1+j)$ for $1\le k\le p$, by splitting at $g=1$, and the lift is bounded in the analytic sum. The linear change of the ordinary lift has the additional small factor of Section~\ref{sec:low} since its highest power in $g^aU_b$ is $p-2$, with coefficient $(t/M_0)g^{a(p-2)}$, bounded by $C\Lambda^{-a}u^{a/2}$ on $x\le1$ by the Mills estimate, retaining a positive power of $x$ for the log at zero. For degree one in the expansion of the reaction the constant coefficient costs $t/M_0$. The source term for the varying background itself uses the exact subtraction in \eqref{eq:normal}, so no negative power of $g$ multiplying a constant survives on this low interval. The bounds remain valid for unit derivatives and positive macro derivatives with the given radial and ordinary lift estimates.

\subsection{A single finite equation}\label{sec:finiteang}

On each finite circle let $\Pi$ project onto a finite set containing the union of all degrees in the support of any $\chi_l^0$ or its derivatives. Such a set exists because $A_*$ has positive minimum. Take both rays in dimension one. Write $\mathcal L_{\rm cap}$ for \eqref{eq:capped} divided by $b$ and define $F_{\rm nl}$ by subtracting the linear operator with angular coefficient $\alpha_0$ from the entire sampled residual at $y=\chi^0\widetilde y$. In particular $F_{\rm nl}$ contains \eqref{eq:mask5} as well as \eqref{eq:prod4}, the sampled radial source and the actual change of lift. Evaluate all products before projecting the output. Solve
\begin{equation}\label{eq:projeqn}
 \mathcal L_{\rm cap}\widetilde y=-\Pi F_{\rm nl}(\chi^0\widetilde y).
\end{equation}
The scalar inverse and \eqref{eq:prod5} give a contraction on a fixed sufficiently large multiple of $s_K$, for $K$ sufficiently large. Indeed the constant part costs $C s_K$, the sampling and low linear changes cost $C s_K$ in operator norm, and all remaining terms have Lipschitz norm $C R$ on a ball of radius $R$ by \eqref{eq:prod5} and Section~\ref{sec:normerr}. Weighted summation over the output degrees commutes with the application of the diagonal inverse since its bound is uniform per degree in the weight \eqref{eq:prod1}.

This gives a real solution by conjugation invariance. Take the contraction at the largest required even order $m_0$ before choosing $K$. Section~\ref{sec:ctinv} gives positive $T_\vartheta$ uniformly and allows the upper endpoint to move inside the padding.

\subsection{Time derivatives in the radial frame}\label{sec:angjets}

Work before the two singular limits and at one finite set of unknown degrees as in Section~\ref{sec:finiteang}. The derivative of the equation of each unmasked coefficient is taken on the full time circle. All norms below can be summed with the given fixed exponential times polynomial degree weight. The graph norm is that of Section~\ref{sec:scgraph}. Use $m_j=m_0-2j\ge4$. Take the initial raw order $m_0$ large enough for every retained $m_j$, with a margin for extraction.

Let $F=(A,C_{\rm std})$, $F_1=(A_x,C_{{\rm std},x}+A)$, $\mathcal M$ the two rows and $s=\mathcal M^{-1}(0,1/a_b)^t$, $a_b=\pi^{-2}$. For the unmasked coefficient $h$ let $\xi=(\beta,\mu)^t=\mathcal M^{-1}(h,h_x)^t$, $u_j=\partial_\tau^j\xi$, $y_j=F u_j$. Distinguish $u_j$ from the frame coordinates of $\partial_\tau^j h$.

Take the wall adjustment of $C_{\rm std}$ throughout. Write
\[
 R_F=(L_b A,L_b C_{\rm std}+2a_b A_x+d_b A),\quad
 R=L_b h-R_F\xi,\quad E_F=bF_\tau-R_F+b d_l F .
\]
The unmasked equation gives, for $f=-\Pi_l F_{\rm nl}$,
\begin{equation}\label{eq:radrow}
 R=b F\xi_\tau+E_F\xi-b f .
\end{equation}
Define
\begin{align*}
 \mathcal D_j&=\sum_{i=1}^j \binom{j}{i} F(\partial_\tau^i s)\partial_\tau^{j-i}R,\\
 \mathcal C_j&=\sum_{i=1}^j \binom{j}{i} a_b F_1(\partial_\tau^i s)\partial_\tau^{j-i}R
                +a_b\partial_x \mathcal D_j+d_b\mathcal D_j .
\end{align*}
We have

\[
 y_j=\partial_\tau^j h-\sum_{i=1}^j\binom{j}{i}F^{(i)}u_{j-i}.
\]
The first term has raw order $m_j+2$. Each other term has order at least $m_{j-i}+1\ge m_j+3$ with the inductive bounds. Directly from $\xi_x=(\mu,0)^t+sR$,
\[
 (y_j)_x=F_1u_j+\mathcal D_j,\quad
 L_b y_j=R_F u_j+R^{(j)}+\mathcal C_j ,
\]

where $\mathcal D_j,\mathcal C_j$ account for differentiation of the inverse row. Differentiating \eqref{eq:radrow} cancels the top coefficient $E_F+R_F$ against $bF_\tau+bd_l F$. Thus
\begin{equation}\label{eq:angtime}
\begin{aligned}
 (L_b-b\partial_\tau-bd_l)y_j
 &=\sum_{i=1}^j \binom{j}{i}(bF)^{(i)}u_{j-i+1}\\
 &\quad+\sum_{i=1}^j \binom{j}{i} E_F^{(i)}u_{j-i}-(bf)^{(j)}+\mathcal C_j .
\end{aligned}
\end{equation}
In particular no derivative $R^{(j+1)}$ occurs. The two errors $\mathcal D_j,\mathcal C_j$ have orders at least $m_j+2,m_j+1$ respectively, by $m_{j-i}\ge m_j+2$ for each $i>0$. The positive derivatives of $s$ cost $O(\Theta\Lambda^{-i})$ by the two rows, \eqref{eq:rowbounds} and the formula for $\pi$. At their respective orders both errors are thus bounded by

$C_j E\Lambda^{-j}\Theta x^{-2+\nu}$.
After division by $b$, $\mathcal C_j$ fits the high weight $x^{-b_s}$ since $\nu<b_0-b_s$. Inverting the two rows recovers $u_j$ from $y_j,(y_j)_x-\mathcal D_j$. The correction to either component is of the same size as $\mathcal D_j$. Recover $R^{(j)}$ from the second identity, including $\mathcal C_j$. Finally
$b F u_{j+1}=b\partial_\tau y_j-b F_\tau u_j$. This expression uses just the microscopic time row of the current graph. The macro derivative of weight $j+1$ is not an additional unknown. The component with a wall condition is $\beta(N)=0$ for all $\tau$, hence $y_j(N)=0$. In the fixed compact transition blend this equation to the raw differentiated one, whose difference in the field is the lower sum above. Spatial commutators cost only derivatives of this lower sum in a bounded interval.

For the linear derivatives on the right side of \eqref{eq:angtime} the coefficient of the only current row after division by $b$ has size
\[
   C_j(\Lambda^{-2}+\Theta/\Lambda).
\]
Dividing by $x^{-b_s}+d_l+\Lambda^{-1}$ costs at most $C_j/\Lambda$ in total. For the lower terms use \eqref{eq:rowbounds} on $u_{j-i}$, whose second component has the extra $x^{-1}$. This gives $O(E\Lambda^{-j}\Theta)$. In derivatives of $b F_\tau$ one gains at least one further $\Lambda^{-1}$, and those of $b d_l F$ retain $d_l$. In the terms with $i\ge2$ derivatives of $bF$ times $u_{j-i+1}$ the index of that row costs a further $\Lambda^{-1}$ after multiplying the rates. At low labels the ordinary differentiated equation suffices. Its coefficients at positive time order $i$ have the same $\Lambda^{-i}$ gain relative to the singular scales, including the mobility factor $j_{\rm mob}/x^2$ in the physical low source. The differentiated time coefficient can be left on the source side since $b^{(i)}/b=O(\Lambda^{-i})$ there and $b\partial_\tau h$ in the microscopic norm is paid by the second-order spatial scale. In particular the term with $i=1$ times the current raw value is absorbed. These estimates concern the actual capped equation on the fixed regular cylinder.

Let $\widetilde y$ be the unmasked variable, and use the derivative of the \emph{same} periodic solution in the two radial coordinates of \eqref{eq:radrow}. Denote its covariant variable at order $i$ by $y_i=F u_i$, $m_i=m_0-2i\ge4$. At the top derivative the raw jet has the exact form
\[
 \partial_\tau^i(\chi^0\widetilde y)
       =\chi^0y_i+
       \sum_{a+b+c=i,\ c<i}
          \frac{i!}{a!\,b!\,c!}\,
          (\chi^0)^{(a)} F^{(b)}u_c .
\]
Each lower term uses at most $m_i+2$ raw orders. Indeed $m_c+1\ge m_i+3$ for $c<i$. Derivatives on the mask retain the cap support and gain $\Lambda^{-a}$, and derivatives on $F$ gain $\Lambda^{-b}$. Here $(a,b,c)$ are only indices of the product formula. In the low region use the ordinary time derivative. The correction on restoring the compact transition is a lower derivative term.

Apply $i$ time derivatives to \eqref{eq:prod4} at fixed supplied label. Any term involving $y_i$ has another small factor at undifferentiated order. In every term with no $y_i$ the powers of $\Lambda^{-1}$ multiply to at least $\Lambda^{-i}$. Estimates \eqref{eq:prod2}--\eqref{eq:prod3} still apply, as the two rotated factors are masked or differentiated masked inputs. In particular no derivative at the next macro order is required for the angular equation. Writing $B_i=\|y_i\|_{\mathcal G_{m_i}}$ and assuming $B_j\le C_j s_K\Lambda^{-j}$ below $i$ gives
\begin{equation}
  \|\partial_\tau^i\mathcal N_{\rm ang}\|_{\mathcal F_{m_i}}
       \le C_i\big(s_K B_i+s_K^2\Lambda^{-i}\big).              \label{eq:prod6}
\end{equation}

At order $i$ the same proof uses \eqref{eq:angtime}, recovery of $R^{(i)}$, and $b F u_{i+1}$ as in \eqref{eq:radrow} and the recovery above. Every linear estimate then has $Y$ replaced by $w_M(B_i+C_i s_K\Lambda^{-i})$ if the lower induction bounds hold. In this statement \eqref{eq:ctlin} is differentiated as a coefficient identity at the fixed supplied angle. Differentiating a separately sampled wave at a fixed physical position would not give the same estimates.

For the normal Taylor remainder the variables are $\delta I,\delta T/x,\delta E_c,z_\tau/j_b$ in \eqref{eq:ctnormal}. The first two retain one $x^{-1}$ by the contact rows. The next uses the linear identity \eqref{eq:ctlin}, hence the current $R^{(i)}$ and the corrected $u_i$, and the last uses $b F u_{i+1}$ as above. The Hessian restricted to the action and relative displacement block is $O(\Theta)$ with positive derivatives $O(\Theta\Lambda^{-i})$ by the pure all-action vanishing in \eqref{eq:ctS} and the moving parameter bounds. Thus in every differentiated product of the normal Taylor bound of Section~\ref{sec:normerr} a term containing the current highest graph still has another factor $O(s_K)$, and all terms without it cost $O(s_K\Lambda^{-i})$ in the source norm. The sampled radial residual term is retained, with its small radial derivative. The compact part uses the finite Taylor contact map. The low terms use the bounded lift and the true low weight.

Combining the source estimates and using Proposition~\ref{prop:scalar} in \eqref{eq:angtime} on this same circle gives

\[
 B_i\le C_i\{s_K\Lambda^{-i}+(s_K+\Lambda^{-1})B_i\}.
\]

At every fixed wall and finite period the raw differentiability follows from the high initial regularity. Apply the scalar estimate to the actual differentiated equation and absorb successively for the fixed list. No selection of a fixed point at a smaller analytic radius or different derivative order occurs. The wall trace of $y_i$ is zero by the wall-adapted second column. All products above are one-sided ordinary jet products at the wall, so nonzero transverse coordinate there is allowed.

Take $K$ large for this finite list and absorb. Restore the raw derivative by the lower sum of \eqref{eq:radrow} and its differentiated frame. Its unprojected raw order is $m_j+2$. The graph bounds with the indicated spatial gains refer to $y_j$ and the corresponding $u_j,R^{(j)}$, not to an arbitrary new projection of $\partial_\tau^j h$.

\subsection{The residual of the full equation}\label{sec:tail}

At the supplied label the full linear operator commutes with the time-only mask except for $(\chi^0)'\widetilde y$, and agrees with the capped linear operator on its support. Therefore
\[
 r_{\rm mask}=(1-\chi^0)F_{\rm nl}
                        +(\chi^0)'\widetilde y
\]
exactly. This includes the generated degrees outside the unknown band. On the genuine time interval the remaining modes satisfy $l\gtrsim\Lambda/\sqrt u$, also after fixed positive derivatives. For every fixed $t$ the inequality
\[
 (1+l)^t e^{-rl}\le C_{r,t} e^{-rl/2}
\]

pays the angular derivatives in an ordinary norm. For $l$ on that support $D_l$ is bounded and is separated from zero high whenever $\alpha_b/A_*$ is bounded below, as on the genuine high label range. For $\chi'$ one also has the $\Lambda^{-1}$ floor. The low source retains its genuine weight. On a unit box use the comparable values of $u$ over that box when locating the support. Thus the tail in ordinary norms is $O(e^{-c_b\Lambda/\sqrt u})$ with the source weight and a fixed $c_b>0$ independent of the selected finite derivative count. This is an ordinary norm estimate. The same conclusion at the unchanged \emph{analytic} radius would already fail for a single exponential-weight-normalized omitted harmonic.
\subsection{A common limit on the physical interval}\label{sec:joint}

To take the two limits we spell out the uniformities in this argument. Use $c_*=c_w=a/16$, $\nu\le b_0/8$ and the exponents of Section~\ref{sec:radphase}. Use $\sigma'=3/4$ down to the end of the first real corrections and $\sigma=11/20$ from the later transition onwards. The analytic radius of the free background is fixed before choosing the number of derivative orders.

At fixed $K$ use a lower wall $d_j=K^{-1}e^{-j}$ and a time circle with effective parameter equal to $\tau$ on $[-j,S_{\rm ext}]$. Construct it by the smoothed reflected segment in Section~\ref{sec:circle}. Include a genuine top slightly above the final needed one. Put $u_{\rm eff}=\exp(\tau_{\rm eff}/M_0)$ and $w_M=u_{\rm eff}^{c_w}$. Their positive derivatives of order $i$ cost their own value times $C_i\Lambda^{-i}$. One has $u_{\rm eff}\le C$, and each circle has $\min u_{\rm eff}>0$ with no uniform lower bound required. The source lift and the coefficient of the known polynomial background are sampled at the effective time. The differential operator on the unknown always uses the circle parameter. The lift identity is claimed on the genuine interval only.

Choose the upper static zero $N\asymp K^\gamma$ with the fixed physical margins of the construction, the radial end at a strictly larger fixed factor and the subsequent working wall at a strictly smaller factor. The stationary energy and bounded distances between consecutive zeros at high labels allow these choices along the same shot sequence. Use all distinct degrees $l\ge0$ with
\[
 \nu_l\min_{\rm circle} A_*\le2d_a,\qquad
 A_*=\frac{t_*u_{\rm eff}}{M_0 r_s^2},\quad \nu_l=l(l+d-2).
\]
This finite set contains every mask and differentiated mask on the circle, including both sides of the return. Here $d$ in $\nu_l$ denotes spatial dimension. For two rays use the finite components. The following constants must be independent of $j$, of this finite cardinality and of $K$ sufficiently large. Only the final compactness arguments at \emph{fixed} $K$ may have local constants depending on $K$.

The Bessel bounds of Section~\ref{sec:bessel} use $z\gtrsim\sqrt\Lambda$ throughout the high band, including the padded factor. They give $j_{\rm mob}/T^2\asymp1$ there, and $j_{\rm mob}/T^2\asymp 1+|\log T|/\Lambda$ at low labels. They bound the intrinsic coefficients on a relative disk, including their effective time derivatives. On high labels the intrinsic differences of the lower parameters from their static values have order $\varepsilon w_M(T^{-2a}+T^{-2})$. This uses $g^{-2a}\lesssim\Lambda^{-2a}u_{\rm eff}^{a}T^{-2a}$ after subtracting degree $p-1$, and $T^2|W_g-W_0|\lesssim\sqrt{u_{\rm eff}}/\Lambda$. All true time derivatives in the slow equation at fixed $T$ have an extra $\Lambda^{-i}$. There is no uniform-in-$T$ improvement of $T\partial_T\log(j_{\rm mob}/j_0)$ by an inverse power of $T$.

Below $2R_1$ even the crude residual bound $C\varepsilon w_M R_1^{r+2}$ at bounded-below labels is smaller than $C s_K w_M x^{-b_0}$ with spare powers. Products of finitely many phase increments there cost no further power because $\varepsilon R_1^r=o(1)$. Low labels use Section~\ref{sec:low} with the lift subtraction. Where the angular lift is retained at very small $T$ there is no derivative of the cutoff, and the constant term cancels. In the transition it costs $C\Lambda^{-a}u_{\rm eff}^{a/2}$ on the fixed collar. For the high angular contact the lift is absent. These arguments preserve the same positive derivative gains.

Let $H_j$ be the resulting normed space of unmasked fields with the graph bounds at order $m_0$ on that cylinder, with the single division by $w_M$ in the graph norm. Let $S_j$ be the source space with high divisor $w_M(x^{-b_s}+d_l^0+\Lambda^{-1})$ and low divisor $w_M(1+j_{\rm mob}/x^2)x^{\sigma'}$. In both spaces $\sigma'=3/4$, with the degree weights of Section~\ref{sec:angprod} applied once. The two linear source changes $\delta T_{\rm lin}\partial_T r_b$ and \eqref{eq:mask5} have operator norm $O(s_K)$, as does the change of lift near zero. All nonlinear terms obey the product bounds above.

Write the entire residual beyond the chosen linear part as $F^0(h)$ with the input mask included. With $\Pi_j$ the degree set above and $B_j$ the scalar inverse applied degreewise, these estimates give
\[
 \begin{split}
 &\|B_j\Pi_j\|_{S_j\to H_j}\le C,\qquad \|F^0(0)\|_{S_j}\le C s_K,\\
 &\|F^0(h)-F^0(g)\|_{S_j}
        \le C(s_K+\|h\|_{H_j}+\|g\|_{H_j})\|h-g\|_{H_j}.
 \end{split}
\]

Here the source norms may include all degrees. Uniform bounds on the coefficient maps at the base, the radial graph estimate and the weighted products are the three places where a dependence on $j$ would break the reasoning. All were taken before the compact limit. For large $K$, $h=-B_j\Pi_j F^0(h)$ thus has one fixed point in the prescribed small ball.

Together with Section~\ref{sec:angjets}, for any fixed finite list of retained orders, these estimates give simultaneously

\[
 \sum_l e^{r_a l}(1+l)^s
      \|F\partial_\tau^i \widetilde\xi_l\|_{\mathcal G_{m_i;l}}
 \le C_i s_K\Lambda^{-i},
 \qquad
 \big|\partial_\tau^i r_{\rm mask}\big|_{\rm unit,ordinary}
 \le C_i\Lambda^{C_i}s_K w_M\Lambda^{-i}
         e^{-c_b\Lambda/\sqrt u}\,F_{\rm cut}.
\]

In the first formula $\widetilde\xi_l$ are the two row components of the unmasked harmonic and $F$ is the radial row. Use the ordinary differentiated field in the low region and the blended definition on the fixed transition. The single-degree graph norm includes division by $w_M$. Thus the first left-hand side is exactly $B_i$ of Section~\ref{sec:angjets}. The second formula is on genuine time, with $F_{\rm cut}=F_l=(1+j_{\rm mob}/x^2)x^{\sigma'}$ low (the low weight, independent of degree) and 1 high. The residual includes \emph{every} harmonic of the nonlinear correction.

Indeed the maximum principle for \eqref{eq:radphase} uses a strict negative zeroth coefficient on every one of the return intervals. The perpendicular inversion uses the fixed angular period. In Proposition~\ref{prop:scalar} the regular estimates use uniform local boxes, the compact limit uses the uniform gap from Lemma~\ref{lem:singex}, and the affine argument on escaping boxes uses $j(T_b)/j_0(x)$ with the actual mobility. None of these constants depends on the number of harmonics, the period or the lower wall. The angular estimate uses a fixed positive $r_a$. For the ordinary tail take $c_b$ strictly below $c_1 r_a/2$ if the omitted degrees have $l\ge c_1\Lambda/\sqrt u$. Any polynomial loss from the chosen orders is absorbed with this strict slack. In dimension one the tail is zero.

Now \emph{fix} such a $K$. On each compact genuine subcylinder bounded away from the left wall the radial solutions and their required charts have ordinary equicontinuous derivatives after reserving two more orders. Extract them and all the degree coefficients on a single subsequence, using ordinary one-sided estimates on compact pieces meeting the upper wall. For each fixed degree the finite equations hold eventually since $\min A_*\to0$. For a fixed compact time interval the union of mask supports there is a fixed finite set, independent of the remaining $j$ after the interval becomes genuine. The known coefficients of the free solution and the physical geometry are unchanged there. Thus all derivatives of the masked input in the finite list converge in ordinary norms. Alternatively the full unmasked series converges at any strictly smaller positive angular radius by the exponential tail bound and degreewise convergence. The original sum bound follows by taking finite subsets of degrees and finite collections of boxes before taking suprema and monotone limits. Each derivative is the derivative of this same limiting field. This proves simultaneous convergence for the nonlinear maps at the retained orders. The weighted estimate implies the low correction tends to zero at the singular end. A bound on genuine intervals of increasing length alone would not prove the high harmonic tail.

The contact equations on this limit define the first nonradial field $o$, with all modes of the residual included as in Section~\ref{sec:tail}.

\subsection{Measuring the nonradial field}\label{sec:measureo}

Fix the static supplied angle $\phi_0(x)$ of the true pure shot. Its derivative is separated from zero and has bounded unit jets high. Use $T_b$ for the radial chart, $p_b=(T_b)_x$, and $L_b$ for its normal operator. Write $E=s_K w_M$ for the original projected error scale. Write $h$ for the unmasked solution, $y=\chi^0 h$, $\mu_{\rm amp}$ for the transverse coordinate and $\mu_c$ for the contact multiplier.

By Section~\ref{sec:angjets}, take $m_i=m_0-2i$ for a fixed finite number of macro derivatives. For any fixed smaller angular radius, all fixed ordinary rotations of $\beta_y,\mu_{{\rm amp},y}$ have bounds $C E,C E/x$ respectively, with gain $\Lambda^{-i}$ on the positive macro derivatives in the retained orders. This follows by summing degreewise the products of derivatives of the mask and of the two row coordinates. The latter are the components of $u_j$, not the frame coefficients of the raw time derivative. The costs $(1+l)^a$ of each fixed additional number $a$ of rotations use a single exponential margin.

Apply the two radial rows to $y$. At fixed supplied angle $P_0=U_{b,T}$ and

\[
 P_0y_T-P_{0,T}y=
 (P_0 A_T-P_{0,T}A)\beta_y+O(E/x).
\]
Here $A=P_0-\sum\lambda_{l,T}Q_{\lambda_l}$ and the coefficient is $O(1/x)$ including the prescribed derivatives. This proves a bound $CE/x$ on the eliminated scalar variable in \eqref{eq:ctinv}. Its inverse is uniformly regular by \eqref{eq:ctdet}, so the change of the action is $O(E/x)$. For the two linear combinations specifying position, write $-\mu_0y=-A_0\beta_y+O(E/x)$ and differentiate once in supplied angle, using $(\beta_y)_x=O(E/x)$. It follows that the resulting position $T_z$ satisfies
\[
 T_z-T_b=-\beta_y+O(E/x),\qquad (T_z-T_b)_x=O(E/x).
\]
For the differentiated error use the jets of the exact two rows, including the gained derivative of $\beta_y$. Every positive macro derivative at fixed supplied angle of each bound carries $\Lambda^{-i}$ by Leibniz and the uniform inverse matrices. These are estimates of the actual pair at the supplied coefficient $\lambda(T_b)$.

At $T_z$, changing $\lambda(T_b)$ to $\lambda(T_z)$ costs $O(E x^{-1-b_0})$ with these same derivatives by the relative radial estimates. The inverse of the oval pair has uniformly bounded derivatives in a compact band. Continue the phase branch from the unperturbed pair, without resetting it modulo $2\pi$. Its phase error is therefore $O(E x^{-1-b_0})$ and the measured frequency error relative to $k_b$ is $O(E/x)$. The real map $x\mapsto \phi_0^{-1}(\phi_0(x)+\delta\phi(x))$ differs from the identity by $O(E x^{-1-b_0})$ in the finite jets. Its inverse has the same bounds by differentiating the composition identity, since the derivative is bounded below. In composing with $T_z$, the shift multiplies a bounded spatial derivative and at positive macro order the spatial derivative of $T_b^{(i)}$ costs $O(E\Lambda^{-i}x^{r-1})$. The undifferentiated motion $T_b^{(i)}=O(E\Lambda^{-i}x^r)$ cancels in the difference. Thus the matched pair satisfies the bounds of Section~\ref{sec:original} below, including the first two positive orders, provided those orders were retained.

The residual is first evaluated as the exact unprojected expression of Section~\ref{sec:tail} at $T_z$. The smaller angular radius gives its exponential tail there. Subsequent \emph{real} reparametrizations have bounded unit derivatives and bounded positive time derivatives of the small changes of supplied label, so preserve that absolute estimate. In particular one does not claim any frequency support for the pullback. These calculations commute with restriction and a joint interior limit with spare orders. They apply only where the radial field and its graph bounds have already been obtained.
\section{An estimate uniform in all angular degrees}\label{sec:angular}

The field $o$ of Section~\ref{sec:measureo} still has an error in arbitrarily high degrees. To correct this error and to leave the prescribed increment we need a real linear estimate without an angular cutoff. We give it first for general coefficients. The moving translation column in the normal direction is important because its large oscillations prevent a direct estimate of each term in the time derivative of the quadratic form.

The radial variable in physical space is $r$, the genuine Bessel position is $T=X(t,r)$ and the common supplied label is $x$. Write $r_{\rm pow}$ for the exponent bounding the growth of the primary shift, $b=1/j_0(x)$, $\pi_i=(T_i)_x$, $B_i=\pi_i/j(T_i)$, $C_i=(T_i)_\tau/j(T_i)$ and $m_i=(b/B_i)^{1/2}$. These are different quantities from the exponent $m$ of degree $2m+1$. Use $\Lambda=\log K$, $D=1+2/m$, $M_0=\Lambda/D$, $u=e^{\tau/M_0}$, $N\asymp K^\gamma$ with $\gamma<1$. Write $\Sigma$ for the unit sphere. In dimension one work on two copies with no angular derivatives. All times in a linear solve are measured from its own true top. A bounded shift of this top changes all weights below by bounded factors.

Let $o$ denote the first projected solution, $f$ its last finite real correction, $b'$ the late spliced trial, $c'$ the first corrected trial and $e'$ the resulting additive solution. The final approximate field is $a'$. A field subscript on a multiplier always specifies the base of the linearization. The finite first corrections all take their derivative at $o$.

The table records the estimates to be proved at high $x$, in the order in which we will use them. The terminal comparison in the second column is taken on the earlier, stationary side of the descent until the final application. The two estimates on each row concern one solution.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\hline
Base & Comparison & Lower angular order & Higher angular order\\
\hline
$o$ & stationary & $K^{o(1)}u^{\kappa_o}x^\rho$ & $K^{o(1)}u^{\kappa_o}x^2$\\
$b'$ & stationary & $e^{4D\tau}x^{-5/4}$ & $e^{4D\tau}x^2$\\
$c'$ & stationary & $e^{7D\tau}x^{-21/10}$ & $e^{7D\tau}x^2$ and a weighted integral\\
$a'$ & descending & $e^{32D\tau}x^{-5}$ & $e^{32D\tau}x^2$\\
\hline
\end{tabular}
\end{center}

These are upper bounds up to fixed factors per unit of source in the respective norms. In row one the source size is $u^{\kappa_s}x^{r_s'}$ with $0<r_s'<\rho<1/2$ and $0<\kappa_o<\kappa_s<2\kappa_o$. In the other rows the low angular order at the high end uses the indicated negative power with source rates $17D/4,29D/4,40D$ respectively. The highest angular order at the high end has power zero with the same source rates, using the integrated source in row three. The regular singular end uses the same pointwise weights for the two indices, $x^\sigma$ for the output and $(1+j/x^2)x^\sigma$ for the input, with the respective time factors. Take $\sigma=3/4$ in row one and $11/20$ thereafter. Inside any row the two indices act on the very same solution. Across rows the bases, charts and even the time intervals can differ.

Each application requires a check of the coefficients on the corresponding interval. We start with an identity for the spatial operator. In this section $a$ and $r$ within the form estimates refer to coefficients, and time differentiation is written $\partial_t$ or $\partial_\tau$ in the rescaled time.

\subsection{The identity in the normal direction}\label{sec:normalid}

A prime denotes the normal derivative and a dot the time derivative of a coefficient. Let $S_n h=(a h')'+Vh$, $r=S_n A$ for any real field $A$. Write $h=A\beta+w$ in any way. Put $Q(h)=\dot a(h')^2-\dot Vh^2$. Then pointwise
\begin{equation}
\begin{aligned}
 Q(h)={}&2\dot A\beta S_n h-\partial_t(Ar)\beta^2-2\dot r\beta w\\
 &+Q(w)+\partial_t(aA^2)(\beta')^2+
 2\beta'\{\partial_t(a A)w'-\partial_t(a A')w\}+\mathcal F',\\
 \mathcal F={}&\partial_t(a A A')\beta^2+2\partial_t(a A')\beta w-2a h'\dot A\beta .
\end{aligned}                                                       \label{eq:fm1}
\end{equation}
Time differentiation on the left is at fixed $h$. No time derivatives of $\beta$ or $w$ occur. To verify, subtract $2\dot A\beta S_nh$ and integrate the second derivative once by the product rule. The remaining pure $\beta^2$ coefficient is $\partial_t(a(A')^2-V A^2)=\partial_t((aAA')'-Ar)$. Its total derivative absorbs the term in $\beta\beta'$. The terms linear in $w,w'$ without $\beta'$ are $2\beta[\partial_t(a A')w'-\partial_t(V A)w]$. Extract their derivative and use $\dot r$. The remaining terms are exactly the second line.

This formula permits the $S_nh$ term to be tested against an angularly varying coefficient before taking any absolute value. It also displays the cost of a defect $\dot r$. Only $O(\epsilon/x^2)$ in that defect is available for free in the norm below. An $O(\epsilon/x)$ bound would be insufficient.

\subsection{The coefficient hypotheses}\label{sec:formhyp}

Let the normal interval be $[d,N]$, $0<d<1$, $N>8$, times $\tau\le T_0$. Take the product with the standard sphere with skew rotation generators $\Omega_i$, $\Delta=\sum_i\Omega_i^2$. In dimension one use two scalar copies. The reference density $b(x)>0$ is fixed in time. Put
\[
 D_i=\Omega_i-v_i\partial_x,\quad
 S=S_n+S_a,\quad S_a=-\sum_i D_i^\dagger s D_i,\qquad
 \mathscr H=L^2(b\,dx\,d\omega).
\]
Here $D_i^\dagger=-D_i+v_i'$ for the unweighted product measure. All adjoint tests have zero trace at the two spatial walls. The following hypotheses are uniform in $\Lambda\ge 2,d,N$ and in time. Fixed threshold 1 and the compact overlap below can be replaced by any fixed radius with constants depending on it. Put $e=e_0\exp(\rho(\tau-T_0)/\Lambda)$, $\epsilon=e/\Lambda$, $\rho>0$ fixed and $e_0=o(1)$.

\begin{itemize}

\item On $x\ge1$, $b\asymp x^{-2}$, $|b'|\lesssim b/x$, $a\asymp1$, $|a'|+|V|\lesssim1$. There is radial $s_0>0$ with $s\asymp s_0$, $|s_0'|\lesssim s_0/x$, $\Lambda x\sqrt{s_0}\le C$. Assume $\dot s\ge c s/\Lambda$, $\sqrt s\,|\dot v|\le C\epsilon/x$, $|\dot a|+|\dot V|\lesssim\epsilon$.
\item On the same range $|v|\lesssim\Lambda e$, $\sqrt{s_0}|\Omega a|\lesssim1/x^2$, $\sqrt{s_0}|\Omega V|\lesssim1/x$. In the nondivergence expansion
\[
 S_a=s\Delta-2\sum_i s v_i\Omega_i\partial_x+s |v|^2\partial_{xx}
                  +d_a\partial_x+\sum_i e_i\Omega_i
\]
assume $|d_a|\lesssim s_0\Lambda^2 e$, $|e_i|\lesssim s_0\Lambda e/x$. In particular $d_a=\sum_i[-\Omega_i(sv_i)+(sv_i^2)']$, $e_i=\Omega_i s-(sv_i)'$.
\item On $x<1$ assume $a\asymp1$, $V\le -c/x^2$, $v=0$, $\dot s\ge0$, $|\dot a|+x^2|\dot V|\lesssim\epsilon$, $s$ radial and nonnegative. Only the low scalar multiplier will be nonradial in the commutator below. It suffices to have these sign and radial assumptions below a fixed smaller threshold, with bounded regular coefficients and $b\asymp1$ on the intervening compact patch satisfying the high bounds.
\item For $x\ge1$ assume a frame
\[
 M_F=\begin{pmatrix} A&C\\ A'&C'+p_c A\end{pmatrix},\quad
 W=\det M_F\ge c,\quad p_c\asymp1,\qquad C(N)=0 .
\]
Its entries and their first normal derivatives are bounded. Assume $\sqrt{s_0}|\Omega M_F|\lesssim1/x$, and likewise for $a$. The same bounds for $\dot A,\dot A'$ carry the additional factor $\epsilon$. In particular $|\dot A|+|\dot A'|\lesssim\epsilon$. Assume
\begin{equation}
 |r|=|S_n A|\lesssim x^{-2},\qquad |\dot r|\lesssim\epsilon x^{-2},
 \qquad K_C=S_n C+2ap_c A'+(ap_c)'A,\qquad |K_C|\lesssim x^{-1}. \label{eq:fm2}
\end{equation}
We need neither a bound on $\dot K_C$ nor an approximation of $A'$ by a frozen periodic derivative.

\end{itemize}

For real smooth Dirichlet $h$ and scalar $q\ge0$ put
\[
 F=b^{-1}(S-q b)h,\quad E=\|F\|_{\mathscr H}+\|h\|_{\mathscr H},\quad
 L=\|\sqrt{s_0}\Omega h\|_{x\ge1},\quad B=(1+\sqrt q)E+L.
\]
Unmarked spatial norms use unweighted $L^2$. Then the uniform instantaneous inequality is
\begin{equation}
 \langle -\dot S h,h\rangle\ \ge\ c_1\Lambda^{-1} L^2-C_1\epsilon B^2 .  \label{eq:fm3}
\end{equation}
We use cutoffs at the fixed transition. In a compact transition containing nonradial angular terms the high conditions are assumed on an open enlarged patch. A high angular norm below is taken on the region where needed, with a spare lower strip controlled by the ordinary compact first test. No regularity of $b$ at the artificial lower wall beyond positivity is used if the exact sign and time-derivative hypotheses hold there.

\subsection{Spatial estimates}\label{sec:spatial}

Test $-(S-q b)h$ against $\zeta h$ where $\zeta=1$ below 1 and $\zeta\asymp x^{-2}$ above, $|\zeta'|\lesssim\zeta/x$ on the high range. The commutator of $D_i$ with the cutoff is $-v_i\zeta'$. By Young, positivity and $V\le C$ above 1 this gives
\begin{equation}
 \|h'\|_{x<1}+\|h/x\|_{x<1}
 +\|h'/x\|_{x\ge1}+\|\sqrt{s_0}\Omega h/x\|_{x\ge1}
 +\sqrt q\,\|b h\|_{x\ge1}\lesssim E.                         \label{eq:fm4}
\end{equation}
The recovery of $\Omega$ from $D$ uses $\sqrt{s_0}|v|\lesssim e/x$.

Let $\chi$ vanish at the lower edge of the high range and equal one from a fixed larger point to the right wall, $|\chi'|\lesssim 1/x$. We claim
\begin{equation}
 \|\chi\sqrt{s_0}\Omega h'\|+\|\chi s_0\Delta h\|
                    +\|\chi h''/x\|\lesssim B.               \label{eq:fm5}
\end{equation}
Here is a proof avoiding commutation of angular derivatives through the mixed normal terms. First solve the nondivergence equation pointwise for $h''$, whose coefficient $a+s|v|^2$ is positive. Writing $Z$ for the sum of the first two norms in \eqref{eq:fm5}, \eqref{eq:fm4} gives $\|\chi h''/x\|\lesssim (1+\sqrt q)E+Z$. Test $(S-qb)h$ against $\chi^2s_0\Delta h$. Integration by parts in the normal divergence term, then on the sphere, yields a positive $\int\chi^2s_0 a |\Omega h'|^2$. The coefficient derivative term costs $C E Z$ by $\sqrt{s_0}|\Omega a|\lesssim x^{-2}$. The term with $(\chi^2 s_0)'$ costs $C E Z$ by \eqref{eq:fm4}, since its size is bounded by $C\chi s_0/x$. The $s\Delta$ term gives the other positive square and the $q$ term is favorable. Integrate the potential term once on the sphere to bound it by $C(L^2+EL)$. The mixed terms and the two first-order coefficients cost at most $C e Z(Z+\|\chi h''/x\|+E+L)$ by their displayed bounds. The forcing costs $CE Z$. This proves \eqref{eq:fm5} by absorption. The same test with an extra $x^{-2}$ in the angular multiplier and cutoff in $x\ge R\ge1$ gives
\begin{equation}
 \|\chi\sqrt{s_0}\Omega h'/x\|+\|\chi s_0\Delta h/x\|
       +\|\chi h''/x\|\lesssim (1+\sqrt q/R)E.              \label{eq:fm6}
\end{equation}
Indeed the potential now uses \eqref{eq:fm4} on both factors, and $q b h/x$ costs at most $\sqrt q E/R$. No derivative of a cutoff divided by the cutoff itself is used. For \eqref{eq:fm5}--\eqref{eq:fm6} restrict first to regular walls so that all differentiations are justified.

\subsection{The terms with differentiated coefficients}\label{sec:dotform}

Put $(\beta,\mu)=M_F^{-1}(h,h')$, $R=S_n h-r\beta-K_C\mu$. The exact equations are
\begin{equation}
 \beta'=p_c\mu-CR/(aW),\quad \mu'=A R/(aW),
 \qquad h''=A''\beta+(C''+2p_c A'+p_c' A)\mu+R/a .       \label{eq:fm7}
\end{equation}
By \eqref{eq:fm4}, $\|(\beta,\mu)/x\|\lesssim E$. On a high plateau \eqref{eq:fm5} and differentiation of the frame equation give $\|(\beta',\mu')/x\|+\|\sqrt{s_0}\Omega(\beta,\mu)\|\lesssim B$. Thus $\|\sqrt{s_0}D(\beta,\mu)\|\lesssim B$. Use nested cutoffs for these assertions, taking the support of each later one inside the preceding plateau. In particular for a bounded coefficient $c$ with $|c'|\lesssim1$, $\sqrt{s_0}|\Omega c|\lesssim1/x$, and $\xi=\beta$ or $\mu$ with $(c\xi)(N)=0$,
\begin{equation}
 \left|\int\chi^2 c\xi S_n h\right|\lesssim B^2 .             \label{eq:fm8}
\end{equation}
In fact replace $S_n h$ by $bF+q b h-S_a h$. The first two terms cost $C(1+q)E^2$. Integrate the angular part by parts to pair $\sqrt s D h$ with $\sqrt s D(\chi^2c\xi)$. The condition at $N$ kills the boundary term even if $v_i(N)\ne0$.

For the boundary terms in \eqref{eq:fm8} we need a trace condition. Only the coefficients $c\xi=A\beta/(aW), C\mu/(aW)$ and $\dot A\beta/\epsilon$ are needed. For each one $c\xi$ vanishes at $N$, because $h(N)=C(N)=0$ implies $\beta(N)=0$. A generic nonzero $\mu$ test requires $v_i=0$ at the wall or an additional trace term. No such generic test is used here.

Multiply $(\beta\mu)'=p_c\mu^2+(A\beta-C\mu)R/(aW)$ by $\chi^2$ and integrate. The boundary product is zero. Replacing $S_n h$ in \eqref{eq:fm8} by $R$ for the indicated two coefficients adds at most $C(E^2+E\|\chi\mu\|)$ by \eqref{eq:fm2}. The cutoff derivative adds at most $CE\|\chi\mu\|$. This proves $\|\chi\mu\|\lesssim B$. Equations \eqref{eq:fm4}--\eqref{eq:fm5} bound $\|\chi S_a h\|$ by $CB$, so \eqref{eq:fm7} gives
\begin{equation}
 \|\chi R\|+\|\chi\beta'\|+\|\chi\mu'\|+
 \|\chi w\|+\|\chi w'\|\lesssim B,\qquad w=C\mu .           \label{eq:fm9}
\end{equation}

Integrate \eqref{eq:fm1} against the squared cutoff. Its derivative term vanishes at the right wall by $\beta(N)=0$ and costs $C\epsilon E^2$ on the fixed transition by the first test and bounded frame inverse. The first term is paid by \eqref{eq:fm8}, the next two by \eqref{eq:fm2} and \eqref{eq:fm4}, and all remaining terms by \eqref{eq:fm9}. We conclude that $|\int Q(h)|\lesssim\epsilon B^2$, adding the low/compact estimate from \eqref{eq:fm4}. Finally
\[
 \partial_\tau\sum_i\int s|D_i h|^2
 =\sum_i\int\dot s|D_i h|^2-2sD_i h\,\dot v_i h'
 \ \ge\ c_1\Lambda^{-1}L^2-C(\Lambda\epsilon^2+e^2/\Lambda) E^2
\]

at fixed $h$, by the bounds on $v,\dot v$ and \eqref{eq:fm4}. This proves \eqref{eq:fm3}.

\subsection{The integrated square and angular regularity}\label{sec:weighted}

Consider smooth time tests vanishing at $T_0$ and in the far past. Choose $q=q_0+q_1$, $q_0\ge0$ bounded constant, $q_1(-\infty)=0$, $q_1'=C_2\epsilon(1+q)$ for $C_2$ fixed sufficiently large. Then $q$ is bounded since $\int\epsilon=e_0/\rho$. In the fixed Hilbert space the exact cross term gives
\[
 \int\|h_\tau+F\|_{\mathscr H}^2
 =\int \big(\|h_\tau\|_{\mathscr H}^2+\|F\|_{\mathscr H}^2+
 q_1'\|h\|_{\mathscr H}^2+\langle-\dot S h,h\rangle\big).
\]
The last pairing is in the unweighted measure. By \eqref{eq:fm3} and the choice of $q_1$, the left-hand side is at least a fixed positive multiple of
\[
 {\cal N}^2=\int(\|h_\tau\|_{\mathscr H}^2+\|F\|_{\mathscr H}^2+
                  \Lambda^{-1}L^2+\epsilon\|h\|_{\mathscr H}^2).
\]
A lower-order term of norm $O(\epsilon)(E+L)$ is absorbable. Also
$\|h/(1+T_0-\tau)\|_{L^2_\tau\mathscr H}\le2\|h_\tau\|_{L^2_\tau\mathscr H}$ by integration by parts. The proof uses real functions and extends by splitting into real and imaginary parts.

We extend the estimate to the highest angular Sobolev index under two additional bounds. Fix an even integer $s_*>0$, $L_0=\Lambda^C$, $C>2$, $\mathcal J=(1-\Delta/L_0^2)^{1/2}$ and $f_*=\mathcal J^{-s_*} f\mathcal J^{s_*}$, including for multiplication operators. Assume the indicated angular coefficient bounds through $s_*+2$ derivatives, each extra word of $j$ rotations costing $\Lambda^j$.

\begin{itemize}

\item On the high region the nonradial parts of $a,a',V$ are $O(e/x)$, of $s$ are $O(s_0 e/x)$, and $s v_i,s |v|^2,d_a,e_i$ have their previous sizes with this derivative convention. Below this region only $V$ varies with angle and its nonradial part is $O(b e)$. Bounded transition regions above the singular low range admit the same high estimates with $x\asymp1$.
\item On the high plateau $A=G A_r$ with $A_r$ radial, $G$ positive, $G-1,G',G''=O(e/x)$, $\dot G=O(\epsilon/x)$, and the nonradial part of $b\dot A+r$ is $O(e/x^2)$. The last expression itself is $O(x^{-2})$. Here and below radial means independent of the angle. This assumes a common real position of the zeros of $A,A_r$ with the above quotient bounds. It is enough to taper $G$ smoothly to 1 on a fixed transition, where only ordinary strong estimates are needed.

\end{itemize}

Let $M=G_*G^{-1}$ and $\nu=e\Lambda/L_0$. Then $M-I,M',M''=O(\nu/x)$ and $\dot M=O(\nu/(\Lambda x))$ as operators on the sphere, with $j\le2$ further rotation commutators costing $\Lambda^j$. Indeed expansion of the finite polynomial $\mathcal J^{s_*}$ and integration of all test derivatives to the left gives
\[
 \|f_*-f\|_{2\to2}\le C_{s_*}\sum_{j=1}^{s_*} L_0^{-j}
          \max_{|\alpha|=j}\|\Omega^\alpha f\|_\infty .
\]
Use $\|\Omega^\ell\mathcal J^{-s_*}\|_{2\to2}\le C L_0^{|\ell|}$ for $|\ell|\le s_*$ by the Casimir identity. The commutator estimate follows from $[\Omega_i,f_*]=(\Omega_i f)_*$. The map $M$ and its inverse preserve both test endpoints. For finite smoothness extend the inequalities on each fixed regular cylinder by density in $H^1_\tau L^2\cap L^2_\tau H^2$ with homogeneous spatial trace and zero terminal value, before inserting $M^{-1}$ of a smooth test. Time cutoff and finite Dirichlet eigenfunction sums with smooth time coefficients give this density.

Set $\mathcal G=b\partial_\tau+S-qb$. The normal part of $\mathcal G_* M-M\mathcal G$ has no time derivative of $h$ and its three coefficients of spatial orders $0,1,2$ have size $O(\nu/x)$ on the high plateau. Substitute the two frame rows and \eqref{eq:fm7}. The coefficient acting on $\beta$ equals
\[
 (b\dot A+r)_*-M(b\dot A+r).
\]
Indeed $MA=\mathcal J^{-s_*}A\mathcal J^{s_*}$ as angular operators, so this is obtained by acting on the sole coefficient $A$ before multiplying by $\beta$. In particular it has size $O(\nu/x^2)$, crucial for the $\beta/x$ norm. The $\mu,R$ coefficients cost $O(\nu/x)$. In compact transition regions control $h''$ by \eqref{eq:fm5}, choosing the taper to occur inside the plateau of that bound. If the nonradial part of $a$ extends lower, use \eqref{eq:fm5} with an earlier threshold in a fixed regular collar. One may always state the assumptions with a spare regular collar below the first nonradial principal coefficient.

For the angular part, the coefficient differences after commuting through $M$ have sizes
\[
 s_0\nu/x,\quad s_0\Lambda\nu,\quad s_0\Lambda^2 e\nu,\quad
 s_0\Lambda^2\nu,\quad s_0\Lambda\nu/x
\]
in the displayed nondivergence order. After multiplication by $x\asymp b^{-1/2}$ these cost $C\nu B$ by \eqref{eq:fm4}--\eqref{eq:fm5}. For the additional terms from $\Delta M$ use $[\Delta,M]=2\sum_i[\Omega_i,M]\Omega_i+\sum_i[\Omega_i,[\Omega_i,M]]$. After multiplication by $x$ the two types are bounded by $C\nu(\Lambda s_0|\Omega h|+\Lambda^2s_0 |h|)$ in angular norm. The mixed derivatives add terms bounded by $C\nu s_0 e(\Lambda |\Omega h|+\Lambda^2(|h'|+|h|))$. For the normal derivatives and first order terms the same estimates use $M',M''$ and $[\Omega_i,M]$. Since $x\Lambda\sqrt{s_0}\le C$, the commutator therefore satisfies
\[
 \|b^{-1}(\mathcal G_* M-M\mathcal G)h\|_{\mathscr H}
       \le C_{s_*}\nu B.
\]
At low $x$ the only term is the bounded angular potential commutator. The integrated error is $o(1){\cal N}$ by Hardy since $\sup_\tau (1+T_0-\tau)\nu\le C e_0\Lambda^2/L_0$ and $\sqrt\Lambda\nu=o(1)$. The same conclusion holds with lower terms $\mathcal B$ when $\|b^{-1}\mathcal B_* M h\|_{\mathscr H}\lesssim\epsilon(E(h)+L(h))$ or the integrated cost is $o(1)\mathcal N(h)$. This condition is on the composition. For first-order tests one may use \eqref{eq:fm4} and the bounds on $M$, $M'$, $[\Omega,M]$ to control $\|Mh\|_{\mathscr H}+\|(Mh)'/x\|_{x\ge1}+\|\sqrt{s_0}\Omega(Mh)\|_{x\ge1}$ by $C(E(h)+L(h))$. There is no assertion that $E(Mh)$ is bounded by $E(h)$. This proves a uniform bound on all angular degrees, without a positive lower bound on the angular ellipticity as $\Lambda\to\infty$.

For any $f$ with $(1+T_0-\tau)\mathcal J^{s_*} f\in L^2_\tau\mathscr H$, define on the test range of $b^{-1}\mathcal G_*$ the functional at $b^{-1}\mathcal G_* k$ by $\int\langle\mathcal J^{s_*} f,k\rangle_{\mathscr H}$. Write $k=Mh$ and use Hardy and the transferred estimate. This is well defined and bounded. The Riesz representative in the closure of that range is unique there. Applying $\mathcal J^{-s_*}$ to that representative gives a weak solution of the transposed equation with right hand side $f$, with the positive $s_*$ norm bounded by the same time moment. All lower order estimates refer to this same solution by applying $\mathcal J^{s-s_*}$ to the representative. The source norm on the right still has index $s_*$. Our positive pairing gives the literal adjoint in $\mathscr H$. For the forward equation $(\partial_\tau-b^{-1} S+q)z=f$ use the negative of the functional, since $\mathcal G$ is its negative transpose. This establishes neither an initial trace prescription nor the late nonzero terminal spectral test. Those use additional arguments.

\section{The linearization at the first nonradial field}\label{sec:original}

We verify the preceding hypotheses on the genuine interval for $o$, before any further correction. In doing so we keep the exact first derivative of the mobility ratio, for which one has only an $O(1/x)$ bound.

\subsection{Geometry before adjusting the zeros}

Use $x$ for the supplied label, $T$ for physical Bessel position, $\pi=T_x$, $b=1/j_0(x)$ fixed, $\widehat b=1/j(T)$, $B=\pi\widehat b$, $C=\widehat b T_\tau$, $m_b=\sqrt{b/B}$ and $\Omega_i$ the \emph{ordinary} rotations. A tilde means evaluation at fixed supplied $x$. Write $E=\Lambda^{-c_*}u^{c_w}$, $\epsilon=E/\Lambda$, $\Theta=x^{-b_0}$ with $0<b_0<1-r_{\rm pow}$, $u=t/t_*$. All bounds below include any one preassigned finite list of ordinary rotations and spatial unit derivatives, using the scaled low units near zero. An indicated first spatial gain need not repeat for each further unit derivative. Reserve two additional time derivatives at the preceding step.

Sections~\ref{sec:joint} and~\ref{sec:measureo} give the following bounds for the same field.

\begin{enumerate}

\item At every fixed phase of the true static \emph{frozen} shot, the pair $(U,U_T)$ is the oval pair with the actual sampled lower coefficients and frequency $k$. The supplied label satisfies $T-x=O(E x^{r_{\rm pow}})$ and $\pi-1=O(E x^{r_{\rm pow}-1})$. The differences of $T,\pi$ and the two matched fields from the corresponding radial ones are $O(E),O(E/x),O(E/x)$ respectively. These differences and the deviations from time-independent static data gain $\Lambda^{-i}$ on $i=1,2$ positive macro derivatives at fixed supplied label. The static potentials have the relative derivative bounds of Section~\ref{sec:bessel} and the frequency comparisons of Section~\ref{sec:measured}.
\item The physical equation has residual $r_m$, the remainder $r_{\rm mask}$ from Section~\ref{sec:tail} expressed in the current chart, exponentially small at fixed supplied label including the needed unit and time derivatives. Below the high plateau use the genuine compact smooth control, the identity chart below a fixed positive threshold, the lift of \eqref{eq:normal} and $U=O(x^\sigma)$ with nonradial change $O(E x^\sigma)$, positive macro derivatives with the preceding gain. The scalar low singular bound and its macro derivative are those of Section~\ref{sec:low}.
\item The radial geometry is the real Bessel geometry of Section~\ref{sec:bessel}. In particular $\partial_T^j\log j=O_j(T^{-j})$ for $j\ge1$ and $\partial_T^j\log\alpha=O_j(1/(\Lambda T^j))$ high. At fixed $T$, $\partial_\tau\log j=O(\sqrt u/\Lambda^2)$, while $\partial_\tau\log\alpha\ge c/\Lambda$ high. The latter is asserted only on genuine time windows. Use $E\gtrsim\sqrt u/\Lambda$ there.

\end{enumerate}

These statements hold also with a fixed time-origin change within the working interval at a cost in constants. Radial quantities may depend on $x,\tau$. In the following derivation angular differences compare to the genuine radial chart, including its time dependence.

In particular, writing $o$ and $b$ as subscripts for this field and the radial approximation, respectively,

\[
 T_o-T_b=O(E),\quad \pi_o-\pi_b=O(E/x),\qquad
 (U_o,U_{o,T})-(U_b,U_{b,T})=O(E/x).
\]

Positive macro derivatives through order two gain $\Lambda^{-1}$ each by the covariant derivative estimates of Section~\ref{sec:angjets}. The static comparator is at the frozen frequency, including when these differences vanish in the remote past. The residual from the complement of the mask is evaluated before any real change of coordinates. It is $O(e^{-c_b\Lambda/\sqrt u})$ times the slow source bound after decreasing $c_b>0$ once, by Section~\ref{sec:tail}. In particular its derivatives on the finite list are $O(E/\Lambda^j)$ for each fixed $j$, uniformly down to $u=0$. This is only an estimate at the supplied label. A fixed-physical-point time derivative of a pulled exponential remainder need not have this bound.

The velocity estimate needs more than $\pi_b-1=O(E x^{r_{\rm pow}-1})$ in unit jets. That estimate alone would lose $x^{r_{\rm pow}}$ in $v_{i,x}$ for $r_{\rm pow}>0$, where $v_i=\Omega_i T/\pi$. We use the coarser bound, the actual equation and the measured phase, before the alignment bumps and the angular form.

At large $x$ the physical pair is $(Q,kQ_\phi)(\phi_0(x),k(x),\lambda(T))$. Write $\varphi(T),k(T)$ for its phase and frequency at physical position. Their two coordinate vectors form an invertible matrix $M$ bounded with its inverse and their fixed derivatives on the ovals. Indeed $\partial_k$ of the energy is bounded away from zero and the phase vector is nonvanishing even at the turns. At the input to the first slow solve the bounds of Section~\ref{sec:measureo} give $\Omega_i T=O(E)$, $\Omega_i\pi=O(E/x)$ and the coarser $\pi_x=O(1)$ in fixed derivatives. These give $v_i,v_{i,x}=O(E)$ provisionally, enough to bound $(\Omega_i-v_i\partial_x)^2\widetilde U$ by $O(E)$, since each term contains one of those coefficients, an angular derivative of one of them, or an angular derivative of the matched field.

With $D_i=\Omega_i-v_i\partial_x$, equation \eqref{eq:shifted} at this field reads
\[
 U_{TT}+C U_T+P_\lambda(U)=F,\qquad
 F=\widehat b\bigl(\widetilde U_\tau-\alpha\sum_i D_i^2\widetilde U-r_m\bigr).
\]
Thus $F=O(1/x^2)$ and $C=O(E x^{r_{\rm pow}-2}/\Lambda)$. The same bounds through the chosen finite unit jets apply. Differentiating the pair yields
\[
 M\binom{\varphi_T-k}{k_T}
 =\binom{0}{F-CU_T}-
   \sum_l\partial_{\lambda_l}(Q,k Q_\phi)\lambda_{l,T}.
\]
As $\lambda_T=O(1/x)$, both entries on the left before multiplication and their fixed unit derivatives are $O(1/x)$. All derivatives of $M$ used here are bounded by the inverse chart and the coarse bounds. Apply this also to the stationary pair with $\lambda^0$ and zero defect. Then $\varphi_{TT},\phi_0''=O(1/x)$. Since $\varphi_T(T(x))\pi=\phi_0'(x)$ with $\varphi_T$ bounded below,
\[
 \pi_x=\frac{\phi_0''-\pi^2\varphi_{TT}}{\varphi_T}=O(1/x),\qquad
 v_{i,x}=\frac{\Omega_i\pi-v_i\pi_x}{\pi}=O(E/x).
\]
Differentiate at fixed label. In the matrix identity the differentiated defect and $\lambda_T$ are $O(1/(\Lambda x))$ by the two time orders reserved above. The differentiated matrix is $O(1/\Lambda)$ by the matched pair. Commuting $\partial_T=\pi^{-1}\partial_x$ costs $-\pi_\tau\pi^{-1}\partial_T$, with $\pi_\tau=O(1/\Lambda)$. This gives $(\pi_x)_\tau=O(1/(\Lambda x))$ and $(v_{i,x})_\tau=O(E/(\Lambda x))$. Each bump of Section~\ref{sec:bumps} and its fixed derivatives are $O(E/x)$, with the macro gain for the first time derivative. The composition rule preserves both strengthened estimates. This argument requires neither a third relative derivative of the measured angular coefficient nor a signed form estimate on an unconstructed field.

\subsection{Translation column, zeros and the wall}\label{sec:bumps}

The preceding argument gives $v_i=O(E)$ and $v_{i,x}=O(E/x)$. Their first macro derivatives gain $\Lambda^{-1}$. The angular Laplacian at fixed $T$ on the base field is $\sum D_i^2\widetilde U=O(E)$. In particular its term $-(\Omega_i v_i)\widetilde U_x$ can have exactly this order.

The radial contribution of $\widetilde U_\tau$ is $O(\epsilon x^{r_{\rm pow}-1})$ and the nonradial difference is $O(\epsilon/x)$. Thus $F,F_T=O((\Theta+E/\Lambda^2)x^{-2})$ with first macro derivative $O(\epsilon/x^2)$ and angular difference $O(E/x^2)$. Also $C=O(\epsilon x^{r_{\rm pow}-2})$, $C_T=O(\epsilon/x^2)$, using a relative derivative for $j$ and one normal derivative of $T_\tau$. Differences of $C,C_T$ cost $O(\epsilon/x^2)$. These estimates permit one more time derivative of $C$ at the same powers.

With $M_p=\partial_{TT}+C\partial_T+P_\lambda'(U)$ use $A_p=U_T-\sum_l\lambda_{l,T}Q_{\lambda_l}$, $C_p=kQ_k$ at the \emph{measured} oval, with parameter derivatives at fixed frequency. Write $H_l=M_p Q_{\lambda_l}+U^l$. The two equations for derivatives of the oval, with determinant bounded away from zero, give $\phi_T-k,k_T=O(\Theta/x)$ and $O(\epsilon/x)$ for their first macro derivatives. Indeed the right sides are $-\sum Q_{\lambda_l}\lambda_{l,T}$ and $F-C U_T-\sum (kQ_\phi)_{\lambda_l}\lambda_{l,T}$. Subtraction of the frozen identities for $Q_{\lambda_l}$ and $kQ_k$ gives $H_l=O(\Theta/x)$ and $M_p C_p+2 A_{p,T}+C A_p=O(\Theta/x)$, with first macro derivative $O(\epsilon/x)$. Differentiating the true equation, including the parameter derivative of the physical polynomial, gives
\[
 M_p A_p=F_T-C_T U_T-\sum_l\big(
 \lambda_{l,T}H_l+2\lambda_{l,TT}(Q_{\lambda_l})_T+
  (\lambda_{l,TTT}+C\lambda_{l,TT})Q_{\lambda_l}\big).
\]
Consequently $M_p A_p=O((\Theta+E/\Lambda^2)/x^2)$, $\partial_\tau(M_p A_p)=O(\epsilon/x^2)$ and the nonradial difference is $O(E/x^2)$. For the last estimate subtract in the two oval equations. The coefficient differences cost $O(E/x)$ and the difference of each $\lambda_{l,T}$ costs $O(E/x^2)$. No estimate of $F_T$ from differentiating the reaction in isolation would imply this.

The true coordinate bump aligning a zero of $A_p$ with the corresponding radial zero costs $O(E/x)$ in spatial jets and $O(\epsilon/x)$ for the first macro derivative. This uses the simple zeros of the limiting momentum near the turns, the uniform slope there and their separated positions. The radial centers move with speed $O(\epsilon)$ or smaller by differentiating the already matched pair. Use identical compact profiles about these centers with disjoint supports, avoiding the noncritical wall. Under reparametrization $C$ gains the term $\widehat b\pi$ times the bump velocity, of size $O(\epsilon/x^3)$, with the same bound on its normal derivative. The other columns above are composed, so the new residual estimates persist. The common quotient, after multiplication by the scalar gauges below, has $G-1,G_x,G_{xx}=O(E/x)$, $\partial_\tau G=O(\epsilon/x)$. Indeed in a neighborhood of a shared root use the integral of the first derivative on the segment from the root for numerator and denominator, with the denominator separated from zero. Use ordinary division outside these neighborhoods.

\subsection{The exact quadratic form}\label{sec:gauge}

Let $\ell_x=\pi C/2$ on the plateau, $\ell(N)=0$, tapering the integral to zero on a fixed compact patch. Then $\ell=O(\epsilon x^{r_{\rm pow}-1})$, its nonradial part is $O(\epsilon/x)$ and $\ell_\tau=O(\epsilon)$. Indeed the difference of $\pi C$ from its radial value costs $O(\epsilon/x^2)$ and the unperturbed derivative costs $O(\epsilon x^{r_{\rm pow}-2})$. The first macro derivatives are integrable in $x$ as well. We have
\[
 |(m_b)_x|\lesssim x^{-1},\qquad |(m_b)_\tau|\lesssim\epsilon,\qquad
 (m_b)_{\rm nonrad}=O(E/x).
\]
For example the derivative of $\log m_b$ in $x$ is
$(\pi j_T/j-j_0'/j_0-\pi_x/\pi)/2$.
The individual relative estimates suffice. Time differentiation at the matched point costs $\epsilon x^{r_{\rm pow}-1}+\sqrt u/\Lambda^2$. The first derivative of the chart enters $\pi$, so apply the same estimates to $\pi_\tau$ and to the unit derivatives. In particular this step does not use an extra $x^{-b_0}$ on the radial mobility derivative.

Write $S_p=\partial_x(\pi^{-1}\partial_x)+\pi P_\lambda'+\sum(D_i-v_{i,x})s_b D_i$, $s_b=B\alpha$, on the plateau. The negative transpose is $G_b=B\partial_\tau+S_p-\partial_x(C\cdot)+B_\tau$. For the congruence $m_b e^{-\ell}G_b(e^\ell m_b h)$ the time derivative term is $b h_\tau$ plus
$b(\ell_\tau-(m_b)_\tau/m_b)h$. The normal terms are exactly
\[
 S_n h=(a_n h_x)_x+V h,\quad a_n=m_b^2/\pi,\qquad
 V=m_b^2(\pi P_\lambda'-C_x/2-\pi C^2/4)
           +m_b(\pi^{-1}(m_b)_x)_x .
\]
The taper error consists of compactly supported first and zeroth order terms with coefficients $O(\epsilon)$. On the low patch $C=0$ and one uses the lifted reaction derivative. With $A=e^\ell A_p/m_b$, $C_g=e^\ell C_p/m_b$ one obtains the exact identities
\[
 S_n A=m_b e^\ell\pi M_p A_p,\qquad
 S_n C_g+2a_n\pi A_x+(a_n\pi)_x A
     =m_b e^\ell\pi (M_p C_p+2 A_{p,T}+C A_p).
\]
Thus the hypotheses on $r,\dot r,K_C$ in Section~\ref{sec:formhyp} hold. The determinant of the pair of rows there is $(e^\ell/m_b)^2\pi$ times the physical determinant, uniformly positive by the pure limit. Replace $C_g$ by $C_g-[C_g(N)/A(N)]A$ at the upper wall, extending that coefficient as constant in $x$ on the plateau. The determinant is unchanged and the $K_C$ bound gains at most a bounded multiple of $r$. The ratio at the wall has bounded derivatives and angular derivatives $O(E/N)$ by noncriticality and the matched-pair estimate. Both $A,A_x$ have first macro derivatives $O(\epsilon)$ and the nonradial part of $b\dot A+r$ costs $O(E/x^2)$.

For the angular part $D_i B=Bv_{i,x}$, $D_i\alpha=0$, and $s=m_b^2s_b=b\alpha$. Set $l_i=D_i\ell$. The exact conjugated expression minus $(D_i-v_{i,x})sD_i h$ is
\begin{equation}
 2s l_i D_i h+s\left[
     (D_i^2m_b)/m_b+2l_i(D_i m_b)/m_b+D_i l_i+l_i^2
                       \right]h .                              \label{eq:angerr1}
\end{equation}
Indeed $(D_i-v_{i,x})s_b D_i=s_b D_i^2$, whereas the corresponding term with $s$ has the additional first derivative $2s (D_i m_b)/m_b$. We have $D_i m_b,D_i^2m_b=O(E/x)$, $l_i,D_i l_i=O(\epsilon/x)$ with the stated angular reserve. To see this, the radial derivative of $m_b$ costs $O(1/x)$, the nonradial derivatives cost $O(E/x)$, and the shear and its ordinary rotations cost $O(E)$. One more derivative of the radial term retains $O(1/x)$ by the unit bounds. The same argument applies to $\ell$. Consequently the scalar in \eqref{eq:angerr1} divided by $b$ is $O(E/\Lambda^2)$, since $\alpha\lesssim\Lambda^{-2}$ high, and the first order term after division by $b$ in $\mathscr H$ costs
\[
 C\epsilon(\|\sqrt{s_0}\Omega h\|+\|h_x/x\|).
\]
For instance $b^{-1/2}s|l_i|\lesssim \epsilon\sqrt{s_0}$ and $\sqrt{s_0}|v_i|\lesssim E/x$. This bound also holds on the actual composed test $M h$ after conjugating the coefficients by $\mathcal J^{\pm s_*}$. Expand in ordinary rotations and the normal derivative first. The bounded coefficient estimates hold with all the finite rotation derivatives, and the commutator bounds of Section~\ref{sec:weighted} apply to each multiplication. Derivatives falling on $M$ or its angular commutator cost $O(E/x)$, paid by $\|h/x\|$. Use the same argument with the compact taper and the bounded time scalar. No angular derivative of the uncontrolled weak primal is being assumed in this calculation.

Take $s_0=b\alpha(T_b)$ on the radial supplied field. Then $|(s_0)_x|\lesssim s_0/x$, $\sqrt{s_0}\lesssim1/(\Lambda x)$, $s-s_0=O(s_0 E/x)$ and $\dot s\ge c s/\Lambda$ high from the genuine radial derivative and the additional $O(\epsilon x^{r_{\rm pow}-1}/\Lambda)$ relative drift. At low labels the chart is fixed and $s$ is radial with nonnegative derivative. Expansion of $\sum(D_i-v_{i,x})sD_i$ gives exactly the two first-order coefficients of Section~\ref{sec:formhyp}, with $d_a=O(s_0 E)$, $e_i=O(s_0 E/x)$. In particular $\sqrt{s_0}|\dot v|\lesssim\epsilon/x$. The nonradial parts of $a_n,\partial_x a_n,V$ have size $O(E/x)$, their positive first time derivatives are bounded by $O(\epsilon)$, and the bounds on the other frame multipliers follow from the two row identities. At low labels the singular kinetic multiplier is purely radial. For the varying reaction, expansion of $P'$ leaves powers of $g^aU$ of degree at most $p-2$ when varying the ordinary lift, giving $O(E)$ after multiplication by $t/M_0$ in macro units. The difference from varying $U$ in the leading degree costs $O(j E x^{(p-1)\sigma})$. This verifies the unscaled nonradial multiplier bound $O(b E)$ even at the singular end. The coercive low sign below a fixed threshold follows from $T^2W_g\to\kappa$ and the fixed low lift bounds.

In particular for $A_o=e^\ell A_{p,o}/m_o$ $S_n A_o=O(x^{-2})$, $\partial_\tau(S_n A_o)=O(E/(\Lambda x^2))$ and the nonradial part of $b\dot A_o+S_n A_o$ is $O(E/x^2)$. For the second column use $e^\ell kQ_k/m_o$ with $p_c=\pi_o$ in the form, adjusting by its ratio to the first at the noncritical upper wall. The ratio stays bounded with the required derivatives because the wall is a static crossing of the \emph{even-potential} reference and the pair is a small perturbation. The second column defect is $O(1/x)$. This supplies the signed form and its ordinary rotation hypotheses, using the angular remainder \eqref{eq:angerr1} above. In particular $x\sqrt{s_0}\lesssim1/\Lambda$ for $s_0=b\alpha(T_b)$.

\subsection{Uniformity on local boxes}\label{sec:localgeom}

In each physical equation, before conjugations and on a high box centered at $L$, multiply by $b$ and use microtime $L^2(\tau-\tau_c)$. The coefficient of time is $L^2 b$. For the scalar radial normal freeze use $a_0=bj(t,x)$, retaining the actual geometry. Both are uniformly Lipschitz in relative coordinates. The coefficient of the pure normal second derivative differs from $a_0$ by $O(L^{r_{\rm pow}-1}+L^{-1})$ in angular multiplier norm by the supplied position and Jacobian bounds. On the low boxes the principal terms are radial and the normal freeze uses positive relative mobility. On compact intervening boxes the nonradial part of the principal terms tends to zero, since the chart there is the original one up to convergent perturbations and radial additions. For a strip of bounded width in the local coordinates in the high range all these assertions hold with any prescribed fixed number of derivatives in the local units. The angular coefficient on a unit box of normal length $r_u$ is comparable to $\kappa_{\rm box}=r_u^2\alpha(t,x)/j(t,x)$, with the ratio close to its radial freeze on small boxes. The mixed contribution relative to the first scaled angular derivative times the first scaled normal derivative is bounded by $C\sqrt{\alpha/j}\,|v|=o(1)$ there. The shear vanishes near zero. All constants on regular compact parts may depend on fixed interpolation thresholds. They do not use any positive absolute lower bound on $\kappa_{\rm box}$.

Apply the estimates of Section~\ref{sec:localreg} below on each such box. For a rotation word in the local units the commutator with any other scaled rotation replaces it by a single scaled rotation times a bounded factor. The angular Casimir commutes with each. Normal derivatives are recovered after the pure tangential and time estimates. For total order $k+2$ with $k$ even, one normal leaves an odd order in the other derivatives and thus at least one rotation, so the mixed estimate supplies that case. At the terminal time the frozen problem uses a zero cutoff in the past and extension of the forcing after the top for the basic estimate only. One differentiates the actual equation on its true interval. This verifies the same list of jets on the lower and upper spaces with the coefficient hypotheses just supplied. Later potential changes have bounded unit jets, and their required principal coefficient changes satisfy the same relative estimates as we will check at each change of base.
\section{Terminal tests and comparison on a logarithmic interval}\label{sec:terminal}

We are free to select a solution of the linearized equation. We do so by allowing tests with suitable nonzero terminal values. Their values must make the boundary term in the integrated square positive, and the corresponding restriction on the solution must control the unstable part of every local normal comparison. The second property must remain uniform when the observation center and the upper wall tend to infinity at different rates.

\subsection{The two model operators}\label{sec:models}

Let $B_\infty=a_c\partial_{XX}+p a_c k_c^2 Q(k_c X+\phi_c)^{p-1}$ with the real unit-peak oscillator $Q$, positive coefficients in fixed compact intervals, on the line or the left half-line ending at a zero of the oscillator, with Dirichlet trace. Write $P_+$ for its separated positive projection, $P_-=1-P_+$. The gap follows from Section~\ref{sec:periodic} by dilation and odd extension for the half-line. Take $B_d$ with the potential formed by replacing $Q$ by the descending cell $Q_d(\sigma,\cdot)$ with identical scaling. Write $\epsilon_\delta=\|Q_d(\sigma)-Q\|_{C^2}$, which tends to zero as the prescribed fraction $\delta\uparrow1$. In particular the changed potential is no larger. By the same quasiperiodic cell minimax argument, the second eigenvalue is still nonpositive and the first stays uniformly positive. Write $P_d$ for the corresponding positive projection.

For $B_0=a\partial_{xx}+V$ on the line or a Dirichlet half-line take the negative of the semibounded form of $-B_0$ on $H^1$ or $H^1_0$ respectively, $a>0$ constant, $V$ bounded smooth and real. The associated domain is $H^2$ with the stated trace by the distributional equation. Bounds are uniform for $a$ in a fixed compact positive interval, $V$ bounded, and a contour in a fixed bounded set separated by a positive distance from the spectrum. Spectral representation and integration by parts bound $(z-B_0)^{-1}$ from $L^2$ to $H^2$. For a smooth bounded weight function $\psi$ with $|\psi'|+|\psi''|\le C$, conjugation by $e^{\delta_{\rm res}\psi}$ perturbs $B_0$ by

\[
 a[-2\delta_{\rm res}\psi'\partial_x+\delta_{\rm res}^2(\psi')^2-\delta_{\rm res}\psi''].
\]
After the resolvent this has norm $<1/2$ for a fixed small $\delta_{\rm res}>0$. Take $\psi$ a smoothed distance to the source interval truncated at the target distance, with the stated uniform bounds, e.g. by convolution on the full line with a smooth unit mollifier. The Neumann series and restriction to the target interval bound the local $H^2$ norm by $C e^{-\delta_{\rm res}\,{\rm dist}}$ times the source $L^2$ norm. Hilbert-valued $C^1$ follows by one-dimensional embedding. The Riesz identities follow in the spectral representation by integrating $(z-\lambda)^{-1}$ or $e^{-tz}(z-\lambda)^{-1}$ on the contour. For two potentials the resolvent difference inserts their difference between two such inverses. Sum over intermediate unit intervals and decrease $\delta_{\rm res}$. This gives the claimed exponential bound times the sup norm of the potential difference. A time integration is unnecessary. Odd reflection at a static zero is valid here because the model potential is even there. It yields the same half-line bounds and the exponentially small image error far from the wall. It is never applied to the physical mixed equation.

With values in any real Hilbert space and uniformly in these parameters, for $t>0$,
\begin{equation}
\begin{split}
 \|P_+-P_d\|_{\infty\to C^1}&\le C\epsilon_\delta ,\\
 \|e^{-t B_\infty}P_+\|_{\infty\to C^1}&\le C e^{-bt},\\
 \|e^{t B_\infty}P_-\|_{\infty\to C^1}
      &\le C(1+t^{1/2}+t^{-1/2}).
\end{split}                                                       \label{eq:model1}
\end{equation}
For $C^1$ data (zero trace in the half-line case), the last estimate omits $t^{-1/2}$. Here and below one can first apply these bounds to compactly supported data in $L^2$.

For the positive pieces use a fixed Riesz contour in $\Re z\ge b>0$ about both positive bands. On the contour the resolvent from data supported on a unit interval to the $C^1$ norm on another interval at distance $D_1$ costs $C e^{-b' D_1}$. For the positive evolution insert $e^{-tz}$ in the contour. The same argument gives $C e^{Ct-b'D_1}$ for $e^{t B_\infty}P_+$.

For $0<t\le1$ the full heat evolution is bounded from sup to $C^1$ at cost $C(1+t^{-1/2})$ by Duhamel with bounded potential and the $L^1$ heat derivative. For $C^1$ data its free term needs no $t^{-1/2}$. On the half-line extend the data oddly and the potential evenly. For $t\ge1$ fix an output unit interval and split the input into the part within distance $M_0(1+t)$ and the rest. The first has $L^2$ norm at most $C(1+t)^{1/2}$ times the sup norm. Spectral nonpositivity gives a uniform $L^2\to C^1$ bound on this part by boundedness of $(1+|B_\infty|)e^{t B_\infty}P_-$ and the normal equation. For each farther input interval, the full evolution has off-diagonal cost $C e^{Ct-b'D_1}$ also in $C^1$. In fact conjugate by $e^{\pm b' X}$ in the direction away from the input. The free generator acquires a constant drift and bounded scalar term, so the heat estimate on successive unit times gives this bound, with the last unit for smoothing. Equivalently do this on the full line with the reflected input, whose reflected distance is no smaller. Subtract the positive evolution and sum the far tail, choosing $M_0$ large. This proves \eqref{eq:model1}, including for passive angular Hilbert variables.

\subsection{A space of terminal values}\label{sec:testspace}

Take the fixed cylinder $[d,N]\times\Sigma$ and terminal measure $b(X)\,dX\,d\omega$ as in Section~\ref{sec:angular}. At sufficiently high $X$, $b\asymp X^{-2}$ and $|b'|\lesssim b/X$. Let the terminal quadratic form on tests be $\mathfrak q$, including any bounded terminal shift. Require the following on $X\ge R_0$, with $R_0$ sufficiently large. A real radial angle $z=\phi(X)\asymp X$ has $k=\phi'\asymp1$, $|k'|\lesssim X^{-1}$, $\phi(N)=z_N$ at a zero of the unit oscillator. The form has a radial comparison with $a_0\asymp1$, $|a_0'|\lesssim X^{-1}$,
\begin{equation}
 \mathfrak q(h)\ge \iint a_0(-|h_X|^2+k^2 V(\phi)|h|^2)
     -\varepsilon_0 \iint (|h_X|^2+|h|^2)
     -C\iint X^{-2}|\Omega h|^2.                              \label{eq:term1}
\end{equation}
Integrals here are in flat $X,\omega$. The comparison only needs $\varepsilon_0$ small fixed, uniformly past $R_0$. This allows an angular shear by the squared triangle inequality. In the applications $V=pQ_d(\sigma_\delta,\cdot)^{p-1}$ or $pQ^{p-1}$ with fixed time and phase. The Dirichlet operator $\mathcal B=\partial_{zz}+V$ on $(-\infty,z_N]$ has spectrum in $(-\infty,0]\cup[b_*,b^*]$, $b_*>0$, as in Section~\ref{sec:models}. Let $P$ be its positive projection. Use also the line projection at patches far from the wall. All spectral and kernel constants can be uniform for $\delta$ in a sufficiently small left neighborhood of 1.

Translate $T_0$ to zero. For a test vanishing in the far past, the integration of $2\langle h_\tau,F\rangle_{\mathscr H}$ in Section~\ref{sec:weighted} now contributes the additional endpoint term
\[
 \mathfrak q(h(0))=\left.\langle (S-qb)h,h\rangle\right|_{\tau=0}
\]
in the unweighted spatial pairing. This is the form to which we apply \eqref{eq:term1}, before any angular conjugation. We construct an admissible test space $\mathcal T$ with $\mathfrak q(h)\ge c\|h\|_{L^2(dX\,d\omega)}^2$ there. In the square argument impose \emph{only} $h(0)\in\mathcal T$ on the unconjugated test. Select the primal by the same representation as before, with its actual highest-index terminal multiplier $M$. Its terminal relation then reads
\begin{equation}
 \int b(X)\langle u_S(X),M(X) h(X)\rangle_{L^2(\Sigma)}\,dX=0
 \quad(h\in\mathcal T),\qquad
 u_S=\mathcal J^{m_0}u_s .                                      \label{eq:term2}
\end{equation}
Here $\mathcal J=(1-\Delta_\Sigma/A^2)^{1/2}$ with $A\ge1$ independent of the limiting parameters in this argument and $m_0=S-s$ a large even integer. Section~\ref{sec:growingrow} treats the case where the angular scale grows. Assume $\mathcal J^{m_0}M\mathcal J^{-m_0}$ is bounded uniformly and differs from $I$ by $o(1)$ as $X\to\infty$ in the limiting family. The multiplier may be an operator on the angular space, local in $X$. The hypothesis can be weakened to a bounded invertible radial scalar plus $o(1)$ if the scalar has bounded logarithmic derivative on the relative scale. Conditions on $M$ concern the composition in \eqref{eq:term2}.

Normalize the upper and lower fields by the same scalar at a sequence of centers $L\to\infty$, $L\le N$. Assume, in these units, on the high part
\begin{equation}
 \|u_s(X)\|_{2,\Sigma}+\|u_S(X)\|_{2,\Sigma}
                  \le C(1+X+L)^{A_0},\qquad
 \|u_s(X)\|_{2,\Sigma}\le C\quad(c_1L\le X\le C_1 L).             \label{eq:term3}
\end{equation}
Here $c_1<1<C_1$ are fixed, with boxes always truncated at $N$. The first bound does not have to hold on the singular low tail. We only require it on the support of the tests. For $R=L^\ell$, $0<\ell<1/3$, cut off the normalized $u_s$ on distance $R$ about $L$ by a function $\chi$ with first two derivatives bounded by $C/R,C/R^2$. Then
\begin{equation}
 \|P_{\rm fr}(\chi u_s)\|_{C^1_X(L^2_\Sigma)}=o(1).               \label{eq:term4}
\end{equation}
Here $P_{\rm fr}$ is the positive projection for the normal comparison with affine phase at the center and the whole line if the wall is farther than $4R$. Otherwise use affine phase based at the wall and the true half-line. A positive constant multiple of the frozen operator has the same projection. No growing power of $R$ multiplies the $o(1)$ in the multiplier hypothesis.

\subsection{Positivity of the boundary term}\label{sec:positivity}

Use harmonics of degree $l$ with $\nu_l$ the eigenvalue of $-\Delta_\Sigma$. Choose $0<\eta_0<1$ and a large constant $Z$. For each degree set
\[
 H_l=\max(Z,(1+\sqrt{\nu_l})^{1/\eta_0}),\qquad
 C_l=P{\bf1}_{z\ge H_l}P\quad\text{on }\operatorname{ran}P .
\]
Let $G_l={\bf1}_{[1-\alpha,1]}(C_l)$ for small fixed $\alpha>0$. Write $\theta_l(z)=\theta(z/H_l)$ where $\theta=0$ below $1/2$, $1$ from 1, smooth and $0\le\theta\le1$. Take $\mathcal T$ to consist of
\[
 h(X,\omega)=(a_0(X)k(X))^{-1/2}
             \sum_l\theta_l(\phi(X))\,v_l(\phi(X),\omega),
 \qquad v_l=G_l v_l
\]
with angular variable in the indicated eigenspace. Extend by zero below the high region. Choose $Z$ so this definition only uses \eqref{eq:term1}. Only finitely many degrees have nonzero range and each $C_l$ is compact on a finite upper strip by elliptic regularity and restriction. The upper trace is zero by Dirichlet. Coefficients used for test traces may be taken smooth with the stated estimates. For $H^1$ coefficients the time trace can instead be extended by the regular Dirichlet heat evolution in reversed time, in the $H^{2,1}$ graph class on the finite cylinder. This latter extension only concerns density of tests.

For $v_l$ in this range, $\int_{z<H_l}|v_l|^2\le\alpha\|v_l\|_2^2$, and $\|v_l'\|_2\le C\|v_l\|_2$ by the band bound. Hence
\[
 \int(-|(\theta_l v_l)'|^2+V|\theta_l v_l|^2)
 \ge (b_*-C\alpha-C/Z)\|v_l\|_2^2 .
\]
In this inequality removal of a gradient square has favorable sign. The change $dX=dz/k$ cancels both leading coefficients in \eqref{eq:term1} with the displayed prefactor. Its derivative only costs $O(1/Z)$ in the form. The angular term on its support costs at most $C Z^{-2+2\eta_0}\sum_l\|v_l\|^2$ by angular orthogonality. Both ordinary form norms are bounded by $C\sum_l\|v_l\|^2$. First take $\alpha$ small, then $Z$ large and $\varepsilon_0$ small. This proves positivity and allows these tests in the time square without requiring the entire positive space. The same construction on two scalar copies has just one cutoff.

\subsection{Localization of the positive projection}\label{sec:localp}

For either $j=0$ or $1$ and $z_c$ within $O(R)$ of $\phi(L)$ let $w=P(-\partial_z)^j\delta_{z_c}$. Denote by $I$ any unit interval on the half-line. Then
\begin{equation}
 \|w\|_{L^2(I)}\le C e^{-b\,{\rm dist}(I,z_c)}.                   \label{eq:term5}
\end{equation}
Indeed the contour estimate of \eqref{eq:model1} sends $L^2$ data on $I$ to the $C^1$ norm near $z_c$ at that cost. This proves the bound by duality. The same argument gives the exponentially decaying unit $L^2$ matrix entries of $P$ and also bounded unit norms of derivatives of its kernel through any fixed order in both variables. For the latter insert $P^2=P$, using the local equation on the contour or the positive band for higher output regularity. For example on disjoint intervals differentiate the homogeneous resolvent equation, and on overlapping intervals use the global band elliptic estimate. The same estimates hold for the line, and reflection at $z_N$ identifies the difference kernel with a reflected line kernel since $V$ is even there. With general $V$ one may assume this symmetry or instead compare by a resolvent cutoff at the wall.

Fix $0<\eta<\eta_0$ and keep $\sqrt{\nu_l}\le L^\eta$. Then $H_l=o(L)$ uniformly. The discarded vector $e_l=(1-G_l)w$ has
\[
 \|e_l\|_2\le \alpha^{-1}\|(1-C_l)w\|_2
      \le \alpha^{-1}\|{\bf1}_{z<H_l}w\|_2\le C e^{-b'L}.
\]
This estimate alone could be lost against a global trace costing a power of a much larger $N$. There is a useful further identity on the rejected space:
\[
 e_l=P{\bf1}_{z<H_l}\widetilde e_l,\qquad
 \widetilde e_l=(1-C_l)^{-1}e_l,\qquad
 \|\widetilde e_l\|_2\le\alpha^{-1}\|e_l\|_2 .
\]
It follows from the spectral cutoff and $\widetilde e_l\in\operatorname{ran}P$. From the matrix entries of $P$, the $L^2(I)$ norm on $I$ to the right of $H_l+1$ has the additional factor $C\exp(-b\,{\rm dist}(I,H_l))$. Consequently on $z\ge Z/2$ one has, for every fixed $B$,
\begin{equation}
 \|(1+z+L)^B(\theta_l G_l w-w)\|_2\le C_B e^{-b''L} .              \label{eq:term6}
\end{equation}
Here on $Z/2\le z\le H_l+1$ use \eqref{eq:term5} for the lost part of $w$ and the ordinary estimate on $e_l$. All constants are uniform in the wall location. This is the reason to use the compression of the sharp spatial indicator \emph{on the model band}. It gives simultaneous positivity for all linear combinations and a second localization of the discarded space.

\subsection{Testing the terminal value}\label{sec:terminalpair}

Let $v$ be any unit angular vector supported in the low degrees just specified. In \eqref{eq:term2} insert $v_l(z)=G_l w\,\mathcal J^{-m_0}\Pi_l v$ where $\Pi_l$ denotes the angular projection. Move $\mathcal J^{m_0}$ onto $M$ and the test. The resulting multiplier is $\widetilde M=\mathcal J^{m_0}M\mathcal J^{-m_0}$. In the $z$ variable the remaining scalar weight is
\[
 D(z)=b(X)(a_0 k)^{-1/2}/k \asymp X^{-2}.
\]
Divide by $D(z_c)$, and use \eqref{eq:term6}, with angular orthogonality \emph{before} applying the bounded multiplier. By \eqref{eq:term3} the error is exponentially small, by weighted Cauchy--Schwarz with any $B>A_0+4$. The union of the original test supports lies in $z\ge Z/2$ where the chart is defined. On the relative patch $D(z)/D(z_c)=1+O(|z-z_c|/L)$ and $\|\widetilde M-I\|=o(1)$. Outside it, the polynomial bound in \eqref{eq:term3} times \eqref{eq:term5} has summable tail $O(\exp(-b'''L))$. Thus \eqref{eq:term2} tests $u_s$ against $w v$ up to $o(1)$ after restricting to $z\ge Z/2$. For the degrees above $L^\eta$, with $A$ fixed, \eqref{eq:term3} gives $O(L^{A_0-m_0\eta})$ on the relative patch directly by $\mathcal J^{-m_0}$, so choose $m_0\eta>A_0+1$. This proves that both the value and the derivative of the projected local field tend to zero uniformly for $z_c$ under consideration. The bounds are dimension-free in the angular Hilbert norm. They do not sum an error over the number of angular harmonics.

Inserting the spatial cutoff costs $O(1/R)$ by subtracting its value at the point of evaluation and using \eqref{eq:term5}, for either test. Outside a doubled support the kernel acts on the cutoff field with error $C e^{-cR}$ by the same bound. If the wall is far use the line kernel in this argument, with the exponentially small reflected error. For a near wall use the affine phase $z_f$ agreeing at the wall, and otherwise the affine phase agreeing at the center. On every patch in use $|\phi-z_f|\lesssim R^2/L$, $|k-z_f'|\lesssim R/L$. The kernel and its first derivative composed with $\phi$ and with $z_f$ on both variables differ by at most $C(R^2/L)e^{-c|X-X_c|}$ by the bounds following \eqref{eq:term5}. The normal Jacobian in the integral and the outer first derivative cost $O(R/L)$ similarly. A center-based phase on the line can have arbitrary offset. Near the wall the same boundary is used in both integrals. This proves \eqref{eq:term4}. A cutoff close to the line/half-line threshold may use the doubled support before deciding which model to use.

We shall use exactly this space in the transposition argument. In particular \eqref{eq:term4} concerns the field in \eqref{eq:term2} selected with these tests.

\subsection{A strict bound up to the beginning of the final interval}\label{sec:earlytop}

We use the terminal restriction in a maximum argument for the final linear equation. In the local frame $(z,z_X)=(F\xi,F_1\xi)$ with $\xi=(\beta,\mu)$, $m=b/a_0$ and $D=W_0/\langle U^2\rangle$. Section~\ref{sec:rates} treats the other applications.

Let $n>4$ be fixed and $c>D_{\max}n(n+1)$, where $D/m\le D_{\max}y^2$ on the macro boxes of Section~\ref{sec:weakphase} (notation of \eqref{eq:gr9}, $y=X/L$). The unknown has had its factor $e^{c\tau}$ divided out and its other purely temporal weights restored, so the left side of \eqref{eq:gr1} has the extra term $bc z/L^2$. Retain the same frame definition, including on the short terminal interval. Form
\[
 M_*=\sup_{X\ge X_0,\tau\le0}X^n\max(|\beta|_s,|\mu|_s).
\]
Assume the regular-domain supremum is finite and that the compact region up to $4\Lambda^B$ costs at most $\Lambda^{C_*}H$, where $H$ is the source size, and the high jets in index $s+M$ cost $\Lambda^{C_*}H X^2$. Here $C_*$ may be enlarged by fixed amounts. On high boxes suppose the lower source costs $\Lambda^{C_*}H L^{-n-2}$ through the unit orders used below. We will rule out $M_*/(\Lambda^{C_*}H)\to\infty$ along $K\to\infty$. At any escaping center $L\ge\Lambda^B$ normalize by dividing by $M_*L^{-n}$. The field and first derivative are bounded, both frame components are bounded by $y^{-n}$, the normalized high bound is $O(L^{n+2})$ and the normalized source is $o(L^{-2})$. Increase the allowance $10$ of \eqref{eq:gr5} there to $n+10$, and $M$ accordingly. The basic local unit estimates through degree 4 need only a finite reserve, e.g. through 8 at the high index. At the terminal time one uses the same frozen estimate with a cutoff zero at the earlier time only. To see this, solve the frozen equation from the cutoff's initial zero value with its source set zero after the real endpoint. The full-line second derivative estimate bounds the derivatives on the original interval, by uniqueness there.

Suppose for every earlier top $\tau_c\le -D_{\log}\log L/L^2$ that on a relative spatial box and a fixed earlier time interval, plus $H_{\log}\log L$ forward microscopic units, the coefficients meet the assumptions of Sections~\ref{sec:graphhyp}--\ref{sec:weakphase} with this killing. A fixed uniformly comparable microscopic clock gives the same argument after changing the constants. Choose $H_{\log}$ large first and $D_{\log}$ sufficiently large for the genuine margin before any switch at comparable labels. These conditions are imposed only for a finite range of comparable labels about each center. We require the actual first time derivatives in the energy test there. In particular a small displacement in $C^0$ alone does not justify it.

The proof of \eqref{eq:gr8} survives this time margin. Replace the squared cutoff measure for $t>0$ relative to the chosen top by the additional weight $e^{-\varrho t}$ with $\varrho>0$ small fixed, cutting to zero on the last unit. Normalize by the original volume $L^3$. Last-unit derivative terms are $O(L^{-20})$ by the uniform unit bounds and the choice of $H_{\log}$. In the $z_t$ test the sign of the weight derivative is favorable. For the covariance identity use
\[
 \mathcal E=|\mu|_s^2/2+(\mu,c_1R)_s
       \ge \tfrac14|\mu|_s^2-C(|\zeta|_s^2+\lambda^2).
\]
Indeed $R$ includes just the additional bounded $bc z/L^2$ and $k_C\mu$ is absorbable. The adverse cost is at most $C\varrho(Y^2+\lambda^2)$ and can be absorbed. The quartic test and \eqref{eq:gr7} use the same weighted measure. This proves \eqref{eq:gr8} through the top on the earlier box. In particular $|\mu|_s=O(L^{-a_1})$ there for some $a_1>0$. The phase variation at fixed top over any patch $O(L^\ell)$, $\ell<1/3$, is $O(L^{2\eta+(\ell-1)/4})$ by the Hölder bound. This is a \emph{power} even if the actual global maximum estimate is only qualitative.

In \eqref{eq:gr9} the extra term is $mc\beta$ on the left. This follows by averaging the same $U^2$ as in the time term, integrating a primitive against $\beta$ with bounded derivatives in root mean square as stated there. In the spatial gradient test, integration of $\partial_h E_2$ by parts up to the top gives a bounded endpoint term. The only time divergences are bounded coefficients times $\mu$ and $m P_L\beta_y$ from the primitive, and $|\beta_y|_s\le CL$ at the top by the unit estimates, while $P_L=O(1/L)$. The endpoint energy has favorable sign. Use a kernel sampling times at lag in $[L^{-2\kappa},2L^{-2\kappa}]$ for the last regularization. Then
\[
 (m\partial_h-D\partial_{yy}+mc)y^{-n}
       \ge m [c-D_{\max}n(n+1)]y^{-n}.
\]
The comparison of Section~\ref{sec:growing}, with this supersolution and the same wall alternative, yields $|\beta(1,0)|_s\le1-c_0+o(1)$ for \emph{every} such earlier top. The fixed $c_0>0$ depends only on the strict killing margin, relative cylinder size and bounds on the leading scalar coefficients. In particular smallness thresholds for errors may be chosen after $c_0$.

\subsection{Closing the estimate up to the terminal time}\label{sec:lastlog}

Here are sufficient short-interval hypotheses, in addition to Section~\ref{sec:earlytop}. Use $s'=L^2\tau$ or the corresponding exact center microscopic clock, on $[-D_{\log}\log L,0]$. Write $Z$ for the normalized lower field with $\mathcal J^s$ applied. Use a cutoff as in Section~\ref{sec:testspace} and put $Y=\chi_0 Z$. Require its terminal hypotheses on this very field and the following actual local comparisons through the stated orders.
\begin{itemize}\item On the patch the normalized equation has bounded unit coefficients, time density radial bounded above and below, principal close to a uniformly positive radial scalar, and angular terms of the scale in \eqref{eq:gr1}, now only with bounded coefficients in that display. The unit estimate applies. After dividing the equation by its scalar time density, the normal coefficients differ from those of $B_\infty$ in the lower angular multiplier norm by at most
$C_\delta L^{-a_2}(1+\log L)^j+C\epsilon_\delta e^{b_1 s'}$, for fixed $a_2,b_1>0$ and finite $j$. The source in those units is power-small. The coefficient of $\epsilon_\delta$ and $b_1$ can be taken uniform near $\delta=1$.
\item Throughout the patch and time interval the first frame column and its normal derivative are within $O(L^{-a_2})$ in the lower multiplier norm of $A_\infty,A_\infty'$ where $A_\infty$ is a bounded constant multiple of $Q'(k_c X+\phi_c)$, so $B_\infty A_\infty=0$. The other column and the inverse row have uniformly bounded norms. Assume these bounds on the same unknown as in the early part, or after an invertible change within $O(L^{-a_2})$ of the identity in value and first derivative. The density in Section~\ref{sec:testspace} is understood, with relative variation $O(R/L)$ on the patch. The wall in the model must be a stationary zero to the indicated accuracy. Merely setting the actual finite-wall potential to be even is insufficient.

\end{itemize}

At the early endpoint $s_a$, Section~\ref{sec:earlytop} gives
\[
 Y(s_a)=\chi_0 A_\infty\beta_0+O_{C^1}(L^{-a_3}),
 \qquad \|\beta_0\|\le1-c_0+o(1)
\]
for some $a_3>0$. Indeed $\beta_0$ is the angular vector at the center after applying $\mathcal J^s$, and the actual value and derivative are given by the two exact frame rows. At a patch touching the wall use $\beta_0=0$ by the Hölder estimate from zero wall trace. The same applies on a patch within $O(R)$ of the wall if the larger relative box contains the wall. Hereafter take $\ell$ small enough for all the supplied coefficient estimates, then $\eta$ small and $M,B$ large in the order already given. The polynomially small variation follows from the true relative powers, independently of the rate at which the center norm approaches its upper bound.

On the whole short interval
\[
 Y_{s'}=B_\infty Y+F,\qquad
 \|F(s')\|_\infty\le C_\delta L^{-a_4}+C\epsilon_\delta e^{b_1 s'}
\]
for some $a_4>0$. Use the unit bounds on $Z,Z_X,Z_{XX}$ and \eqref{eq:gr5} to pay $O(L^{-2+2\eta})$ for the angular terms and $O(R^{-1})$ for the spatial cutoff commutator. Absorb fixed powers of $\log L$ by decreasing $a_4$. All such estimates refer to the actual lower unknown. At the terminal time, \eqref{eq:term4} gives $\|P_dY(0)\|_{C^1}=o(1)$ and \eqref{eq:model1} gives $\|P_+Y(0)\|_{C^1}\le C\epsilon_\delta+o(1)$.

Use the exact Duhamel formulas in $P_-$ from $s_a$ and in $P_+$ backwards from 0. Only the bounded positive spectral band is evolved backwards. Both forcing contributions are $O(\epsilon_\delta)+o(1)$ in $C^1$ by \eqref{eq:model1} since a polynomial in $\log L$ times $L^{-a_4}$ vanishes, and the integral of $(1+t^{1/2}+t^{-1/2})e^{-b_1 t}$ is finite. The initial $C^1$ error also survives multiplication by $O(\sqrt{\log L})$. For the leading datum, $B_\infty(\chi_0 A_\infty)=[B_\infty,\chi_0]A_\infty=O(R^{-1})$, and the separated positive inverse gives $\|P_+\chi_0 A_\infty\|_{C^1}=O(R^{-1})$ by the fixed contour with factor $1/z$. Integrate $e^{t B_\infty}P_- B_\infty(\chi_0 A_\infty)$ over the elapsed time to get $O((1+\log L)^{3/2}/R)$. At the wall the leading datum is zero. We conclude
\[
 \|Y-\chi_0 A_\infty\beta_0\|_{C^1}\le C\epsilon_\delta+o(1)
\]
through the short interval. At the center use the inverse row to conclude
$|\beta|_s\le1-c_0+C\epsilon_\delta+o(1)$ and $|\mu|_s\le C\epsilon_\delta+o(1)$ in normalized units. Choose $\delta$ sufficiently close to one after the uniform constants and deficit, but before choosing $K$. This excludes an escaping near-maximum. Together with Section~\ref{sec:earlytop} it gives $M_*\lesssim\Lambda^{C_*}H$ under the stated assumptions.
\section{A uniform inverse at two angular orders}\label{sec:inverse}

The estimate of Section~\ref{sec:angular} concerns the slowly moving field $o$. There will be two further changes, a correction with a long spatial tail and the actual descent from a stationary oscillation. We give a sufficient criterion for these changes, retaining a fixed power of time on both sides of the inverse. The hypotheses on the displaced coefficients will be checked as the fields are constructed.

\subsection{The sign of the change during descent}\label{sec:descsign}

We first give the scalar model of the estimate. Here $V$ is the potential of the actual pure profile, $V_d$ its difference from the potential of the extrapolated incoming profile, in the spatial operator before multiplication by the mobility. Both use the same dilated variables. In this comparison only, write $j_\infty$ for the square of the dilation in \eqref{eq:ovalunits}, $\Phi$ for the supplied phase position differing from $X$ by $O(B)$ with $B=e^{5D\tau}X^{-3/2}$ as in Section~\ref{sec:extension}. In particular no $X$-dependent mobility is denoted by $j_\infty$. Let $\lambda_a$ be the positive exponent of Section~\ref{sec:cell}. For sufficiently large fixed $C_-$, call $\tau\ge-C_-\log X/X^2$ the active region at high $X$. There put

\[
 w_a=\exp(\lambda_a j_\infty X^2\tau),\qquad V_0=p Q_d(j_\infty X^2\tau+\sigma_\delta,\phi_q(X))^{p-1},
\]
where $\sigma_\delta$ is the shift for fraction $\delta$ and $\phi_q$ the actual lifted stationary angle in unit-peak convention. On this interval, uniformly as $X\to\infty$,
\begin{equation}
 |V_d|\lesssim w_a,\qquad
 -\partial_\tau V_d\ge c_\delta X^2 w_a V_0-o(1)X^2 w_a,\qquad
 |V|\le C V_0+o(1).                                                 \label{eq:pureobs6}
\end{equation}
For clarity these are pointwise statements, including the loss near the zeros. To obtain them center the patch of Section~\ref{sec:descent} at an incoming zero with $L=i d_*=j_\infty^{1/2}X+O(1)$. Its nonlinear time is $s=L^2\tau$, and the change in the drift-free fast position at fixed $X$ costs $O(L^{-1})$ per microscopic time. At its base the pure phase agrees with the stationary one up to a power by Proposition~\ref{prop:rate} and the simple zero. The shift from $\Phi-X$ costs $O(B)$, and $s-j_\infty X^2\tau=O(\log X/X)$. The actual height shift differs from $\sigma_\delta$ by a power since the delay is now fixed. Thus the difference of potentials and its microscopic derivative equal those of the leading descending cell minus the stationary cell, multiplied by the constant amplitude power $j_\infty$, up to $o(1)w_a$. Use the sharpened difference in Section~\ref{sec:taylor}, with the target strip \emph{fixed first}, so that angular position errors, changes in the amplitude factors and transport terms multiply the difference. A bound on each potential separately would not give this result. The fixed shifts are bounded for fixed $\delta$. At the leading cell $-Q_{d,t}/Q_d\ge c_\delta e^{\lambda_a j_\infty X^2\tau}$ on the arches by the past expansion and strict decrease, also up to the endpoints by Hopf on $-Q_{d,t}$ and on the cell. This proves \eqref{eq:pureobs6}.

In the earlier region $V_d=0$ before the Taylor splice, and between that splice and the active strip it and its microscopic derivative can be made $O(X^{-P})$ for fixed $P>6$. On the part between $-T$ of Section~\ref{sec:descent} and the chosen strip this follows from the same difference and $C_-\lambda_a j_\infty>P+2$. Earlier, Taylor comparison in the true incoming region gives the stated precision. Near the starting point of the comparison use a larger window of actual early derivative bounds than is needed for Taylor extrapolation. The earlier cutoff for time derivatives and Taylor order is selected before the last negative matching margin. Fixed compact regions have a bound $C_R e^{b_a\tau}$ because the difference vanishes for sufficiently negative time.

For the scalar observation estimate write $E=X^2(\partial_{XX}+V-q_{\rm low}/X^2)h$, $q_{\rm low}\ge c>0$ and $\mathscr H=L^2(X^{-2}dX)$. Let $b_a>0$ be a fixed extension rate. Take $R_d$ large and later $R_l\gg R_d$. Extend $w_a$ before activation by its value at activation times $\exp(b_a(\tau-\tau_a(X)))$, where $\tau_a=-C_-\log X/X^2$. Set $M=X^2 w_a$. Its relative logarithmic derivative in space on $X\ge R_d$ is $O(\log X/X)$, in the Lipschitz sense at the interface. On the inactive part $X^2 M\lesssim e^{b_a\tau}$. With all unmarked integrals in $dX$,

\begin{equation}
 \int_{2R_d}^N M h^2
 \le C\left(\int_{\rm active,\ X\ge R_d} M V_0 h^2+
              \|E\|_{\mathscr H}^2+C_{R_d}e^{b_a\tau}\|h\|_{\mathscr H}^2\right).
                                                                    \label{eq:pureobs7}
\end{equation}
Indeed, on each bounded-size period of the high oscillator there is a subinterval of fixed length with $V_0$ bounded below. Extend its definition to the inactive part by the same formula. The angle has derivative comparable to one. The elementary mean estimate using the integral of $h_X$ across the cell controls the weighted norm by observation plus gradient, using comparability of $M$. At a truncated last cell use the zero trace instead. Test $(\partial_{XX}+V-q_{\rm low}/X^2)h=X^{-2}E$ by $\chi^2 M h$ with cutoff between $R_d$ and $2R_d$. The cutoff costs a compact term, the derivative of $M$ an arbitrarily small multiple of the norm, and $q_{\rm low}$ is favorable. The potential term uses \eqref{eq:pureobs6} on the active region and boundedness with the inactive weight elsewhere. The forcing costs a small multiple of the norm plus $C\|E\|_{\mathscr H}^2$ since $M\lesssim X^2$. Combine and absorb. This proves \eqref{eq:pureobs7}.

\subsection{One negative angular derivative in the spatial estimate}\label{sec:neg}

Three issues interact. One needs uniform angular product constants, a time estimate on the commutator in the remote past and a local terminal projection independent of the total length $N$. We use a negative angular norm in the strong spatial estimate, vary the angular norm with time in transposition only, and make the terminal selection of Section~\ref{sec:testspace}. The strict inequality between time exponents of source and output is essential. The earlier inverse on the long slow interval does not have this margin.

Use the notation of Section~\ref{sec:angular}, including \eqref{eq:fm1}--\eqref{eq:fm9}, with $T_0=0$. For clarity $x$ denotes the high label, $L=\|\sqrt{s_0}\Omega h\|$ the angular energy and $e=e_0\exp(\rho\tau/\Lambda)$. Constants may depend on the fixed orders and fixed thresholds but not on $\Lambda,N,d$. In this section $q$ is nonnegative and bounded, and the temporarily fixed angular scale $A_0$ satisfies $1\le A_0\le C\Lambda$. Write
\[
 J=(1-\Delta_\Sigma/A_0^2)^{1/2},\quad
 |g|_-=\|J^{-1}g\|_{2,\Sigma},\qquad
 \|f\|_-=\||f|_-\|_{L^2(dx)} .
\]
All coefficient bounds for the original form, including the nonradial parts in Section~\ref{sec:weighted}, are required also through $S+5$ \emph{unscaled} rotations for an even $S$. More precisely the high nonradial parts of $a,a',V$ are $O(e/x)$, of $s$ are $O(s_0 e/x)$, $v,v'=O(e)$ with $v'=O(e/x)$, $d_a=O(s_0 e)$, $e_i=O(s_0 e/x)$. The shared-root quotient obeys the bounds of Section~\ref{sec:weighted} and the nonradial part of $b\dot A+r$ is $O(e/x^2)$. The angular derivatives of bounded frame and inverse entries are bounded. If $p_c$ varies in angle its deviation from a positive radial function and the first angular derivative of this deviation are small. These properties are preserved by bounded scalar changes with the corresponding bounds. At low labels the only nonradial principal issue is excluded as in Section~\ref{sec:weighted}. As usual there is a spare compact interval for each fixed transition.

For the symmetric old spatial operator and any sufficiently high cutoff $\chi$, we have
\begin{equation}
 \|\chi\mu\|_-+\|\chi R\|_- \ \le\ C(E+A_0 L/\Lambda),            \label{eq:hy1}
\end{equation}
where $E=\|b^{-1}(S_{\rm old}-q b)h\|_{\mathscr H}+\|h\|_{\mathscr H}$, $\mu$ and $R$ are the frame quantities in \eqref{eq:fm7}. Here $\chi$ equals 1 through the upper wall. To prove it use the weighted estimate \eqref{eq:fm6} and \eqref{eq:fm4}. Multiplication in $|\cdot|_-$ is uniformly bounded by a $C^1$ coefficient norm, by duality. Since $|\Omega f|_-\le C A_0\|f\|_2$, the nondivergence expansion gives
\[
 \|\chi x S_a h\|_-\le C(E+A_0 L/\Lambda).
\]
Indeed the diagonal term uses $x s_0\le C\sqrt{s_0}/\Lambda$, the mixed one needs the negative norm because $x^2\sqrt{s_0}|v|\le C e x/\Lambda$ would grow in a direct application of \eqref{eq:fm6}. Use $|\Omega h'|_-\le C A_0\|h'\|_2$, giving $C e A_0 E/\Lambda^2$. The prescribed upper bound on $A_0$ makes this $O(e E/\Lambda)$. For the normal square use \eqref{eq:fm6}, and the two first orders use \eqref{eq:fm4}. The remaining terms give
\[
 \|\chi x R\|_-\le C(E+A_0 L/\Lambda+\|\chi\mu\|_-)
\]
by the true residual and $|K_C|\lesssim x^{-1}$. Integrate the derivative of the negative-norm inner product of $\beta,\mu$ multiplied by $\chi^2$. There is no upper boundary term. The leading term $(\mu,p_c\mu)_-$ dominates a fixed multiple of $|\mu|_-^2$. The error from $\beta'$ costs $C\|\chi R\|_-\|\chi\mu\|_-$, that from $\mu'$ costs $C E\|\chi xR\|_-$ and the cutoff derivative costs $C E\|\chi\mu\|_-$. Use $\|\chi R\|_-\le(\inf_{\chi\ne0}x)^{-1}\|\chi xR\|_-$ and choose the fixed plateau sufficiently far out. Absorption proves \eqref{eq:hy1}. On compact collars use the corresponding strong tests with constants depending on the collar.

For $f_*=J^{-S}fJ^S$ there is the refined bound
\begin{equation}
 \|(f_*-f)u\|_2\le C_S A_0^{-1}
    \left(\sum_{1\le|\gamma|\le S+1}\|\Omega^\gamma f\|_\infty\right)|u|_- .  \label{eq:hy2}
\end{equation}
Indeed in $[f,J^S]$ at least one derivative hits $f$, leaving at most $S-1$ derivatives on $u$. Pair with $J^{-S}$ applied to a unit vector, transfer those derivatives to the other side by integration by parts, then take the $J^1$ norm there. Terms with $j$ derivatives on $f$ have prefactor at most $C A_0^{-j}$ after the remaining derivatives on the test, since $J^1$ uses rotations divided by $A_0$. The same proof works for first and second commutators with rotations. The estimate is valid for a matrix of such multiplication operators. Products with the conjugated multiplier are bounded on the negative space as well because the unconjugated part acts by duality, and \eqref{eq:hy2} maps the negative space to $L^2$.

Put $M=G_*G^{-1}$ using the common-root quotient as in Section~\ref{sec:angular}. Then $M-I$, its first two spatial derivatives and the indicated angular commutators have the bound \eqref{eq:hy2} with $C e/(A_0x)$. In the normal part of $\mathcal G_* M-M\mathcal G$ the coefficient acting on $\beta$ is exactly $(b\dot A+r)_*-M(b\dot A+r)$ and costs $C e/(A_0 x^2)$, by the same computation as in Section~\ref{sec:weighted}. The other two coefficients acting on $\mu,R$ now map $|\cdot|_-$ to $L^2$ at cost $C e/(A_0 x)$. By \eqref{eq:hy1} the normal error, measured after division by $b$ in $\mathscr H$, is at most
\begin{equation}
                C_S(e E/A_0+e L/\Lambda).                       \label{eq:hy3}
\end{equation}
In a compact transition the ordinary strong derivative estimate suffices for the same result. In the low region use the bounded commutator of the nonradial potential divided by $b$.

For completeness the angular terms obey \eqref{eq:hy3} too. The commuted second-order diagonal has coefficient $O(s_0 e/(A_0 x))$ in \eqref{eq:hy2}, with the action of $M-I$ estimated in the same way. After multiplication by $x$ this is paid by $C e\|s_0\Omega h\|\le C e E/\Lambda$ by \eqref{eq:fm4}. The commuted mixed coefficient costs $C s_0 e/A_0$ and hence $C e\|x s_0 h'\|\le C e E/\Lambda^2$ after using one inverse angular derivative. The other commuted second derivative costs $C s_0 e^2/A_0$ and uses \eqref{eq:fm6} there. The first derivatives and $[\Omega_i,M]$, $[\Delta,M]$ terms are bounded directly by \eqref{eq:fm4} since $\Lambda x\sqrt{s_0}\lesssim1$ and $[\Delta,M]$ has only one angular derivative on the field. In the terms with spatial derivatives of $M$ the bounds on these derivatives are the same as for $M-I$. This proves \eqref{eq:hy3} for the old conjugation. The $eL/\Lambda$ term can be paid even though the angular square has coefficient only $c/\Lambda$.

\subsection{A time-dependent scale in the test norm}\label{sec:scale}

Fix $0<c_{\rm out}<c_{\rm mid}<c_{\rm in}$, all independent of the large parameter. We will require $c_{\rm out}$ above the strict high comparison threshold. For $\tau\le0$ take
\[
 A_0(\tau)\asymp\min(1+|\tau|/B,\Lambda)
\]
equal to 1 at zero, with a smooth saturation, $|\dot A_0|/A_0\le C/(B+|\tau|)$ and $B$ a large fixed constant. For the highest field $J(\tau)^S z$ the test operator includes $J^{-S}\partial_\tau J^S$ in addition to the fixed-scale conjugation. Its operator norm is bounded by $C_S/(B+|\tau|)$, by taking the logarithmic derivative on each eigenspace. The scale derivative of the test multiplier $M$ has the same bound, by the product rule and boundedness of the two conjugated zeroth order operators. This term is treated as a separate error before using the fixed-scale identity on the $\beta$ coefficient in Section~\ref{sec:neg}. No derivative of a time-dependent harmonic projection is involved.

An additional part of the scalar shift, with initial value zero in the remote past, is chosen by
\begin{equation}
 q_{\rm small}'=C_*\left(\epsilon+(e/A_0)^2+(B+|\tau|)^{-2}\right),
 \qquad \epsilon=e/\Lambda .                                     \label{eq:hy4}
\end{equation}
Its supremum is bounded by $C'_*(e_0+B e_0^2+1/B)$ since the saturated tail contributes at most $C e_0^2/\Lambda$ to the integral. For any required fixed $C_*$ take $B$ large first and then $K$ large so that $0\le q_{\rm small}\le(c_{\rm in}-c_{\rm mid})/2$. In particular this shift need not have bounded integral over the entire past. The extra part of the squared norm has the correct sign. The cost \eqref{eq:hy3} involving the unforced $\|h\|_{\mathscr H}$, the varying-scale derivative and the original lower terms are absorbed by \eqref{eq:hy4}, while the coefficient on the spatial residual is small and $e/\Lambda=o(\Lambda^{-1/2})$. This works on the core and the active region as described next.

\subsection{Two changes of the potential}\label{sec:hybrid}

We state the hypotheses on the two changes. In this paragraph all derivative bounds used in angular multiplication are again \emph{unscaled}, with the finite reserve in Section~\ref{sec:neg}. Quantities denoted by $o_R(1)$ can be made small by taking the high threshold large and then $K$ large. Let

\[
 S_h=S_{\rm old}+\chi_l Z_l+Z_d,\qquad
 F=b^{-1}(S_h-q b)h,\qquad E_h=\|F\|_{\mathscr H}+\|h\|_{\mathscr H}.
\]
Here the suffix on $S_h$ denotes the hybrid symmetric form, independent of the test $h$. Assume the following.

\begin{itemize}

\item The late compact potential satisfies $\|b^{-1}\chi_l Z_l\|+\|\partial_\tau(b^{-1}\chi_l Z_l)\|\le C(1+R_l^{2-\mu})\theta(\tau)$ in scalar sup, $1<\mu<3/2$, $0\le\theta\le C e^{c_*\tau}$, $c_*>0$. Its unscaled angular derivatives in this fixed compact patch after division by $b$ are $o_K(1)\theta$. Only that last zeroth-in-time estimate is used for its angular commutator. The other late perturbations with the same time density have strong bound $C R_l^{1-\mu}(1+\sqrt q/R_l)\theta E_h$ after multiplication by $M$ and conjugation. A sufficient condition for this is the following set of bounds in ordinary angular derivatives, namely high $O(\theta x^{-1-\mu})$ changes of normal coefficients, $O(s_0\theta x^{-1-\mu})$ of the angular second coefficient, $O(s_0\theta x^{-\mu})$ of the mixed term, and the stated lower terms, supported above $R_l$ for the perturbations outside the compact reaction. Indeed use \eqref{eq:fm4}, \eqref{eq:fm6} with $E_h$ and starting radius $R_l$ in \eqref{eq:fm6}. In these two weighted tests only bounded potential, bounded unscaled angular derivative and the low sign up to a compact term are needed. With $M$ inserted one expands the derivative on the product. Its lower derivative terms use \eqref{eq:fm4}, and $J^{-S}fJ^S$ preserves the coefficient bounds by \eqref{eq:hy2}.
\item For $x\ge R_d$ in the active strip $\tau\ge -C_-\log x/x^2$ let $w_a$ be a common radial envelope with $0<w_a\lesssim1$, $\partial_x\log(x^2w_a)=o_R(1)$. Require $|Z_d|\lesssim w_a$, $-\partial_\tau Z_d\ge c x^2w_a V_0-o_R(1)x^2 w_a$, with $V_0\ge0$ uniformly bounded below on a fixed subinterval in every bounded-length phase period, and the hybrid potential bounded by $C V_0+o_R(1)$ there. Each positive angular derivative of $Z_d$ costs $o_R(1)w_a$. On earlier high strips $Z_d$ and its required angular derivatives are zero or $O(x^{-P}e^{c_0\tau})$, with $P>6$ and the same bound on the microscopic time derivative. On compact patches its size and first macro derivative after division by $b$ are bounded by $C_R e^{c_0\tau}$, and the positive angular derivatives of $b^{-1}Z_d$ by $o_K(1)e^{c_0\tau}$ there. The compact exponential can always be used for a fixed finite time support. The $o_R(1)$ bounds refer to every prescribed finite list of derivatives. No pointwise division by $V_0$ is needed.
\item Tiny earlier corrections are allowed via the actual shared-root update of Section~\ref{sec:rootchange} below. Its extra cost is required to be at most $K^{-\zeta}\exp(\rho'\tau/\Lambda)(E+L)$ for some fixed $\zeta,\rho'>0$ after the polynomial normal losses, unscaled derivatives and conjugation. Here $E$ is the old quantity. The total test multiplier remains local in $x$, uniformly bounded with bounded inverse, its commutators with the fixed terminal $J^{m_0}$ as in Section~\ref{sec:testspace}. This update has to concern the same physical reference and cannot be justified by taking separate inverses. Because its multiplier is conjugated multiplication, the equality for the active potential still holds before adding $J^{-S}\partial_\tau J^S$. All scale derivatives have the bound already stated.

\end{itemize}

The square estimate follows directly under these conditions. In detail extend $w_a$ as in Section~\ref{sec:descsign} so $x^4w_a\lesssim e^{c_0\tau}$ on the earlier region, with relative spatial derivative small. For this require on the switching curve $\tau_a=-C_-\log x/x^2$ that $x^4w_a(\tau_a(x),x)\lesssim1$ and that the total derivative of $\log[x^2 w_a(\tau_a(x),x)]$ along it is $o_R(1)$. These follow for the radial exponential with slowly varying positive rate bounded away from zero, of derivative $O(1/x)$, for sufficiently large $C_-$. Use the boundary value times $\exp(c_0(\tau-\tau_a))$ on the earlier side. With $I=\int_{x\ge 2R_d}x^2 w_a |h|^2$, use \eqref{eq:pureobs7} on each ray and integrate over angles. The derivative test now uses the full form. Its positive gradients $a|h'|^2+s|D_i h|^2$ pay the derivative of the multiplier because $\sqrt s|v_i|\lesssim1/x$ and the logarithmic derivative is small. Uniformly this gives
\[
 I\lesssim \int_{\rm active,\ x\ge R_d} x^2 w_a V_0 |h|^2
          +\|F\|_{\mathscr H}^2 + C_{R_d}e^{c_0\tau}\|h\|_{\mathscr H}^2 .
\]
Also $E\le C(E_h+\sqrt I+C_{R_d,R_l}(\theta+e^{c_0\tau})\|h\|_{\mathscr H})$. One first fixes $R_d$ large for the active errors, then takes $R_l\gg R_d$ and
\[
 q=c_{\rm mid}+q_{\rm small}+q_d+q_l,\quad
 q_d'=C_{R_d}e^{c_0\tau},\qquad
 q_l'=C(1+R_l^{2-\mu})\theta .
\]
Take $q_d,q_l$ zero at $-\infty$ with large enough indicated constants. They are integrable and $\sqrt{\sup q}/R_l$ is bounded with this order of choices. Fix $C_*$ and $B$ in \eqref{eq:hy4} after these choices. The angular commutator of $Z_d$ in $\mathscr H$ has bound $o_R(1)\sqrt I+o_K(1)C_{R_d} e^{c_0\tau}\|h\|_{\mathscr H}$, by \eqref{eq:hy2} or its ordinary $L^2$ version and $w_a^2\lesssim w_a$. For the factor $M-I$ use the same direct size estimates. All remaining compact costs carrying $\epsilon$ or $e/A_0$ are small after $K$ is large. The tiny update is harmless by the terminal Hardy estimate and exponential smallness in $\Lambda$.

Use the space of Section~\ref{sec:testspace} at time zero on the original tests, requiring \eqref{eq:term1} for $S_h-qb$. Its threshold can be increased after all the shifts are bounded. Expanding the square as in Section~\ref{sec:angular} now gives control of
\begin{equation}
 \|h(0)\|_{\mathscr H}^2+
 \int_{-\infty}^0\!\!\left(\|h_\tau\|_{\mathscr H}^2+\|F\|_{\mathscr H}^2+
      I+\Lambda^{-1}L^2+
      [\theta+e^{c_0\tau}+(e/A_0)^2+(B+|\tau|)^{-2}]
                       \|h\|_{\mathscr H}^2\right)d\tau .         \label{eq:hy5}
\end{equation}
In using \eqref{eq:hy3} against the hybrid norm it is essential that $w_a$ in the active strip is bounded. Compact constants multiplying $\sqrt I$ do not occur in the $o_R(1)$ active errors. Constants multiplying the old adverse $\epsilon E^2$ may depend on fixed $R_l,R_d$ since $\epsilon$ is then taken small. This establishes the estimate first on regular test cylinders.
\subsection{Uniform local regularity}\label{sec:localreg}

We give the local estimates used for the selected solution. In a box centered at $(x_c,\tau_c)$ let $r=1$ at large labels, $r\asymp x_c$ at small labels. Use time unit $r^2/j_c$ with the actual mobility at the center. Freeze the angular scale $\kappa_{\rm box}=r^2\alpha_{{\rm rad},c}/j_c$ in the entire box and count a derivative $\sqrt{\kappa_{\rm box}}\Omega_i$ as one, together with one rescaled normal derivative or half a time derivative. Scales on overlapping boxes are comparable. The normalized coefficients have bounded derivatives in these units. In particular the low potential is multiplied by $r^2$, and the physical shear satisfies $\sqrt{s}|v|=O(E/x)$ high and vanishes low. In a sufficiently small box the principal part is within a small fixed $\delta$ of a radial scalar freeze in angular multiplier norm, the angular coefficient measured relative to $\kappa_{\rm box}$ and the mixed coefficient relative to $\sqrt{\kappa_{\rm box}}$. We use these hypotheses at each application. They persist in positive even angular norms by taking adjoints of the multiplier estimates in the negative norms, with the corresponding derivative reserve.

For scalar frozen coefficients $a_c,b_c\asymp1$ and $\kappa_c=\kappa_{\rm box}$ the squared symbol is
\[
 |i b_c\omega+a_c\xi^2+\kappa_c\nu_l|^2=b_c^2\omega^2+(a_c\xi^2+\kappa_c\nu_l)^2 .
\]
Consequently, for a localized $u$ in the rescaled coordinates,
\begin{align*}
 &\|u_t\|_2+\|u_{xx}\|_2+\kappa_c\|\Delta_\Sigma u\|_2
                   +\sqrt{\kappa_c}\|\Omega u_x\|_2\\
 &\hspace{3em}\le C\|(b_c\partial_t-a_c\partial_{xx}-\kappa_c\Delta_\Sigma)u\|_2.
\end{align*}
A compactly supported smooth test on a full normal and time line may be put in a large rectangular torus by zero extension. Apply the periodic Parseval identity to each frequency and each spherical component. The real positive eigenvalue sum $a\xi^2+\kappa\nu_l$ controls each term separately and the mixed square via $2\sqrt{a\kappa}\,|\xi|\sqrt{\nu_l}\le a\xi^2+\kappa\nu_l$. At a normal Dirichlet face take odd extension of the \emph{test} in the normal variable. Its derivative has matching traces, so no second-derivative measure occurs. For a time top retain only the spatial expansion. A scalar mode obeys the integrated square identity for $b v'+\lambda v$ with cross term $b\lambda |v({\rm top})|^2\ge0$ since the earlier trace is zero. Thus full-line Fourier inversion is unnecessary. For the one-normal Hilbert-valued parabolic embedding, extend a half interval across the wall by $3v(-x)-2v(-2x)$ in wall coordinates before applying a cutoff, matching both the value and the first derivative. Represent by the whole-line heat kernel acting on $v_t-v_{xx}$ after a past cutoff. Cauchy--Schwarz with the kernel differences gives the modulus of Section~\ref{sec:relenergy}, valid also up to the top. Extension is needed only for the norm inequality.

For the variable coefficients absorb $\delta$ times these four norms, including the squared shear in the normal coefficient. A cutoff in $x,t$ contributes only $u_x,\sqrt{\kappa_c}\Omega u,u$ with coefficients of the corresponding cutoff order. By integration by parts in the positive spatial form the first derivatives cost an arbitrarily small multiple of the second-order terms plus the reciprocal multiple of $\|u\|_2$. The iteration over nested cutoff radii in Section~\ref{sec:units} therefore bounds the four norms on a smaller box by the norms of $u$ and the source on the original box. Constants are independent of $\kappa_c$, the number of angular modes and the lower wall.

Take an even total order $k\ge4$. Differentiate all tangential and time words of total order through $k$ first, preserving the zero wall. The Casimir commutes with rotations, the commutator of two scaled rotations is a scaled rotation times a bounded constant, and every coefficient derivative leaves fewer tangential or time derivatives on the principal derivatives of the solution. The preceding estimate and induction on slightly smaller boxes give all $L^2$ derivatives through $k+2$ with at most two normals. With one normal at total order $k+2$ the other order is odd, so at least one rotation is present and the mixed derivative estimate applies. For higher normal counts solve the equation for the normal second derivative, using the full invertible coefficient. Applying the remaining words gives terms of the same total order with fewer normals or terms of lower order, so induction gives the rest with sources only through $k$. Thus every derivative through $k$ belongs locally to $W^{2,1}_2$ in one normal variable and time with values in the angular Hilbert space. The kernel estimate above gives the pointwise and Hölder bounds, including at the wall and through the terminal slice. All coefficient differentiations act on the true coefficients, never on the frozen scale.

\subsection{The selected solution on finite walls}\label{sec:select}

Let $n>4$ and $c_{\rm out}>D_{\max}n(n+1)$ with strict fixed margin, and $c_{\rm out}<c_{\rm in}<2c_{\rm out}$. The constant $D_{\max}$ here is a bound for the high effective coefficient relative to the quadratic position. Use the ordinary unscaled angular Sobolev indices $s>\dim\Sigma/2$ and $S=s+m_0$, both even. Use at both levels the same even total unit order $k\ge12$, with $x$ and $\sqrt{\kappa_{\rm box}}\Omega$ counting once and the local microscopic time twice. The latter angular coefficient is frozen per box as in Section~\ref{sec:localreg}. Write $W=x^\sigma$ for $x\le1$ and $W=x^{-n}$ for $x\ge1$, $1/2<\sigma<1$. The low mobility is $j\asymp x^2(1+|\log x|/\Lambda)$ there and the fixed density is comparable to $1/j$. Normalize a physical right hand side so its unit jets at high $x$ have sizes
\[
        e^{c_{\rm in}\tau}x^{-n}\quad(H^s),\qquad
        e^{c_{\rm in}\tau}\quad(H^S),
\]
and at low $x$ both have size $e^{c_{\rm in}\tau}(1+j/x^2)x^\sigma$. Bounded transformations to the normalized field must preserve these source estimates. Require the regularity hypotheses of Section~\ref{sec:localreg} for these \emph{unscaled} spaces, namely uniformly bounded fixed derivatives in local units, a scalar radial leading freeze with small perturbation in angular multiplier norm on a small box, including shear relative to the scaled angular coefficient. At the low end require a radial normal and angular principal part with strict barrier for $x^\sigma$ in the scalar equation after taking the angular norm. For the comparison at high labels require the early and late box hypotheses of Section~\ref{sec:terminal} in ordinary angular derivatives, and the multiplier bound of Section~\ref{sec:testspace} with $A=1$. In particular the early coefficients have the indicated true time regularity and the model at the wall has the correct phase.

Use $w=\exp(\int_0^\tau q)$ and conjugate the solution by $J^S/w$. Then
\[
 C^{-1}e^{(c_{\rm in}+c_{\rm mid})\tau/2}
               \le w(\tau)\le e^{c_{\rm mid}\tau}.
\]

The source divided by $w$ and acted on by $J^S$ has bounded $L^2_\tau\mathscr H$ norm with the additional factor $1+|\tau|$. This uses the high integral $\int_1^\infty x^{-2}dx$, the low integral of $x^{2\sigma-2}(1+|\log x|/\Lambda)$, and the strict time margin. The negative test pairing is bounded by \eqref{eq:hy5} and Hardy (or directly by $|h(0)|+\sqrt{|\tau|}\|h_\tau\|$ in $\mathscr H$ against the exponentially decreasing right side).

Let $b=1/j_0$, $\mathscr H=L^2(b\,dx\,d\omega)$, $w=\exp\int_0^\tau q$, and $R=e^\ell/m_i$ at the current base $i$, where $m_i=(b/B_i)^{1/2}$ and $\ell$ is fixed from the original field. Use the normalized transpose $\mathscr G$ \emph{before} subtracting $q b$. The physical primal is $y$, the normalized field $z=Ry$ and $Z=J^S z/w$ with $J=J(\tau)$ from Section~\ref{sec:scale}. For tests $h$ vanishing on both spatial walls with $h(0)\in\mathcal T$ and compact support on the left in time, put
\[
 Ah=b^{-1}J^{-S}(\mathscr G-q b)(J^S\mathcal M h).
\]
Here $\mathcal M$ is the composed angular multiplier, not a projector. The functional
\[
 Ah\ \longmapsto\
 -\int_{-\infty}^0 (J^S(Rf/w),\mathcal M h)_{\mathscr H}\,d\tau
\]
is bounded by the square estimate and the time and space integrability of the indicated source. Indeed $\|h(\tau)\|_{\mathscr H}\le\|h(0)\|_{\mathscr H}+\sqrt{|\tau|}\|h_\tau\|_{L^2(\mathscr H)}$. Represent it on the range closure by $Z$ and set its orthogonal complement to zero. This choice is fixed and linear in $f$. As operators with time derivative the conjugations in $A$ are exact. For instance with $K_J=J^{-S}\partial_\tau(J^S)$ differentiating only the scale, $M_o=G_*G^{-1}$ satisfies
\[
 (\partial_\tau M_o)_{\rm scale}+K_J M_o=G_*K_JG^{-1}
\]
and $\|K_J\|\le C/(B+|\tau|)$. In particular scale differentiation does not cause a normal derivative loss in the first-column calculation.

On every finite cylinder with the two positive walls fixed, the label and angle domain is diffeomorphic to a smooth Euclidean annulus by $(x,\vartheta)\mapsto x\vartheta$, or to two intervals in dimension one. Time coefficients divided out are positive scalars. The principal quadratic form before multiplication by bounded positive scalar factors is a positive square in the normal derivative plus the sum of the positive angular squares on $\Omega_i-v_i\partial_x$. At each point these control all covectors by the rotation identity. On a fixed compact time interval this gives strict Euclidean parabolicity. All coefficients and the derivatives needed to write its transpose in nondivergence form are continuous there. The fixed positive density only changes lower terms after identifying the adjoint. Thus the regular-cylinder $L^2$ and trace result in \cite[Theorem~2.11 and Remark~2.4]{DK} is used with continuous principal coefficients, which have arbitrarily small mean oscillation on sufficiently small boxes, and bounded lower coefficients. For a backward test reverse time and impose homogeneous Dirichlet data and zero initial value in the reversed time. Norm bounds at this step may depend on both walls and the interval, and no assertion is needed at $x=0$.

For zero-terminal tests this is the distributional physical equation with arbitrary normal derivatives of the test allowed on the walls. To verify the trace assertion without assuming an a priori pointwise representative, work first on any fixed compact time interval of the regular cylinder. Products by $J^{\pm S},\mathcal M^{\pm1}$ and $e^{\pm\ell}m^{\pm1}$ in the test conversion preserve support in time and the two zero spatial traces. For smooth physical tests the inverse conversion produces tests in $H^1_\tau L^2\cap L^2_\tau H^2$ there, with the same zero terminal trace. They are admissible by approximation. For example first project on a finite number of Dirichlet and spherical modes and approximate the remaining time coefficients with endpoint zero. In $A$ the conjugated angular multiplications are bounded on the finitely required angular Sobolev levels by the product and dual estimates. Thus $A$ is continuous in this graph norm at fixed walls. No uniform equivalence of the unconjugated graph norms in $K,d$ is needed.

Choose a smooth scalar time cutoff $\zeta$ zero near an earlier $t_a$ and one near the interval of interest, possibly up to time zero. In the physical supplied chart let $L_i$ be the forward operator divided by its true time coefficient. Its weak identity shows that $\zeta y$ solves
\[
 L_i(\zeta y)=\zeta f+\zeta' y
\]
by transposition from zero at $t_a$ with zero spatial trace. The right side belongs to ordinary $L^2$ there. On this fixed regular bounded cylinder the time-dependent operator is strictly parabolic with smooth enough coefficients and homogeneous Dirichlet data. The energy solution with this right side agrees a.e. with $\zeta y$. To verify this, subtract the two identities and solve the adjoint Dirichlet problem backwards from zero against smooth compactly supported forcing, using the same graph approximation. The adjoint solution is in this graph class by ordinary finite-cylinder parabolic regularity. This argument uses the actual scalar equation before any angular Hilbert norm. In particular $\zeta y$ has an $L^2$ time trace and no unknown boundary source. Testing with permitted terminal traces now gives
\begin{equation}
        (J(0)^S z(0),\mathcal M(0)h(0))_{\mathscr H}=0
                   \quad(h(0)\in\mathcal T) .                     \label{eq:sel1}
\end{equation}
One can take \eqref{eq:sel1} first by moving derivatives to the finite regular test and then using the stronger local trace below. There is no requirement $z(0)=0$.

\subsection{Two estimates on the selected solution}\label{sec:two}

Since $\|(1-\Delta)^{S/2}J^{-S}\|\le A_0^S\le C(1+|\tau|)^S$, the space-time bound for $e^{-c_{\rm out}\tau}z$ in $H^S(\Sigma)$ with measure $b\,dx\,d\tau$ is uniform. No time differentiation of a high angular norm is needed to use it. All following estimates are on the unweighted angular spaces for this field with the constant killing $c_{\rm out}$ in its equation.

The high norm uses exactly this $y$. By the scalar weight bounds and $A_0(\tau)\lesssim1+|\tau|$,
\[
 \int_{-\infty}^0\|e^{-c_{\rm out}\tau}y\|_{\mathscr H(H^S_\omega)}^2
 \,d\tau\le C\|Z\|_{L^2_\tau\mathscr H}^2 .
\]
The notation on the left means $L^2(b\,dx;H^S(\Sigma))$. The polynomial $(1+|\tau|)^S$ is paid by $c_{\rm mid}-c_{\rm out}>0$. Work with this rescaled physical equation, not the equation for a differentiated multiplier. The unit estimate of Section~\ref{sec:localreg} gives the coarse bounds through the same even total order $k$. To justify its a priori operations, localize once before each finite sequence of derivatives, including a past collar. Finite-parameter regularity for the scalar equation first supplies the unweighted derivatives on these boxes. Equivalently take difference quotients of the time and rotation words in a slightly larger box with homogeneous wall, then recover the extra normals from the equation. At fixed parameters smooth sources in local $L^2$ norms can be used here by approximating the localized data, preserving the zero wall. The top of the local box is treated from earlier times. The uniform estimates then use the anisotropic argument with the fixed angular weight of that box. In this proof there is no spatial smoothing across a true wall of a nonradial coefficient or source.

The coarse sup is bounded by $C x^2$ high for unit source and by $C x^{1/2}(1+|\log x|/\Lambda)$ low. Below a fixed small positive threshold use the scalar norm inequality on $H^S_\omega$ for the \emph{actual} physical variable. The angular Laplacian has a radial nonnegative coefficient, and all nonradial zeroth terms in the macroscopic equation have bounded norm there. The positive low potential and $-\sigma(\sigma-1)j/x^2$ yield a strict positive lower bound of order $1+j/x^2$ on the supersolution divided by $x^\sigma$. Bounded low reaction terms here can be made small or absorbed by the uniform small-label estimates of Section~\ref{sec:low}. Start from a finite earlier slice with an additional $C_d e^{-\epsilon(\tau-\tau_a)} x^\sigma$ to pay its data by the coarse bound with $d>0$ fixed. Send $\tau_a\to-\infty$ before $d\downarrow0$. This yields the improved low estimate at index $S$ and hence the same at $s$. The local jet estimate retains both bounds.

Now apply Section~\ref{sec:terminal} to this same solution. The proof of \eqref{eq:gr5} works for \emph{every} $L=x_c\to\infty$ by the unscaled Sobolev bounds. Indeed for a word of order $j$ in $\Omega/\Lambda$, use the cutoff $\sqrt{\nu_l}\le L^\eta$, obtaining
\[
 |D^j v|_{H^s}\le C_j L^{j\eta}|v|_{H^s}
                      +C_j L^{(j-m_0)\eta}|v|_{H^S}.
\]

Consequently no threshold of the form $L\ge\Lambda^B$ is needed. The multiplier proofs of the graph estimates use unscaled angular derivatives throughout, with the explicit $1/\Lambda$ in the physical angular terms retained.

Use the maximum of the \emph{two coordinates} of the retained frame for $e^{-c_{\rm out}\tau}y$ in the $H^s_\omega$ norm, divided by $x^{-n}$ above the fixed high threshold. Denote it by $M_*$. It is finite at fixed regular walls by the coarse estimate. If the upper estimate at the lower angular index $s$ failed for unit sources, the bounded frame and its inverse imply $M_*\to\infty$ on a subsequence. Relative near-maximizers with value $(1-o(1)) M_*$ have centers $L\to\infty$ because each fixed compact range is controlled by the top estimate. On their relative boxes divide by $M_* L^{-n}$. Then both coordinate norms are bounded by $(x/L)^{-n}$, the lower field and first normal derivative are bounded by the two frame identities, and the high field through the unit orders used in the comparison costs $O(L^{n+2})$. The scaled lower source is $o(L^{-2})$ in the microscopic equation. For the terminal pairing at time zero the global high bound is $C L^n x^2$, including when $N/L$ diverges. The polynomially weighted error in Section~\ref{sec:localp} is necessary for exactly this step. Formula \eqref{eq:sel1} and Section~\ref{sec:pairmap} below give its pairing for the physical variable, with just the allowed radial scalar. Its conclusion is local smallness in $C^1$ of the prescribed comparison band for the lower variable after applying its $s$ derivatives.

Apply the early estimate of Section~\ref{sec:earlytop} to both coordinates with this normalization. For centers earlier than the last logarithmic interval it gives $\|\beta\|\le1-c_0+o(1)$ at the center and $\|\mu_{\rm amp}\|=o(1)$, with $c_0>0$. For centers in the last interval use the earlier top at its left edge with the same normalization. The strict deficit at the center there and the power modulus on that edge give the starting datum for the Duhamel split of Section~\ref{sec:lastlog}. On the whole short interval it gives the same bounds up to $C\epsilon_\delta+o(1)$ by \eqref{eq:model1} and the coefficient comparisons. Choose $\delta$ at the stage of the limiting model, using only constants uniform in $\delta$ there. On a stationary comparison $\epsilon_\delta=0$. Either conclusion contradicts the chosen coordinate near-maximum. A field maximum divided by a different constant would not by itself give this contradiction. For the slow growing comparison use $x^\rho w_o$ instead with the polynomially enlarged bound on the compact range and the restricted terminal scales of Section~\ref{sec:rates} below. The same two-coordinate normalization works since $\rho(1-\rho)>0$. Apply the local estimate at index $s$ after the value bound to obtain its full jet bound on the same $y$.

The result is a single linear inverse on each regular interval with uniform estimates
\begin{equation}
 \begin{array}{c|cc}
 &H^s&H^S\\ \hline
 x\ge1 & C e^{c_{\rm out}\tau}x^{-n}& C e^{c_{\rm out}\tau}x^2\\
 x\le1 & C e^{c_{\rm out}\tau}x^\sigma& C e^{c_{\rm out}\tau}x^\sigma .
 \end{array}                                                     \label{eq:sel6}
\end{equation}

\subsection{Removal of the lower wall and the nonlinear estimate}\label{sec:walllimit}

The selection can be made simultaneously for all sources. Let the walls form a decreasing sequence approaching zero, with all other parameters fixed. Extend the cofinite filter on the integers to a maximal proper filter by the maximal principle, using the union as an upper bound on a chain. For every subset either it or its complement is in this filter, since a set meeting every filter member could otherwise be adjoined. Each bounded scalar sequence has a unique limit along it by nested bisection of a compact interval. Take the limit of the pairing with \emph{every} local square-integrable test against the regular solutions for \emph{every} prescribed source. The local upper bound for each fixed source and box is independent of the wall once the box is inside. The scalar limits preserve finite sums and products and satisfy the same bounds. Riesz representation in each box yields a solution linear in the source with compatible restrictions. Testing derivatives and pairings against compactly supported smooth functions shows weak convergence of all bounded local derivatives with that same limit. Uniform supremum bounds in Hilbert-valued spaces follow by testing the bound against integrable simple vectors on each fixed compact box, by approximation first with smooth vectors and then by duality. The integral bound follows by duality on finite unions of boxes and monotone convergence. At a fixed upper wall the zero trace is preserved by the local graph bound and the one-dimensional trace inequality. This selection is made separately for each of the four different bases. One never differentiates a lower-wall extension by zero.

With \eqref{eq:sel6}, fixed $s>\dim\Sigma/2$ and finite total order the usual Sobolev multiplication estimate, applied after each distribution of the unit derivatives, costs no power of $\Lambda$. One can prove this by the ordinary angular product rule and interpolation on the fixed sphere. The high quadratic multipliers of the normalized polynomial cost $C x^2$ and the bounded-field factors are in unscaled coefficient norms. Dividing by the two high source weights gives, respectively, $C x^{2-n}$ and $C x^{4-n}$. At low labels expansion about the actual lifted field gives coefficient bound $C(1+j)$ for each quadratic or higher term (in the normalized operator, with the positive powers of $g$ retained). Thus $(1+j)x^{2\sigma}/[(1+j/x^2)x^\sigma]$ is bounded. The time comparison is $2c_{\rm out}>c_{\rm in}$. On a small solution ball the quadratic bound and its difference version follow. This is a test on the source and response in the same unscaled norms, including both tails.

Hence a residual tending to zero in the two displayed source norms suffices for a uniform local contraction, with any additional coupled map tending to zero in value and Lipschitz norm.
\section{The four applications of the linear estimate}\label{sec:rates}

At the bases $o,b',c',a'$ the lower angular norms in the table of Section~\ref{sec:angular} have spatial powers $\rho,-5/4,-21/10,-5$ at the high end. Only $a'$ uses the descending wave. We allow a loss of $K^{o(1)}$ in the first estimate and require a uniform bound in the last. The coefficient comparisons for $o$ follow from Section~\ref{sec:original}. We check the other comparisons before applying each inverse.

\subsection{The estimate allowing spatial growth}\label{sec:growingrow}

In the argument for this estimate use $b_0=1/j_0(x)$ for the reference density and $r_s$ for the source exponent $r_s'$ from the table. Let $S_0$ denote the top time, $U_0$ the field at the base, and use the notation of Section~\ref{sec:gauge}. For clarity we allow also a compact change of the reaction with the estimates of Section~\ref{sec:hybrid}. For the first row take this change zero, $q_R=0$, and all later perturbation bounds $B_*=0$. In the comparison with a late field write $B_*=C\theta x^{-\mu}$ for the bound on its displacement with respect to the original one, $\mu>1$.

Let $L_0$ be the physical linearization at $U_0$. With $D_i=\Omega_i-v_i\partial_x$, $v_i=\Omega_iT/\pi$, $s_b=B\alpha(T)$, the pulled equation is
\[
 B y_\tau-Sy-C y_x=B f,\quad
 S=\partial_x(\pi^{-1}\partial_x)+\sum(D_i-v_{i,x})s_bD_i+\pi V .
\]
Here $V$ is the normal linearized potential including the true low terms. The derivative of the angular density cancels because $D_i s_b=s_b v_{i,x}$. With $G=B\partial_\tau+S-\partial_x(C\cdot)+B_\tau$ and $\mathscr G=m_b e^{-\ell}G(e^\ell m_b\,\cdot)$ the physical output is $y=e^{-\ell}m_b z$ and the weak equation is
\[
 -\int (z,b_0^{-1}\mathscr G h)_{\mathscr H}
      =\int(e^\ell f/m_b,h)_{\mathscr H},\qquad
 \mathscr H=L^2(b_0\,dx\,d\omega).
\]
The time coefficient is always $b_0$. Indeed $\mathscr G$ is a congruence of the \emph{negative} transpose, and $m_b B=b_0/m_b$. This determines the sign of the inverse used below.

Choose $w_o=u^{\kappa_o}$ and $w_s=u^{\kappa_s}$ with $0<\kappa_o<\kappa_s<2\kappa_o$. Take them large enough for any fixed physical decay requirements. Let
\[
 q=\kappa_o/M_0+q_R+q_s,\quad
 q_R'=C_1(1+R^{2-\mu})\theta,\qquad q_s'=C_R\epsilon(1+q)
\]
with both added functions zero at $-\infty$, $\epsilon=e_0 e^{\rho_0(\tau-S_0)/\Lambda}/\Lambda$, $e_0=o(1)$ from the old operator. The two positive primitives have integrals up to $S_0$ bounded by $O_R(1)$ and $O_R(\Lambda e_0)$ respectively, by integration and Gronwall. In particular $w_o\exp\int_{S_0}^\tau(q_R+q_s)$ is between $K^{-o(1)}w_o$ and $w_o$. It suffices to pay the latter small loss at the source.

Put $S_h=S_{\rm old}+\chi_R Z_l$ with only the compact reaction difference as in Section~\ref{sec:hybrid}. For
$F=b_0^{-1}(S_h-q b_0)h$, $L_a=\|\sqrt{s_0}\Omega h\|$ on the high region, the test norm squared is
\begin{equation}
 \|h(S_0)\|_{\mathscr H}^2+
 \int_{-\infty}^{S_0}
   (\|h_\tau\|_{\mathscr H}^2+\|F\|_{\mathscr H}^2+
     \Lambda^{-1}L_a^2+(\theta+\epsilon)\|h\|_{\mathscr H}^2).        \label{eq:grow1}
\end{equation}
Expand the square with $h_\tau+F$. The terminal term has positive sign and is discussed below. The negative time derivative of the compact reaction costs at most $C(1+R^{2-\mu})\theta\|h\|^2$, paid by $q_R'$. In \eqref{eq:fm3} use the old $E$ bounded by $\|F\|+(1+C_R\theta)\|h\|$. Its adverse terms are paid by $q_s'$ and the unperturbed square since $\Lambda\epsilon=o(1)$. The resulting constants in front of the positive $\theta$ and graph terms may be chosen uniformly in large $R$ by choosing $K$ last. The old lower-order perturbations and old angular conjugation are as in Section~\ref{sec:weighted} with $J=(1-\Delta_\Sigma/\Lambda^{2C_0})^{1/2}$, $C_0>2$, $S$ any fixed even index. Here Hardy uses the additional trace in \eqref{eq:grow1}, by applying the zero-trace bound to $h-h(S_0)$. The compact reaction commutes up to $o_K(1)C_R\theta$ by the finite commutator bound there. The late perturbation outside this symmetric patch has strong bound
\[
 C R^{1-\mu}(1+\sqrt{\sup q}/R)\theta(\|F\|+\|h\|).
\]
For the two highest tangential terms use \eqref{eq:fm6} for $S_h$, including derivatives on the old root multiplier $M_o$. Here $x\Lambda\sqrt{s_0}\le C$. For the normal second use $x\,|\delta a|\lesssim B_*$ and the same weighted estimate. For the angular first and zeroth terms use Section~\ref{sec:hybrid} and \eqref{eq:fm4}. This absorption uses $\theta^2\le\theta$, $\sup q\lesssim 1+R^{2-\mu}$ for large $K$, and $\mu>1$. It makes no estimate of the time derivative of the late spatial form. Thus \eqref{eq:grow1} is controlled by the square of the actual highest negative-transpose operator on $M_o h$, with $M_o$ the single old multiplier of Section~\ref{sec:weighted}.

Use the space of Section~\ref{sec:testspace} on $h(S_0)$ with the \emph{stationary} potential, and make exactly these changes for the growing angular scale, taking
\[
 H_l=\max(Z,(1+\sqrt{\nu_l}/\Lambda)^{1/\eta_0}),\qquad
 \sqrt{\nu_l}\le\Lambda L^\eta,\quad 0<\eta<\eta_0 .
\]
Indeed the angular loss in the terminal form is $C(\Lambda x)^{-2}|\Omega h|^2$ by the old coefficients, so the proof of positivity is unchanged. The normal comparison uses $a_0=b_0j(x)$ or its actual slowly varying radial equivalent and $k=\psi_{\rm z}'=\phi_0'/k_*$ in the unit-peak convention, with $O(1/x)$ relative derivative. The bounded $q b_0$ is absorbed by choosing $Z$ after $R$. There is no requirement that the terminal test space span the entire positive space. For the estimate \eqref{eq:term4}, restrict to $L\ge\Lambda^{B_1}$ with $B_1>2(C_0-1)/\eta$. Then $H_l=o(L)$ on the chosen low band, and the high tail costs $L^{-M\eta/2}$ for $M=S-s$. The multiplier in its terminal pairing is $J^M M_o J^{-M}$, which is uniformly close to the identity at high labels. For example for $G=A_{\rm old}/A_{\rm rad}$, $M_o=J^{-S}GJ^S G^{-1}$, this composition is
\[
             (J^{-s}GJ^s)(J^M G^{-1}J^{-M}) .
\]
Both factors differ from $I$ by $O(e/x)$ by the same product estimate. The pairing is initially for the normalized field $z$. To read $y$ include the bounded factor $e^\ell/m_b$, a radial scalar to $O(x^{-\delta})$ with slow logarithmic derivative for its radial leading term. No conclusion for arbitrary smaller scales with this $J$ is used.

Use Riesz representation on the range closure at index $S$. Applied to $f$ with bounded unit source jets in $J^S$, weights $w_s F_l$ at low and $w_s x^{r_s}$ at high, $0<r_s<1/2$, the forcing moment costs $K^{o(1)}$. The time integral uses $w_s/w_o$, the spatial integral at high is $\int_1^\infty x^{2r_s-2}dx$, and the one at low is bounded by $C\int_0^1 x^{2\sigma-2}(1+|\log x|)dx$. The real solution $y$ satisfies $L_0 y=f$ with its wall data and the stated terminal relation by negative pairing and parabolic duality on regular subintervals as in Section~\ref{sec:select}. Zero terminal tests alone are enough when no improved growth estimate is needed. The same local estimates there give a crude bound $K^{o(1)} w_o x^2$ high, $K^{o(1)} w_o x^\sigma$ low in fixed finite total unit jets at $S$. Apply the low barrier to $y/w_o$, which has only an additional favorable nonnegative killing. At compact collars the angular and normal principal parts can be frozen in small boxes since the nonradial map and scaled shear are small, also when the radial compact reaction change is large. Angular coefficients use the regular box scaling, and these local estimates permit an arbitrarily large, fixed, even total order. In the sequel each use has an advance reserve at the source. In particular no extra angular derivative at the same order of the source is implicit.

\subsection{The physical frame on the inner interval}\label{sec:physframe}

Apply Proposition~\ref{prop:graph} to the ungauged $y$, on $x\sim L$ in time $t=L^2(\tau-\tau_c)$, with density $b=L^2 b_0$ and normal operator
\[
 {\cal L}=b_0 j(T)\{\pi^{-2}\partial_{xx}
             +(C/\pi-\pi_x/\pi^3)\partial_x+V\}.
\]
The angular operator is $b_0\alpha\sum(\Omega_i-v_i\partial_x)^2$. Thus in \eqref{eq:gr1} $\sigma=L^2\Lambda^2 b_0\alpha$, $g_i=L^2\Lambda b_0\alpha v_i$, $h_2=L^2 b_0\alpha\sum v_i^2$, $q_i=0$ and $h_1=L^2 b_0\sum(\alpha v_i v_{i,x}+\Omega_i\alpha\,v_i)$. These signs follow by expanding the square before writing $D_i g_i$ with $D_i=\Omega_i/\Lambda$ in Section~\ref{sec:graph}. The bounds follow from $v_i=O(e+B_*)$, $v_{i,x}=O((e+B_*)/x)$ for the ordinary rotations, the radial symbol estimates and the true coordinate comparison. The right side has factor $b_0$, and therefore costs $K^{o(1)}w_o L^{r_s-2}$ locally.

For clarity use the actual physical frame $A=U_{0,T}-\sum\lambda_{l,T}Q_{\lambda_l}$, $C_g=kQ_k$, with the second column converted to $C_1=(k/\phi_0') C_g$ as in Section~\ref{sec:rows}. For a small common-root change in the supplied variable use the composed row, still with a static $\phi_0$ in the leading comparison. The error in $\pi-\phi_0'/k$ is $O(x^{-1-b_1}+e/x+B_*/x)$ for some $b_1>0$, and similarly for its fixed unit derivatives, decreasing $b_1$ as needed. The physical $C_g$ column and adjusted $C_1$ residuals before multiplying by $b_0j(T)$ differ by
\[
 \begin{gathered}2\pi^{-2}(1-q_c\pi)A_x+
 \{d(1-q_c\pi)-\pi^{-2}q_c\pi_x\}A+
 2\pi^{-2}q_{c,x}(C_g)_x+
 (\pi^{-2}q_{c,xx}+d q_{c,x})C_g ,
 \\q_c=k/\phi_0',\quad d=C/\pi-\pi_x/\pi^3 ,\end{gathered}
\]
where the generalized residual is first multiplied by $q_c$. This is $o(1)/x$ by the actual pair estimates. Near the wall subtract the needed multiple of $A$ from $C_1$. One may localize the difference of this multiple from its slow counterpart by a smooth cutoff in $x/N$ near $N$. Its first macro derivative is bounded and its value difference $O(\theta N^{-1-\mu})$. The slow coefficient is uniformly bounded and has small first macro derivative. The correction retains the determinant bound. The first column spatial defect is $O((x^{-b_1}+e/\Lambda^2)/x^2+B_*/x)$ by Section~\ref{sec:bumps} and the relative comparison. Multiplication by $L^2$ makes the last term $O(L^{1-\mu})$. The time term $b A_t$ has the same required little-$o(L^{-2})$ bound by the matched slow derivatives and $B_*$. In the $C_1$ row an $O(L^{-2})$ term suffices. After extra unit derivatives bounded constants replace the small factors. In the frozen pure limit, $A=U(\phi_0)$ and $C_1=a\lambda^a Q_*(\psi_{\rm z})$ up to a wall multiple of $A$, with $\lambda=k_\infty/k_*$. Thus
\[
 W_0=\lambda^{2a+2}\big((a+1)(Q_*')^2+a Q_*^{p+1}\big),\qquad
 U(\phi_0)=\lambda^{a+1}Q_*'(\psi_{\rm z}),\qquad W_0/\langle U^2\rangle=1+2a .
\]
Here $Q_*,Q_*'$ are evaluated at $\psi_{\rm z}$, $W_0$ is constant by $a(p+1)=2(a+1)$ and the mean identity follows by multiplying $Q_*''=-Q_*^p$ by $Q_*$ and integrating over one period. The stated powers follow from the quantitative phase and pair assumptions, with the radial mobility retained in the leading normal coefficient. This verifies the coefficient reduction without differentiating the late mass gauge twice.

Take $r_s<\rho<1/2$. In the comparison for $w_o x^\rho$ use Section~\ref{sec:lastlog} in place of the artificial future condition of Proposition~\ref{prop:graph}. The comparison then uses only the time up to the actual top and the terminal tests there. The early inequality is unchanged with $g=(x/L)^\rho w_o/w_o(\tau_c)$, since $m g_h-Dg_{yy}$ has a strict positive lower bound on fixed relative rectangles by concavity. At the center of the short interval the normalized high bound is at most a fixed power of $1+L+x$ using the crude estimate and the threshold $L\ge\Lambda^{B_1}$. All $K^{o(1)}$ constants are paid in the initial comparison level, before dividing by the putative diverging ratio. Normalize using the larger of the two frame coordinates as in Section~\ref{sec:two}. The details for all four rows are below.

On the smaller true work windows the affine estimate follows directly from Section~\ref{sec:affine}, with fixed positive time margins. Conversion to the ungauged chart before the root bumps does not require a new affine fit. In fact the inverse bump has derivative $1+O(e/x)$, velocity $O(\epsilon/x)$, and the physical pair row $(A,C_g; A_T,C_{g,T}+A)$ can be used in both charts. For the standard row relative to this one the first column is identical, so the $O(1)$ transverse change multiplies only the small transverse component. For high second derivatives use the actual equation or the generalized defect formula. More explicitly in physical variables
\[
 y_{TT}+C y_T+Vy=
  R_A\,\beta+K_{\rm std}\,\mu+R/(b_0j(T)).
\]
Here $R_A=(\partial_{TT}+C\partial_T+V)A$ is the spatial defect of the first column. Both terms on the right besides $R$ have the required bound and $C$ here is the transport damping in the fitted chart. Changes of $C$ for an inverse bump are $O(x^{-2}\epsilon/x+x^{-2}B_*)$. The first macro derivative in the new chart follows from $y_t=F\xi_t+F_t\xi$ in microscopic time and the bump chain rule. No division by $U_{0,T}$ is involved.

Consequently the linear map on these inner windows satisfies, writing $w=w_o$ and $A_*$ for $K^{o(1)}$ times the source norm,
\begin{equation}
 \begin{split}
 |y|+|\beta|&\lesssim A_* w x^\rho,\qquad
 |\mu|+|\beta_x|\lesssim A_* w x^{\rho-1+\nu},\\
 |y_{TT}+C y_T+V y|+L^{-2}|\partial_\tau y|_x
       &\lesssim A_* w x^{\rho-2+\nu}.                            \label{eq:grow2}
 \end{split}
\end{equation}
The bounds have the prescribed fixed unit and ordinary angular jets. For the latter one can work with $s$ above the required ordinary order plus the embedding margin and convert from $J^s$ at cost $\Lambda^{C_0s}$. Thus the exponent loss $\nu$ need not depend on how many extra orders are used for the spectral split.

\subsection{The terminal relation in the physical variable}\label{sec:pairmap}

In the remaining applications return to $b=1/j_0$ and to $r_s$ for the physical radius.

For each base $i$ fix the wall, the spacetime chart, and the scalar time factor $w=\exp(\int_0^\tau q)$ of its own row. Let $J=(1-\Delta_\Sigma/A^2)^{1/2}$, $s$ and $S>s$ even Sobolev indices, $J^S$ acting on angular variables at fixed supplied label. Write $L_*=J^{-S}LJ^S$, also for time dependent operators. At $o$ take $A=\Lambda^{C_0}$, $C_0>2$. For every other row take the varying $A\asymp\min(1+|\tau|/B,\Lambda)$ of Section~\ref{sec:scale} with $A(0)=1$. Put $R_i=e^\ell/m_i$. For the original root quotient $G=A_o/A_{\rm rad}$ use the common roots and extensions of Section~\ref{sec:original}. Let $H=A_f/A_o$ after alignment when $f$ has been constructed, $H=1$ in row one. Taper the quotients as in Section~\ref{sec:rootchange}. Keep the product
\[
                         \mathcal M=H_*G_*G^{-1}.
\]
The multiplier $H$ does not change during the two late corrections or the physical solve.

In the original row, Equations~\eqref{eq:fm3}, \eqref{eq:fm5}, \eqref{eq:fm9} and Section~\ref{sec:weighted} apply by Section~\ref{sec:original} with $e=CE$, $\epsilon=e/\Lambda$. The time shift of Section~\ref{sec:growingrow} needs only $\kappa_o/M_0+q_s$, $q_s'=C\epsilon(1+q)$, $q_s(-\infty)=0$. In particular $q_s=O(e)$ and $\int_{-\infty}^0q_s\lesssim\Lambda^{1-c_*}$. The normal conjugation uses $M_o A_o=(A_o)_*$ as angular operators in the common-root range, giving the $O(\nu/x^2)$ coefficient for the $\beta$ term, $\nu=e\Lambda^{1-C_0}$. The integrated errors in Section~\ref{sec:weighted} tend to zero by
\[
 \sup (1+|\tau|)\nu=O(\Lambda^{2-C_0-c_*}),\qquad
 \sqrt\Lambda\sup\nu=O(\Lambda^{3/2-C_0-c_*}).
\]
Use the terminal trace term in Hardy's estimate, subtracting $h(0)$ first. On later rows the same calculation in the negative angular norm of Section~\ref{sec:neg} bounds the error by $C(e E_h/A+e L_h/\Lambda)$ for the original spatial graph norm $E_h$ and angular energy $L_h$. In particular the mixed term in \eqref{eq:hy1} costs
\[
 \|x s_0 v\Omega h_x\|_-\le C A e \Lambda^{-2}\|h_x/x\|_2.
\]
This uses one negative angular derivative before the unweighted spatial norm. The term from differentiating the scale is $O((B+|\tau|)^{-1})$ as an angular operator including on $M_o$. These are absorbed by \eqref{eq:hy4} with $B$ large and $K$ large after $B$, and by the angular square with coefficient $c/\Lambda$. For a later row include the changes proved in the subsequent sections before invoking \eqref{eq:hy5}. In that argument the growing shift on the compact late potential is chosen before the terminal threshold. The precise algebra for the new normal operator, including its order relative to $\mathcal M$, is the identity in Section~\ref{sec:rootchange}.

At each top apply \eqref{eq:term1} with $z=\psi_{\rm z}$ in the rising-zero convention of \eqref{eq:ovalunits}. Indeed the exact normal coefficients of the original symmetric form are, to $o(1)$ uniformly on escaping patches,
\[
       a_0=bj(t,x),\qquad
       V=a_0\lambda^2 p Q_*(\psi_{\rm z})^{p-1}.
\]
For $V$ use the formula of Section~\ref{sec:gauge}. The geometric potential, lower polynomial coefficients, derivatives of $m_o$ and $C_o$ all tend to zero there. In particular $m_{o,xx}=O(1/x)$ suffices, by differentiating its logarithmic derivative with the spatial unit estimates. The shift $q b$ tends to zero for fixed thresholds. The angular square in the lower bound costs $C(\Lambda x)^{-2}|\Omega h|^2+o(1)|h_x|^2$. In the last row add the active difference from the descent comparison, giving the same expression with $Q_d(\sigma_\delta,\psi_{\rm z})$ instead of $Q_*(\psi_{\rm z})$. The radial scalar $a_0$ has relative derivative $O(1/x)$, and $\psi_{\rm z}'=\lambda+O(x^{-2})$. At the wall $\psi_{\rm z}$ is exactly a zero of the model. Thus the actual unconjugated terminal test has positive energy by Section~\ref{sec:positivity}, including after increasing the test threshold for the shifts. A stationary test does not require a zero through the corresponding mixed physical wave.

With the test operator of Section~\ref{sec:select} take its Riesz representative on the closure of its range. The functional is bounded by the derived square estimate. For row one the high source integral involves $\int_1^\infty x^{2r_s'-2}\,dx$, the low one involves $\int_0^1 x^{2\sigma-2}(1+|\log x|/\Lambda)\,dx$. The time moment costs at most $C\Lambda^{3/2}\exp(C\Lambda^{1-c_*})=K^{o(1)}$ by the gap $\kappa_s-\kappa_o$. For all later rows choose $c_{\rm mid}$ strictly between the two rates, use the integrable compact shifts of Section~\ref{sec:scale} and \eqref{eq:hy4}. The time surplus between the source and $w$ pays the first moment even for the integrated source by Cauchy--Schwarz. The surplus between $w$ and the requested output rate pays $(1+|\tau|)^S$. Thus we have, for this one representative, the true physical equation, zero traces on the regular spatial walls, the highest integral estimate, and
\[
    (J(0)^S R_i y(0),\,\mathcal M(0) h)_{\mathscr H}=0,
                \qquad h\in\mathcal T,\qquad \mathscr H=L^2(b\,dx\,d\omega).
\]
The regularity argument using the localized energy solution in Section~\ref{sec:select} applies on finite slabs. In particular the test conversion and inversion are performed at fixed walls and finite time. The uniform estimates come from the square and Section~\ref{sec:localreg}, independently of the fixed-slab regularity constants.

For the physical lower field $J^s y$ set $M=S-s$. Move the derivatives across the pairing against $J^{-M}h$ (the test space is invariant under this angular operation). The exact resulting multiplier on $h$ is
\begin{equation}
             (J^{-s}R_iHGJ^s)(J^M G^{-1}J^{-M}).                \label{eq:pair1}
\end{equation}
This follows from $J^S\mathcal M=HGJ^S G^{-1}$ and self-adjointness of $J$. The first factor uses the dual multiplier estimate with $s$ rotations, the second the direct estimate with $M$. Both $G-1$ and $H-1$ are small with these derivatives, and $R_i$ is a bounded positive radial multiplier up to $o(1)$ on escaping labels. Its radial leading term can be taken to be $(j(t,x)/j_0(x))^{-1/2}$, using $\ell=o(1)$ and $m_i^2=bj(T_i)/\pi_i$. It has bounded relative derivative. In fact it is $1+o(1)$. In \eqref{eq:pair1} the order of $G^{-1}$ is essential.

In the growing case take the terminal support scale $\max(Z,(1+\sqrt{\nu_l}/\Lambda)^{1/\eta_0})$ of Section~\ref{sec:growingrow}. Read the trace only for $L\ge\Lambda^{B_1}$ with $B_1>2(C_0-1)/\eta$, at $\sqrt{\nu_l}\le\Lambda L^\eta$, $0<\eta<\eta_0$. The omitted tail at center $L$ costs $O(L^{-M\eta/2})$ times the upper bound. In the other cases use $A(0)=1$ and $\sqrt{\nu_l}\le L^\eta$ at every escaping center, with cost $O(L^{-M\eta})$. Constants depending on angular orders are fixed in advance. In both cases increase $M$ for the normalized upper power as in \eqref{eq:gr5}. Section~\ref{sec:localp}, with its second localization of the discarded test vector, applies at these centers even if $N/L\to\infty$ arbitrarily fast. No use is made of a trace estimate for an arbitrary full positive spectral projection.

\subsection{The maximum estimates in the four cases}\label{sec:maxrows}

The condition $n>4$ in Section~\ref{sec:select} allows the pointwise product estimate of Section~\ref{sec:walllimit}. In the linear maximum argument the restriction on $n>0$ comes from the strict rate comparison below. Section~\ref{sec:lateweights} applies it with $n=5/4$ and $21/10$. For the latter exponent we also need the integrated estimate proved in Section~\ref{sec:spacetime}.

The coarse bound follows on the high side by the factor $L^2$ from the inverse square root of the box volume in $b\,dx\,d\tau$. On the singular side use the low comparison on the physical field after the time factor is removed, at a fixed lower wall first. The homogeneous transient tends to zero when the past slice tends to $-\infty$ before removal of that wall. For the integrated row apply \eqref{eq:integral4} and sum after multiplying by the box volumes. The bounded overlap of the enlarged boxes retains both the integral and the pointwise coarse estimates.

On an early relative box use the ungauged physical equation of Section~\ref{sec:physframe}. The first column is $A_p$, and the second is $(k/\phi_0')kQ_k$ with $k$ and $\phi_0'$ both in the $2\pi$ convention. For the unit-peak model divide both frequencies by $k_*$ as in \eqref{eq:ovalunits}, leaving the ratio unchanged. Subtract a spatially constant multiple on the plateau to make the latter zero at the wall. Keep the radial factor $bj(t,x)$ in the diffusion. The expansion of the angular square and the second column conversion are those of Section~\ref{sec:physframe}. In particular
\[
 \sigma-\sigma_0=O(L^{r_{\rm pow}-1}+L^{-1}),\quad
 g_i=L^2\Lambda b\alpha(T)v_i,\quad
 g_i=o(1),\quad (g_i)_x=O(L^{-1}),\quad q_i=0
\]
in \eqref{eq:gr1}. Thus the divergent term in \eqref{eq:gr9} uses a derivative of $g_i$ on the \emph{relative} scale. The normal principal change and \eqref{eq:gr2} follow with any sufficiently small positive power below $1-r_{\rm pow},b_0$ by the measured-pair estimates, including the near-identity old root changes. The first and second parabolic defects cost $o(L^{-2})$ and $o(L^{-1})$ by Section~\ref{sec:original} and the displayed conversion of Section~\ref{sec:physframe}. The time derivative of every normal coefficient in microtime costs $O(L^{-2})$, since $(T_x)_\tau$ is bounded and relative differentiation of $j$ costs $O(1/x)$ while $T_\tau=O(1+x^{r_{\rm pow}})$. The term with the second time derivative of position occurs with factor $L^{-2}j^{-1}$ and is controlled by the second macro estimate in the original row. The modifications at later bases are verified below. The determinant in the limit is $\lambda^{2a+2}[(1+a)Q'^2+a Q^{p+1}]$ and the mean square of the first column is $\lambda^{2a+2}\langle Q'^2\rangle$, giving effective diffusion $D$. These two limits are independent of the angular dimension.

Divide the physical field by its output time factor. At a near-maximum use both frame coordinates as in Section~\ref{sec:two}, with spatial weight $x^\rho$ in the first row and $x^{-n}$ elsewhere. The extra killing in the first row is $\kappa_o/M_0>0$, or equivalently one retains the original weight in the comparison function. If the asserted bound failed the maximum divided by the allowed constant would diverge, in row one after including the $K^{o(1)}$ factor of the source estimate and the fixed polynomial in $\Lambda$ on $x\le4\Lambda^{B_1}$. Hence centers escape and at each such $L$ the upper jets after normalization cost $O(L^{n+2})$ or $O(L^{2-\rho})$ in row one. The normalized microscopic source is $o(L^{-2})$ in the lower angular norm, using $r_s'<\rho$ in row one. The positive derivatives in Sections~\ref{sec:units}--\ref{sec:weakphase} only use a smaller list through unit order 8 for this argument. Apply those sections with the one-sided modification of Section~\ref{sec:earlytop} at every top for which the enlarged logarithmic future is still early. In the last three rows the effective leading diffusion divided by $(x/L)^2$ is
\[
                 D j(t,x)/x^2\le (1+o(1))D .
\]
This uses the actual bound on the flat Mills ratio for $x\ge1$ and $j/j_0=1+o(1)$ uniformly, without replacing this quantity by one in the equation. Each row has a strict comparison, since
\[
 (32/30)(5/4)(9/4)<4,\quad (32/30)(21/10)(31/10)<7,\quad
 n(n+1)=30<32\quad(n=5).
\]
Choose the common upper diffusion ratio strictly below $32/30$. The growing row instead has the fixed strict margin $\rho(1-\rho)>0$. Thus after normalization the first coordinate has the strict deficit on early tops and the second tends to zero.

On the last $D_{\log}\log L$ microscopic units the old comparison of the normal equation to the stationary generator at the center costs a power on patches of width $L^\ell$ for sufficiently small fixed $\ell>0$. Indeed freeze $j(t,x)$ after division by $L^2$ at this center, with variation $O(L^{\ell-1}+\log L/L^2)$. The angular equation retains the explicit factor $\Lambda^{-2}$ on the Laplacian and bounded coefficients in \eqref{eq:gr1}. The first column is the stationary momentum up to the power error because the phase variation from a linear phase on this patch costs $O(L^{2\ell-1})$. At a nearby true wall freeze the phase at its exact zero. The last three rows have the same estimates after the updates below, with the additional error $C\epsilon_\delta e^{b_1s'}$ in the final row, $s'=L^2\tau$. Equation \eqref{eq:pair1} here and the normalized upper and lower bounds are precisely the hypotheses of the local terminal projection estimate. Use its positive-band estimate in place of a global projection in Section~\ref{sec:lastlog}. That proof uses the early deficit and one backward Duhamel integral on the separated positive band only. It bounds the two coordinates at any later center by $1-c_0+C\epsilon_\delta+o(1)$ and $C\epsilon_\delta+o(1)$ respectively. In the first three rows $\epsilon_\delta=0$. The uniform choice of $\delta$ in the last row is discussed below. This contradicts the normalized maximum. Apply the lower local estimate and, on interior windows when required, the affine estimate of Section~\ref{sec:affine} by reserving the extra orders. The two orders lost in using the coarse jets in Section~\ref{sec:units} are reserved at that invocation, not iterated in the additive contraction. The singular interval limit of Section~\ref{sec:walllimit} is made once per linear solve, retaining one bounded linear map on the prescribed source space.
\section{Finite real corrections and localization of the residual}\label{sec:finite}

We now use the first row of the table in Section~\ref{sec:angular}. The masked solution need only be improved to a sufficiently large fixed power of $K^{-1}$. The remaining error will be partitioned in physical position, before any further change of variables. We keep the whole slowly varying factor in the estimates on the operator.

\subsection{Correction in a fixed physical equation}\label{sec:fincor}

Set $U_0=o$, $L_0$ its physical linearization, $w=w_o$ and let $r_s$ temporarily denote the source exponent $r_s'$ as in Section~\ref{sec:growingrow}. To display the effect of sampling a fixed source, write it as $F_b^\sharp$. Here it is zero. We will use the same differential with a nonzero source in Section~\ref{sec:late}.

Write the nonlinear variation over the true pre-bump $U_0$ by the contact variable $Z=Z_0-\mu_0 y$ of \eqref{eq:ct}, with $\mu_0$ its contact multiplier, unrelated to $m_b$. At fixed supplied angle $\vartheta$ use the value of $\lambda_0$ at the original label. Use the compact generating interpolation of Section~\ref{sec:ctcompact}, in physical base coordinates. At low labels the change is additive. In the fixed supplied chart put
\[
 {\cal E}(y)=(\mathcal R(U[y])-F_b^\sharp)(T[y])
          =r_0+L_0 y+{\cal N}(y).
\]
The first derivative of $U[y]$ at fixed $T$ is $y$ by the contact differential. Hence $\mathcal N(0)=0$, $\mathcal N'(0)y=\delta T_{\rm lin}\,\partial_T r_0$. This derivative includes the derivative of the \emph{same} force on the moving point. The sampling is real for all these corrections, and the new target is never defined from $U[y]$.

Let $a_1,a_2,a_\Delta$ be bounds in \eqref{eq:grow2}, including the stated compact and low controls, for two fields and their difference. The high contact system gives
\begin{equation}
 \begin{split}
 \eta&=-\mu_0^2 T_{0,\vartheta}
      (U_{0,T} y_T-U_{0,TT} y),\\
 |\eta|+|\delta I|+|\delta T+\beta|+|\partial_x\delta T|
      &\le C a_i w x^{\rho-1+\nu}.
 \end{split}                                                      \label{eq:corr3}
\end{equation}
Indeed $U_{0,T}-A$ and its unit derivative are $O(1/x)$ and the determinant in \eqref{eq:ctdet} stays separated from zero. The equation for $\delta T$ uses both $A_0,A_0'$ through $A_0^2+(A_0')^2$. The terms $z_\vartheta+A_0'\beta$ and $z+A_0\beta$ for $z=-\mu_0 y$ obey the second bound by the two rows of \eqref{eq:grow2}. For $E_c=(\partial_{\vartheta\vartheta}+p q_*^{p-1})Z$, $\delta E_c$ is \emph{linear} in $y$. \eqref{eq:ctlin}, \eqref{eq:grow2} and $C=O(1/x)$ imply
\[
       |\delta E_c|+|z_\tau/j(T_0)|\le C a_i w x^{\rho-1+\nu}.
\]
Here $\partial_T S_0$ for the base spatial force, $\lambda_T$ and the derivatives of the contact multiplier satisfy the bounds of Sections~\ref{sec:rows} and~\ref{sec:measureo}. Alternatively write $z=-A_0\beta+e_1$ where $e_1=\mu_0[(U_{0,T}-A)\beta-C_1\mu]$. The bound on $e_1$ holds through two more derivatives. Since $A_0$ is killed by the pure variational operator,
$\delta E_c=-2A_0'\beta_\vartheta-A_0\beta_{\vartheta\vartheta}+(\partial_{\vartheta\vartheta}+p q_*^{p-1})e_1$ gives the same bound directly. In the first proof solve \eqref{eq:ctlin} for $\delta E_c$ using $|S_E|\ge c$, so no raw $O(x^\rho)$ second derivative enters this bound. These estimates hold with fixed unit derivatives, and for differences by the linearity of $\eta,\delta E_c$ and bounded inverse formulas. In the exact normal residual divided by $j(T_0)$ the variables $\delta I,\delta E_c,\delta T/x,z_\tau/j(T_0)$ have this small size and the coefficient Hessians are bounded. Also $\delta I-\delta I_{\rm lin}=O(\eta^2)$ and $\delta T-\delta T_{\rm lin}=O(\eta^2)$ by the two equations with fixed $\lambda_0$. In the latter the terms depending only on $z,z_\vartheta$ are linear. A term from the frozen force is estimated separately by its real spatial derivatives times $(\delta T)^2$. The overall quadratic cost is at most $Cx^2(a_i w x^{\rho-1+\nu})^2+C(a_i w x^\rho)^2$.

For the nonradial base, with $\mu=\mu_c$ and $\Gamma=\mu Q_\lambda-B_\lambda$ in the contact formula, the exact first derivative is
\[
 \Omega U|_T=\frac{\mu_0}{\mu}(\Omega U_0|_{T_0}+\Omega y)
       +\mu^{-1}\{(\Omega\mu_0)y+(\Gamma-\Gamma_0)\Omega\lambda_0\}.
\]
On the right, $\Omega y$ differentiates the supplied label representation. Differentiate the \emph{whole} right side with $\Omega-(\Omega T/T_\vartheta)\partial_\vartheta$. Here $\Omega T$ has the size of the base plus $O(a_i w x^\rho)$ and $T_\vartheta$ is bounded below. The nonlinear remainder after subtraction of the exact linearization costs at most $C(a_i w x^{\rho+\nu})^2$ at fixed derivative order by \eqref{eq:corr3}, allowing fixed powers of $\Lambda$ on converting angular norms. Indeed $\alpha$ is bounded and its radial derivatives satisfy the relative estimates of Section~\ref{sec:low}. Differentiating rational functions adds only products of bounded base derivatives and small perturbation derivatives when $a_i N^{\rho+\nu}$ is small. One time derivative of the variation inside $z_\tau/j$ counts as two unit orders. On compact charts use the parameter form of the generating differential. At low labels the polynomial contributes at most $C(1+j)(a_i w x^{\sigma'})^2$ after subtraction of the ordinary background and the linear term.

In this section use $\sigma'=3/4$, so $F_l=(1+j/x^2)x^{\sigma'}$ low. Redefine the input norm $\mathcal F_k$ for these real corrections to be a sup of ordinary rotations and scaled total jets through fixed order $k$ divided by $w_s F_l$ low and $w_s x^{r_s}$ high. A finite increase of that order supplies the Sobolev source and box Hölder margins of the inverse. Let $a_i$ include at least $k+6$ such pointwise orders in \eqref{eq:grow2} and in the compact and low estimates. The difference estimate by one integral derivative is
\begin{equation}
 \|{\cal N}(y_1)-{\cal N}(y_2)\|_{\mathcal F_k}
 \le C_k\Lambda^{C_k}N^{2\rho+2\nu}
   (a_1+a_2+\|r_0\|_{\mathcal F_{k+2}})\,a_\Delta .                 \label{eq:corr4}
\end{equation}
In the linear sampling term $\delta T=0$ on the singular low part. Products use $w^2\lesssim w_s$ on these windows. The exponent loss $2\nu$ in \eqref{eq:corr4} does not grow with the later Sobolev reserve, since \eqref{eq:grow2} is used for the specified ordinary derivatives with the conversion constant at each finite order.

Fix a final error exponent $P_{\rm res}>12\gamma+10$ large enough for the desired finite final estimates. Choose $0<c<\min(c_b,1)$ so the actual initial source through all chosen orders is $\le K^{-c}$, and choose $\rho,\nu$ with $\gamma(2\rho+2\nu)<c/10$ and $0<r_s<\rho$. Choose $n$ with $nc/2>P_{\rm res}+2$. Reserve orders backwards a finite number of times. For output order $k+6$, first require a lower even angular index larger than $k+6+\dim\Sigma/2$, a unit order above $k+10$, then the upper surplus in Section~\ref{sec:graph}, then the corresponding higher input jets, allowing regularity and harmless conversion margins. Each step is a finite integer function of the already fixed output order. All $K^{o(1)}$ losses and constants occur finitely often. Increase $R$ for these fixed choices, then take $K$ large. No angular-radius shrinking operation depends on $n$.

Choose $h_*<S_w<S_0$ inside the positive lifetime, with $h_*$ the slice of Section~\ref{sec:selection}. For each subsequent construction one may reduce the upper endpoint, keeping it above $S_w$. Use $n$ nested genuine time intervals with strictly decreasing upper endpoints in $(S_w,S_0)$, leaving positive gaps for the affine graph. On a regular $[d,N]$ take $y_0=0$ and
\[
 y_i=y_{i-1}-R_i[\chi_i{\cal E}(y_{i-1})] ,
\]
where $R_i$ solves the \emph{same} $L_0$ through $S_0$ with the indicated descending order, and $\chi_i=1$ through the new top and vanishes smoothly before the preceding valid top. Extend the source alone by zero. The cumulative field on the inner interval obeys
\[
 {\cal E}(y_i)={\cal N}(y_i)-{\cal N}(y_{i-1})
\]
exactly. By \eqref{eq:corr4} the first increment costs at most $K^{-c+o(1)}$ and each subsequent increment at most $K^{-c/2}$ times the preceding one in the stipulated decreasing norms. Thus the new residual through the final reserved orders is at most $K^{-P_{\rm res}}$. No iteration with unbounded loss of derivatives on the last field is justified by \eqref{eq:corr4}.

For fixed $K$ take a common diagonal limit of these finite fields on interior compact cylinders as $d\downarrow0$, using the spare orders and the actual low decay. The identities on the last time interval and source bounds pass by strong local convergence. The new physical wall can move by $O(K^{-c+o(1)}N^\rho)$, so re-extract on a smaller noncritical wall with the fixed relative padding of Section~\ref{sec:joint}. No trace of an old correction has to vanish at the smaller wall.

\subsection{Changing the linearization and aligning the zeros}\label{sec:rootchange}

For this calculation use $l$ as the index of the original field $o$, $n$ as the index of the last correction, and $t_0=K^{-c+o(1)}w x^{\rho+\nu}$ high. Thus $B_*=0$ for the reference in this calculation. Re-extract the physical pair at $\lambda(T[y])$ as in Section~\ref{sec:measureo}. The change of $\lambda$ costs $O(t_0/x)$ by radial sampling. Uniform oval invertibility and \eqref{eq:corr3} give

\begin{equation}
 \delta T=O(t_0),\quad
 \delta\pi,\delta(U,U_T),\delta A_{\rm phys}=O(t_0/x),\quad
 \partial_\tau\delta(T,\pi,U,U_T,A_{\rm phys})=O(t_0).          \label{eq:corr5}
\end{equation}
All changes are compared at matched phase, with fixed unit and ordinary angular derivatives. The time bound follows from the last line of \eqref{eq:grow2} and multiplication of microscopic time by $L^2$. Realign the new simple roots of $A_{\rm phys}$ to the original ones by disjoint bumps of size $O(t_0/x)$ and first macro derivative $O(t_0)$. They preserve \eqref{eq:corr5} and avoid the chosen wall. Hadamard division on each bump with a spare spatial derivative, and direct division off them, give for $A_i=e^\ell A_{{\rm phys},i}/m_{b,i}$
\[
 M=A_n/A_l=1+O(t_0/x),\qquad M_\tau=O(t_0)
\]
including the needed spatial derivatives. Taper to one in a compact overlap where ordinary strong estimates apply. At singular labels the operator change is the potential change alone and in macro units costs $O(K^{-c+o(1)}w)$ by the polynomial expansion in Section~\ref{sec:low}.

The high \emph{normal} action on the first column needs one additional inverse power. To see it, in the true moving frame write
\[
 U_{TT}+C U_T+P_\lambda(U)=F,\qquad
 F=j^{-1}[\widetilde U_\tau-\alpha\Delta_{\rm phys}U-
                F_b^\sharp-r_i].
\]
Here $r_l=r_0$ and $r_n$ is the residual after the finite corrections, both evaluated at their own physical points. From \eqref{eq:corr5}, the force bounds and $D_i=\Omega_i-v_i\partial_x$ in the new and previous coordinates,
\[
 \delta(F,F_T,C,C_T)=O(t_0/x^2).
\]
In particular when differentiating $\delta T_\tau$ only its unit derivative $O(t_0)$ is required. The change of the coefficient $j^{-1}$ times the old $T_\tau=O(x^{r_{\rm pow}}+1)$ costs $O(t_0 x^{r_{\rm pow}-3})$. In the corrected Jacobi formula \eqref{eq:rowA} the remaining products have a factor $\lambda_T=O(1/x)$ multiplying the change of $H_i=(\partial_{TT}+C\partial_T+P_\lambda')Q_{\lambda_i}+U^i$, or have at least two radial derivatives of $\lambda$. The change of $H_i$ is $O(t_0/x)$ by the matched pair derivatives and $\partial_T=\pi^{-1}\partial_x$. The change of $\lambda_T$ is $O(t_0/x^2)$. Thus the corrected physical column residual changes by $O(t_0/x^2)$.

For the ungauged normal parts write $\Delta_g=2\pi^{-1}\ell_x-C$. With $S_{\rm for}=S_{\rm normal}+C\partial_x$, $S_{\rm adj}=S_{\rm normal}-\partial_x(C\cdot)$ the identity is
\[
 e^{-2\ell}S_{\rm adj}(e^{2\ell}U)=
 S_{\rm for}U+2\Delta_g U_x+(\Delta_{g,x}+2\ell_x\Delta_g)U .
\]
The mismatch need not vanish on the late field. It is $O(x^{-2})$ there, with change $O(t_0/x^2)$ including its unit derivative by \eqref{eq:corr5} and $\ell_x=O(x^{r_{\rm pow}-2})$. The normalized normal space-time action on $A_i$ is exactly
\[
 \mathscr G_i^{\rm nor} A_i =
 m_{b,i} e^\ell[B_i\partial_\tau A_{{\rm phys},i}
 +(2B_i\ell_\tau+B_{i,\tau})A_{{\rm phys},i}
 +e^{-2\ell}S_{{\rm adj},i}(e^{2\ell}A_{{\rm phys},i})].
\]
The first-order drift on the right is absorbed into the physical column equation since $S_{\rm for}=\pi(\partial_{TT}+C\partial_T+P_\lambda')$. The mass time derivatives have canceled except for $B_{i,\tau}$. In particular the normal difference
\begin{equation}
       D_n=\mathscr G_n^{\rm nor}M-M\mathscr G_l^{\rm nor}
       \quad\text{satisfies}\quad D_n A_l=O(t_0/x^2).             \label{eq:corr6}
\end{equation}
There is no derivative in time on the argument of $D_n$. Its remaining three coefficients as a spatial operator are $O(t_0/x)$ separately, so the bound in \eqref{eq:corr6} does require the column identity.

Here is a direct highest-order test which avoids a separate graph for the conjugated late field. Use the old rows $A_o,C_o$ of Section~\ref{sec:angular} and its test multiplier $M_o$. On the high plateau $A_o-A_l=O(B_*/x)$ with two normal derivatives, so $D_n A_o=O(t_0/x^2)$ by \eqref{eq:corr6}. Write $D_{n,*}=J^{-S}D_n J^S$. Expand $D_{n,*} M_o h$ using just the three \emph{jets} of $h$ given by the two rows and \eqref{eq:fm7}. In the coefficient of $\beta$ these jets are $A_o,A_o',A_o''$, with no derivative on $\beta$. The operator coefficient of this column is exactly
\[
        J^{-S}(D_n A_o)J^S ,
\]
since $J^S M_o A_o=A_o J^S$ and one can differentiate this identity in $x$ twice. This argument treats angular coefficients as operators throughout. The other coefficients of $\mu,R$ have size $O(t_0/x)$ by bounded products and finite angular commutators. The strong norm after division by $b_0$ therefore costs at most
\[
 C\sup t_0\big(\|\beta/x\|+\|\mu\|+\|R\|\big)
\]
on high labels. These norms are taken in the original frame. The test multiplier for the new operator is $(J^{-S}M J^S)M_o$, with bounded inverse. All conjugations here are spatial at the fixed time. For a varying scale $J$ use the same identities in $x$ and include the exact time derivative of the entire product. Equivalently conjugate the operator identity $\mathscr G_n M=M\mathscr G_l+D$ by $J^S$ as a time-dependent operator, including both appearances of $J^{-S}\partial_\tau J^S$.

For the angular difference, $\delta s/s_0=O(t_0/x)$, $\delta v=O(t_0)$ and $\delta v_x=O(t_0/x)$. Expanding the two angular derivatives costs at most $C\sup t_0$ times the sum of the three norms \eqref{eq:fm5}, the first norms \eqref{eq:fm4}, the angular energy and $\|h\|_{\mathscr H}$. For example the three principal costs are controlled by $s_0|\Delta h|,\sqrt{s_0}|\Omega h'|,|h''|/x$ using $x\sqrt{s_0}\le C/\Lambda$. First-order terms with coefficients $s_0 t_0$ are paid by $|h'|/x$ or by $\sqrt{s_0}|\Omega h|$ after multiplying by $x$. Derivatives on $M_o$ and on the quotient use their ordinary coefficient bounds, with at most fixed powers of $\Lambda$ for the scaled norm. The same holds for the angular mass and gauge terms by the product rule since the mass changes by $O(t_0/x)$ including two spatial derivatives. Compact regular changes use the enlarged compact version of \eqref{eq:corr5}. The scalar shift commutes. Altogether the new cost is bounded at each time by
\begin{equation}
   K^{-\zeta}w(\tau)\left(E_{\rm old}+L_a\right)                   \label{eq:corr7}
\end{equation}
for a fixed $\zeta>0$, allowing all fixed powers of $\Lambda$ and the bound on $q$. Here $E_{\rm old}$ is the old strong spatial norm with the given shift. In Section~\ref{sec:growingrow}, replace it by $\|F\|+(1+C_R\theta)\|h\|$. In the terminal application use the additional $\sqrt I$ and compact terms of Section~\ref{sec:hybrid}. The Hardy and $\Lambda^{1/2}$ costs are harmless since $\sup(1+S_0-\tau)w(\tau)\lesssim\Lambda$. The adjoint estimate therefore survives both for the present zero-terminal use and for the future active comparison, provided the latter's separate hypotheses hold. In that comparison the multiplication by the departure potential commutes with $M$ before angular conjugation. This proof requires uniform angular bounds on the fixed lists in \eqref{eq:corr5}--\eqref{eq:corr6}. It gives no inference from a bound on the solution in value only.

\subsection{The fixed test multiplier after the corrections}\label{sec:ftest}

Let $o$ denote that projected field and $f$ the result of the finite slow corrections in Section~\ref{sec:fincor}, with no late correction. On the appropriate padded chart align their first-column roots once, retaining the gauge $\ell$ of $o$, the fixed density $b=1/j_0$ and the scalar multipliers $m_i=(b/B_i)^{1/2}$, $B_i=(T_i)_x/j(T_i)$. Put
\[
 G=A_o/A_{\rm rad},\quad H=A_f/A_o,\quad
 A_i=e^\ell A_{p,i}/m_i,\qquad
 {\cal M}=H_*G_*G^{-1},\qquad L_*=J^{-S}LJ^S .
\]

For example a change of label by $\delta$ uses the identity

\[
 \partial_\tau[T_f(x+\delta)-T_f(x)]
 =\delta\int_0^1 (T_f)_{x\tau}(x+\theta\delta)\,d\theta+
       (T_f)_x(x+\delta)\delta_\tau .
\]

Here $T_f$ denotes the position function of $f$, with the subscript referring to the field. The identity avoids a loss from estimating the possibly large velocity at each position separately. With $\nu$ the fixed loss of Section~\ref{sec:fincor}, put

\[
 t_f=K^{-c+o(1)} u^{\kappa_o}x^{\rho+\nu}
             \le K^{-\zeta} u^{\kappa_o}
\]
for some $\zeta>0$. In this display and below the $o(1)$ in exponents can incorporate constants from finitely many fixed jets. The position error is $O(t_f)$ and the pair, first column and Jacobian errors at the matched points are $O(t_f/x)$. The changes of their first macro derivatives cost $O(t_f)$ by \eqref{eq:grow2}. Align only the nearby simple zeros of the first columns on the fixed high plateau by the common compact bumps. This costs $O(t_f/x)$ in spatial jets and $O(t_f)$ after a macro derivative, since each slope is bounded below. The quotient $H$ obeys the same difference bounds from one, by the integral of the first derivative through each common zero. All these are ordinary rotation bounds, using a fixed larger lower angular index in each of the preceding finite corrections.

Let $\mathscr G_i$ be the congruent negative transpose in Section~\ref{sec:select} before the temporal shift, with the same $\ell$ and the actual $m_i$. In $D_f=\mathscr G_f H-H\mathscr G_o$ the time derivative of the argument cancels. The normal coefficients change individually by $O(t_f/x)$, but the action of its normal part on $A_o$ is $O(t_f/x^2)$ by \eqref{eq:corr6}. Here is the gain relevant to the signed form. In the column equation at $f$ write $\mathfrak r_f=\mathcal R(U_f)$ for the normalized residual. The new $F$ contains $-\mathfrak r_f/j$ instead of the old mask residual term. The residual and its first spatial derivative cost at most $K^{-P_{\rm res}}u^{\kappa_s}x^{r_s'}$ before division, whereas $T_\tau$ and the angular square change by $O(t_f)$ in the bracket. The relative change of $j$ times the old velocity is $O(t_f x^{r_{\rm pow}-1})$. Thus the differences in $C,C_T,F,F_T$ cost $O(t_f/x^2)$. The corrected Jacobi identity and the congruence formula in Section~\ref{sec:rootchange} give the same power for the normal column, including the time factors. None of these estimates use two new macro derivatives.

Use \eqref{eq:corr6} with $(l,n)=(o,f)$ and $M=H$, writing $D_f^{\rm nor}$ for this normal difference. In $(D_f)_* M_o$ the coefficient of the first frame coordinate in the normal calculation equals $J^{-S}(D_f^{\rm nor}A_o)J^S$, by differentiating $J^S M_o A_o=A_oJ^S$ twice in $x$. It is crucial that no later multiplier is present between these operators. The remaining normal terms are bounded by $C\sup_x t_f(\|\mu\|+\|R\|)$ in the notation of \eqref{eq:fm7}. The angular terms have the strong bound of Section~\ref{sec:rootchange}. The full cost is $O(K^{-\zeta}u^{\kappa_o})(E_h+L_h)$ at the old graph norm. The terminal Hardy and angular square losses are polynomial in $\Lambda$, so this perturbation is absorbable. The defect estimates in the primal equation use the \emph{physical} first column of $f$ with first residual $o(1)/x^2$, the second column defect $o(1)/x$ and the same true principal comparison, by the physical comparison of Section~\ref{sec:physframe}. These estimates compare the resulting operator to $o$ and do not appeal to an inverse at $f$.

\subsection{Support in the physical actuator}\label{sec:support}

Restore $r_s=1/2$ for the physical source radius, $r_f=5/2$ for the final radius and $L_f=r_f-r_s$. Take $\theta$ to be the cutoff used at the inner edge of the physical pulse.

Use the setup of Section~\ref{sec:radial} for the local addition, with $r_s<r_{c0}<r_{c1}<1$, $\theta=0$ on $r\le r_{c0}$, $L_f>0$, $u=t/t_*$, $h=(\Lambda/D)\log u$, $K=e^\Lambda$, $T=X(t,r)$ and $t_*\sim L_f^2/(4D\Lambda)$. Put
\[
 q_0=r_{c0}-r_s,\qquad b_*=\frac{q_0^2}{4L_f^2}\in(0,1/4),\qquad
 s(u,T)=u(1-\log T/\Lambda).
\]
This $s$ is used only in the cutoff. Let $\chi$ be smooth, zero on $s\le b_*$ and one on $s\ge2b_*$. Let $\eta$ be smooth, zero for $u\le1/4$ and one for $u\ge1/2$. Choose both with values in $[0,1]$ and set
\[
       \zeta=\eta(u)+(1-\eta(u))\chi(s(u,T)).
\]
Use the \emph{physical} label $T$ in this formula, before any subsequent real chart changes.

At every $r\ge r_{c0}$ and $0<u\le1$, the true Bessel formula gives
\[
 T/K\le C\exp[-q_0^2/(4D t_*u)],\qquad
 s(u,T)\ge\frac{q_0^2}{4D t_*\Lambda}-\frac{u\log C}{\Lambda}
             =4b_*+o(1).
\]
Indeed the nonnegative Gaussian tail integrand has bounded multiplier for $r\ge r_{c0}$ and $t\le t_*$, and its lower integration endpoint exceeds one for large $K$. Thus $\zeta=1$ throughout a neighborhood of the spatial region on which the physical field is used. At later times $u\ge1/2$ this is true for \emph{all} labels.

On $\operatorname{supp}\zeta$ with $0<u<b_*$ one has
$T\le\exp[-\Lambda(b_*/u-1)]$. The same conclusion holds for all derivative supports. For high $T\ge1$ on that support, $u\ge b_*$. Positive derivatives are bounded in the unit norms since $T\partial_T s=-u/\Lambda$ and $\partial_h s=sD/\Lambda$ at fixed $T$, with $s$ bounded on the derivative support of $\chi$. Relative low time units cost a bounded factor. The high and compact chart substitutions have bounded relative derivatives, including the assigned angular orders. If a weight is taken at the box center, the variation on a fixed enlargement costs at most a fixed factor in $T$ and $e^{d h}$ at high labels, and likewise in $\log T$ at low labels. No multiplier derivative grows like an inverse power of the early physical time.

\subsection{Transfer to faster time weights}\label{sec:transfer}

Suppose a genuine normalized slow field $U_f$ with $\mathcal R(U_f)=\mathfrak r_f$ has the required chart and all needed finite ordinary jets and satisfies, with $x$ the supplied label,
\begin{equation}
 |\mathfrak r_f|_{\rm unit}\le C K^{-P_{\rm res}}
  \begin{cases}
  (1+j_{\rm mob}/x^2)x^{\sigma'},&x\le1,\\
  x^{r_s'},&1\le x\le C K^\gamma .
  \end{cases}                                                     \label{eq:supp1}
\end{equation}
Here $r_s'\ge0$ is a source growth exponent, distinct from the source radius. The label is unchanged at sufficiently small $x$ and $T\asymp x$ high. Harmless factors $K^{o(1)}$ can be retained on the right. Use $\sigma'=.75$, $\sigma=.55$, $\Delta=\sigma'-\sigma=1/5$. These are both allowed by the low barrier and the compact exclusion of the preceding slow steps. A positive power of $u$ in \eqref{eq:supp1} would improve the estimate and is not used.

For a requested source weight $e^{d h}$ on $h\le0$, $d>0$, set $A=d/D$ and
\begin{equation}
 {\cal C}(A)=\max_{0<u\le1}
 \left\{A\log(1/u)-\Delta(b_*/u-1)_+\right\}
 =\begin{cases}
 A\log(1/b_*), & A\le\Delta,\\
 A\log(A/(\Delta b_*))-A+\Delta,&A>\Delta.
 \end{cases}                                                     \label{eq:supp2}
\end{equation}
To check this take $v=1/u$. Up to $1/b_*$ the first expression is increasing. Above that point it has derivative $A/v-\Delta b_*$ and is concave. In particular the maximum is finite. For the high lower norm with weight $x^n$ and the low norm with exponent $\sigma$, \eqref{eq:supp1} implies
\begin{equation}
 \left\|e^{-d h}\zeta \mathfrak r_f/F\right\|_{\rm unit}
    \le C K^{-P_{\rm res}+\gamma(n+r_s')+{\cal C}(A)+o(1)},\qquad
 F=\begin{cases}
 (1+j_{\rm mob}/x^2)x^\sigma,&x<1,\\
 x^{-n},&x\ge1 .
 \end{cases}                                                     \label{eq:supp3}
\end{equation}
In the low region use $T^\Delta$ and the support inequality. If the supplied and physical labels differ on a compact transition, use $T^\Delta\asymp x^\Delta$ there. On the high region use $u\ge b_*$ up to a bounded-label adjustment at the edge $T<1$ handled by the same low estimate. All time weights refer to values of the unit jets, with equivalent bounds on jets of the weighted field. For the integrated highest norm use \eqref{eq:supp3} at a slightly \emph{larger} rate $d'>d$ and the integrability of $e^{2(d'-d)h}$ against $dh$ and $x^{-2}$ against $dx$ on the high side. The genuine top may be shifted to a fixed positive $h$ at bounded extra cost. The positive band is estimated directly by \eqref{eq:supp1}. A mere $K^{-P_{\rm res}}$ estimate without the support restriction and low surplus would not pay $e^{-dh}$ on the full negative interval for any finite $P_{\rm res}$.

For the corrections in Section~\ref{sec:fincor} the low exponent has been $\sigma'$ throughout. It is strictly between $1/2$ and one, so the same barriers, integrability, products and scalar exclusion apply. We retain the slow time factor $w_s$ or $w_o$ in the operator estimates and drop it in \eqref{eq:supp1} only to estimate the faster time weights on the support of $\zeta$.

Choose $Q$ large enough for the actual outgoing and active comparisons, including all physical unit conversions. Take $P_{\rm res}$ strictly larger than
\[
  12\gamma+10,\quad
  \gamma(Q+r_s'+2)+2,\quad
  \gamma(n+r_s')+{\cal C}(d'/D)+2
\]
for each of the finitely many rate and weight pairs used. The orders of the outgoing and comparison arguments specify finite powers before the finite correction count. As in Section~\ref{sec:fincor}, select the exponential tail exponent from the fixed smaller angular radius before that count. Take the finite number of corrections sufficiently large for $P_{\rm res}$ and reserve their orders backwards. No control bound independent of the data or of $P_{\rm res}$ is claimed. Define the frozen physical source in normalized variables
\[
                       F_0=(1-\zeta)\mathfrak r_f .
\]
It vanishes for $u\ge1/2$ and on $r\ge r_{c0}$. In particular it is zero on every fixed bounded time window about the last log layer when $K$ is large. Keep the same physical function under subsequent changes of chart. No derivative of a cutoff multiplying the state is introduced here.
\section{Bringing in the pure history}\label{sec:late}

At a small positive time we will compare two evolutions with different behavior at large radius. For that comparison we first need an incoming solution on a genuine time interval. The field $v_e$ of Section~\ref{sec:extension} has a prescribed error there. We transfer this error, in physical coordinates, to the equation with the ordinary lift and all the lower powers. The transfer takes a splice, one contact change and one additive change.

\subsection{The two fixed sources}
Write $U_s=f$ and $\mathcal R_0=\mathcal R-F_0$, where $\mathcal R$ is the normalized residual of \eqref{eq:normal}. Thus $\mathcal R_0(U_s)=\zeta \mathfrak r_f$. Set $R_{\rm late}=\Lambda^{\xi_1}$ with $\xi_1$ smaller than the exponent in the radial construction. Recall that $F_{\rm pure}=\partial_\tau v_e-T^2(\partial_{TT}v_e+v_e^p)+\kappa v_e$ is the residual of the dilated pure extension. With a smooth cutoff $\chi=\chi(T/R_{\rm late})$, one up to $R_{\rm late}$ and zero from $2R_{\rm late}$, the desired equation will be $\mathcal R_0(e')=\chi F_{\rm pure}$. Both sources are fixed functions of $(\tau,T,\omega')$. The linearization on physical fields is unchanged. If an evaluation point moves, both sources have to be differentiated there. We reserve at least two additional derivatives for that purpose.

We use the following estimates on the incoming side.

At small $T$, $|U_s-q|\lesssim\Lambda^{-b}T^\sigma$ in low relative unit jets. From any fixed positive lower cutoff up to $2R_{\rm late}=2\Lambda^{\xi_1}$,
\begin{equation}
 |U_s-q|_{\rm unit}+|j/T^2-1|_{\rm unit}
   +|T^2 W_g-\kappa|_{\rm unit}
   \le C\Lambda^{-b}(1+T)^{C_1},                                \label{eq:late1}
\end{equation}
with some $b>0$. Here and below the prescribed jet list includes ordinary rotations. These estimates require $\xi_1$ sufficiently small. They use the quantitative static rate, the compact/polylog comparison of Section~\ref{sec:measureo} and the smallness of the actual slow correction, and hold uniformly to the remote past. No uniform convergence of $j/T^2$ at $T=0$ is asserted.
At high labels $f$ has the static phase chart of Section~\ref{sec:measureo} up to the change of Section~\ref{sec:rootchange}. Its normalized operator is compared to the old projected symmetric form through the old root multiplier and the extra multiplier from that update, whose cost is \eqref{eq:corr7}. This persists on smaller padded walls. No need arises to differentiate the exact field twice in macro time in a new gauge.

The common chart before the high bumps is recovered from the true pair at the finite field itself. On the growing central range the real field, coordinate and phase deviations from the corresponding stationary ones cost $O(\Lambda^{-b}(1+T)^{C_1})$, changing the two constants in \eqref{eq:late1} if necessary. The fixed list of rotation and unit orders can be chosen before $\xi_1$.

Choose a top $S_0>0$ strictly inside the positive lifetime. Use finitely many shorter windows with tops still above a fixed $S_w>h_*>0$, where $h_*$ denotes (in normalized time) the positive slice selected in Section~\ref{sec:selection}. The lifetime and slice here and below are in the time variable of the normalized equation. Write $s=\tau-S_0\le0$ on the first window.

\subsection{Two cancellations on the annulus}

Use $q,v_e$ in the common dilation of Section~\ref{sec:extension}. Set
\[
 d=v_e-q,\quad B=e^{5Ds} T^{-3/2},\quad
 \mathcal L_\infty z=z''+(p q^{p-1}-\kappa/T^2)z,\quad
 \mathcal F_\infty(v)=v_\tau-T^2(v''+v^p)+\kappa v .
\]
Here $d$ is a field, unrelated to a lower wall. At high labels $d,d',d_\tau,F_{\rm pure}=\mathcal F_\infty(v_e)$ are $O(B)$ in fixed unit jets by Section~\ref{sec:extension}. At small labels $d=O(e^{5Ds} T^{\beta_0})$, $\beta_0>\sigma$, with the corresponding bounds on the time derivative and fixed relative jets, and $F_{\rm pure}=0$. The low rate on the past follows from Proposition~\ref{prop:rate} and on the bounded remaining band from the regular endpoint estimate. On the high annulus $T\sim R_{\rm late}$ one has
\begin{equation}
        d=q'\psi+O(B/T),\qquad d'=q''\psi+O(B/T),
 \quad |\psi|\le C B,\quad |\psi'|+|\psi''|\le C B/T .            \label{eq:late2}
\end{equation}
Take $\psi=(q'd+q''d')/(q'^2+q''^2)$. The denominator stays bounded below. The energy identity of Section~\ref{sec:taylor} gives
$|q'd'-q''d|\lesssim B/T+B^2\lesssim B/T$ by expanding the two energies at the same $T$. The same bound in unit jets follows by differentiating the energy identity once in space and using the equation with the available jets. At positive microscopic time order use $d_\tau=O(B)$ and the factor $T^{-2}$. This proves both expansions in \eqref{eq:late2}. Put $w=(q',q'')$, $u=(d,d')$. Then $u'=w'\psi+O(B/T)$ since $\mathcal L_\infty d=O(B/T^2+B^2)$ and $\mathcal L_\infty q'=-2\kappa q/T^3$. Differentiation of the scalar quotient gives $\psi'=O(B/T)$, also in the indicated unit jets. Moreover $\psi_\tau=O(B)$. No division by a vanishing component occurs.

Choose a fixed smooth cutoff $\chi(T/R_{\rm late})=1$ up to $R_{\rm late}$, zero from $2R_{\rm late}$. A prime on $\chi$ includes the factor $R_{\rm late}^{-1}$. Define
\begin{equation}
 z=\chi d+\chi' a q\,\psi+
             \tfrac12\chi(\chi-1)q''\psi^2.                     \label{eq:late3}
\end{equation}
The last two terms are used only on the annulus. Then
\begin{equation}
  |\mathcal F_\infty(q+z)-\chi F_{\rm pure}|_{\rm unit}\le C B
                   \quad(T\sim R_{\rm late}).                           \label{eq:late4}
\end{equation}
Indeed the time contribution beyond $\chi d$ is $O(B/T+B^2)$. In the spatial expression before multiplication by $T^2$, let $N(z)=(q+z)^p-q^p-p q^{p-1}z$. For the direct interpolation the extra linear term is
\[
 2\chi'd'+\chi''d=2\chi' q''\psi+O(B/T^2),
\]
and $N(\chi d)-\chi N(d)$ is
\[
 \tfrac12 p(p-1)\chi(\chi-1)q^{p-2}q'^2\psi^2
                     +O(B^2/T+B^3).
\]
These losses cost respectively $TB$ and $T^2 B^2$ on the macro scale. The identities
\[
 \mathcal L_\infty(aq)=2q^p=-2q''+2\kappa q/T^2,\qquad
 \mathcal L_\infty q''=-p(p-1)q^{p-2}q'^2
                -4\kappa q'/T^3+6\kappa q/T^4
\]
give exactly the two opposite terms for the last two summands of \eqref{eq:late3}. Derivatives on $\chi'\psi$ cost $O(B/T^2)$, those on $\chi(\chi-1)\psi^2$ cost $O(B^2/T)$ by \eqref{eq:late2}. The additional nonlinear differences are $O(B^2/T+B^3)$. Since $B\lesssim T^{-3/2}$, the total remaining error is $O(B/T^2)$. These estimates persist for the fixed spatial and microscopic derivatives by the same identities.

\subsection{Error at the first trial}\label{sec:trial}

Denote the trial by $b'$ and its field by $U_{b'}$. Use the trial and fixed physical force
\[
             U_{b'}=U_s+z,\qquad F_{b'}=\chi F_{\rm pure} .
\]

With this notation
\[
 r_{b'}=\mathcal R_0(U_{b'})-F_{b'}=\zeta \mathfrak r_f+
 \underbrace{\mathcal R(f+z)-\mathcal R(f)-\chi F_{\rm pure}}_{r_{b'}^z}.
\]

There is no angular displacement in specifying this force, and no need for a holomorphic evaluation of it. The last two terms in \eqref{eq:late3} are absent below $R_{\rm late}$. For any $n_0<3/2$ and $d_{\rm start}<5D$, choose $\xi_1>0$ small, then $K$ large. The true residual $r_{b'}=\mathcal R_0(U_{b'})-F_{b'}$ satisfies, with finitely many actual unit and unscaled angular derivatives,
\begin{equation}
 |r_{b'}|\le C\Lambda^{-\delta_1} e^{d_{\rm start}s}
  \begin{cases}
  F_l,&T\le1,\\ T^{-n_0},&T\ge1
  \end{cases}\qquad \delta_1>0 .                                \label{eq:late5}
\end{equation}
Above $2R_{\rm late}$ only $r_{b'}^z$ vanishes exactly. Include $\zeta \mathfrak r_f$ from \eqref{eq:supp3} throughout. On the fixed positive and growing central range subtract the equation of $U_s$ and then the pure difference equation of $q+z$ and $q$. Apart from \eqref{eq:late4} every remaining term is a difference of coefficients or of backgrounds times at least one factor $z$ or a derivative. For the leading polynomial this follows by subtracting $[(U_s+z)^p-U_s^p]-[(q+z)^p-q^p]$ before estimating. The angular Laplacian of $z$ at fixed $T$ is zero. Hence the remaining bound is $C\Lambda^{-b}(1+T)^{C_2} e^{5Ds}$ by \eqref{eq:late1}, since $g\gtrsim\Lambda T$ there and lower-degree differences have a gain $g^{-a}$ or better after factoring out $j$. Choose $\xi_1(C_2+n_0+2)<b/2$. The annular error of \eqref{eq:late4} has a gain $\Lambda^{-\xi_1(3/2-n_0)}$. The exponent $\delta_1$ may depend on $\xi_1$.

At low $T$, $z=d$, $F_{\rm pure}=0$. The mobility term after substituting the pure equation is $(1-j/T^2)d_\tau$. Divided by $F_l$ it costs at most
\[
 C e^{5Ds} T^{\beta_0-\sigma}
      \min(1,(\log\Lambda+|\log T|)/\Lambda).
\]
The geometric term $j(W_g-\kappa/T^2)d$ has the same bound by the Mills estimates. The leading polynomial difference uses $U_s-q=O(\Lambda^{-b}T^\sigma)$ and $j/(1+j/T^2)\le T^2$. Lower powers $l\ge1$ have coefficients after division by $1+j/T^2$ bounded by
$C T^2 g^{-a(p-l)}\lesssim\Lambda^{-a(p-l)}u^{a(p-l)/2} T^{a(l-1)}$.
The base lift is bounded and the constant cancels. The relative derivative estimates follow by the same products in the true low units and the positive spare power of $T$. This proves \eqref{eq:late5}, including the remote past.

We record precisely why the trial has the operator comparison required for the real inverse. On $T$ high up to $2R_{\rm late}$ use \eqref{eq:late2}, also off the annulus with $d$ in place of $z$ and $\chi=1$. Then
\[
       (z,z')=\chi\psi(q',q'')+O(B/T)
\]

in unit jets. For $U_s$ replace $(q',q'')$ by $(U_{s,T},U_{s,TT})$ at cost at most $O(B/T)$ by decreasing $\xi_1$ in \eqref{eq:late1} with one additional power. At the shifted point $T-\chi\psi$ the pair of $U_{b'}$ thus equals the old one up to $O(B/T+B^2)$. Indeed $z'=O(B)$ and the old pair has bounded second derivatives. The same statement after differentiation uses $\partial_T(\chi\psi)=O(B/T)$ and fixed unit jets. The coefficient change $\lambda(T-\chi\psi)-\lambda(T)$ is $O(B/T)$ in those units. The real oval inversion therefore realizes an exact matched phase at displacement $O(B)$ and with pair and Jacobian change $O(B/T)$. Its first macro derivative changes by $O(B)$ since $\partial_\tau d,\partial_\tau\psi=O(B)$, the old pair at fixed physical point has first macro derivative $O(1+\Lambda^{-b}T^{C_3})$ here, and the actual Jacobian is bounded below. This latter bound follows on the polylog range from the slow chart and the tiny update, shrinking $\xi_1$ first. At the outer cutoff all changes vanish. Use the same root changes for both fields after matching in the restored charts.

Fix the large threshold $R_l$ of Section~\ref{sec:hybrid} and interpolate \emph{only the chart} to the old one below $R_l$ on a relative transition ending before $5R_l/2$. There the raw reaction discrepancy is $O(B)$, the Jacobian difference remains $O(B/T)$ and the first macro bound $O(B)$. The low comparison follows from the exact polynomial expansion, the genuine decay $T^{\beta_0}$ and the low compact reaction estimate of Section~\ref{sec:rootchange}. On any fixed compact patch every positive angular derivative in this relative reaction has the extra factor $o_K(1)$ times $e^{5Ds}$ by \eqref{eq:late1}, since all pure additions are radial and angular dependence involves a small old angular factor. At the singular end the ordinary lift enters only lower-order coefficients or the small perturbation of the leading term. Thus with any $1<\mu<3/2$ all required late comparisons in Section~\ref{sec:hybrid} hold for the trial with envelope $e^{5Ds}x^{-\mu}$. In particular the reaction time derivative in the compact interpolation range costs $C(1+R_l^{2-\mu})e^{5Ds}$ after division by $b_0$. Outside that range the change in the normalized zeroth coefficient is bounded by $O(B/x)$, using the matched pair. The fixed time coefficient does not change. The strong comparison proof there applies relative to the chart of $f$, including its tiny multipliers. The first-contact test multipliers commute with scalar potentials before applying the common angular conjugation. No term differentiates a late gauge twice.

\subsection{The two weights for correction}\label{sec:lateweights}

For $n>1$ define $H_n(x)=x^{-n}$ for $x\ge1$, $H_n=x^\sigma$ below, with $F_n$ the same weight except $F_l$ below. Fix
\[
                   D n(n+1)<c<d_{\rm in}<2c .
\]
On $s\le0$ use $e^{d_{\rm in}s}F_n$ for all prescribed source jets. The same single high solution from Section~\ref{sec:select} gives lower estimates $e^{cs}H_n$, with the crude highest estimate $e^{cs}x^2$ at high labels. Here use \emph{zero} active term at the true terminal, the stationary tests in Section~\ref{sec:testspace}, and the genuine time margin inside the validity of the trial. Omit the active observation, $I$, and $q_d$ altogether at this stage. The active positivity hypothesis has no role for this comparison. No use of the nonlinear estimate requiring $n>4$ occurs. The effective diffusion is $\le(D+o(1))(x/L)^2$ on escaping high relative boxes because the true factor $j_0(x)/x^2\le1+o(1)$ for $x\ge1$ follows from the Mills upper expansion, the radial ratio differs from one by $o(1)$, and the normalized Jacobian and limiting frequency ratio tend to one. Thus $D$ in the displayed strict inequality suffices. The trial meets the short-interval hypotheses with a stationary potential by Section~\ref{sec:trial} and the old comparison. In particular the late $O(B/x)$ high error becomes $O(x^{1-\mu})$ after multiplication by $x^2$.

The affine argument in Section~\ref{sec:affine} applies to the same lower solution on any fixed smaller window. To check its hypotheses divide by $e^{cs}$ and on each relative box by $L^{-n}$. This gives a bounded value, microscopic source $O(L^{-2})$, a bounded extra scalar killing divided by $L^2$ and a top angular reserve of size $O(L^{n+2})$. Use the unscaled form of \eqref{eq:gr5} with angular cutoff $L^\eta$, replacing the polynomial allowance by $L^{n+10}$. The affine source cost after dividing by the error at step $j$ and multiplying by $r_j^2$ is $O(R_0^2(L^{-2+2\eta}+1/(LR_0)))=o(1)$ for $R_0=L^{1-\theta}$, $\theta>\eta$. All relative coefficient and frame hypotheses are as in Section~\ref{sec:physframe}. Extra rotations are obtained by taking the lower ordinary angular index above the desired order and embedding threshold. Consequently \eqref{eq:grow2} holds with $w x^\rho$ replaced by $e^{cs}x^{-n}$ and an arbitrary fixed loss $\nu>0$ on the differentiated estimates. No $\Lambda^C$ conversion is incurred. At $x<1$ use the same low estimate as before. These estimates persist on the actual singular cylinder by the limit procedure of Section~\ref{sec:walllimit}, or by a diagonal limit after the finite steps. The scalar killing in the affine estimate is used only on small relative scales. The full positive shift was retained in the preceding maximum argument.

Specifically take $\nu=1/32$ and
\[
 (n_i,c_i/D,d_i/D)=(5/4,4,17/4),\quad (21/10,7,29/4)
 \qquad(i=0,1).
\]
The weight $d_i$ is the input rate $d_{\rm in}$. Both satisfy the strict inequalities above. Use \eqref{eq:late5} only at $(n_0,d_0)$. We call the trial $b'=U_{b'}$, the field after the contact variation $c'$ and the field after addition $e'$. At each new field we check the operator hypotheses before using a subsequent estimate.

\subsection{Relative coordinates}\label{sec:latechange}
Set $\mu=21/20$, $\theta=e^{4D(\tau-S_0)}$ and $t_l=\theta x^{-\mu}$ for high $x$. Positive changes of top within the fixed windows cost only constants. The following are the needed bounds. The first row compares $b'$ to $f$.

\[
 \begin{array}{c|c|c|c}
 &\text{position}&\text{matched pair and Jacobian}&
                    \text{first macro change}\\ \hline
 b' & B & B/x & B\\
 c'-b' \text{ in restored coordinates} & a_0' & a_0'/x & a_0'\\
 e'-c' \text{ in restored coordinates} & a_1' & a_1' & a_1'x^{1/32}
 \end{array}
\]
Each entry is a bound up to a fixed factor, where
$B=e^{5D(\tau-S_0)}x^{-3/2}$,
$a_0'=C\Lambda^{-\delta_1}\theta x^{-5/4+1/32}$,
$a_1'=C\Lambda^{-\delta_1}\theta x^{-21/10}$.
The first line follows from Sections~\ref{sec:late}--\ref{sec:trial} by the short real displacement of the matched pair. The second and third lines are used only after the preceding row has been solved. Every line costs at most $O(t_l),O(t_l/x),O(t_l)$ in the three columns. On the interpolation of the coordinate itself allow $O(t_l)$ for the pair only and keep its reaction difference in the compact scalar potential. Retain exactly the old chart below that interpolation. Precompose with the same already fixed root changes of $f$ at each comparison. A time derivative of the difference $T_f(x+\delta)-T_f(x)$ costs at most
$C|\delta|\sup |(T_f)_{x\tau}|+C|\delta_\tau|$, even when $|(T_f)_\tau|$ is large.

Use a second fixed transition for the contact variation on $[3R',4R']$, $R'>R_l$, in the restored chart before root changes. Both oval equations already hold there. Use the compact construction of Section~\ref{sec:ctcompact} with its second order base polynomial and use addition below. Thus no uniform contact estimate as $R'\to\infty$ on the compact part is needed. Choose $R_l$ first, $R'$ second, then $K$. This leaves the prescribed force unchanged.

We detail the comparison used in the second and third rows, assuming their respective correction bounds. For the contact variation the two physical rows in \eqref{eq:grow2} and \eqref{eq:corr3} give position change $O(a_0')$ and action and Jacobian changes $O(a_0'/x)$ by the oval inversion of Section~\ref{sec:rootchange}. Write $a_i=a_0'$ in the next calculation.

Specifically, in this latter calculation the first macro derivative of $y,y_x$ is $O(a_i)$ by \eqref{eq:grow2} after conversion of microscopic time, including the factor $x^{1/32}$ already in $a_i$. At fixed supplied angle the coefficients of the two algebraic equations for the \emph{increments} of position and action involve the bounded pair, its derivatives in angle, $\lambda(T)$ and $\partial_\vartheta\lambda(T)$. The linear terms $A_0 T,A_0'T$ cancel their base values in those equations. The coefficients have bounded first macro derivative since $T_\tau=O(1+x^{r_{\rm pow}})$ only enters the parameter derivatives with a factor $O(1/x)$, or via $T_{\vartheta,\tau}=O(1)$. Thus the two increment derivatives are $O(a_i)$, with no claim of another $1/x$. For the change from supplied to sampled lower coefficients the exact identity
\[
 \lambda(T+\delta T)-\lambda(T)=
 \delta T\int_0^1\partial_T\lambda(T+v\delta T)\,dv
\]

gives $O(a_i/x)$ also at first time order, since $x^{r_{\rm pow}-2}\lesssim x^{-1}$. The oval inverse and static phase reparametrization give first time changes $O(a_i)$ by the difference formula of Section~\ref{sec:rootchange}. On each fixed remaining compact patch the finite corrections have size $C_{R'}\Lambda^{-\delta_1}\theta$ in these jets. At a given fixed $R_l,R'$ this can be bounded by $\theta x^{-1-\mu}$ for $1\le x\le 4R'$ by taking $K$ sufficiently large. For the additive correction use Section~\ref{sec:integral} on the smaller genuine window. At $n_1=21/10$ the first macro derivative then costs $C\Lambda^{-\delta_1} e^{7D (\tau-S_0)}x^{-(21/10-1/32)}$, with $21/10-1/32>1+21/20$. Thus $\mu=21/20$ is allowed. On the high plateau use the actual phase of the corrected pair. Below $R_l$ retain exactly the chart of $f$, also after the last correction. This does not alter the physical force or equation.

Now precompose the compared charts by the \emph{same} already fixed changes from Section~\ref{sec:rootchange}. The change of Jacobian is still $O(t_l/x)$, the first time changes are still $O(t_l)$, and the matched pair change is $O(t_l/x)$ outside the interpolation. Indeed the only new time term on a difference is the spatial derivative of that difference times the common label velocity, which is bounded. For the interpolated pair use the high comparison at the two chart endpoints and the real shift of size $O(t_l)$ between them. Pair derivatives along a segment use unit spatial jets evaluated at a bounded displacement from the original supplied label. In taking a time derivative, write the segment in that supplied coordinate by inverting $T_s$ first. The time derivative of its inverse \emph{relative displacement} is bounded by $C t_l$ by the integral formula of Section~\ref{sec:rootchange} and the lower bound on $(T_s)_x$. This avoids estimating a raw fixed-$T$ derivative times a displacement at an exponentially high position.

In the normal adjoint take the old $\ell$ and the new $B,\pi,m$ as in Section~\ref{sec:rootchange}. At high positions the changes of the normalized second and first coefficients are $O(t_l/x)$ because $\delta\pi=O(t_l/x)$, $\delta\log j=O(t_l/x)$ and $\delta C=O(t_l/x^2)$. The last bound uses $x^r t_l/x\le t_l$. The time derivative of $\log(B_{\rm new}/B_s)$ is $O(t_l)$ and occurs with the factor $b$. The two spatial derivatives of the mass difference are $O(t_l/x)$. In the matched region the normalized reaction changes by $O(t_l/x)$ as well. In all these comparisons derivatives of $j$ are relative, with no inference of power decay of the derivative of $j/j_0$ beyond $O(1/x)$. On the interpolation the reaction discrepancy $Z_l$ is only $O(t_l)$, with first time derivative $O(t_l)$ by the matched segment calculation. Retain this change on the left as $\chi_l Z_l$, with cutoff one through $5R_l/2$ and zero above $3R_l$. On the fixed positive range below $R_l$ the change is in reaction only. On the singular range use the lifted polynomial difference of Section~\ref{sec:trial} and the low relative estimates of the corrections. There $\delta U=O(\theta x^\sigma)$, while a first macro time derivative can cost the additional factor $A=1+|\log x|/\Lambda$ since the low time unit is $x^2/j$. The same estimates without $\theta$ hold on the old field. The lift is the same at the same label. After division by $b$, each term of the reaction difference is a bounded factor times
\[
 (t/M_0)g^{a i} c_i(A_b)\big((U+\delta U)^i-U^i\big),\qquad 1\le i\le p-1,
\]
including the bounded normalization $j_0/j$ if the operator is first divided by the true mobility. This ratio and its macro derivative are bounded by Section~\ref{sec:bessel}, as are the polynomial coefficients and their derivatives on the lift. Here $g\lesssim\Lambda u^{-1/2} x\sqrt A$. Since $a i\le2$, the absolute value and that of its first macro derivative are bounded by
$C\theta \Lambda^{a i-2}u^{1-a i/2} x^{(a+\sigma)i} A^{1+a i/2}\le C'\theta$.
The positive power of $x$ pays for the logarithm, also at $i=p-1$. Fixed ordinary rotations distribute over these same products. Hence
\[
 \|b^{-1}\chi_l Z_l\|_\infty+
 \|\partial_\tau(b^{-1}\chi_l Z_l)\|_\infty
 \lesssim (1+R_l^{2-\mu})\theta .
\]
Positive ordinary angular derivatives of the first term are $o_K(1)\theta$ on this fixed range. The trial addition is radial in physical position and the angular derivatives of the old shape and displacement are small there. The angular lift, which need not be small, comes with a lower degree after differencing, hence with a factor $(t/M_0)g^{a j}$ for $j\le p-2$ low. Both later corrections carry an additional $\Lambda^{-\delta_1}$. Any fixed powers of $R_l,R'$ multiplying those errors are taken before $K$.

Finally, $\delta v_i=O(t_l)$, $\delta v_{i,x}=O(t_l/x)$ for $v_i=\Omega_i T/\pi$, $\delta s_{\rm ang}=O(s_0 t_l/x)$ for the angular coefficient $s_{\rm ang}=b\alpha(T)$. The expanded changes in the mixed and normal second derivative terms from the angular part are $O(s_0 t_l)$ since $v$ is bounded. Changes in the two first derivative coefficients cost $O(s_0 t_l)$, including the gauge remainders by the exact expansion in Section~\ref{sec:gauge}. These are uniform with all the required rotations.

\subsection{The order of the test multipliers}\label{sec:ordertest}
Write $\mathscr G_i$ for the normalized negative transpose with common shift $-qb$ at $i=o,f,l$, where $l$ denotes the late field being tested. Let $Z_d$ be the active scalar (zero in both corrections), $Z_c=\chi_l Z_l$ the compact late scalar and $\mathcal M_o=G_*G^{-1}$ the original angular multiplier. Put $D_f=\mathscr G_f H-H\mathscr G_o$ and $[Z,M]=ZM-MZ$. With $L_*=J^{-S}LJ^S$ also for differential operators, differentiation of the whole time dependent product gives

\begin{equation}
\begin{aligned}
 (\mathscr G_l+Z_d)_*{\cal M}
 -{\cal M}(\mathscr G_o+Z_c+Z_d)
 ={}&H_*[(\mathscr G_o)_*{\cal M}_o-{\cal M}_o\mathscr G_o]
      +(D_f)_*{\cal M}_o\\
 &+(\mathscr G_l-\mathscr G_f-Z_c)_*{\cal M}\\
 &+H_*\big[(Z_c+Z_d)_*{\cal M}_o-{\cal M}_o(Z_c+Z_d)\big].
\end{aligned}                                                    \label{eq:order1}
\end{equation}
Indeed $\mathcal M=H_*\mathcal M_o$ and the two scalar changes commute with $H$ before conjugation. All operators use the same supplied label, including the active multiplication at the actual physical point. The identity needs neither a right inverse of an adjoint multiplier at a different terminal wall nor a second selection of a primal. In the first line the possibly expensive second order term is $(D_f)_*{\cal M}_o$, \emph{without} any late multiplier on its right. Thus the column cancellation of \eqref{eq:corr6} is tested on $A_o$, as required. By that calculation its cost is $O(\sup t_f)(E_{\rm old}+L)$, using the notation there. This is paid at the old rate. Replacing $E_{\rm old}$ by the hybrid estimates uses the additional $\sqrt I$ and fixed compact terms of Section~\ref{sec:hybrid}. No claim of a rate $\theta$ for the slow error is used.

For the second line, put $E_h=\|b^{-1}(S_{\rm old}+Z_c+Z_d-qb)h\|_{\mathscr H}+\|h\|_{\mathscr H}$. The normal cost outside $R_l$ is bounded by
\[
 C\sup_{x\ge R_l}(x t_l)
       \left(\|h/x\|+\|h_x/x\|+\|h_{xx}/x\|\right).
\]
Cutoffs in these norms may start at $R_l/2$. This follows by multiplying the coefficient bounds by $b^{-1/2}\asymp x$. For the angular second derivatives use the last estimate of Section~\ref{sec:latechange} and the three terms in \eqref{eq:fm6}. For example $x s_0 t_l\,|\Omega h_x|$ costs a factor $x^2\sqrt{s_0}t_l\lesssim x t_l$ relative to $\sqrt{s_0}|\Omega h_x|/x$. The pure angular term $s_0 t_l|\Delta h|$ costs $x t_l$ relative to $s_0|\Delta h|/x$. Lower derivatives on $h$ use \eqref{eq:fm4}. Conjugation at the current angular scale preserves the scalar upper bounds with the fixed rotation reserve. Derivatives hitting $\mathcal M$ use bounded commutators with rotations and its first two bounded spatial derivatives. Hence the cost is
\[
 C R_l^{1-\mu}\theta (1+\sqrt q/R_l) E_h .
\]
In particular the large constant on the compact reaction is absent here. The last line of \eqref{eq:order1} needs precisely the compact angular smallness of Section~\ref{sec:latechange} and the \emph{separate} active comparison of Section~\ref{sec:match}. At the terminal time, with $m_0=S-s_{\rm anglev}$ the difference of Sobolev indices, $J^{m_0}\mathcal M J^{-m_0}$ is the product of the conjugated factors. The first two are conjugated by $J^{-(S-m_0)}$ on the left, the last by $J^{m_0}$. Each is uniformly bounded and differs from the identity by $O((E+t_f)/x)$ on the high plateau, by the ordinary rotation bounds and even integer product rule or its dual. This is the composition needed in Section~\ref{sec:testspace}. This conclusion uses the fixed final scale there.

\subsection{The frame after transposition}\label{sec:lateframe}

In applying Proposition~\ref{prop:graph} after transposition, first undo the gauge. In the notation above the primal unknown is $y=e^{-\ell}m_i z$ at stage $i$. On the high box $x\asymp L$ the equation in time $t=L^2(\tau-\tau_c)$ is
\[
 L^2 b\,y_t=b j(T_i)
 [\pi_i^{-2}y_{xx}+(C_i/\pi_i-\pi_{i,x}/\pi_i^3)y_x+V_i y]
    +b\alpha(T_i)\sum(\Omega_j-v_{i,j}\partial_x)^2 y
    +b f_{\rm phys}.
\]
For the final inverse add the actual departure potential. The estimates here apply only where that change and its first unit time derivative are negligible powers as in Section~\ref{sec:match}. Include constant killing from the chosen temporal rescaling as a separate lower term. Use as the leading radial scalar $a_0=b j(x,\tau)$, leaving $L^2 b/a_0=L^2/j(x,\tau)$ and its true bounded relative derivatives in the phase equation. The angular expansion is the one in Section~\ref{sec:physframe}. In particular with $\sigma_0=L^2\Lambda^2 b\alpha(x,\tau)$ one has
\[
 \sigma-\sigma_0=O(L^{r-1}+L^{-1}),\qquad
 g_j=L^2\Lambda b\alpha(T_i)v_{i,j},\quad
 g_j=o(1),\quad \partial_x g_j=O(1/L)
\]
with the same bounds after the required rotations. The last derivative uses $\partial_x v_{i,j}=O(1/x)$. Terms involving $v_i$ without angular derivatives on the unknown are small after multiplication by $L^2$ since $\alpha\lesssim\Lambda^{-2}$ and $v_i$ is bounded. Thus the apparent term with an unbounded angular derivative is exactly the one integrated as a spatial divergence in the graph calculation. The only velocity in these coefficients is in $C_i=j^{-1}T_{i,\tau}$. For example
\[
 \partial_t C_i=L^{-2}
 (j^{-1}T_{i,\tau\tau}-C_i\,\partial_\tau\log j(T_i)).
\]
For the radial piece $T_{\tau\tau}=O(1+x^{r_{\rm pow}})$ suffices. For the slow and late correction differences, one additional microscopic time derivative of the first macro estimate suffices, since $L^2/j$ is bounded on the high box. In particular the indicated derivative is $O(L^{-2})$. Treat the unit jets by the same product rule. The time derivatives of the measured pairs and Jacobians are bounded at fixed label, hence $O(L^{-2})$ in this microscopic time. No comparable claim is made for the active departing wave during its last logarithmic interval.

We specify the frame used for the remaining primal estimates. For the primal estimates on $o$ use its own physical column. After the finite slow steps use the actual physical first column of $f$ on the aligned chart and the standard second column described in Section~\ref{sec:physframe}. By \eqref{eq:corr5}--\eqref{eq:corr6}, in particular the physical identity preceding \eqref{eq:corr6}, the first \emph{spatial} defect changes from $o$ to $f$ by $O(t_f/x^2)$ before multiplication by the bounded radial mobility. The first time derivative of this column changes by $O(t_f)$, so its parabolic contribution is $O(t_f/L^2)$. The standard second column changes by $O(t_f/x)$ in spatial jets. The adjustment at $N$ can change by $O(t_f(N)/N)$ and is constant in $x$, so it contributes only a multiple of the first-column defect and a bounded macro derivative times $L^{-2}$. Thus the required two defects for $f$ are $o(1)/L^2$ and $o(1)/L$. The small factors here need not be inverse powers of $L$. When using bounded constants for additional derivatives of the defects, the same calculation uses the respective unit jets.

For a later inverse retain this pair of \emph{functions of the common label} in the comparison. From $f$ to $l$ outside the fixed transition the cost is $O(t_l/x)$, giving $O(L^{1-\mu})$ after the same multiplication. On the earlier side of the departure strip take the scalar change and all unit derivatives used in this estimate to be $O(L^{-P})$, $P>2$, choosing the margin before the log comparison. Since the density $L^2 b$ is fixed, these comparisons preserve both parabolic defects and the zero of the second column on the wall. At a smaller wall adapt the second column there first. The row approximations by powers in \eqref{eq:gr2} use $x^{r_{\rm pow}-1}$, $O(E/x)$, $O(t_f/x)$, and the noncritical wall normalization. The true scalar limits are those of Section~\ref{sec:physframe} with the measured frequency.

For the late contact estimate the field has to be expressed in the undisturbed angle chart of the \emph{trial}. At high labels the first column of that trial differs from the row just used by $O(t_l/x)=o(x^{-2})$ in spatial jets, and its first macro derivative is bounded. The standard second column comparison is bounded with bounded inverse replacing the wall adjustment. In particular the transverse coordinate changes by a bounded multiple of the earlier transverse coordinate plus $o(x^{-2})$ times the value and first derivative. A direct way to retain the graph remainder is to use the physical equation
\[
 y_{TT}+C_i y_T+V_i y
 =R_{A,i}\beta+K_{{\rm std},i}\mu_{\rm amp}
          + R/(b j(T_i)).
\]
With a retained frame both defects on the right here are the \emph{spatial} defects computed with that frame at the current coefficients. The physical expression is unchanged except for the velocity term when the common root changes are undone, and a bounded additional velocity costs $O(x^{-2})$ there. The restored first macro derivative at fixed supplied label follows by the chain rule and the bounded bump velocity. This proves the bounds in \eqref{eq:grow2} needed for the late contact. It does not require transferring an angular spectral projector through the chart change.

Finally the actual terminal primal pairing is initially for $J^S z$. In terms of $J^S y$ it has multiplier $(e^\ell/m_i)_*\mathcal M$ by duality. Conjugating this by $J^{m_0}$ as in Section~\ref{sec:ordertest} adds the factor $J^{-s_{\rm anglev}}(e^\ell/m_i)J^{s_{\rm anglev}}$. Its radial leading value on the high plateau is $(b j(x,\tau))^{-1/2}$ with logarithmic derivative $O(1/x)$, since $\pi_i-1$ and $(T_i-x)/x$ are power-small and $\ell=O(\epsilon x^{r_{\rm pow}-1})$. All remaining terms are $o(1)$ in operator norm using the same rotation reserve. This gives the permitted radial factor in Section~\ref{sec:testspace}. For the slow growing estimates the same computation uses the fixed larger angular scale and the range of centers $L$ in Section~\ref{sec:growingrow}.

\subsection{Checking the first base}

We first compare the trial $b'$ with the corrected field $f$. By Section~\ref{sec:latechange} the normalized normal coefficients change by $O(t_l/x)$ on the matched plateau, including the zeroth coefficient because the reaction compares the pair there. The time derivative of the mass ratio costs $O(t_l)$ and occurs with $b$. The corresponding changes in the angular square have coefficients $O(s_0t_l/x)$ on the angular diagonal and $O(s_0t_l)$ on the mixed and other terms. In the interpolated chart put the reaction part into the symmetric compact potential $Z_c$ of Section~\ref{sec:hybrid}. Its macro magnitude and derivative are bounded by $C(1+R_l^{2-\mu})\theta$ and its nonradial part by $o_K(1)\theta$ at fixed $R_l$. This last estimate uses the radiality of $d$ at the same physical point, the smallness of the changes in the first angular field on a fixed collar, and the true low lift when $x$ is small. In that lift a term with a derivative of the ordinary background loses at least one degree and has coefficient $(t/M_0)g^{a j}$ with $j\le p-2$ in macro units. Its high power of $\Lambda$ is negative on a fixed low collar. The remaining noncompact operator perturbation costs
\[
 C R_l^{1-\mu}(1+\sqrt{\sup q}/R_l)\,\theta
             (\|F_{\rm graph}\|_{\mathscr H}+\|h\|_{\mathscr H})
\]
by \eqref{eq:fm6} applied to the actual hybrid form and \eqref{eq:order1}. Choose $R_l$ large after the possible activation threshold, then the compact contact threshold, and then $K$ large. The shifts in Section~\ref{sec:hybrid} pay the compact derivative and the indicated error. The factor containing the shift is bounded since $\sup q=O_{R_d}(1+R_l^{2-\mu})$. Applied to the primal frame of $f$, the extra spatial residual after multiplication by $L^2$ is $O(L^{1-\mu})$ on escaping patches. The changed microtime derivatives of the normal terms have the required $O(L^{-2})$ bound. In the only velocity term $C_i$ this follows by taking one additional \emph{unit} time derivative of the first macro comparison, then using $j^{-1}\asymp L^{-2}$. Thus the signed and primal estimates apply at $b'$.
\section{Solving for the incoming field}\label{sec:integral}

\subsection{One change of contact coordinates}
Linearize at $b'=U_{b'}$ and solve for the negative of the trial error with the first row of Section~\ref{sec:lateweights}. Use the contact chart of Section~\ref{sec:fincor} with the fixed force $F_0+F_{b'}$ in the residual. Work on the actual restored field at high labels. All time cutoffs equal one on a smaller window that still extends beyond $S_w$. Let $A_0^*=O(\Lambda^{-\delta_1})$ denote the size of this increment in the graph bounds with weight $e^{c_0s}H_{n_0}$. The remaining error at $x\ge1$ is bounded by
\begin{equation}\label{eq:latecontact}
 C(A_0^*+\Lambda^{-\delta_1})A_0^* e^{2c_0s}x^{-2n_0+2\nu}.
\end{equation}

In fact the two contact variables each supply $e^{c_0s}x^{-n_0-1+\nu}$ in the divided normal residual. Multiplication by $j(T)\lesssim x^2$ leaves exactly the indicated powers. In the angular term ordinary rotations require no conversion, $\alpha\le C$, and the full first derivative formula in Section~\ref{sec:fincor} applies. In the force term ordinary finite derivatives of $F_{b'}$ are bounded also at high labels by the extrapolation estimates. The fixed linear sampling term uses $\delta T_{\rm lin}\partial_T r_{b'}$, with the real bound \eqref{eq:late5} for $n_0,d_0$. The low nonlinear differences cost at most $C(A_0^*)^2 e^{2c_0s}(1+j)x^{2\sigma}$, and below the contact region the sampling term vanishes.

In particular the sampled linear term differentiates the trial error with \emph{both} fixed forces subtracted. The displacement does not move the angle. In the region of sampling, the first two normal derivatives of $F_0$, with all additional unit and rotation derivatives needed here, are bounded by $K^{-P_{\rm res}+o(1)}x^{r_s'}$ by Section~\ref{sec:support}. Hence the Taylor error on the real segment satisfies the same two-displacement estimate, including on the compact transition. Sampling is absent near zero.

The resulting field $c'$ is re-extracted on a shorter padded wall.

Its relative displacement and its first macro time change from the trial are
$O(\Lambda^{-\delta_1}e^{c_0s}x^{-n_0+\nu})$.

The matched pair and Jacobian changes have an additional $x^{-1}$.

These are precisely the second row estimates of Section~\ref{sec:latechange}, by \eqref{eq:corr3} and \eqref{eq:corr5} with the decaying weights. The operator comparisons of Sections~\ref{sec:latechange}--\ref{sec:lateframe} therefore apply to $c'$ as well. At low labels use the relative polynomial and ordinary lift bounds. The nonradial part after division by $b_0$ gains $o_K(1)$ on every fixed compact patch. Keep \eqref{eq:corr7} at its own rate.

\subsection{A space-time estimate at the highest angular order}\label{sec:spacetime}
For the additive step use the real inverse of Section~\ref{sec:select} with the stationary terminal tests and the same physical conversion. We retain a space-time bound at high angular order. We will use the original pointwise spaces again in the exterior problem.

The issue is the volume factor $x^2$ in the coarse value estimate on the high tail. Multiplying by this estimate in the largest angular space and then estimating a pointwise source loses two powers. The dual argument gives an integral bound \emph{before} this loss. Carry it through the nonlinear step.

Use $b\asymp x^{-2}$ for $x\ge1$, the same low density as before, $\tau\le0$ measured from the end of the particular real interval, $c=c_{\rm out}$ and $d=c_{\rm in}$, with
\[
 D_{\max}n(n+1)<c<d<2c,\qquad n\ge2 .
\]
The letters $d,c$ here are rates. Let $s>\dim\Sigma/2$ and $S=s+m_0$ be even integers with the same large fixed surplus $m_0$ as in the linear argument. Increase the even unit order $k$ beyond all the prescribed lower jet lists. In a unit box use the same frozen derivatives as in Section~\ref{sec:localreg}. In particular at a high center $L$ these are $\partial_x,L^{-2}\partial_\tau,\sqrt{\kappa_{\rm box}}\Omega_i$, the time derivative counting twice. Write $|u|_{j,k}$ for the sum of the ordinary angular $H^j$ norms of these jet words of total degree at most $k$. In integrals freeze the units on each cell separately. On overlapping fixed enlargements the scales are uniformly comparable. Use $d\mu=b\,dx\,d\tau$.

For $x\ge1$ require the following finite norms, adding the indicated terms:
\begin{equation}
 \begin{aligned}
 \|f\|_{\mathcal Y,+}&=
 \|e^{-d\tau}x^n |f|_{s,k}\|_\infty+
 \|e^{-d\tau}|f|_{S,k}\|_{L^2(d\mu)},\\
 \|y\|_{\mathcal X,+}&=
 \|e^{-c\tau}x^n |y|_{s,k}\|_\infty+
 \|e^{-c\tau}|y|_{S,k}\|_{L^2(d\mu)} .
 \end{aligned}                                                     \label{eq:integral1}
\end{equation}
For $x<1$ retain the two original supremum norms at the highest index, with weights $e^{d\tau}(1+j/x^2)x^\sigma$ and $e^{c\tau}x^\sigma$ for source and response, respectively. Write $\mathcal X,\mathcal Y$ for the resulting distributional derivative spaces with the sum norms. All derivatives are taken on the full open cylinder, including across $x=1$. Only the norms are split. These are complete by local completeness of the weighted $L^2$ and essential supremum spaces and closure of distributional differentiation on each compact box. The true upper and lower Dirichlet traces on regular cylinders are imposed on the response.

Under the linear hypotheses the selected inverse satisfies
\begin{equation}
 \|y\|_{\mathcal X}+
 \sup_{x\ge1,\,\tau\le0} e^{-c\tau}x^{-2}|y|_{S,k}
 \le C\|f\|_{\mathcal Y}.                                         \label{eq:integral2}
\end{equation}
We give the modifications needed to derive this estimate. At regular walls the very same transposition space and terminal tests apply. In the functional bound use
\[
 \|(1+|\tau|)J(\tau)^S(Rf/w)\|_{L^2(d\mu;L^2_\Sigma)}
 \lesssim \|f\|_{\mathcal Y},
\]
where $R=e^\ell/m_{c'}$ at the base $c'$ and $w\gtrsim e^{(d+c_{\rm mid})\tau/2}$ for $c<c_{\rm mid}<d$. Indeed the quotient from the high source has an extra $e^{(d-c_{\rm mid})\tau/2}$ and the low spatial square integral is bounded by the integrability of $x^{2\sigma-2}(1+|\log x|/\Lambda)$ at zero. The time-polynomial conversion to ordinary rotations is paid by the remaining strict time margin as in Section~\ref{sec:pairmap}. It follows that
\begin{equation}
 \|e^{-c\tau}y\|_{L^2(d\mu;H^S)}\le C\|f\|_{\mathcal Y}.              \label{eq:integral3}
\end{equation}
This is a bound on the actual primal variable. It includes high frequencies even where the positive-band tests do not reach them.

Use $U=e^{-c\tau}y$ and $F=e^{-c\tau} f$ for the local estimates. In high units the killing has bounded coefficients and the source has the additional factor $O(L^{-2})$ with the requisite unit derivatives. We may bound this factor by a constant. On a unit box $Q$ with a fixed enlargement $Q^+$ the frozen graph estimate at the highest angular order, with the wall version when necessary, gives
\begin{equation}
 \sup_Q |U|_{S,k}^2
 \le C L^4\int_{Q^+}
       \big(\|U\|_{H^S}^2+|F|_{S,k}^2\big)\,d\mu.                     \label{eq:integral4}
\end{equation}
Specifically the constant scalar multiplier estimate uses $L^2$ in the normal and time variables for the input and returns two further orders of parabolic graph regularity. Apply it to the time and rotation words of total order at most $k$ with cutoff, solve the equation for the other normal derivatives and use $W^{2,1}_2$ embedding in the normal and time variables on each word up to order $k$. This is the estimate of Section~\ref{sec:localreg} before bounding its input by a supremum. An $L^2$ source with these derivatives suffices, using smooth approximation at fixed regular walls or difference quotients of the tangential words. At the final time use backward difference quotients with an earlier collar. Equivalently estimate up to interior tops approaching zero with uniform constants. Never differentiate a source extended by zero past the final time. The factor $L^4$ converts $d\mu$ to the unit measure since $b\asymp L^{-2}$ and $dt_{\rm micro}=L^2d\tau$. All these arguments use the actual equation with scalar density and the stated uniform freeze in the angular multiplier norm. They do not infer angular regularity from a scalar value estimate.

For clarity, tile the high range by normal intervals of length between $1/2$ and 1, merging or subdividing the last one to end at the wall. In each column of center $L$ use time intervals of length $L^{-2}$ counted back from zero. The fixed enlargements are truncated at zero and the true wall. One may instead subdivide by a fixed factor for the local estimates. Neighboring columns have comparable time steps. At any point only a bounded number of columns and a bounded number of enlarged time intervals per column occur. The low side of the transition uses only a fixed compact enlargement into $x<1$. Time derivatives of the exponential weight in the frozen units cost bounded factors.

The integral of $|F|_{S,k}^2$ over the high range and this compact enlargement is bounded by $C\|f\|_{\mathcal Y}^2$ since $d>c$, including the low strip where only the supremum bound is available. Thus \eqref{eq:integral3}--\eqref{eq:integral4} give the old $O(L^2)$ coarse estimate with the full jets. Multiplying \eqref{eq:integral4} by $\mu(Q)\lesssim L^{-4}$ and summing proves the new \emph{integrated} part of \eqref{eq:integral2}. On low boxes bounded away from zero one uses the same argument with constants. On the tail towards zero the original low barrier and local estimates apply with boundary data supplied on the compact overlap. The low highest bound therefore persists.

The lower maximum argument now has all its original inputs. The global polynomial estimate on the high angular field, also at time zero, follows from \eqref{eq:integral4}. The lower forcing bound is unchanged. The normalization by $M_*L^{-n}$ gives the same polynomial allowance $O(L^{n+2})$ on the high angular jets in a relative box. The coefficient comparison uses $c>D_{\max}n(n+1)$, with no condition $n>4$ there. In the stationary comparison the descending perturbation is zero. Thus the argument in Section~\ref{sec:maxrows} and the local lower jet estimates give the missing lower supremum part of \eqref{eq:integral2}. Take the same joint limit as in Section~\ref{sec:walllimit} on the singular interval. The new integral inequality is weakly closed on every finite union of boxes, and exhaustion gives it globally. There is still only one linear map.

\subsection{The nonlinear estimate}

Suppose the physical polynomial remainder at fixed supplied label has the form $\sum_{j=2}^p a_j y^j$. Assume the earlier coefficient bounds, in particular the $H^S$ multiplier norms of all its unit coefficient jets are $O(x^2)$ high and $O(1+j_{\rm mob})$ low, where $j_{\rm mob}$ denotes the mobility. On a high cell the tame inequality is
\begin{equation}
 |a_j y_1\cdots y_j|_{S,k}
 \le C x^2 \sum_{i=1}^j |y_i|_{S,k}\prod_{r\ne i}|y_r|_{s,k}.          \label{eq:integral5}
\end{equation}
Indeed distribute each frozen unit derivative by Leibniz. In a fixed angular chart, the Fourier weight of order $S$ on a product is bounded by a constant times the sum of the weights of order $S$ on individual factors. Use Young's convolution inequality and $\|\widehat v\|_1\lesssim\|v\|_{H^s}$ for the other factors. Finite smooth localization on the fixed sphere gives the stated inequality, and the case of two rays is scalar. The term where the high angular index falls on the coefficient uses $|y_1|_{s,k}\le |y_1|_{S,k}$. Unit rotations are already distributed as derivatives, so no inverse of their scale is introduced.

For the top source norm in \eqref{eq:integral1} use only the $i$th factor in $L^2(d\mu)$ and the others in the decaying lower supremum. The remaining weight is
\[
 x^{\,2-(j-1)n} e^{(jc-d)\tau}\le1.
\]
For the lower source use the ordinary algebra inequality at index $s$, giving exactly the same weight. Low labels use $(1+j_{\rm mob})x^{2\sigma}/[(1+j_{\rm mob}/x^2)x^\sigma]\lesssim1$. Telescoping the powers yields for $\|u\|_{\mathcal X},\|v\|_{\mathcal X}\le r\le1$
\begin{equation}
 \|\mathcal N(u)-\mathcal N(v)\|_{\mathcal Y}
       \le C r\|u-v\|_{\mathcal X}.                               \label{eq:integral6}
\end{equation}
The threshold for this implication is $n=2$. The expression $x^{4-n}$ arises from replacing the integrated factor by its coarse pointwise bound, which is unnecessary here. For a residual small in $\mathcal Y$, the map $y\mapsto \mathcal R_{\rm lin}(-f_{\rm res}+\mathcal N(y))$ is a contraction on a ball of radius $2C\|f_{\rm res}\|_{\mathcal Y}$ for $C$ the linear bound. This argument uses no large power of $\Lambda$ in either estimate. A source with a mere pointwise bound $C e^{d\tau}$ at the top need not have the weighted integral in \eqref{eq:integral1} over the entire past. The time surplus in the next application is essential.

\subsection{The equation after addition}
We check that the two rows do give the required rates.

Indeed $n_0(n_0+1)=45/16<4$, $n_1(n_1+1)=651/100<7$ and $d_0<5D$. The ratio $D_{\max}/D$ may be taken below $32/30$ for both rows, since $(32/30)(651/100)<7$. By \eqref{eq:latecontact} the residual at $c'$ is bounded at high labels, in the required jets and ordinary angular derivatives, by

\begin{equation}
 C\Lambda^{-\delta_1}e^{8D\tau}x^{-39/16},
 \qquad 39/16=2n_0-2\nu .
 \label{eq:integral7}
\end{equation}
Increasing the constant absorbs the fixed time shift between the two tops. The linear sampling term contains the trial residual at rate $d_0$ times the contact at $c_0$ and so obeys this bound as well. The low bound is $C\Lambda^{-\delta_1} e^{8D\tau}(1+j_{\rm mob}/x^2)x^\sigma$. The contact comparison is made before evaluating the result in the new label. Re-evaluation uses uniformly bounded unit derivatives of the relative change, and $x$ is comparable on both charts. Choose the lower angular order and the spatial and temporal derivative orders for the contact step at $b'$ (row 0) high enough to supply all the source estimates for the additive step at $c'$ (row 1), including its ordinary $H^S$ norms. These are fixed finite choices in reverse order.

Since $39/16>21/10$ and $8>29/4$, \eqref{eq:integral7} gives the new source norm $\mathcal Y$ of size $O(\Lambda^{-\delta_1})$, including integrability at $-\infty$.

Apply \eqref{eq:integral2} and \eqref{eq:integral6} with row 1 at $c'$. The contraction gives an additive solution in the fixed chart with
\begin{equation}\label{eq:actualincoming}
 \mathcal R(e')=F_0+\chi F_{\rm pure} .
\end{equation}

The last additive displacement is controlled at high labels by $C\Lambda^{-\delta_1}e^{7D\tau}x^{-21/10}$ in the required fixed ordinary jets. The coarse macro time derivative alone loses $x^2$ and would give only $x^{-1/10}$. On the smaller genuine window \emph{apply the affine estimate to this same solution}. Its lower field satisfies the row 1 bound, its full source in the lower norm satisfies \eqref{eq:integral1}, and its highest jets satisfy \eqref{eq:integral4} with the prescribed finite reserve. Dividing on a relative box by $e^{7D\tau_c}L^{-21/10}$ leaves normalized forcing $O(L^{-2})$ in microscopic units and highest jets $O(L^{21/10+2})$ up to a fixed factor. One may divide by the small overall size as well. Section~\ref{sec:affine}, with the indices in Section~\ref{sec:lateweights}, supplies the $O(L^{-2+\nu})$ microscopic derivative at fixed label after this normalization. In detail the derivative of the affine lift comes only from its frame and is $O(L^{-2})$ by the coefficient hypotheses, the unit remainder is $O(L^{-2+\nu})$, and restoring the time weight costs $O(L^{-2})$. This holds in the needed lower spatial, angular and microscopic derivative list after reserving the additional orders first. Thus the actual added macro derivative is
\[
 O(\Lambda^{-\delta_1} e^{7D\tau}x^{-21/10+\nu}).
\]
This last use of the affine estimate takes place with true future padding, before constructing any departing wave.

For example take $\mu=21/20$. Then $1+\mu<21/10$ and $\mu<39/32$. Re-extracting the phase in the supplied label uses the noncritical oval and its strictly positive phase speed. The new displacement, its unit spatial derivatives and the change of the pair have the direct $x^{-21/10}$ bound, which already suffices for $x^{-1-\mu}$. At fixed label the first macro derivative changes by the improved bound above and the product of the direct bound with bounded macro derivatives of the old measured pair and the normalized phase parameters. In composing with the old map, terms from the derivative of its velocity are bounded by the old Jacobian time estimate. Equivalently solve for the shift in the old label before applying the old map. Hence the first macro comparison still has the required $x^{-\mu}$ decay. The low and compact comparisons use the unchanged lower and highest orders.

In particular $21/10-1/32-1-21/20=3/160>0$. This proves the third row of Section~\ref{sec:latechange}.

Write $U_e=e'$ for this incoming field. For comparison on $T\lesssim \Lambda^\xi$ with $\xi<\xi_1$, recall that $U_{b'}=f+v_e-q$ there. Thus we have the gain in \eqref{eq:late1} with exponent reduced to the minimum of $b$ and $\delta_1$ before the remaining finite losses. In the high strip about zero the pure extrapolation error has the inverse powers prescribed in Section~\ref{sec:extension}, and $F_0=0$. The pure source will be removed when we replace the extrapolation by the actual departure.
\section{Matching two limits on overlapping cells}\label{sec:overlap}

In the inner part of the ball the pulse must leave the increment $F$ of Proposition~\ref{prop:ball}. At high labels the incoming field oscillates, whereas the desired forward solution has bounded physical derivatives. We use a descending periodic wave to join these fields. The two free coefficients of its linearized equation have different functions. In the local expansion one fixes the future mean and the other fixes the heights of the positive maxima at the change of regime. We leave the depths of the negative lobes free. This allows the reaction to contain even powers and a constant term.

\subsection{Stability on a finite time interval}\label{sec:slab}
In this subsection $D$ denotes a polynomial degree, independent of the diffusion constant.

Let $Q,Q_d$ be as in Section~\ref{sec:cell}, with positive arch on $(0,d_*)$. Work on the full circle of length $2d_*$. Write $u(t,\theta)=Q_d(t,\theta)$ and $B(t)=\partial_{\theta\theta}+p u^{p-1}$. Fix $\sigma$ in a compact interval. At this time the positive turns are $\theta_l=d_*/2+2l d_*$. For $T_-,T_+\to\infty$, set $I=[-T_-,T_+]$, $T=1+T_-+T_+$. Consider
\[
 Z(t,\theta)=\sum_{j=0}^D\theta^j z_j(t,\theta)
\]
where each $z_j$ is periodic. The lift of $\theta$ here has a bounded origin. Use the maximum of the coefficient sup norms as $\|\cdot\|_{\rm per}$, with spatial $C^1$ when indicated. For sufficiently large $T_\pm$ there is a constant independent of both endpoints such that
\begin{equation}
\begin{split}
 \|Z\|_{\rm per,C^1}\le C_D T^{D+1}\Big(
 &\|Z(-T_-)\|_{\rm per,C^1}+\|Z(T_+)\|_{\rm per,C^1}\\
 &+\|Z_t-B(t)Z\|_{\rm per}+
             \max_{0\le l\le D}|Z(\sigma,\theta_l)|\Big).             \label{eq:cellmatch1}
\end{split}
\end{equation}
The same holds with a fixed affine change of space and the corresponding constant change of time in a compact nondegenerate range. No claim is made for arbitrary bounded functions in place of the displayed finite polynomials.

\emph{Degree zero.} Suppose the estimate fails on a sequence with both ends tending to infinity. Normalize the left side to one. Both end norms tend to zero, $T$ times the source tends to zero and the point value tends to zero. By heat smoothing on compact slabs a subsequence converges in local spatial $C^1$ to a bounded homogeneous solution $z$, taking a subsequence of $\sigma$ as well. For example use the heat representation from one slab earlier. On the final time length $\epsilon$ the derivative of the convolution has norm $O(\sqrt\epsilon)$. The earlier part is equicontinuous with its first spatial derivative.

At the past end, $B_-=\partial_{\theta\theta}+pQ^{p-1}$ has one positive eigenvalue in each half-translation symmetry, all other eigenvalues nonpositive. This follows by the argument in Section~\ref{sec:periodic} on the two half-cell twists. Denote the eigenvalues by $\lambda_+>\lambda_a>0$, where $\lambda_a$ is the anti-periodic one identified in Section~\ref{sec:cell}. Strictness follows from positivity and simplicity of the top full-circle eigenfunction. On the nonpositive space the forward semigroup has bounded $C^1$ norm and $C^0\to C^1$ cost $C(1+t^{-1/2})$ by the heat estimate up to time one and the $L^2$ spectral bound thereafter. On the positive space the reverse evolution decays exponentially. Duhamel on $[-T_-,-A]$ from the left in the first space and from $-A$ in the second, with
$\|B(t)-B_-\|\le Ce^{\lambda_a t}$ for the potential, gives
\[
 \sup_{[-T_-,-A]}\|z_0(t)\|_{C^1}
 \le C\big(\|z_0(-A)\|_{C^1}+o(1)+e^{-\lambda_a A}\big).
\]
For the limiting solution the nonpositive component at any $t<0$ is $O(e^{\lambda_a t})$ by the same formula from the left endpoint. Its positive components are $O((1+|t|)e^{\lambda_a t})$ by the backward formula from a fixed negative time.

There are precisely two independent solutions decaying this way in the past. The past split, with zero nonpositive contribution at $-\infty$ and the positive projection prescribed at a fixed sufficiently negative time, is a contraction in the bounded norm since $\int_{-\infty}^{-A}e^{\lambda_a t}\,dt$ is small. One solution is $u_t$, anti-periodic, with nonzero value at the positive turn. For a second take the positive half-periodic eigenfunction $\phi_+$ and solve from $-\infty$ for $e^{-\lambda_+ t}v_+(t)\to\phi_+$. In the normalized evolution the constant initial term is $\phi_+$, the perturbation is integrable and the unperturbed semigroup is bounded, so the Volterra equation is contractive there. The resulting $v_+$ stays strictly positive. Its mean is nondecreasing by the equation and tends to a finite strictly positive limit by integrability of the future potential.

Since the right endpoint norm and total forcing tend to zero, the limiting solution has zero future limiting mean. Indeed the mean at $A$ differs from the end mean by at most $o(1)+C\int_A^\infty\|p u^{p-1}\|_\infty$. Therefore the coefficient of $v_+$ vanishes, and the positive-turn value then kills $u_t$. This gives $z=0$. The previous past estimate excludes escape to the left. The future heat equation with integrable potential gives $\sup_{[A,T_+]}\|z_0\|_{C^1}\le C(\|z_0(A)\|_{C^1}+o(1))$ for $A$ large, by the free heat estimate and absorption. Escape to the right is impossible as well, a contradiction.

\emph{Descent.} The point values interpolate the $D+1$ numbers $z_j(\sigma,d_*/2)$ by a fixed Vandermonde matrix. In descending $j$, the extra forcing in the $j$th equation consists of $2(j+1)\partial_\theta z_{j+1}+(j+2)(j+1)z_{j+2}$. Apply the degree-zero estimate at most $D+1$ times. Likewise all coefficient norms, including first spatial derivatives, are bounded by the corresponding ordinary norms on any fixed interval of $D+1$ full periods, enlarged slightly, with bounded origin. Evaluate at translates of each angle and invert a fixed-size Vandermonde matrix, then differentiate. This is the only use of an interpolation constant, and $D$ is fixed before taking the physical large-parameter limit.

\subsection{Physical variables at fixed centers}\label{sec:cellunits}
At $t=t_*$ let the ordinary forward solution have initial value $Y_+(t_*)=G(t_*)+F$. The background $G$ is already smoothed and $F$ vanishes in a neighborhood of the front. Use its ordinary Dirichlet evolution for $t\ge t_*$. Write $c$ for the constant of the translation in Section~\ref{sec:transform}. On high cells the physical fields to be matched are $Y_i=c+g^a U_e$ and $Y_o=Y_+$. Their local representatives at a center $r_c$, with $g_c\asymp\Lambda L$ fixed in angle and time, are

\[
 U_i=g_c^{-a}(Y_i-c), \qquad U_o=g_c^{-a}(Y_o-c).
\]

Use $Y=c+g_c^a U$ to return from a cell to physical variables. We read heights after translation. On the low collar we retain $A_b$ from \eqref{eq:normal}. Temporarily put $x=-r$, $x_c=-r_c$ and use $p_l$ for the coefficients of $P(c+z)$ in degree $l$. Thus $p_{p-1}=0$. Write

\[
 y=g_c(x-x_c),\quad s=g_c^2(t-t_*),\quad U=g_c^{-a}(Y-c),\quad D_i=\Omega_i .
\]
On a genuine annulus $r\asymp1$ the physical equation becomes
\begin{equation}
 U_s-U_{yy}=U^p+b(y)U_y+d(y)\sum_i D_i^2 U+
                    \sum_{l=0}^{p-2} c_l U^l+F_{\rm cell},\quad
 b=-\frac{n-1}{g_c r},\quad d=\frac{1}{g_c^2 r^2},
 \quad c_l=p_l g_c^{-a(p-l)},                                   \label{eq:cellmatch2}
\end{equation}
where $n$ denotes the space dimension here. The field being constructed solves the equation up to a small error with $F_{\rm cell}=0$. The incoming field $U_i=(g/g_c)^a U_e$ may have a prescribed local source $F_{\rm cell}$. A family of centers can be used, covering a high collar at $t_*$ with bounded overlap of unit patches and genuine larger neighborhoods. Neighboring $g_c$ have bounded ratios. Here are the data needed for the construction. The fraction and lift conditions are verified below in Section~\ref{sec:point}.
\begin{itemize}

\item On boxes of arbitrary \emph{fixed} spatial size and any required fixed multiple of $\log L$ in $s$ about zero, the incoming field has bounded fixed $y,D_i$ jets, and its positive time jets satisfy
\begin{equation}
 |\partial_s^j U_i|_{\rm jets}\le C_j L^{-b_* j},\quad j\ge1        \label{eq:cellmatch3}
\end{equation}
for a fixed $b_*>0$, through sufficiently many fixed orders. Its source has arbitrarily high prescribed power smallness there, including those jets. Only a finite reserve is needed per requested precision. At $s=0$, the central pair is $(A Q(\theta), A^{m+1}Q'(\theta))$ with $A\asymp1$, $D_i$ jets bounded at fixed order, and a consistent real phase lift $\theta$ of size comparable to $L$. Subtract even multiples of $d_*$ for the local variable. The lifts on neighboring patches must agree by real continuation. Their differences on overlaps are bounded on a fixed patch. There is no freedom to change the first-lobe label between two patches.
\item The target on the forward side is the bounded ordinary solution $Y_+$ of the physical equation for $t\ge t_*$ with bounded fixed physical jets. Only jets at $t_*$ and a forward Taylor remainder are used. Its translated normalized value is $O(g_c^{-a})$. It may have nonzero mean and the constant term of $P$ is retained.
\item To prescribe the positive maxima at $s=0$ take a positive function $G_*(x)$ with bounded relative derivatives on the annulus and a smooth interpolation $M(i)$ with $M(i)\asymp i^a$, $|M^{(j)}(i)|\lesssim i^{a-j}$. Only the asymptotic range of the delayed law with the delay fixed is used. Put $i_c=\theta/d_*+1/2$ in the angle convention $Q(0)=0$, $Q'(0)>0$. At all nominal \emph{positive} extrema $\theta_{\rm nom}=d_*/2+2l d_*$ on the real lift, the discrete index is $\theta_{\rm nom}/d_*+1/2=2l+1$. Thus
\[
 S_c=\frac{G_*(x_c)M(i_c)}{g_c^a A}
\]
is the central leading fraction. Assume it stays in a fixed compact subinterval of $(0,1)$. With a different phase origin translate the index formula accordingly. The half offset matters for high-order matching even though it has no effect on the leading limit.

\end{itemize}
These hypotheses use the actual phase, including any accumulated radial frequency error. They do not follow from comparing the leading monomial of $P$ with $P$ at one point.

\subsection{Verification on the physical annulus}\label{sec:physicaljets}

Here are details checking uniformity on the family of actual cells. Write $q=r-r_s$. For $t=t_*$ and $T$ between a growing power of $\Lambda$ and a fixed multiple of $K^\gamma$ one has $0<c_\gamma\le q\le C$ by the tail integral in Section~\ref{sec:bessel} and $t_*\Lambda\to L_f^2/(4D)$. Both inequalities persist with fixed radial padding in units $1/g_c$ and for fixed enlargements of the label range. In the integral for $zM$ of Section~\ref{sec:bessel}, $z=q/\sqrt t$, and the shifted radius is $r+tw/q$. Each fixed physical $r$ derivative of the integrand after factoring $e^{-w/(2D)}$ is bounded by a polynomial in $w\ge0$ uniformly on that annulus, by the displayed bounds on $L(t,r)$ of Section~\ref{sec:bessel}. Also $zM$ is bounded below by its contribution from $[0,1]$. Thus $g/T=q/(t zM)$ and $G_*=(g/T)^a$ have bounded relative derivatives of every required order there. Ordinary physical derivatives of $Y_o$ are bounded there including one-sided time jets, because the initial value there is smooth with uniform interior reserves after the preliminary smoothing. This can also be seen by applying the local heat identity to a spatial cutoff, differentiating once on the last heat kernel and passing previous spatial derivatives to the polynomial on successively smaller annuli. Initial terms use the corresponding derivatives of the smooth datum, and cutoff terms with separated supports are integrable to each fixed order. Time derivatives then follow by the equation.

Take $L\asymp T(t_*,r_c)$, $g_c\asymp\Lambda L$, $|y|,|s|\le L^{\xi_t}$, $\xi_t<\min(\eta,1)$, with $y=g_c(r_c-r)$ and $s=g_c^2(t-t_*)$. On such boxes $\tau=O(L^{-2+\xi_t})$, $T/T(t_*,r_c)=1+O(L^{-1+\xi_t})$ by the Bessel integral and its time equation. In particular $t/t_*>1/2$, so $F_0=0$. The incoming source in \eqref{eq:cellmatch2} is
\[
 F_{\rm cell}=g_c^{-2}(g/g_c)^a(M_0/t)\chi F_{\rm pure} .
\]
The multiplier before the cutoff costs $O(L^{-2})$ including fixed unit derivatives. On this entire box the Taylor estimate in Section~\ref{sec:taylor} applies since $\xi_t<\eta$, also after the fixed dilation. Hence the prescribed arbitrary accuracy on these boxes costs only a finite Taylor order. At the high wall the largest variation in label is $O(L^{\xi_t})=o(L)$, within the fixed-factor input padding. No time condition on the incoming slow field after the end of these boxes is used for the forward extension by the ordinary field.

In this convention the argument for \eqref{eq:cellmatch3} there starts with $|\partial_s U_i|\lesssim L^{-1}$ for the scaled physical incoming field, since at fixed physical location $T_s=O(L^{-1})$, $g_s/g=O(L^{-2})$, $\tau_s=O(L^{-2})$. The first two formulas follow from $T_t=D T_{rr}+(n-1)T_r/r$ and its differentiated equation. At fixed $T$ use $U_{e,\tau}|_T=\widetilde U_{e,\tau}-(T_\tau/T_X)\widetilde U_{e,X}$, $T_\tau=O(1+X^{r_{\rm pow}})$ and the first macro derivative bound $O(1+X^{r_{\rm pow}})$ on the matched field. These estimates remain true with the ordinary angular reserve. Interpolation for \eqref{eq:cellmatch3} takes place on ordinary rotation segments. Choose the time-jet box exponent smaller than the Taylor margin $\eta$. Padded true time and radial coverage allow these boxes even at the last inverse wall. Include the actual small force in the past comparisons. In this computation $X$ denotes the supplied label in $T(\tau,X,\omega')$ and $\widetilde U_e$ denotes the incoming field in that label.

Here is one way to obtain \eqref{eq:cellmatch3} using a wider incoming cylinder. Suppose the same bounded spatial and angular jets hold there, with the first $s$ derivative $O(1/L)$ through a finite reserve. Assume the actual source has the stipulated smallness there. Let its radius and duration in both directions be $T_0=L^\xi$ (here $\xi=\xi_t$) with $\xi>0$ sufficiently small, shrinking by fixed fractions as needed. At fixed angle the equation at a time slice differs from the stationary pure spatial equation by $O(L^{-b_0})$, $b_0=\min(1,2/m)$, because the translated degree $p-1$ is absent. In the energy oval variables this gives
$A_y=O(L^{-b_0})$ and $\theta_y=A^m+O(L^{-b_0})$ by the invertible two-row derivative, independent of the location of turns. The same estimate follows by continuation from the center on $|y|\le T_0$, since $T_0 L^{-b_0}=o(1)$. Thus the potential differs from its pure stationary freeze at that angle by $O(T_0^2 L^{-b_0}+T_0/L)$ on the whole box, with fixed spatial derivatives, using also the first time bound. We obtain the angular estimates by interpolation at fixed spatial points.

Run the time induction through a finite count $J_t$, without commuting angular derivatives through the frozen potential. For $j=1$ take $B_1=L^{-1}$. For $j>1$ set $B_j=L^{-1} T_0^{-(j-1)/3}$. Assume a crude uniform bound for mixed time, space and ordinary angular derivatives of the input through the larger reserve. This also follows by differentiating \eqref{eq:cellmatch2} in time from the corresponding spatial and angular jet bounds. If an estimate $C B_j$ is available uniformly in angle with fixed spatial derivatives, interpolation against the crude bound of order $N$ in a rotation gives $|D_i^2\partial_s^j U_i|\le C B_j^{1-2/N}$. The same applies with one rotation and a spatial derivative. Choose $N>8(1+\xi(J_t-1)/3)$ so that $B_j^{-2/N}\le L^{1/4}$ for all $j\le J_t$. This is ordinary one-variable interpolation along the ordinary rotation flow, and is uniform for bounded angles by using fixed intervals of that flow. The only second angular derivatives needed inside \eqref{eq:cellmatch2} are repeated rotations.

Differentiate $j$ times at fixed $y$ and cut off the result on a spatial interval of length $O(T_0)$. With $\mathcal B$ the stationary pure linearization at the center, this gives $Z_s=\mathcal B Z+f_j$. The error, with any fixed smaller list of spatial derivatives, is $O(B_j/T_0)$ if $3\xi<b_0$, $2\xi<1$. Indeed the cutoff costs $1/T_0$, the frozen discrepancy is bounded as above, the angular cost is at most $C L^{-7/4}$ times $B_j$, and the ratio for a product of $l\ge2$ positive time jets is at most $(L^{-1}T_0^{1/3})^{l-1}$. Thus $\|\mathcal B^k f_j\|_2\le C_k B_j/\sqrt{T_0}$ for the fixed lower normal orders. As in Section~\ref{sec:cell}, propagate the nonpositive spectral part forwards over a fixed fraction of $T_0$, applying $\mathcal B$ to the source on the last unit and using $C/t$ otherwise, and the positive part backwards over a large multiple of $\log L$ using its gap. One obtains $\|\mathcal B^k Z_s\|_2\lesssim B_j(1+\log T_0)/\sqrt{T_0}$. Elliptic recovery and one-dimensional embedding prove the $B_{j+1}$ bound. This uses only finitely many descending spatial orders. Interpolate once more to recover every required fixed mixed angular word with, for instance, $B_j^{1/2}$ in place of $B_j$. Successive one-rotation interpolation with sufficiently large finite input orders gives this bound even for noncommuting words. Thus $b_*=\xi/6$ suffices, independent of $J_t$. This argument needs genuine padding on both sides of the time slice. A terminal trace bound alone would not suffice.

The local patch must accommodate both neighboring expansions on the same finitely many translates. This uses fixed enlarged windows with true spatial and time padding.

\subsection{Expansion from the actual pair}\label{sec:cellscheme}

For each requested error power $P_0$ we build a local approximation on fixed multiples of $\log L$. It is evaluated in the fixed coordinates of Section~\ref{sec:cellunits}. All polynomial degrees below are finite. We use an auxiliary variable $\epsilon$ for bookkeeping and evaluate at $\epsilon=1$ after truncating by powers of $\epsilon$. The expansion is about the \emph{actual central pair}. Its phase or amplitude need not approach any prescribed leading constant at a power rate.

Grade the Taylor data as follows.
\begin{itemize}
\item $b^{(i)}(0)$ has order $m(i+1)$, $d^{(i)}(0)$ order $m(i+2)$, $c_l$ order $p-l$. The two operators $ D_i$ inside the sum cost zero orders. Angular differentiation acts on actual smooth coefficient functions, including the base pair.
\item The actual time Cauchy data $\partial_s^j(U_i,\partial_y U_i)(0,0)$ have order $j$. Prescribe the central Taylor series in $s$ with these orders. Both entries for $j=0$ are kept unchanged.
\item For the ordinary field $B=(Y_+-c)/g_c^a$, use the Taylor monomial of spatial degree $i$ and time degree $j$ at order $1+m(i+2j)$. For the required peak values $G_*(x_c+y/g_c) M(i_c+\Delta i)/g_c^a$, assign orders $m i$ to the relative spatial coefficient of degree $i$ and $j$ to $M^{(j)}(i_c)/M(i_c)$. Here $\Delta i$ is a bounded difference on fixed patches, with the exact discrete index of Section~\ref{sec:cellunits}. All these data at order $r$ are $O(L^{-\gamma_{\rm cell} r})$ with fixed jets, for $\gamma_{\rm cell}=\min(b_*,1/m)$, using the assumed derivative bounds also for $G_*,M$. On the high annulus we use $G_*(x)=(g(t_*,-x)/X(t_*,-x))^a\asymp\Lambda^a$.

\end{itemize}
First solve \eqref{eq:cellmatch2} formally in powers of $\epsilon$ from the given central time polynomials as spatial Cauchy data at $y=0$, ignoring the small incoming $F_{\rm cell}$. The term of order zero is $P=AQ(ky+\theta)$, $k=A^m$. At order $r>0$ the new unknown is a polynomial of degree at most $r$ in $s$, solving
\[
 (\partial_s-\partial_{yy}-pP^{p-1})F_r=H_r
\]
with known lower terms. The degree follows by induction on products, since angular differentiation of a fixed coefficient at fixed $y,s$ does not raise the time degree. Descend time degree and solve the second order ODE with the given two Cauchy data. The solutions are polynomials in $y$ times smooth full-periodic functions of $ky+\theta$ because the fundamental pair is $Q'$ and $aQ+ky Q'$ up to constant changes and scaling, and integrating polynomials times periodic functions preserves this class. All phases can be reduced modulo a fixed full period inside periodic coefficients. Each coefficient has size $O(L^{-\gamma_{\rm cell} r})$ in fixed smooth norms, by induction on the finite hierarchy. The angular operator only acts on \emph{earlier} terms, since $d$ starts at order $2m$.

To verify accuracy, let $N$ be the retained order. The polynomial residual of the incoming approximation is $O(L^{-\gamma_{\rm cell}(N+1)}(1+\log L)^{C_N})$ on each fixed spatial patch. The actual time Taylor remainder costs $O(L^{-b_*(N+1)}(1+\log L)^{N+1})$. For the two Taylor polynomials compare the coefficients at $s=0$ through degree $N$. Their spatial Cauchy data agree. The equation for the error of order $j$ in time has as forcing the next time-jet error, with the first neglected jet bounded by \eqref{eq:cellmatch3}, and bounded potential times the current error. Lower time-jet errors in the force multiply at least one positive-order field derivative. The only angular error term is $O(L^{-2})\sum D_i^2$ on the current error. Descend from $j=N$ in the triangular ODE estimate on a fixed interval. For example, in a sup norm of spatial derivatives through $q\ge2$, the estimate is
\[
 E_q\le C_{N,q}(L^{-\gamma_{\rm cell}(N+1)}+L^{-b_*}E_q+
                                         L^{-2}E_{q+2}),
\]
where $E_q$ also includes angular words through total order $q$ and all time indices $j\le N$. To justify the bound one first solves the vector ODE for the undifferentiated angular level with the next time errors on its right. For one additional angular word, terms from differentiating the bounded potential have lower angular order and are paid by the preceding bound, while all terms from the angular operator retain $L^{-2}$. Spatial derivatives follow by differentiating the ODE on the same interval. Actual Taylor jets are bounded through any prescribed fixed reserve, so iterating the last error term finitely often gives the desired power. Include the genuine $F_{\rm cell}$ in the first term by reserving at least this precision. This step compares bounded fixed spatial patches, without propagation of data over an increasing physical distance.

The ordinary Taylor polynomial on the right solves the same formal equation at every retained order. Indeed the time derivative and second spatial derivative lower the degree of a monomial by $2m$ in its coordinate powers while retaining the assigned coefficient order. The drift times first derivative, the angular term and the polynomial product have exactly the same assigned coefficient order at fixed output powers.

Now take the zeroth term
\[
       V_0=A Q_d(k^2 s+\sigma,ky+\theta),
 \qquad Q_d(\sigma,d_*/2)=S_c .
\]
At each order solve the forced equation about $V_0$ with the incoming polynomial as past asymptote and the ordinary polynomial as future asymptote. Subtract these asymptotes with smooth time cutoffs. In $(t,\vartheta)=(k^2s+\sigma,ky+\theta)$, descend spatial polynomial degree as in \eqref{eq:cellmatch1}. The periodic forcing at each coefficient decays as $e^{\lambda_a t}$ in the past and $e^{-k_0^2 t}$ in the future, up to polynomials, where $k_0=\pi/d_*$. Indeed subtracting the corresponding exact formal equation on either end leaves at least one already decaying factor. Differentiating a lower term in angle can introduce powers of $s,y$ by the chain rule but does not change these rates. For the leading difference use the cell asymptotics in Section~\ref{sec:cell}.

On a past ray solve the nonpositive part from $-\infty$ and the two positive components backwards from a fixed negative time. With a weaker exponential weight, the perturbation is contractive. Moving the exponentially small potential perturbation times the now bounded unknown into the source recovers the exact $\lambda_a$ with a polynomial by direct integration, including resonance in the anti-periodic component. Continue to the future. The potential is integrable so the solution stays bounded and its mean has a limit. Choose the $v_+$ coefficient to cancel this limit. The mean then decays by its tail integral, and the remaining free heat modes by the circle gap, with at most one extra polynomial degree. The remaining multiple of $u_t$ preserves that mean. Choose it to match the coefficient of the target terminal \emph{positive peak}. More precisely, solve the critical-point equation by Taylor expansion at $s=0$, $ky_l+\theta=d_*/2+2l d_*$. Leading curvature is negative and bounded away from zero for fixed compact fractions. The current displacement makes zero contribution to the current value, since the leading slope vanishes. The target also has spatially constant order-zero term. All required heights at the present order are thus polynomials in $y_l$ after using the prescribed discrete increment $\Delta i=ky_l/d_*$. The new coefficient of $y_l^j$ is read off from the periodic coefficient at the common positive turn, and is freely assigned since $u_t(\sigma,d_*/2)\ne0$. Increase the starting degree if necessary to include all lower polynomial products and target data. Equations of smaller spatial degree use the already chosen higher terms. This gives the required unique finite list at each order. No height constraint on a negative lobe is needed for a mixed polynomial.

All operations use fixed linear maps in the normalized periodic variables, evaluation and Taylor expansion on compact nondegenerate parameter sets, and finitely many angular derivatives with a reserve chosen in advance. Bounds are $C_N L^{-\gamma_{\rm cell} r}$ times fixed polynomials in $s,y$ at order $r$, preserving the difference rates on the two rays. In particular evaluating the truncated field gives residual and terminal positive peak defects $O(L^{-\gamma_{\rm cell}(N+1)}(1+\log L)^{C_N})$. Choose the two log lengths to make the ray differences smaller than the required error at both ends, then take $N$ with strict power margin. A fixed power of a logarithm is harmless after those choices. This obtains the approximation separately on each patch.

\subsection{Comparing two local expansions}\label{sec:twoep}

Let two neighboring constructions be expressed in the same physical patch variables $y,s$. At fixed angle the changes between such coordinates are affine in $y$ and constant rescalings of $s$ and amplitude. Dilation preserves the equation and the stationary scaling. In the common variables the two leading stationary pairs have frequencies, phases at zero (using their true lifts), and amplitudes differing by $O(L^{-\gamma_{\rm cell}})$. Indeed both compare with the same incoming data on every fixed overlap by Section~\ref{sec:cellscheme}, and the action oval has a smooth inverse with a consistent lift. The corresponding fractions differ by $O(L^{-\gamma_{\rm cell}})$, by the same amplitude estimate and by the relative derivative bounds for $G_*,M$ over bounded spacings. Thus the two leading descending cells also agree to $O(L^{-\gamma_{\rm cell}})$ times a polynomial in $\log L$, in fixed jets. Use a common time interval on which both asymptotic comparisons hold at the endpoints. One can construct on sufficiently large fixed multiples of the intended log interval, since all scale ratios are bounded.

Take a requested auxiliary power $P$ well above $P_0$ and choose all accuracies in Section~\ref{sec:cellscheme} larger still. Expand the second approximant around the first fast variables $(k^2s+\sigma,ky+\theta)$, by Taylor in the small differences of the two fast arguments. The second term at each order is a polynomial in the common $y$ with periodic coefficients evaluated at its own shifted angle and time. This follows directly from the construction, with all time dependence allowed inside the coefficients. At fixed angle the Taylor increments are affine in $y$ or $s$. Periodic coefficient derivatives grow at most polynomially over the log window. Thus the difference equals
\[
                 E=Z+O(L^{-P})
\]
with $Z$ in the class of \eqref{eq:cellmatch1} of some fixed degree $D$, including through two spatial derivatives and one time derivative. First determine the needed degrees, then take an enlarged fixed spatial interval covering all their interpolation periods. Enlarging this fixed interval affects constants but not the degree of any construction. Use the same bounded lift origin in the polynomial coordinate for all these periods. In using this argument at every angle one can choose the reducing integer locally, on a rotation segment of bounded length, because the phase derivative is bounded. No uniform bound on the oscillation across the whole sphere is needed. Use the common lifted index when changing the reducing integer.

Here are the stability details. Denote the supremum of the coefficient $C^1$ norm of $Z$ over angles by $H$. The approximants at fixed physical points on the enlarged patch have bounded high ordinary angular derivatives up to powers of $\log L$. The difference at such points has absolute size $O(H+L^{-P})$. To apply angular interpolation at a fixed physical point one needs these two estimates in a neighborhood of that point for all angles in question. Use the fixed radial centers and enough extra fixed intervals. At \emph{any} additional bounded radius the coefficient norm bounds the field with a constant depending on that radius. Thus ordinary interpolation on each ordinary rotation orbit gives
\[
 \max_i |D_i^2 E|_{\text{fixed physical point}}
   \le C_q(1+\log L)^{C_q} (H+L^{-P})^{1-2/q}
\]
with any fixed reserved $q>2$. One may also first take the supremum over all overlapping centers under the common bound. Coefficient extraction does not require differentiating an angularly chosen reducing integer.

Subtract the physical equations and use the leading linearization $p V_0^{p-1}$. The lower monomials, nonlinear secant discrepancy and drift coefficients are bounded by $C L^{-b}$ for some $b>0$ on this fixed spatial region, after decreasing $\gamma_{\rm cell}$ for log factors. The angular term carries $O(L^{-2})$ in these units. Consequently the spatial sup of the residual of $Z$ for \eqref{eq:cellmatch1}, and hence its coefficient sup by interpolation, costs
\begin{equation}
 C\big(L^{-P}+L^{-b} H+
       L^{-2}(1+\log L)^{C_q}(H+L^{-P})^{1-2/q}\big).             \label{eq:cellmatch4}
\end{equation}
At the two ends $Z$ has size $O(L^{-P})$ in the coefficient $C^1$ norm by the common past and future comparison. At each of the fixed positive turns in \eqref{eq:cellmatch1}, the two actual local maxima at $s=0$ lie within $C L^{-b}$ of the same leading turn. They have the same integer label, because the lifted phases agree to $o(1)$ throughout that finite interval. The difference of maxima lies between the differences of the two fields evaluated at these two separate maximizing points. The difference of the two target heights is at most $C L^{-1}$ times the distance between these points. The distance itself is bounded by $C(H+L^{-P})$ by the derivative difference and uniform strict curvature. Therefore
$|Z(\sigma,\theta_l)|\le C(L^{-P}+L^{-b}H)$
after decreasing $b$. Comparing the two peak locations only with the leading location would not suffice to gain arbitrary powers.

Use \eqref{eq:cellmatch1} and then Young's inequality in \eqref{eq:cellmatch4}. The $H$ term costs $o(1)H$ and is absorbed. For the last term the power after Young is $L^{-q}$ times fixed log factors. Choosing $q>P+2$ gives $H=O(L^{-P+1})$. This proves overlap to any prescribed finite order by increasing the reserves. For higher derivatives interpolate using the individually bounded larger jets through their powers of $\log L$, with a spare power margin, on slightly smaller domains. No large exponent in a forward Lipschitz bound must be beaten by the prior length of the incoming interval.

This also compares two \emph{different truncations} of the same prescription. For a prescribed final power use an inner pair of endpoint times large enough for that accuracy but inside the two constructions. The higher-order extra terms need not be individually invariant under change of origin.

\subsection{Phase and rate at the same physical point}\label{sec:point}

Return to $x$ for the supplied label. We verify the geometric and fraction estimates just used. The physical field in this calculation is $c+g^a U_e$, where $U_e$ denotes $e'$ in Bessel coordinates. Use $\psi_{\rm z}=(\phi_0+\pi/2)/k_*$ throughout the matching, with the frozen angle $\phi_0$ of Section~\ref{sec:measured} and $Q=Q_*$ in the unit-peak convention of Section~\ref{sec:history}. The lifted integer is fixed by continuation of the first rising crossing from the compact range. The static frozen potential involves only the linear parameter $-W_0$ in addition to the pure power. Its potential energy is even, so a zero is exactly a quarter period from a turn. In particular the static upper wall is at an integer multiple of $d_*$. This choice of angle need not locate the zeros of the perturbed polynomial.

At high labels use the matched frame, common roots and signed estimates at the finite field $f$ from Section~\ref{sec:finite}, then the relative changes of Sections~\ref{sec:late} and \ref{sec:integral}. This gives $T_\omega=O(E_s+B_*+K^{-\zeta})$ with ordinary rotations, where $E_s=o(1)$ is the angular displacement bound at $o$, $B_*\lesssim T^{-21/20}e^{3D(\tau-S_0)}$ by the three-column table and the last term bounds the finite corrections. To invert at fixed physical $T$ use $\Omega-(\Omega T/T_X)\partial_X$ repeatedly with finitely many extra unit spatial derivatives. This is a real chain rule.

Normalize the static phase $\psi_{\rm z}$ with zero at a rising crossing and period that of $Q$, fixing the upper wall at a static zero. Require $\psi_{\rm z}\asymp X$, $k_0=\psi_{\rm z}'\asymp1$, $|k_0'|\lesssim X^{-1}$. For the static pure shot $q_K$ take the autonomous pure oval of $(q_K,q_K')$. Since $|W_0|\lesssim X^{-2}$, $|W_0'|\lesssim X^{-3}$, its energy error is $O(X^{-2})$ by integration from the full endpoint. Thus $k_0=\lambda+O(X^{-2})$ with the same order for its derivative, and $\psi_{\rm z}=\lambda X+O(1)$ by integration anchored on a compact interval. Passing to the frozen singular oval costs $O(X^{-2})$. In the corresponding chart the matched pair and coordinate estimates of Sections~\ref{sec:measureo}, \ref{sec:rootchange} and \ref{sec:latechange} give, with $X=x$,

\begin{equation}
 T-X=O(X^{r_{\rm pow}}+1),\qquad T_X-1=O(X^{-b_1}),\qquad
 U_e=\lambda^a Q(\psi_{\rm z})+O(X^{-b_1}),\qquad b_1>0,\quad r_{\rm pow}<1 .       \label{eq:highphase2}
\end{equation}
The derivative row has the differentiated leading approximation to the same positive power. These estimates include the fixed ordinary angular list and tolerate the common-root bump. The lift fixes the integer label at the comparison radius. Do not replace $j/T^2$ by one at exponential radii.

Write $T=X(t,r)$, $g=-X_r$, $a=1/m$, $r$ for radius and $x$ for the static supplied label. At time $\tau=0$ write $r_0=r(0,x,\omega)$ for the physical radius in the current matched chart, and $r_b$ for the radius at label $x$ of the \emph{radial primary}. The true chart, with the old root changes included, has
\[
 T(0,x,\omega)=T_b(0,x)+O(1),\quad
 T_x=1+O(x^{-\beta}),\quad
 (U_e,U_{e,T})=(\lambda^a Q,\lambda^{a+1}Q')(\psi_{\rm z}(x))+O(x^{-\beta})
\]
for some $\beta>0$. The first bound may be only logarithmically small. The errors are in the needed finite ordinary angular derivatives and spatial unit derivatives. Also $T_\tau=O(1+x^{r_{\rm pow}})$ for the growth exponent $r_{\rm pow}<1$ of the old primary, and $(T_x)_\tau=O(1)$, with the same derivatives. To avoid confusion with radius write $r_{\rm pow}$ for that exponent below. The geometry gives $\partial_T\log g=O(1/x)$ and $g\asymp\Lambda x$ on the high patches near time zero. The constant $\lambda$ converts unit peak to limiting energy $1/2$.

Fix a radial patch center $r_c$ with $g_c=g(t_*,r_c)$ and $|g_c(r_c-r_b)|\le C$. Let $y=g_c(r_c-r)$ and let $y_0=g_c(r_c-r_0)$. On the whole patch, including any fixed enlargement, put $\rho=g(t_*,r)/g_c$. By integration in $T$, $\rho=1+O(x^{-1})$, including after the angular substitutions with bounded derivatives. The two real physical data for the autonomous oscillator at $t_*$ are
\begin{equation}
 (\rho^a U_e,\ \rho^{a+1}(U_{e,T}+a(g_T/g)U_e)).
 \label{eq:pt1}
\end{equation}
This is exact for the translated field, because $\partial_y=(g/g_c)\partial_T$ at fixed time. If the pair at $\rho=1$ is $(A Q(\theta),A^{m+1}Q'(\theta))$, multiplication by $(\rho^a,\rho^{a+1})$ changes its amplitude to $\rho^a A$ and leaves its phase unchanged. The omitted term from $g_T/g$ has size $O(x^{-1})$. The oval inverse has bounded derivatives on the compact positive energy annulus. In particular at $y_0$ the phase of \eqref{eq:pt1} is $\psi_{\rm z}(x)+O(x^{-\beta'})$ with $\beta'=\min(\beta,1)$, including after ordinary rotations.

Here are details on varying the spatial point. At $r_c$ the matched inverse label differs from $x$ by $O(1)$ in angles, by the real inverse function rule and positive lower bound on $T_x$. Thus \eqref{eq:pt1} throughout the patch has amplitude $\lambda^a+O(x^{-\beta'})$. At any bounded $y$ on it the phase differs from $\psi_{\rm z}(x(y,\omega))$ by $O(x^{-\beta'})$ in the same norms. Moreover
\[
 \partial_y x(y,\omega)=\rho/T_x=1+O(x^{-\beta'}),\qquad
 \psi_{\rm z}'(x(y,\omega))=\lambda+O(x^{-2})
\]
using the static normalization in \eqref{eq:highphase2}. These bounds persist under the fixed angular derivatives, since each such derivative of the relative position is bounded. Therefore, writing $A_c,\theta_c$ for the central pair parameters, $k_c=A_c^m$, integration or subtraction of the two remainders gives
\begin{equation}
          k_c y_0+\theta_c=\psi_{\rm z}(x)+O(x^{-\beta'}).             \label{eq:pt2}
\end{equation}
For a variable upper endpoint $y_0$ the products in Leibniz's rule use bounded angular derivatives of this endpoint and the same spatial bounds with spare unit derivatives. The lift of the angle is fixed by the same rays from the main compact region. Only changes on a bounded patch are made. An independent choice of integer on each patch would invalidate the positive peak prescription. Equation \eqref{eq:pt2} has no hypothesis that $|\theta_c-\psi_{\rm z}(x)|$ be power small. In fact neither term on the left has this property separately.

\subsection{The time derivative on the active strip}\label{sec:pointtime}

Put $s=g_c^2(t-t_*)$, $s_f=\lambda^2 g(t_*,r_b)^2(t-t_*)$, $t=t_* e^{\tau/M_0}$ and $\mathcal D=x^{-2}\partial_\tau$ at fixed label. Use the center and its data frozen at time zero. On the active interval $-C_-\log x/x^2\le\tau\le0$ the identities are
\begin{equation}
 \begin{split}
 \mathcal D(k_c^2s-s_f)
   &=\frac{t}{M_0 x^2}(k_c^2g_c^2-\lambda^2g(t_*,r_b)^2),\\
 \mathcal D y&=\frac{g_c}{g(t,r)}x^{-2}
       [T_\tau-(t/M_0)X_t(t,r)] .
 \end{split}                                                     \label{eq:pt3}
\end{equation}
The first right side costs $O(x^{-\beta'})$. The last derivative in the second one is the partial derivative at fixed physical radius. Since $X_t=Dgg_T-(d-1)g/r$ and $t g^2/M_0\asymp x^2$, its contribution costs $O(x^{-1})$. The chart velocity costs $O(x^{r_{\rm pow}-2})$. These estimates hold while $y$ remains in a fixed larger patch. Integrating over at most $C_-\log x$ in microtime shows it stays there for all sufficiently large $x$. Positive rotations of the intrinsic coefficients are obtained at the same time by the relative $T$ estimates and the bounded angular derivatives of $T$. Thus both bounds hold with these rotations. In particular, with $w_a=\exp(\lambda_a s_f)$,
\begin{equation}
 k_c^2s-s_f,\quad k_c y+\theta_c-\psi_{\rm z}(x)
      =O(x^{-\beta'}(1+\log x))                                \label{eq:pt4}
\end{equation}
also through one $\mathcal D$ and the stated rotations.

For the central fraction use $i_c=\theta_c/d_*+1/2$, $G_*=(g_c/T(t_*,r_c))^a$ and $T(t_*,r_c)=x+O(1+x^{r_{\rm pow}})$. By \eqref{eq:pt2}, $\psi_{\rm z}(x)=\lambda x+O(1)$ and the delayed peak law of Section~\ref{sec:delay} with delay fixed, $G_* M(i_c)/(g_c^a A_c)=\delta+O(x^{-b})$ for some $b>0$. The derivative bounds on $M$ and the smooth inverse at the chosen descending height transfer this estimate to $\sigma_c-\sigma_\delta$. Its constant can depend on $\delta$.

Let $\mathfrak d=Q_d-Q$ in the common angle. Every prescribed derivative is $O_\delta(e^{\lambda_a s_f})$ on the segment between the shifted arguments in \eqref{eq:pt4}, including any derivative in angle alone, by the exact past asymptote in Section~\ref{sec:cell}. Apply the fundamental theorem of calculus to $\mathfrak d$ along that segment. Equations \eqref{eq:pt3}--\eqref{eq:pt4} and the ordinary product rule give
\[
 (g_c/g)^a A_c\,\mathfrak d(k_c^2s+\sigma_c,k_c y+\theta_c)
 -\lambda^a\mathfrak d(s_f+\sigma_\delta,\psi_{\rm z}(x))
 =O_\delta(x^{-b'} w_a)
\]
for every sufficiently small $b'>0$ with the designated derivatives. For the time derivative of $g$ use the intrinsic relative time estimate at fixed $T$ and $(g_T/g)T_\tau$ times $x^{-2}$. Positive grades with polynomial logarithmic factors and an additional power obey the same conclusion after decreasing $b'$. The absolute Taylor errors are used only after choosing their power larger than the largest exponent in $w_a^{-1}$ on this strip. On earlier intervals use absolute errors. This proves the needed change of variables for the difference used in Section~\ref{sec:match}.

\subsection{Gluing at fixed radial centers}\label{sec:grid}

For the same physical center replace $g_c$ by $\rho g_c$, where $\rho$ is a positive number independent of angle and time bounded above and away from zero. The coordinates $y,s$ become $\rho y,\rho^2s$. The unknown, amplitude, frequency and phase become $\rho^{-a}U,\rho^{-a}A,\rho^{-1}k,\theta$. The scalar $S_c$ of the height prescription is unchanged, since $g_c^a A$ is unchanged. Thus $ky+\theta$, $k^2s+\sigma_c$ and all the discrete indices are unchanged. The ordinary future and both components of the incoming pair scale by their actual powers, and each coefficient $b^{(i)},d^{(i)},c_l$ in increasing spatial Taylor order scales by $\rho^{-1-i},\rho^{-2-i},\rho^{-a(p-l)}$ respectively. In particular the sizes of all fixed scaled jets and error bounds are equivalent, including the weighted difference from the actual incoming field at negative times. One may apply the overlap estimate directly to the two constructions in the same coordinates. This justifies using $g_c=g_0 L$ with $g_0=(M_0/t_*)^{1/2}$ at the comparison with a pure zero and the instantaneous $g_c=g(t_*,r_c)$ in the rate test at the same location. Their ratio tends to a fixed positive number at the comparison, by \eqref{eq:match4} and $e^{z_c}/L\to1$. No equality of these two units is assumed.

Put $T_*(r)=X(t_*,r)$ and let $R=\Lambda^\xi$ be the smaller matching scale in Section~\ref{sec:match}. The only points where a high cell, or a cutoff between that cell and a true field, is needed satisfy $T\ge R/2$ and
\[
          |\tau| T^2\le C_{\rm win}\log T.
\]
Here $T=X(t,r)$ is the actual position, and the constant can be arbitrarily large but fixed before choosing the local expansion orders. On this set $T_*/T=1+O(T^{-2}\log T)$. Indeed $\partial_\tau\log T$ at fixed radius is bounded on the padded high range by Section~\ref{sec:bessel}, using $T_t=Dgg_T-(d-1)g/r$. Starting at the actual point and continuing towards time zero, the log variation up to first exit from $[T/2,2T]$ is $O(T^{-2}\log T)$, so the exit cannot occur. The same argument holds in the opposite direction. Take successive wall factors larger than this fixed enlargement. The Bessel geometry is available on any fixed multiple of $K^\gamma$ by the strict inequality $\gamma<1$. High zeros of the stationary supplied phase are separated and have bounded gaps, so fixed-factor larger walls at noncritical crossings can be taken, including the padding needed for the genuine solutions on which the cell data depend.

On this set cover the radial interval by the unit intervals of $T_*$ with centers given by its inverse, extending the cover by fixed margins. Take smooth translates of a bump positive on $[-1,1]$ and supported on $(-2,2)$, divided by their sum, as a partition. Use genuine larger intervals for all comparisons. The relation $\partial_rT_*=-g(t_*,r)$ and $g_T/g=O(1/T)$ imply $g_c|r-r_c|=O(1)$ on each support, with bounded derivatives of $T_*$ in the scaled patch coordinates. At overlapping centers $g_c$ and the local microscopic times are comparable. In the supplied coordinates the microtime derivative of $T_*$ is bounded too. Indeed it is $-g(t_*,r)$ times the microtime derivative of $r$, bounded after this multiplication by the physical drift and the matched $T_\tau$ estimate in Section~\ref{sec:pointtime}. Higher derivatives follow by the same chain rule from the unit jets. All angular derivatives are taken at a single physical point before pulling back the partition. In particular fixed rotations of a cutoff composed with the supplied chart are bounded, using the bounded angular displacement and its derivatives.

One can switch simultaneously from this sum to $U_i$ on the past side and $U_o$ on the future side, first returning each representative to physical units. Use cutoffs in $\tau T^2/\log T$ with transitions on $[-2C_-, -C_-]$ and $[C_+,2C_+]$ with sufficiently large constants for the prescribed accuracy. The negative transition is chosen strictly \emph{before} the strip on which division by the exponential weight is needed. These constants denote the cutoff times here and can exceed the strip constants in Section~\ref{sec:match}. On the transitions the local expansions agree with the corresponding actual fields to the required inverse powers, since $|s|/|\tau T^2|$ stays between two positive constants and all endpoint approximations hold with larger logarithmic margins. The number $C_{\rm win}$ is chosen to cover both transitions. Elsewhere outside the cell support use the true field of the appropriate sign of time. In particular an arbitrarily early negative point requires no data at the radius $r$ at time $t_*$.

To compute the residual subtract one participating representative from all summands in the same unit. The derivatives of the partition times these differences have the required inverse powers by the overlap estimate. The same is true of the nonlinear defect since the translated normalized fields and the finitely required jets are bounded, and the normalized reaction is polynomial with bounded coefficients. The factors from returning to the Bessel equation cost $O(T^2)$ on the cell boxes, paid by two spare powers. The endpoint fields have the prescribed residuals in the respective zones by Section~\ref{sec:physicaljets}. On the patch containing the central cutoff annulus one can add the family of centers at the neighboring pure zeros to the comparison. The pure spacing bound gives a fixed spatial overlap after enlargement. This proves the same error bound for the sum as for those particular comparisons and justifies the use of \eqref{eq:match6} in Section~\ref{sec:match}.
\section{Matching the actual departure}\label{sec:match}

We combine the pure difference near the front with the expansions of Section~\ref{sec:overlap} farther inside. The approximation $U_{\rm app}=a'$ will serve as the last base of the inverse. Its error is measured in absolute units except in one comparison of signed potentials.

\subsection{The smaller annulus}
Write $T=X(t,r)$ and use $X$ without arguments also for the supplied label $x$ of Section~\ref{sec:point}. Let $g_0=(M_0/t_*)^{1/2}\asymp\Lambda$ and $F_b^\sharp=\chi F_{\rm pure}$ on the padded cylinder. By \eqref{eq:actualincoming} the incoming and desired normalized equations are

\[
             \mathcal R_0(U_e)=F_b^\sharp,\qquad \mathcal R_0(U)=0.
\]
The physical outer cutoff error is handled separately. Denote the unit-peak pure fields by $v^o,v_e^o,q^o$ and by $v,v_e,q$ their dilations $\lambda^a v^o(\tau,\lambda T)$ etc., chosen so $q$ has limiting energy $1/2$. The pure difference $\mathfrak p=v-v_e$ vanishes on $T\le T_l$ and on $\tau\le\tau_l<0$ for fixed $T_l,\tau_l$. Write $F_{\rm pure}$ for the pure residual of $v_e$. The precision of the slow extrapolation in Section~\ref{sec:taylor} is chosen as specified below.

Fix an intermediate exponent $0<\xi_2<\xi_1$. By Sections~\ref{sec:late} and \ref{sec:integral} we have the following estimates after decreasing $\xi_2$ if needed.

On $T_l/2\le T\le\Lambda^{\xi_2}$ on any fixed time interval about departure within the supplied lifetime one has
\begin{equation}
 U_e-v_e,\quad F_b^\sharp-F_{\rm pure},\quad j/T^2-1,\quad
 T^2 W_g-\kappa=O(\Lambda^{-b}(1+T)^C)                           \label{eq:match1}
\end{equation}
for a positive $b$ and finite $C$. Require ordinary angular derivatives, unit normal and microscopic time derivatives, including enough for fixed changes of coordinates. These estimates are real and physical. Apply the compact comparison of Section~\ref{sec:late} and the two estimates of Section~\ref{sec:integral} before choosing the smaller matching exponent. In this region $\chi=1$, so the trial of Section~\ref{sec:trial} satisfies $U_{b'}-v_e=f-q$. The first contact and the additive correction have size $O(\Lambda^{-\delta_1})$ times a fixed polynomial in $1+T$, and $F_b^\sharp-F_{\rm pure}=0$ since the entire comparison region lies below $R_{\rm late}$. The central exponent in \eqref{eq:match1} must therefore be chosen strictly below the late splice exponent. Take the finite reserve of unit jets needed by the real inverse function rule. In the force estimate $F_b^\sharp$ denotes the source for $\mathcal R_0$ throughout.

At smaller $T$ use the regular low bounds and $F_b^\sharp=0$ there. For sufficiently negative time the force vanishes everywhere. At high labels on the entire negative interval and the strip $0\le\tau\le c T^{-2+\eta}$ it is zero or has arbitrary prescribed inverse power by the Taylor comparison and real sampling. One needs this only through finitely many orders and can decrease $c$ under the coordinate changes.

Use the high comparison \eqref{eq:highphase2}. Keep $G_*=(g(t_*,r)/T(t_*,r))^a$ in the height law, even when choosing another cell scale $g_c$. At $t=t_*$ the physical pair at a center $r_c$ satisfies

\[
 A=(g(t_*,r_c)/g_c)^a(\lambda^a+O(L^{-b_2})),\qquad
 i_c d_*=\lambda T(t_*,r_c)+O(L^{1-b_2})
\]
for some $b_2>0$. Indeed differentiating $g^a$ costs $O(1/L)$, and the oval inverse is smooth at turns. Use \eqref{eq:highphase2} with the fixed half offset in the index. Consequently
$G_*M(i_c)/(g_c^a A)=\delta+O(L^{-b_3})$
for the delayed law with a positive $b_3$. The bound holds in the angular list since derivatives of the central phase at fixed radius are bounded and the lift is differentiated before division by $L$. This proves the fraction condition and gives a common limiting time shift. It uses the actual instantaneous $g$.

\subsection{The annular error and the index of a maximum}\label{sec:annular}

Fix the final two Sobolev levels and total order and take $n>4$ for the high decay (here $n$ is a weight exponent). Use any required fixed large power $P>n+6$. Other than in the verification of the active weights, no division by an early exponential is used. Near the physical front take
\[
 U_{\rm in}=U_e+\mathfrak p(\tau,T)
\]
at the \emph{real physical} $T$. No holomorphic evaluation of this field occurs. Below $T_l$ the added field and frozen force vanish. Above $T_l$ subtract the exact equation for $U_e$ and the pure difference equation for $\mathfrak p$ to obtain
\begin{equation}
\begin{split}
 \mathcal R_0(U_{\rm in})={}&F_b^\sharp-F_{\rm pure}+
 (T^2-j)\mathfrak p_{TT}+(jW_g-\kappa)\mathfrak p\\
 &+T^2[(v_e+\mathfrak p)^p-v_e^p]-
 \frac{t}{M_0}g^{-a}
  [P_{\rm phys}(A_b+g^a(U_e+\mathfrak p))-P_{\rm phys}(A_b+g^aU_e)] .
\end{split}                                                       \label{eq:match3}
\end{equation}
Here $P_{\rm phys}$ is the normalized physical polynomial before translation and $A_b$ the old lift. No angular derivative of $\mathfrak p$ at fixed $T$ occurs. For $\tau\le\tau_l$ all terms vanish identically. On the fixed remaining interval, $g\asymp\Lambda T$ for $T\ge T_l$ on the logarithmic range. The leading difference in \eqref{eq:match3} is small by \eqref{eq:match1}, and all other terms of the polynomial cost a fixed power of $\Lambda^{-1}$ times a polynomial in $1+T$, using $g^{-a}$ for each lost degree. The constant cancels. Thus \eqref{eq:match3} costs $C\Lambda^{-b'}(1+T)^{C'}$, $b'>0$, in the specified jets. This includes angular differentiation after evaluation in the actual supplied chart.

For $T\gtrsim R=\Lambda^\xi$ use the mixed field $U_{\rm out}$ of Section~\ref{sec:grid}, continuing by $U_e$ to earlier times and by the actual ordinary field to positive times past the log layer. The mixed residual in normalized units costs $C_P T^{-P}$ there after raising the local powers before the factor $j\lesssim T^2$. The earlier force is zero or of the same accuracy on negative times. For positive times outside the layer the ordinary field solves the same actual equation. For negative time sufficiently far left the approximation agrees with $U_e$ and has zero force. The following comparison on $[R,2R]$ is needed for cutoff derivatives. A bound on the individual residuals would not suffice.

Choose centers in the overlap by $\log(\lambda T(t_*,r_c))=z_c$ as in Section~\ref{sec:descent}, using even incoming zeros $i$ so that the leading arch is rising. Their spacings in $T$ are bounded above and below by the incoming comparison with the pure stationary shot. Set $L=i d_*$, $g_c=g_0 L$, $x=-r$, $y=g_c(x-x_c)$, $s=g_c^2(t-t_*)$. On any fixed spatial patch on the required log interval the actual change obeys
\begin{equation}
 \tau=s/L^2+O(\Lambda^{-b'}L^{C'}),\quad
 \log(\lambda T)=z_c+y/L+D\tau+O(\Lambda^{-b'}L^{C'}),\quad
 g/g_0=T(1+O(\Lambda^{-b'}L^{C'})).                               \label{eq:match4}
\end{equation}
The exponents may change finitely often in this section. Expand $\tau=M_0\log(1+s/(M_0 L^2))$ and differentiate $\log T$ at fixed $x$, obtaining
$\partial_\tau\log T=t(D g g_T-(d-1)g/r)/(M_0 T)=D+O(\Lambda^{-b'}L^{C'})$
by the actual Mills estimates. Its $y$ derivative is $g/(g_0 LT)$. At $\tau=0,y=0$ the identity fixes the integration constant. The same formulas hold with each fixed derivative by the relative Bessel estimates. This establishes \eqref{eq:match4} with the correct direction of the drift.

In physical units divided by $g_c^a$, the central field is therefore
\begin{equation}
              L^{-a}W^o(s/L^2,z_c+y/L)
                         +O(\Lambda^{-b'}L^{C'}),                \label{eq:match5}
\end{equation}
where $W^o(h,z)=w^o(h,z+D h)$ is the drift-free unit-peak solution. In fact $v=T^{-a}w^o(\tau,\log(\lambda T))$. At fixed orders the chain rule costs at most fixed powers of $L$ by the actual unit estimates, including across the true terminal slice. The physical low lift is constant on this high comparison region and is removed by translation. The incoming field has the same formula with the extrapolated $W_e^o$. After division, at positive turn number $l$ relative to this even zero the target is $M(i+1+2l)/L^a$ up to the displayed real error by \eqref{eq:match4}. The center used for Taylor coefficients is specified below. The ordinary future data, all lower coefficients and the geometric drift in these coordinates differ from the limiting pure data by $O(\Lambda^{-b'}L^{C'})$. In the angular term the use of ordinary rotations gives the extra $\Lambda^{-2}$ directly.

For a fixed finite expansion all central Cauchy data and their required jets, including the lifted local index, thus differ from the corresponding pure ones by $O(\Lambda^{-b'}L^{C'})$. To see that the same index is being used, continue the lift from the compact anchored pair of \eqref{eq:match1}. The pure extrapolation at a high label differs from the stationary pair by $O(T^{-3/2})$ with its unit jets, and the labels of the incoming zeros at the base of Section~\ref{sec:descent} are the stationary labels by the incoming rate and convergence in the past. The small real perturbation in the oval cannot change a lift by an entire turn. On the high overlap the moving physical phase at $s=0$ differs from the one at the log base by $O((1+\log L)/L)$ from Section~\ref{sec:physicaljets}, so taking the same rise and a bounded offset is legitimate.

Here two pure expansions intervene. First use the full-period construction of Section~\ref{sec:cellscheme} with the \emph{pure extrapolated pair at $s=0$} in \eqref{eq:match5}, zero ordinary future and the pure normalized coefficients. Let its amplitude and angle be $A_c^o,\theta_c^o$, on the lift passing close to $i d_*$, and let $k_c^o=(A_c^o)^m$. The Taylor center and the evaluation increments of this construction are
\[
 i_c^o=\theta_c^o/d_*+\tfrac12,\quad
 k_c^o y_l^o+\theta_c^o=(i+\tfrac12+2l)d_*,\quad
 \Delta i^o=k_c^o y_l^o/d_* .
\]
Thus $i_c^o+\Delta i^o=i+1+2l$ exactly. The mixed hierarchy has the identical relation with its own central pair. In comparing the coefficients, use $M(i_c^o+\Delta i^o)/L^a$ expanded at $i_c^o$ and its mixed counterpart expanded at $i_c$. The real geometry comparison applies to these two centers. It does not say that $i_c^o$ differs from the even zero label $i$ by $O(\Lambda^{-b'}L^{C'})$. In fact $i_c^o-i=1/2+o(1)$ and replacing the Taylor center by $i$ while keeping the same increment would give a relative error $a/(2i)+o(i^{-1})$ for fixed delay. This error would exceed the required high powers. Second, compare the full-period pure expansion with the earlier-zero expansion of Section~\ref{sec:descent} by the finite-slab estimate. They prescribe the same physical positive turns $i+1+2l$ and agree to the requested powers on both ends of a common inner slab. This comparison does not require equality of the two leading shifts or Taylor centers.

The finite hierarchy of Section~\ref{sec:cellscheme} depends smoothly on these bounded inputs. In the normalized variables its two linear split maps are fixed, both endpoint functionals act on the finite spatial polynomial coefficients, and the only divisions at the terminal turn use its strict curvature and strict descending speed on the chosen compact fractions. Smooth dependence also follows by differentiating the coefficient equations in the normalized variables and the endpoint evaluations, the subtracted endpoint tails being exponentially integrable with at most polynomial losses. Hence the whole mixed expansion on this overlap differs by $O(\Lambda^{-b'}L^{C'})$ from the corresponding pure construction, with all fixed jets. The latter agrees with \eqref{eq:match5} up to $O(L^{-P'})$ for any preassigned $P'$ by the overlap comparison in Section~\ref{sec:twoep} and Proposition~\ref{prop:log}. On the forward part of this comparison use the approximate forward fields of Section~\ref{sec:glue}. Their initial data agree to the demanded power, and the decaying potential propagates this to the forward log cutoff, with a larger input reserve. For the polynomial comparison of two local expansions it suffices to have a fixed enlarged interval for the Vandermonde test. For the forward comparison with the \emph{actual} pure solution one uses the polylogarithmic patches of Section~\ref{sec:glue}, not forward propagation through a fixed lateral boundary.

Before the past cutoff the difference is $\mathfrak p$, of arbitrarily high inverse power there by Sections~\ref{sec:glue} and \ref{sec:extension} with the cutoff constant chosen first for the requested precision. Between the future cutoff and the fixed positive endpoint the pure tail in \eqref{eq:match5} (evaluated with actual $\tau,T$) is again of arbitrarily high inverse power by Sections~\ref{sec:glue} and \ref{sec:extension}. Indeed the drift-free spatial label $e^{\log(\lambda T)-D\tau}$ stays comparable to $T$ and $T^2\tau$ is above a large multiple of $\log T$. The ordinary solution in normalized units costs $O(\Lambda^{-a}T^{-a})$ on this high range. Choosing $P'$ with spare powers for derivatives gives throughout the real cutoff annulus
\begin{equation}
 |U_{\rm in}-U_{\rm out}|_{\rm jets}
              \le C(\Lambda^{-b'}R^{C'}+R^{-P'}).                 \label{eq:match6}
\end{equation}
For past and future endpoints choose crossed log intervals or evaluate a higher-accuracy expansion on an inner window, so that both estimates hold wherever a cutoff varies.

Use a smooth cutoff of $T/R$. The normal derivative terms cost at most $C R^2$ times \eqref{eq:match6}, including application of the fixed unit derivatives. The polynomial discrepancy costs the same by boundedness in normalized units. Thus, with $P,P'$ larger than $n+6$, after fixing the earlier orders choose $\xi>0$ below $\xi_2$ with $\xi(C'+n+4)<b'/2$ for the finitely many estimates, increasing $C'$ and decreasing $b'$ as needed. Both negative source norms in Section~\ref{sec:select} and the positive source bound with weight $T^{-n}$ are $O(\Lambda^{-\delta_0})$ for some fixed $\delta_0>0$. There is no price for the time exponent on the negative support since it starts at a fixed time. The low exponent needs no loss since there is no error where $\mathfrak p=0$ and $F_b^\sharp=0$. This choice uses one additional matching radius, with the late splice radius kept larger.

Here $U_{\rm out}$ denotes the field from Section~\ref{sec:grid} after return to the Bessel variables. The resulting composite is $U_{\rm app}$. On the whole early side where it equals $e'$ and the pure source vanishes, $\mathcal R(U_{\rm app})=F_0$. Thus the small residual used below is always $\mathcal R_0(U_{\rm app})$. On fixed time intervals about the departure and on the positive side $F_0$ vanishes for large $K$.

\subsection{A relative estimate on the last strip}\label{sec:strip}

For the form estimate, high absolute accuracy through an arbitrarily extended early window is unnecessary. First choose a fixed target strip
$-C_-\log X/X^2\le\tau\le0$
so the leading departure on its earlier side is below $X^{-P_{\rm strip}}$, $P_{\rm strip}>6$, with a strict margin. Use wider windows for all earlier comparisons. Only on this first strip do we divide by
\begin{equation}
 w_a=\exp(\lambda_a s_f),\qquad
 s_f=\lambda^2 j_r(X,0)t_*(e^{\tau/M_0}-1)M_0/t_*
      =\lambda^2 j_r(X,0)M_0(e^{\tau/M_0}-1),                    \label{eq:match7}
\end{equation}
where $j_r(X,0)=j(t_*,T_r(0,X))$ on the original radial supplied chart ($T_r$ here denotes the radial map, not a derivative). Thus $s_f=\lambda^2 g(t_*,r_r)^2(t-t_*)$ in physical time. The radial coefficient $\lambda^2 j_r/X^2$ is uniformly positive with derivative $O(1/X)$, giving the required spatial derivative of $\log w_a$ and the interface decay in Section~\ref{sec:hybrid}. Neither the radial temporal rate in \eqref{eq:match7} nor the principal coefficient in the short Duhamel estimate is set to its flat limit.

In \eqref{eq:match7} let $0<c_1<c_2$ bound $\lambda_a|s_f|/(x^2|\tau|)$ on this interval and on its fixed multiples, possible from $\gamma<1$. Choose $P_{\rm strip}>6$ with the required derivative margins and $C_-$ with $c_1C_->P_{\rm strip}+3$. The unweighted remainder on the strip must beat $x^{-P_1}$ with $P_1>c_2 C_-+P_{\rm strip}+3$. Only the strip $-C_-\log x/x^2\le\tau\le0$ needs the relative comparison. On earlier intervals pay absolute inverse powers. In the early energy proof choose $H_{\log}$ to pay the final-unit tail and $D_{\log}$ to leave this margin even at the least comparable label. These enlarged constants do not enlarge the strip on which a division is required. Choose the actual log cutoff times with enough room to test past, future and neighboring expansions.

At a high supplied point, evaluate the fixed-center expansions at the actual physical radius and time. The physical move from the radius at the same label at $t_*$ costs $O((1+\log X)/X)$ in unit microscopic position, by the radial velocity and the matched chart time bound. The \emph{absolute} displacement between a radial center and the actual angular field at $t_*$ can be $O(E_s)$, too large for any required inverse power in $X$. It is retained in the spatial argument because expansion at the actual radius with its own physical incoming phase gives $\psi_{\rm z}(X)+O(X^{-b_4})$ there, by \eqref{eq:highphase2} and the smooth direct map. Equivalently the angular shift at a fixed radial patch center cancels against the shift of the evaluation point by the same two-row equation. This comparison is only used on unit patches. For the time argument the displacement affects $g/g_{\rm rad}$ through its \emph{relative} derivative $O(1/X)$ in position. For some $b_4>0$ one therefore has
\[
 k_c^2 s=s_f+O(X^{-b_4}\log X),\qquad
 k_c y+\theta_c=\psi_{\rm z}(X)+O(X^{-b_4}\log X),\qquad
 \sigma_c=\sigma_\delta+O(X^{-b_4}) .
\]
The first identity uses $k_c=A^m$ for the local amplitude in Section~\ref{sec:cellunits}, not the supplied radial derivative $k_0$. Use the same estimates for each positive angular derivative, with zero differentiated radial target. At fixed label, one microscopic time derivative of the second argument is $O(X^{-b_4})$, and that of the first difference is of the same size. The angular estimates follow by the real chart chain rule on the incoming pair, the bounded true derivatives of the lift at fixed physical radius, and the residual orders of the stationary spatial Cauchy comparison of Section~\ref{sec:cellscheme}. Fixed normal unit derivatives are bounded. On the smaller logarithmic range the corresponding statements follow from \eqref{eq:match1}, \eqref{eq:match4} and $j_r/X^2=1+O(X^{-b_4})$ there, decreasing $\xi$ for the necessary powers. The high stationary comparison with the \emph{same} lifted phase is used in both cases.

For the derivative comparison keep $\mathfrak d(t,\vartheta)=Q_d(t,\vartheta)-Q(\vartheta)$ together. For $t\le\sigma_\delta+1$ all required derivatives, including derivatives in angle alone, cost $C_\delta e^{\lambda_a t}$ by the exact past asymptote. Let $\mathcal D=x^{-2}\partial_\tau$ at fixed supplied $x=X$. The local arguments $(k_c^2s+\sigma_c,k_c y+\theta_c)$ differ from $(s_f+\sigma_\delta,\psi_{\rm z})$ by $O(X^{-b_4}(1+\log X))$, also after the indicated rotations or $\mathcal D$ and rotations. All positive argument derivatives used here are bounded. Apply the fundamental theorem of calculus on the segment between these pairs. Intermediate time arguments differ from $s_f+\sigma_\delta$ by $o(1)$. The chain rule after the segment integration therefore gives an error $O(X^{-b'_4}w_a)$ for the composed difference and these derivatives, with any $0<b'_4<b_4$. The amplitude $(g_c/g)^a A$ has the same comparison with $\lambda^a$ by the unit spatial bounds on $g$ relative to its center and the amplitude formula in Section~\ref{sec:cellunits}. Differentiating the ratio by $\mathcal D$ uses its relative time derivative and the $O(1/X)$ spatial derivative of $\log g$ on a high unit patch. This argument does not allow an angular differentiation of $Q$ at a separately fixed phase. Such a term would have no $w_a$.

At each positive grade in the cell expansion the difference from the incoming polynomial on the negative ray has a factor $e^{\lambda_a(k_c^2s+\sigma_c)}$ up to polynomials in $s,y$. Thus once the actual Taylor and overlap remainders are smaller than $X^{-P_1}$ with
$P_1>2+\sup_{\rm target}|\log w_a|/\log X$
(uniform upper bound for large labels), the difference of the departing and actual incoming fields is
\begin{equation}
 \lambda^a[Q_d(s_f+\sigma_\delta,\psi_{\rm z})-Q(\psi_{\rm z})]
                          +O(X^{-b_5} w_a)                       \label{eq:match8}
\end{equation}
for some $b_5>0$, including ordinary angular derivatives and one microscopic time derivative of the difference. For the interior definition use precisely the sharpened comparison of Section~\ref{sec:taylor} on this target strip applied at the actual $T$, replacing the physical rate there by \eqref{eq:match7} with its order from \eqref{eq:match1}. On the annulus one may first increase $P'$ and reduce $\xi$ in \eqref{eq:match6} to pay $P_1$, then compare to the same expansion. Changes among real partitions differentiate their differences, with bounded unit derivatives. Before the target strip and beyond the actual negative cutoff the field agrees with $U_e$ on the outer part. On the inner part the difference $\mathfrak p=v-v_e$ vanishes in the region where the two pure fields coincide. Elsewhere before the past cutoff it satisfies the inverse power bound from Section~\ref{sec:annular}, with the cutoff chosen for the required power. Between these two negative endpoints the larger comparison and the decaying difference give $O(X^{-P_{\rm strip}})$ with the required derivatives, taking all Taylor precisions larger than $P_{\rm strip}$. This assertion uses only absolute powers there. All such errors vanish for sufficiently negative time.

Form $Z_d=b j\,g^{-2}\{P_{\rm phys}'(A_b+g^a U_{\rm app})-P_{\rm phys}'(A_b+g^a U_e)\}$, with $b$ now the fixed density. In the real comparison the same $T$ and scalar normalization are used in the two terms. The ordered identity \eqref{eq:order1} conjugates the \emph{same} multiplication $Z_d$ on both sides. From \eqref{eq:match8}, the polynomial identity for differences of powers, $g^{a(p-1)}=g^2$ and the small lower coefficients, its leading term is
\[
 b j_r\lambda^2 p[Q_d(s_f+\sigma_\delta,\psi_{\rm z})^{p-1}
                          -Q(\psi_{\rm z})^{p-1}]
\]
with error $O(X^{-b_6}w_a)$ for a positive $b_6$, with the same derivatives. The radial factor $bj_r$ is bounded above and below, its time variation in these units negligible. At a zero one uses the absolute derivative estimate. Away from zeros and by continuation to them, $-Q_{d,t}/Q_d\ge c_\delta w_a$ by the strict descent and the asymptotic and Hopf estimates of Section~\ref{sec:descsign}. This gives exactly the favorable derivative in Section~\ref{sec:hybrid} with $V_0=pQ_d(s_f+\sigma_\delta,\psi_{\rm z})^{p-1}$. Every positive ordinary angular derivative costs $O(X^{-b_6}w_a)$ there. The compact-region angular smallness follows from \eqref{eq:match1}, since the limit is radial and all the added pure functions are evaluated in real coordinates. At the very low end $Z_d=0$.

For the terminal test form the radial comparison is $a_0(-|\partial_X h|^2+k_0^2 V(\psi_{\rm z})|h|^2)$ with the radial mobility retained in $a_0$. Indeed the fixed-density leading coefficient is $b j/T_X^2$ and the leading potential is $b j\lambda^2 p Q_d^{p-1}$. By \eqref{eq:highphase2}, $k_0=\lambda+O(X^{-2})$ and \eqref{eq:match8}, they have the indicated ratios up to a power. The bounded $q b$ shift is negligible at high labels. The old shear contributes at most $C X^{-2}|\Omega h|^2+o(1)|h_X|^2$. The actual terminal multiplier consists of the old common-root quotient conjugation and the change at $f$. These differ from the identity by $O(E_s/X)+O(K^{-\zeta})$ with the required unscaled rotations. On $X\sim L$ the radial frozen coefficient varies by $O(L^{\ell-1})$ on the patch of radius $L^\ell$, and the static phase has affine error $O(L^{2\ell-1})$. This supplies the model of Section~\ref{sec:testspace} and the short-interval potential comparison of Section~\ref{sec:lastlog}, for which the amplitude of the true departure relative to the stationary wave is bounded by $C\epsilon_\delta e^{cL^2\tau}$ plus power errors. The early comparison uses the incoming operator to the required power since $Z_d$ and its first microscopic derivative there are arbitrarily small powers by the choice of margin. These checks concern the departure terms. The earlier form, graph and regularity estimates on $U_e$ apply in this unchanged chart.

\subsection{Sign and uniformity of the terminal estimate}

We spell out how \eqref{eq:match8} enters the signed estimate. Keep the chart of $e'$ and the test factors of $o,f$.

On the target strip the potential difference, its first microtime derivative and its angular derivatives have the expansion in \eqref{eq:match8} and the potential calculation following it with remainder $O(x^{-b_6}w_a)$. The leading difference has the factor $w_a$ even at points where the oscillator vanishes. Since $\partial_\tau s_f\asymp x^2$, its negative derivative is bounded below by $c_\delta x^2 w_a V_0$ up to the same relative error times $x^2$, $V_0=p Q_d^{p-1}$. The loss $c_\delta\downarrow0$ is allowed here. The normalized potential of the hybrid form is bounded by $C V_0+o(1)$ since the static contribution cancels the subtracted term. The ordinary angular derivatives of $Z_d$ cost $o(1)w_a$. On the earlier side use an absolute power $x^{-P}$, $P>6$, including its first microscopic derivative and the required unit derivatives, with bounded support in negative time. Extend $w_a$ to that side only for the observation estimate as in Section~\ref{sec:hybrid}. The logarithmic derivative of its boundary value has size $O((1+\log x)/x)$ because $(j_r/x^2)'=O(1/x)$. On compact regions the angular difference converges to zero at a fixed power, and the contribution vanishes near the singular end. These are the hypotheses of the active observation estimate and of the compact and angular bounds of Section~\ref{sec:hybrid}. Apply the ordered identity \eqref{eq:order1}. No root change uses the actual time-varying active potential. A smallness estimate on $Z_d$ alone would not permit dropping the derivative term of the active square.

The choice of peak fraction does not rely on a later high threshold. In the short-interval supremum argument use first the uniform limiting stationary coefficient bounds and strict high comparison margin. The model operators of Section~\ref{sec:models} have a fixed gap for fractions sufficiently close to one, by monotonicity of the potential on the descending cell and norm continuity from the stationary one. The normalized lower maximum bounds the frame, hence the field and first spatial derivative by fixed constants. On this strip the unit estimate for the second derivative also uses uniform leading constants. Indeed the perturbations are powers tending to zero at every fixed choice of the fraction and delay, the source tends to zero in normalized units, and the angular tail after the spectral split in Section~\ref{sec:graph} is negligible. For the leading cell the bound
\[
        \|Q_d(t+\sigma_\delta)-Q\|_{C^j}
           \le C_j\epsilon_\delta e^{\lambda_a t}\quad(t\le0)
\]
has $C_j$ uniform for the finite list, by the nonzero past asymptote in Section~\ref{sec:cell}. Since $s_f/(L^2\tau)$ is bounded below uniformly on the fixed comparable patch, the constant multiplying $\epsilon_\delta$ in the two Duhamel estimates is uniform. Constants depending on the inverse of the height derivative or on the compact observation occur only in the power remainders or the threshold. Choose $\delta$ close enough to one for the strict deficit, then the history, then the thresholds and $K$. This proves the requirements for the last application of the inverse.

\subsection{Order of choices}
The four applications of the inverse are at $o,b',c',a'$, each with one transposed solution for both estimates. Only the third uses the integrated angular space. Only the fourth uses the potential $Z_d$.

To choose finite regularity, start at the physical inverse's two levels and total even order and take the fixed power margin for all terminal strips first. Take finite jet reserves backwards through the outgoing, additive and contact operations. The tail exponent of the original angular projection uses a radius strictly inside a fixed positive angular tube. It is unchanged by prescribing any further finite number of jets there. Hence the number of real slow corrections is fixed before their higher derivative requirements. Allow the corresponding finite monotonically decreasing list of orders and windows and choose the radial primary orders last.
\section{A bounded control on the physical domain}\label{sec:physical}

The pulse has so far been constructed in a spherical collar. There are two boundaries to consider. We can pay for an arbitrary bounded error on the inner collar because it is inside the actuator. On the outer collar even an exponentially small error must be cancelled. We do so by coupling a forward Dirichlet problem on $\Omega$ to the last inverse.

\subsection{Cutoffs and estimates for the approximate solution}
Use $r_s=1/2$, $r_f=5/2$, $L_f=2$ from Section~\ref{sec:radial}, a sufficiently large outer radius $r_o$ and $D_g>r_o+1$. Make the following choices of smooth cutoffs of $r$ before fixing the data.
\begin{itemize}

\item $\theta=0$ up to $r_{c0}$ and 1 from $r_{c1}$ with $r_s<r_{c0}<r_{c1}<1$, leaving a fixed margin inside the actuator. Place every high wall below $r_{c0}$ by choosing $\gamma<1$ close enough to 1 that $L_f\sqrt{1-\gamma}<r_{c0}-r_s$. This follows by the true Mills estimate and holds also for the fixed positive time margin and fixed-factor padding.
\item $\alpha=1$ up to $.75 r_o$ and 0 from $.8 r_o$, $\beta=0$ up to $.3 r_o$ and 1 from $.4 r_o$. Use $r_o$ so large that $.28r_o>r_f+1$. Retain the true free lift throughout the collar of interest. Here $\alpha$ is a spatial cutoff.

\end{itemize}
Write $h=\tau$ and $\mathcal L=\partial_t-\Delta$. Denote $A_b+g^a U_{\rm app}$ on the two sides of zero by $V_-$ and $V_+$, respectively. For $h\le0$ use \eqref{eq:sel6}, with $\sigma=11/20$, $n=5$, $c_{\rm out}=32D$, $c_{\rm in}=40D$ and an intermediate shift strictly between these two rates. The effective diffusion on escaping relative intervals is at most $D+o(1)$, so we can take $D_{\max}<32D/30$. For the two product bounds the powers of $x$ left after the division by the source weights are $2-n$ and $4-n$, both negative. Also $2c_{\rm out}>c_{\rm in}$. The normalized residual $\mathcal R_0(U_{\rm app})$ is $O(\Lambda^{-\delta})$ in both source norms for some $\delta>0$, using $\delta$ locally for an error exponent. Use the same even total order $k$ on the two sides of the inverse, with ordinary angular Sobolev indices $s,S$, $s>\dim\Sigma/2$. Let $W(T)$ be a smooth positive weight equal to $T^\sigma$ for low $T$ and $T^{-n}$ for high $T$.

For $0\le h\le h_*$ the approximation $V_+$ has the same initial value as the negative approximation and satisfies on the physical collar
\begin{equation}
 \frac{t}{M_0}|\mathcal L V_+-P(V_+)|
       \le C\Lambda^{-\delta}g^a W(T),\qquad
 \frac{t}{M_0}(1+|V_+|^{p-1})
       \le C_0+C_3 T^2 e^{-bT^2h}.                             \label{eq:phy1}
\end{equation}
The low multiplier $1+j/T^2$ is bounded on this fixed physical collar in the positive time interval. Constants may depend on the data and chosen history, but are independent of $K$. The second inequality uses the future decay of the leading real cell and the small high tails. In the inner comparison the pure forward part has $|W^o(h,z)|\le C e^{az}\exp(-b e^{2z}h)+C_M e^{-Mz}$ at high $z$ by Section~\ref{sec:glue}. The mismatch on the central range is $O(\Lambda^{-b'}(1+T)^C)$ in normalized value, so $j$ times its $(p-1)$st power is bounded after reducing $\xi$. In the outer comparison the real positive cells have the same leading exponential up to the forward log cutoff, with the higher positive weights absorbing logarithms as in Section~\ref{sec:cellscheme}. A uniform bound on the normalized oscillatory part alone would not give \eqref{eq:phy1}. Outside the support of the oscillatory part one uses the true ordinary solution $Y_+$ starting at $G(t_*)+F$. The low estimates hold also with first derivatives on the far cutoff. We use the central comparison again at $h_*$ in Section~\ref{sec:release}.

\subsection{The exterior equation before the departure}\label{sec:exterior}

Choose \emph{one} singular right inverse for the fixed negative approximation before coupling. For a trial normalized error $y$ in a small two-level ball write $V_i$ for the corresponding inner physical field $V_-+g^a y$, $\widetilde V=G+\theta(V_i-G)$, $A=G+\alpha(\widetilde V-G)$. No values of $V_i$ are used below the available wall. Take $\widetilde A=G+\eta(A-G)$ with $\eta=0$ below $.28r_o$, 1 on the support of $\beta$. Set
\[
 H_\alpha=\alpha P(\widetilde V)+(1-\alpha)P(G)-P(A)
        -2\nabla\alpha\cdot\nabla(\widetilde V-G)
        -\Delta\alpha(\widetilde V-G).
\]
Solve on $\Omega$ from zero with zero boundary values
\[
 \mathcal L C_e=
 C_e\int_0^1P'(\widetilde A+\lambda\beta C_e)\,d\lambda-H_\alpha.
\]
On the support of $\beta$ the factor multiplying $\beta C_e$ is the exact secant at $A$. On the support of $H_\alpha$, $\beta=1$. Consequently the residual of $A+\beta C_e$ outside the actuator is $\alpha(\mathcal L V_i-P(V_i))+[\mathcal L,\beta] C_e$. Prescribe precisely
\begin{equation}
        -(t/M_0)g^{-a}[\mathcal L,\beta] C_e                      \label{eq:phy2}
\end{equation}
as the extra normalized source on the inner domain, extending it by zero off the switch of $\beta$. This is the sign in the physical equation.

On the far annuli put $q=r-r_s$. For $0<t\le t_*$ the Mills formula gives $T=K e^{-q^2/(4Dt)}$ times factors bounded above and below by fixed powers of $t$, and $g/T\asymp q/t$. The low difference $V_i-G$ and its required derivatives are bounded by $C\,{\rm poly}(1/t,\Lambda) T^{a+\sigma}$, including the Lipschitz difference. This uses ordinary radial/time derivatives converted from the low units $T\partial_T,(T^2/j)\partial_h$ and weighted angular derivatives. At fixed exterior radii conversion costs only powers of $1/t,\Lambda$, also for the highest Sobolev level. Hence $\widetilde A$ is bounded, and $H_\alpha$ and its Lipschitz difference are $O(K^{-2})$ for sufficiently large fixed $r_o$. The exterior equation has a unique small mild solution by contraction on a bounded ball since $t_*\to0$. Gaussian domination of the Dirichlet heat operator and comparison with a constant potential give
\[
 |C_e|\le C e^{-Q/t},\quad Q=.027r_o^2
\]
on a slightly enlarged $\beta$ switch. Indeed $.35^2/4>.027$, with strict spatial margin. For differences the distributed term is bounded by $C\|\delta y\||C_{e,2}|$, which has the same propagation bound from $|H_{\alpha,2}|$ by a second Duhamel integral and the heat semigroup law. Globally $C_e=O(K^{-2})$ by the sup bound on $H_\alpha$.

For the derivatives on the smaller switch, write $f=C_e\int_0^1P'(\widetilde A+\lambda\beta C_e)d\lambda$ on the enlarged switch. For a smooth cutoff $\zeta$ there, zero off a compact annulus, the whole-space Duhamel formula uses
\[
      \mathcal L(\zeta C_e)=\zeta f+(\Delta\zeta)C_e
                                      -2\operatorname{div}(C_e\nabla\zeta).
\]
On a strictly smaller annulus where $\zeta=1$ the last two terms cost $C e^{-Q/t}$ in arbitrary fixed derivatives because their supports are separated, differentiating the kernel. For the first term, each spatial derivative on the kernel costs $C(t-s)^{-1/2}$ in the sup norm, and also in $L^\infty_r L^2_\omega$ for input and output supported or restricted to regular annuli. Indeed the absolute derivative is bounded by the widened Gaussian times this factor and the angular integral at fixed $r,r'$ is bounded by $C (t-s)^{-1/2}\exp(-c(r-r')^2/(t-s))$ for the widened Gaussian. Apply Schur on the sphere then integrate in $r'$. This proof also works for two rays.

First obtain $H^S$ angular control of $C_e$ with no other derivatives by induction in the number of rotations, using that the heat semigroup commutes with them. An extra rotation on the output costs one kernel derivative on a bounded annulus. At the preceding order the source product is controlled by the ordinary tame inequality in $H^j\cap L^\infty$ and the known sup bound. The coefficient $\widetilde A$ is uniformly controlled in those norms with polynomial costs. Keep a factor $e^{-Q/s}$ from $C_e$ also in the product differences, applying the same induction to $\delta C_e$ with its Lipschitz factor. Then use Cartesian derivatives of order $m$ followed by up to $S$ rotations. They commute with the heat equation. To gain one Cartesian derivative, commute it past the rotations at cost of terms of the same derivative type since $[\Omega,\partial_i]$ is a constant first derivative. For $m\le k$ the product bounds use the known $H^S$ norms of the $m$ ordinary derivatives of $\widetilde A$, at polynomial cost. This gains $k+1$ spatial derivatives of $C_e$. Recover the mixed time derivatives of total order at most $k+1$ from the local equation, inducting on time count. On the right the polynomial source then needs at most total order $k-1$. Use nested fixed annuli for these finitely many steps. Time convolutions with $(t-s)^{-1/2}s^{-m}e^{-Q/s}$ preserve $e^{-Q/t}$ at polynomial cost for all sufficiently small $t$. Thus no derivative of $H_\alpha$ is required, no global rotational symmetry of the domain is used, and the single extra derivative in the commutator is available.

Dividing \eqref{eq:phy2} by the low source weight costs at most
\[
 C\,{\rm poly}(\Lambda,1/t)
     e^{-(Q-(a+\sigma)q^2/(4D))/t} e^{-c_{\rm in} h}.
\]
The discarded factor $K^{-a-\sigma}$ is favorable. For $q\le .4r_o$ and $0<a\le1$, $(a+.55)q^2/(4D)\le .022r_o^2$. Also $-h=M_0\log(t_*/t)\le M_0t_*/t$ with $M_0t_*$ bounded in terms of $L_f,D$. Choose $r_o$ so that the remaining exponent pays this cost with a strict margin. The estimate is then $O(K^{-\zeta_0})$ for some $\zeta_0>0$ in both source norms and their Lipschitz differences. The choice depends only on the fixed exponents and radii. Here we take $n=5$, $c_{\rm out}=32D$, $c_{\rm in}=40D$ using the limiting high diffusion bound in Section~\ref{sec:lateweights}. Any finite polynomial loss in $1/t,\Lambda$ is absorbed. Both choices of the exterior size can therefore be made before $G,F$.

Apply the selected inverse to minus $\mathcal R_0(U_{\rm app})$ plus the nonlinear reaction remainder and \eqref{eq:phy2}. This is a contraction on a ball of radius $C\Lambda^{-\delta}$ by the product estimate following \eqref{eq:sel6}. At its fixed point the normalized inner residual is $F_0$ plus \eqref{eq:phy2}. On the support of $\nabla\beta$ and $\Delta\beta$ we have $\alpha\theta=1$. Converting \eqref{eq:phy2} back to physical units therefore cancels $[\mathcal L,\beta]C_e$. The term from $F_0$ vanishes separately,
\[
                 \alpha\theta (M_0/t)g^a F_0=0 .
\]
Indeed $F_0$ vanishes on $r\ge r_{c0}$ by Section~\ref{sec:support}, also on both derivative collars of $\theta$. On the unused core we use only the ordinary background. Thus no bound on the converted source deep inside that core is needed.

The fixed point gives $Y^-=A+\beta C_e$. The force equals the residual on a compact subset of the actuator. At $t\downarrow0$ with $K$ fixed the low $T$ decay on $r\ge r_{c0}>r_s$ beats every inverse power of $t$ after conversion of the needed jets. Hence the field joins $G(0)$ uniformly and the force is bounded. The outer term is a genuine mild solution with homogeneous Dirichlet trace. Subtract the ordinary heat solution with the resulting data and bounded source, or integrate the localized formulas from a positive time and pass to zero, to obtain the mild identity for $Y^-$. No limit of a zero-extended artificial derivative is used.

\subsection{The positive interval}\label{sec:positive}

Let $I$ interpolate from $G(t)$ to $Y_+(t)$ by a smooth scalar coefficient in $h$, 0 at 0 and 1 at $h_*$. Put
\[
 Z=G+\alpha[I+\theta(V_+-I)-G].
\]
Choose smooth spatial $\vartheta,\eta_f$ compactly supported in the actuator, each 1 on the region where $\theta\ne1$ and on an open enlargement. Use the bounded-on-bounded-sets feedback
\[
       \vartheta(\mathcal L Z-P(Z))-\eta_f[P(y)-P(Z)].
\]
For a solution from $Y^-(t_*)$ the error $e=y-Z$ solves
\[
 \mathcal L e=(1-\eta_f)[P(Z+e)-P(Z)]-
                         (1-\vartheta)(\mathcal L Z-P(Z)).
\]
The initial error is bounded by $C(\Lambda^{-\delta}g^a W+K^{-2})$ on the collar with only the latter term outside. The far switch of $\alpha$ adds at most $C K^{-2}$ to the physical residual by the true low bound and its first derivative. All remaining uncanceled errors satisfy \eqref{eq:phy1}.

Choose a smooth radial function $\varrho(r)$ equal to $r$ from $r_{c0}$ to $.8r_o$, constant near zero and beyond $.9r_o$, with range in a fixed compact interval of permitted radii strictly above $r_s$. Ensure that the lower saturation is above the moving wall and still strictly below $r_{c0}$. Evaluate $T,g$ at $\varrho$ in the following bound. For $0<b_0\le b$ put
\begin{equation}
 B=C (K^{-1}+\Lambda^{-\delta}g^a W(T))
     \exp\{C_1 h+C_2(1-e^{-b_0 T^2 h})\}.                       \label{eq:phy3}
\end{equation}
In particular the small \emph{physical} term $K^{-1}$ is multiplied by the same spatial factor as the normalized bound. On this fixed regular interval $t\asymp\Lambda^{-1}$, $h_t\asymp\Lambda^2$, $j/T^2\asymp1$ with constants allowed to depend on $r_o$. The first two radial derivatives of $\log T,\log g$ are $O(\Lambda),O(\Lambda^2)$ and their first derivatives in $h$ at fixed radius are bounded, by the true Bessel formulas. Choose $W$ with bounded first two logarithmic derivatives. The same logarithmic bounds hold for the sum in parentheses, by convex combination and the square of the first derivative. The spatial derivatives of $1-e^{-b_0 T^2 h}$ have these bounds too since $v^j e^{-v}$ is bounded. Consequently
\[
   |\Delta B|/B\le C(C_2)h_t,\qquad
   \partial_h\log B\ge C_1-C_4+C_2 b_0 T^2 e^{-b_0 T^2 h}.
\]
For the second inequality $T_h\ge0$ at the fixed radii for large $K$, since $T_t=D g g_T-(d_{\rm space}-1)g/r$ and $g_T\gtrsim\Lambda$ there. The radial Hessian is bounded also at the center by the constant saturation.

On $|e|\le 2B$, the physical secant divided by $h_t$ where the feedback is active or absent has absolute value after multiplication by $1-\eta_f$ bounded by $C'_0+C'_3 T^2 e^{-bT^2h}$. Indeed the contribution of $B^{p-1}/h_t$ tends to zero for fixed constants, using $jW^{p-1}\le C$ since $n>4$, $p\ge3$. Where $\varrho\ne r$ the reaction is eliminated by feedback or the reference is bounded ordinary data. Choose $C$ for the initial and residual bounds, $C_2$ to dominate the exponential part, then $C_1$ for all spatial and constant costs, then $K$ large. Thus \eqref{eq:phy3} is a supersolution for the absolute error on the bootstrap interval. Comparison gives $|e|\le B$ through $h_*$ by bounded continuation. This keeps the exterior value term $O(K^{-1})$ with a fixed multiplicative constant at every time. The possibly large supremum over radii of a traveling potential has not been integrated in time. After constructing the solution evaluate the feedback along it to obtain a particular bounded signed control in the actuator.
\section{Release of the thin annulus}\label{sec:release}

We now switch off the control. We first identify the physical height and width of the remaining wave. In the cubic case the heat bound based on absolute values alone has a logarithmic loss at precisely this scaling. Here the choice made in Section~\ref{sec:mass} enters.

\subsection{The profile at the switch}

Write $t_+=t_*\exp(h_*/M_0)$, $B_*=(M_0/t_*)^{1/2}\asymp\Lambda$, $q=r-r_f$. Choose a smooth radial cutoff $\chi$ identically one about $r_f$ with support in a small fixed regular annulus disjoint from the target support, inside the region $\theta=\alpha=1$. For the unit-peak pure drift-free line solution $W^o$ put $U_*(z)=W^o(h_*,\log\lambda-z)$ with $\lambda$ the fixed real dilation. The terminal data can be written
\[
       y(t_+)=b_K+\chi B_*^a U_*(B_*q)+e_K,\qquad
       \|b_K-G(0)-F\|_\infty\to0 ,
\]
where $b_K\in C_0$, $e_K$ is supported in a fixed regular annulus, and for some $\epsilon>0$
\begin{equation}
 \|e_K\|_\infty\le C B_*^{a-\epsilon},\qquad
 M(e_K):=\int\sup_\omega |e_K(r,\omega)|\,dr
                   \le C B_*^{a-1-\epsilon}.                     \label{eq:release4}
\end{equation}
The first bound may be weakened to $C B_*^a$ for the cubic. We check both estimates directly.

At $t_+$ with $|\log T|\le C\log\Lambda$ the Mills formulas and $\partial_h\log T$ in Section~\ref{sec:annular} give
\[
  \log T=-B_*q+D h_*+O(\Lambda^{-b_1}(1+\log\Lambda)^C),\qquad
             g/(B_*T)=1+O(\Lambda^{-b_1}(1+\log\Lambda)^C).
\]
Indeed at $r_f,t_*$ the logarithm is zero, $-\partial_r\log T=g/T$ and $\partial_h\log T=D+O((1+\log\Lambda)^C/\Lambda)$ in this range. The constants in the second bound also follow directly from $j/T^2$ there and $t/t_*=1+O(\Lambda^{-1})$. Integrate on the band, whose radial width is $O(\log\Lambda/\Lambda)$. The pure term in the real field is
$(g/T)^a W^o(h_*,\log(\lambda T)-D h_*)$, giving the displayed shift, with no extra amplitude $\lambda^a$. Its value and first derivative in the last variable are bounded at fixed positive time. The normalized difference from this term on $T$ between a fixed positive constant and $2\Lambda^\xi$ has size $O(\Lambda^{-b_2}(1+T)^C)$ before multiplication by $g^a$, by the same central estimate as in Section~\ref{sec:annular}. Take $\xi(C+a+2)<b_2/2$ as well. In the outer part of the transition the pure tail is smaller than every inverse power of $T$, and the ordinary field has bounded physical size. At small $T$ the normalized difference of the solution from the pure part after removing the lift is $O(\Lambda^{-b_2} T^\sigma)$ by the low estimates in Section~\ref{sec:trial}, using the true regular branch. At $T\le1$ on this physical collar the lift equals $G$ and $Y_+-G$ is bounded. Weighted errors from \eqref{eq:phy3} contribute at most $C\Lambda^{-\delta} B_*^a T^a W(T)$ everywhere on the comparison collar. Its normal integral costs an extra $C/B_*$ since $dr\le C\,dT/(B_*T)$ in magnitude.

For $T<\Lambda^{-\zeta}$ with fixed small $\zeta>0$ the low bound $C T^{a+\sigma}$ after division by $B_*^a$ is sufficient without a rate in the difference. The pure profile at the comparison edge has the same positive tail power, and one can integrate that tail in $B_* q$ directly. For $T>2\Lambda^\xi$ the high log cutoff has passed, so the ordinary field is exact there before \eqref{eq:phy3}. Again integrate the pure tail directly in $B_* q$. In the intervening band the bounded ordinary terms cost $O(B_*^{-a})$ in normalized value and at most an extra logarithm in normalized mass. On its complement away from the annulus, the forward approximation agrees with $Y_+$ on the inside and tends uniformly to $G$ on the outside. Here $Y_+-G$ is uniformly small off the target by strong continuity at $t_*$ and the bounded ordinary reaction over the vanishing forward duration. On this complement \eqref{eq:phy3} also tends to zero uniformly, since $T$ is either exponentially large or small. Use a further fixed cutoff equal to one on the indicated band to split the remaining error there into $e_K$ and a uniformly small part included in $b_K$. This proves \eqref{eq:release4} after decreasing $\epsilon$. One may choose the annulus wholly inside the available ball. Continuous $C_0$ traces follow from bounded physical source and positive-time heat smoothing.

\subsection{Absolute mass and higher powers}
For a function supported in a fixed regular annulus $I$ define $f^*(r)=\sup_{\omega'}|f(r,\omega')|$ there and zero elsewhere. For $0<t\le1$, by domination and integration in angle, on a slightly larger regular annulus $J$ one has
\[
 S_D(t)|f|(r,\omega')\le C t^{-1/2}
 \int_I e^{-(r-r')^2/(4t)}f^*(r')\,dr'.
\]
Indeed the squared distance is $(r-r')^2+rr'|\omega'-\omega''|^2$, and the angular integral of the second Gaussian is bounded by $Ct^{(d-1)/2}$, also for $d=1$ with two rays. Outside $J$ the bound is $Ct^{-d/2}e^{-c/t}M(f)$. In particular
\begin{equation}\label{eq:annheat}
 \|S_D(t)|f|\|_\infty\le\min(\|f\|_\infty,C M(f)t^{-1/2}),\qquad
 M_J(S_D(t)|f|)\le C M(f),
\end{equation}
where $M_J$ restricts the radial integral to $J$. These estimates also apply inside a Duhamel integral, by positivity. No symmetry of the domain or of the data is needed.

For $p>3$ let $f$ be the annular perturbation $\chi B_*^a U_*(B_*q)+e_K$, $m_f=M(f)$, $E=\|f\|_\infty$. Then $m_f\to0$ and $m_f E^{(p-3)/2}$ can be made as small as needed by the pure choice of Section~\ref{sec:delay}, since $a-1+a(p-3)/2=0$. The integral on $(0,\infty)$ of $\min(E,Cm_f/\sqrt t)^{p-1}$ is $(1+2/(p-3))C^2m_f^2 E^{p-3}$. Compare the free physical continuation with the uniformly bounded free solution from $b_K$. If $D_1$ is the difference, the absolute secant is bounded by $C(1+|D_1|^{p-1})$. Under $\int_0^t\|D_1\|_\infty^{p-1}\le1$ comparison gives the heat estimate up to a fixed factor. The small product makes this bootstrap strict. At time $m_f$ (or any positive vanishing time for $m_f=0$) the difference tends uniformly to zero.

\subsection{Signed evolution in the cubic case}

Take $p=3$, write $B=B_*$ and reset the time origin to $t_+$. Let $U$ be the pure line solution from $U_*$. Translation and reflection preserve the conclusion of Section~\ref{sec:mass}. Including its first bounded interval, the solution satisfies
\[
 \int_0^\infty\|U(s)\|_\infty^2\,ds<\infty,\qquad
 \|U(s)\|_1\le C(1+s)^{-1/2}.
\]
The initial profile and its derivative have tails of every polynomial order by the positive time estimates in Section~\ref{sec:glue}. The potentials of the linear equations for $U$ and $U_z$ are $U^2$ and $3U^2$, respectively. Heat comparison on finite intervals therefore gives
\[
 |U(s)|+|U_z(s)|\le C S_{\mathbb R}(s)(|U(0)|+|U_z(0)|)
 \le C_j (1+s)^{j/2}(1+|z|)^{-j}
\]
for every fixed $j$, where $S_{\mathbb R}$ is the free line heat semigroup. The second estimate follows from the Gaussian moment bound using $1+|z|\le(1+|z-w|)(1+|w|)$. Both functions have uniformly bounded $L^1$ and supremum norms.

Put $H=(1+\log B)^2$ and $T_B=H/B^2$. Denote by $G_B$ the free solution for $P$ from $b_K$, bounded on a fixed positive interval by uniform convergence of the data. Compare with
\[
 V_B=G_B+F_B,\qquad F_B(t,r)=\chi(q)B U(B^2t,Bq).
\]
For $R_B=\mathcal L V_B-P(V_B)$ we have
\begin{align*}
 \mathcal L F_B-F_B^3
  & = B^3(\chi-\chi^3)U^3-2B^2\chi'U_z-B\chi''U
       -\frac{d-1}{r}(B\chi'U+B^2\chi U_z),\\
 P(G_B+F_B)-P(G_B)-F_B^3
  &=(3G_B+a_2)F_B^2+(3G_B^2+2a_2G_B+a_1)F_B ,
\end{align*}
where $a_2,a_1$ are the quadratic and linear coefficients. The constant term cancels. On the supports of $\chi-\chi^3,\chi',\chi''$ one has $|Bq|\ge cB$, so every fixed power can be gained from the tail estimates for $B^2t\le H$. Curvature and the quadratic cross term cost $O(B^2)$ in supremum and $O(B)$ in mass by $dr=dz/B$. Thus
\[
 \sup_{t\le T_B}\|R_B(t)\|_\infty\le C B^2,\quad
 \int_0^{T_B} M(R_B(t))\,dt\le C H/B,\quad
 \int_0^{T_B}\|V_B(t)\|_\infty^2\,dt\le C.
\]
The last estimate uses the integrated potential of the line solution.

For the actual free evolution $y_B$ put $D_B=y_B-V_B$. Its initial value is $e_K$. The equation for $D_B$ has source $-R_B$ and secant bounded by $C(1+|V_B|^2+|D_B|^2)$. Comparison up to any time of bounded existence in this interval gives
\[
 |D_B(t)|\le C_0\exp\left(C\int_0^t\|D_B(s)\|_\infty^2\,ds\right)
 \left(S_D(t)|e_K|+\int_0^t S_D(t-s)|R_B(s)|\,ds\right).
\]
Write $m_B=M(e_K)$, $E_B=\|e_K\|_\infty$. By \eqref{eq:release4}, $E_B\le CB$ and $m_B=o((\log B)^{-1/2})$. Splitting \eqref{eq:annheat} at $(Cm_B/E_B)^2$ gives
\[
 \int_0^{T_B}\|S_D(t)|e_K|\|_\infty^2\,dt
 \le C m_B^2\left(1+\log^+\frac{T_B E_B^2}{C^2 m_B^2}\right)=o(1),
\]
with zero contribution for zero data. Indeed $T_B E_B^2\le CH$ and $m_B^2|\log m_B|\to0$. The forcing term in parentheses is bounded in supremum by $CB^2t$, with squared integral $O(H^3/B^2)$. Thus the assumption that the integrated squared supremum of $D_B$ is at most one improves to a bound below $1/2$. The error stays bounded by $C(E_B+H)$, so continuation gives the estimate through $T_B$.

On a slightly larger annulus $J$ the same comparison and \eqref{eq:annheat} give
\[
 M_J(D_B(T_B))+\|D_B(T_B)\|_{L^\infty(\Omega\setminus J)}
       \le C(m_B+H/B),\qquad
 \|D_B(T_B)\|_\infty\le C(Bm_B/\sqrt H+H)\le C'B .
\]
The mass of $F_B(T_B)$ is at most $C(1+H)^{-1/2}$. Choose a cutoff $\zeta$ equal to one on $J$, supported in a still larger regular annulus inside the ball of radius $D_g$. At this actual time split the data as
\[
 \widetilde b_B=G_B(T_B)+(1-\zeta)D_B(T_B),\qquad
 \widetilde f_B=F_B(T_B)+\zeta D_B(T_B).
\]
The bound on the mass over the larger annulus follows also from the supremum outside $J$. Hence $\widetilde b_B\to G(0)+F$ uniformly,
$E'=\|\widetilde f_B\|_\infty=O(B)$ and
$m'=M(\widetilde f_B)=o((\log B)^{-1/2})$.
On a fixed short interval of length $t_0$ the free evolution from $\widetilde b_B$ is uniformly bounded and
\[
 \int_0^{t_0}\min(E',Cm'/\sqrt t)^2\,dt
 \le C(m')^2\left(1+\log^+\frac{t_0(E')^2}{C^2(m')^2}\right)\longrightarrow0 .
\]
Apply the same comparison with this bounded evolution and zero residual. At time $m'$ after $T_B$ the difference is at most $C\sqrt{m'}$, with an arbitrary vanishing positive time allowed for zero perturbation. Thus the actual solution approaches $G(0)+F$ uniformly. This second use of the absolute mass estimate works because the signed line evolution has already reduced the mass.

\subsection{Completion of the proof}
In both cases the times following the preliminary smoothing tend to zero. The free solutions from the converging backgrounds converge at these times to their common limiting data by strong continuity on $C_0$ and the uniform reaction bound. Given the time limit $b$ and tolerance $\epsilon$ in Proposition~\ref{prop:ball}, choose the smoothing duration below $b/2$ with error below $\epsilon/2$, then $K$ large enough that the remaining duration and error are below $b/2$ and $\epsilon/2$. The control is bounded for this choice, is supported compactly in the unit actuator and vanishes during the free intervals. This proves Proposition~\ref{prop:ball} and hence Theorem~\ref{thm:main} by Section~\ref{sec:reduction}.

\section*{AI assistance}
OpenAI Codex and Dot were used to develop the argument, carry out exploratory calculations and prepare proof drafts. Codex also assisted with writing and reviewing the manuscript. The numerical experiments are not inputs to the proof.

\end{document}